\documentclass[12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{mathrsfs}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{array}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage[left=3cm,right=3cm,top=3cm,bottom=3.5cm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{hyperref}
\allowdisplaybreaks[2]

\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  bookmarksdepth=2,pdfauthor={}}
\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]

\newtheorem{theorem}[thm]{Theorem}
\newtheorem{proposition}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{corollary}[thm]{Corollary}

\theoremstyle{definition}

\newtheorem{definition}[thm]{Definition}

\theoremstyle{remark}

\newtheorem{remark}[thm]{Remark}

\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*}
\setlist{itemsep=3pt,topsep=5pt}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\T}{\mathbb{T}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}

\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Id}{Id}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\Span}{span}

\title[Isometric embeddings in \(\mathbb{R}^{\,n(n+1)/2+28}\)]{EVERY CLOSED SMOOTH \(n\)-MANIFOLD EMBEDS
    ISOMETRICALLY IN \(\mathbb{R}^{\,n(n+1)/2+28}\)}
\author{Wenchang Yang}
\address{Tsinghua University, Beijing, China}
\author{Yi Wang}
\address{Tsinghua University, Beijing, China}
\date{}

\begin{document}

\begin{abstract}
    We prove that every closed smooth Riemannian
    \(n\)-manifold admits a smooth isometric embedding
    into \(\mathbb{R}^{s_n+28}\), where \(s_n=n(n+1)/2\).
    This improves the previous upper bound
    \(s_n+\max\{n+5,\,2n\}\) to a dimension-independent
    surplus of \(28\).
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{paper:introduction}

Let $(M,g)$ be a smooth Riemannian manifold of dimension $n$. An
isometric embedding of $(M,g)$ into $\R^N$ is a smooth embedding
$f:M\to\R^N$ satisfying
\begin{equation}\label{paper:isometry}
 \ip{df_x(u)}{df_x(v)}=g_x(u,v)\qquad(x\in M,\ u,v\in T_xM).
\end{equation}
In local coordinates this is a system of
\[
 s_n=\frac{n(n+1)}2
\]
equations, one for each independent metric coefficient, and $N=s_n$ is
the smallest dimension in which one can expect solvability for every
metric (Remark~\ref{paper:sharpness}). We call $N-s_n$ the
\emph{surplus}. Nash \cite{Nash} proved that every closed Riemannian
manifold embeds isometrically in a Euclidean space, and G\"unther
\cite{Gunther1989,Gunther1991} obtained the sharpest classical bound
\[
 N=\max\Bigl\{\tfrac{n(n+5)}2,\ \tfrac{n(n+3)}2+5\Bigr\}=s_n+\max\{2n,\ n+5\}.
\]
In these results the surplus
grows linearly with $n$. The main result of this paper replaces it by a
constant.

\begin{theorem}\label{paper:main}
Every closed smooth Riemannian manifold $(M^n,g)$ admits a smooth isometric
embedding into $\R^{s_n+28}$.
\end{theorem}

No orientability, parallelizability, connectedness or Euler
characteristic assumption is made. For $n\le14$ the theorem follows from
the classical bound, since $\max\{2n,n+5\}\le28$ exactly when $n\le14$;
its content is the range $n\ge15$. The seven-label construction
described below is used for $n\ge16$, and the case $n=15$ uses a
nowhere-zero vector field, which exists on every closed odd-dimensional
manifold (\S\ref{global:dimension}).

\begin{remark}[The universal dimension $s_n$ cannot be lowered]
\label{paper:sharpness}
Let $N<s_n$. Then some smooth metric on the torus $\T^n$ admits no
$C^\infty$ isometric immersion into $\R^N$. Indeed, fix $k\ge0$ and
consider maps $F$ defined near $0\in\R^n$ with $F(0)=0$. The $k$-jet at
$0$ of $(dF)^TdF$ depends polynomially on the $(k+1)$-jet of $F$. The
$(k+1)$-jets form a space of dimension at most $N\binom{n+k+1}n$, and the
$k$-jets of symmetric matrices a space of dimension $s_n\binom{n+k}n$.
Since $\binom{n+k+1}n=\frac{n+k+1}{k+1}\binom{n+k}n$, the first is
smaller than the second as soon as $(s_n-N)(k+1)>Nn$, which holds for
large $k$. For such $k$ the image of the jet map has measure zero, so it
misses a jet with positive definite constant term. Its Taylor polynomial
is a positive definite metric near $0$; gluing it to the flat metric by
a cutoff equal to $1$ near $0$ and supported where the polynomial metric
is positive definite gives a smooth metric on $\T^n$, and an isometric
immersion of it would realize the omitted jet.
\end{remark}

\subsection*{Background}
A map is \emph{free} if its first and second derivatives
$\partial_iF$, $\partial_i\partial_jF$ are linearly independent. For a free
map the linearized metric operator has an algebraic right inverse, and
this is the mechanism of the classical proofs \cite{Nash,Gunther1989}.
It costs a surplus linear in $n$ twice over. First, a free map needs
$N\ge n+s_n$, simply to accommodate its columns. Second, a free map
exists only if there is a bundle monomorphism
$J(TM)=TM\oplus\Sym^2TM\to\varepsilon^N$, and for general $M$ the
characteristic classes of $J(TM)$ obstruct such a monomorphism unless
$N-(n+s_n)$ is comparable to $n$.

\subsection*{The idea of the proof}
We replace freeness by a weaker condition. A covector $\xi$ is
\emph{good} for an immersion $F$ if the second fundamental form of $F$
is injective on $\Sym^2(\ker\xi)$, and $F$ is \emph{phase regular} if
every point has a good covector; no continuity of the good covector is
required. For phase-regular maps an exact metric correction holds as
soon as $N\ge s_n+1$ (Theorem~\ref{foundation:metric-repair}), with all
derivatives in transverse parameters, uniformly over atlases with any
number of charts, and for polynomially degenerating phase margins
(Theorem~\ref{foundation:polynomial-repair}). The global problem is then
reduced, by composing with fast phases on products of Hopf spheres
(Theorem~\ref{foundation:selector-assembly}), to the construction of one
exactly isometric phase-regular map, a \emph{selector}, on a model
space.

A genuinely free structure is needed only on a subbundle of $TM$ of rank
$m=n-6$, whose complement in the target has rank comparable to $n$, so
that general position applies. The remaining six tangent directions are
carried by an exactly isometric free map of a product of six Hopf
spheres into $\R^{28}$ (Theorem~\ref{hopf:main}), and the mixed second
derivatives between the two blocks are produced by a normal tensor
$T:E\otimes\R^7\to W$ with seven labels. Its coefficients come from a
four-dimensional space of $3\times3$ matrices, the complement of an
orthogonal product configuration of Tiles type from the theory of
unextendible product bases \cite{DiVincenzoTerhal2000}. The tensor must
satisfy a flat alternating Gram identity, two regularity conditions and
the bound
\[
 \dim_\C\mathcal B_T\le4
\]
on the complex family $\mathcal B_T$ of five-dimensional label planes
$H\subset\C^7$ with $\ker T_\C\cap(E_\C\otimes H)\ne0$. This bound is
proved by two incidence counts, one over the region where the six
active directions split off (Theorem~\ref{ext:exterior}) and one over
the corank-one locus of a generic six-frame
(Proposition~\ref{core:main}). It controls the characteristic variety of
the mixed rows of the metric equation, which leads to a periodic
differential right inverse (Proposition~\ref{analytic:critical-inverse}).
The bound $4=k-2$, with $k=6$ active variables, is critical: the raw
characteristic locus then has dimension at most $k$, and Lagrangian
components are excluded by a Hessian identity and polynomial jet
interpolation on the Hopf spheres.

The dimension count is as follows. For $n=m+6$ the principal model
consists of a free block in $\R^{j_m}$, $j_m=m+s_m$, a seven-frame of
normal vectors, and a residual normal bundle of rank $5(m+1)+10$, for a
total of
\[
 D_P=j_m+7+5(m+1)+10=s_n+1 .
\]
The old map lies in a hyperplane of dimension $D_P-1$. The six active
directions are carried by the free Hopf block in $\R^{j_6+1}=\R^{28}$,
whose unit cofactor normal plays the role of the remaining model
coordinate, so that
\[
 N=(D_P-1)+(j_6+1)=s_n+28 .
\]
Section~\ref{limits:floor} shows that $28$ is the least surplus
compatible with the full complex seven-label condition and these two
identities. This is a limitation of the construction, not an
obstruction to isometric embeddings in smaller dimension.

\subsection*{Organization of the paper}
Section~\ref{sec:outline} describes the proof step by step and
Section~\ref{global:inputs} fixes notation. Section~\ref{foundationF:section}
proves the foliated, parametric and relative free realization theorem,
Section~\ref{hopf:section} constructs exact free Hopf blocks, and
Section~\ref{foundation:repair} proves the exact metric correction.
Section~\ref{foundation:assembly} passes from selectors to isometric
immersions and then to embeddings. Section~\ref{global:source-bundles}
constructs the source bundles and their complete boundary classes.
Sections~\ref{ext:seed-section}--\ref{sec:core} construct the
seven-label tensor: the coefficient model (\S\ref{ext:seed-section}),
the incidence estimates (\S\ref{ext:incidence-section}), the exterior
count (\S\ref{ext:exterior-section}) and the core count
(\S\ref{sec:core}). Sections~\ref{global:active} and~\ref{global:collar}
prepare the active block, the protected collar and the horizontal
frame, and Sections~\ref{analytic:setup}--\ref{analytic:hopf} construct
the periodic inverse. Section~\ref{global:completion} completes the
metric, Section~\ref{global:line-absorption} absorbs the surviving line,
and Section~\ref{global:dimension} proves Theorem~\ref{paper:main} in all
dimensions. Section~\ref{limits:floor} proves the lower bound within the
construction. Appendix~\ref{appendix:certificates} specifies the finite
exact computations used in the proofs.

\section{Outline of the proof}\label{sec:outline}

Throughout, $\gamma(F)=(dF)^TdF$ denotes the induced metric. We fix
$n\ge16$ and the parameters
\begin{equation}\label{paper:parameters}
 q=7,\qquad k=6,\qquad m=n-6,\qquad M=n-5,\qquad r=n-4,
 \qquad c=5,\qquad C_0=10;
\end{equation}
the cases $n\le15$ are treated in \S\ref{global:dimension}.

\subsection*{Step 1: Free realization}
Free maps realizing a prescribed complete formal class with prescribed
leaf metric exist in the foliated, parametric and relative setting when
the target exceeds $j_d$ by at least five
(Theorem~\ref{foundationF:realization}). The class is realized by the
higher-order ample theorem, the map is shortened along the leaves, and
the deficit is added by a supported metric primitive with parameters
built on G\"unther's construction.

\subsection*{Step 2: Exact free Hopf blocks}
On a product of $d$ Hopf spheres there is an exactly isometric free map
into $\R^{j_d+1}$, one dimension more than the number of its columns,
independently of the sphere sizes (Theorem~\ref{hopf:main}). The
induction adds one sphere at a time with an orthogonal matrix primitive
whose orbit moments are prescribed exactly, and removes the remaining
error by an exact metric correction on a torus bundle.

\subsection*{Step 3: Exact metric correction}
For a phase-regular map in $\R^N$, $N\ge s_n+1$, every nearby positive
metric is induced by a nearby map
(Theorem~\ref{foundation:metric-repair}). Positive defects are produced
by the quadratic part of high-frequency normal waves in good phases, and
the oscillatory errors are removed by finite differential formulas; one
smooth iteration converges in every norm, including transverse
derivatives. A quantitative form allows phase margins and reference
bounds that degenerate polynomially in a small parameter
(Theorem~\ref{foundation:polynomial-repair}).

\subsection*{Step 4: Selectors and embeddings}
A selector is an exactly isometric phase-regular map on
$B\times(S^{2C-1})^s$, isometric along the Hopf directions with
coefficients in a bundle $W\subset B\times\R^s$. Composing a selector
with fast Hopf phases and correcting the small metric error by Step~3
gives an isometric immersion of every closed $(M,g)$ with $TM\cong f^*W$
(Theorem~\ref{foundation:selector-assembly}). For $N\ge s_n+2$ exactly
isometric families of probes remove double points
(Theorem~\ref{foundation:embedding-upgrade}).

\subsection*{Step 5: Source bundles}
A generic six-frame in $TM$ has corank at most one, along a core of
dimension at most five, where it determines a possibly nonorientable
line (Proposition~\ref{global:prepared-source}). Two source transports
identify the complete boundary classes of the exterior and the core
(Proposition~\ref{global:source-transports}).

\subsection*{Step 6: The seven-label tensor}
For symmetric operators on $E$ the tensor $T:E\otimes\R^7\to W$ of
\S\ref{ext:seed-section} has a flat alternating Gram, by the
partial-transposition invariance of the Tiles projector. Symmetric
evaluation bounds the cokernels in the incidence counts
(\S\ref{ext:incidence-section}). The exterior count, with old rank
$M\ge9$ and reserve $C_0=10$, and the core count, with old rank $r\ge12$
and reserve $c=5$, give parameters with $\dim_\C\mathcal B_T\le4$ and the
regularity used later (Theorem~\ref{ext:exterior},
Proposition~\ref{core:main}).

\subsection*{Step 7: Active block, collar and frames}
The active free block shares its unit cofactor normal with one model
coordinate (Proposition~\ref{global:shared-normal}). The activity is
selected before the tensor is perturbed, a normalized collar scaling
keeps the boundary data, and the actual normal frame is made horizontal
by an $h$-principle for an infinitesimally invertible relation
(\S\ref{global:collar}).

\subsection*{Step 8: The periodic mixed inverse}
With the tensor fixed, the mixed rows of the metric equation lead to a
periodic operator on the active Hopf source. Its adjoint presents a
$\mathscr D$-module whose characteristic variety is controlled by the
bad-label set. Relative involutivity \cite[Theorem~2.1]{Wu}, the
exclusion of Lagrangian components for a polynomial activity, and one
killing point on every orbit show that the module vanishes, which gives
a differential right inverse depending smoothly on all parameters
(Proposition~\ref{analytic:critical-inverse}).

\subsection*{Step 9: Completion and the surviving line}
The selector is completed to any finite precision by the periodic
inverse and the free pairing inverses
(Proposition~\ref{global:finite-completion}) and made exact by
Theorem~\ref{foundation:polynomial-repair}. Over the core, the surviving
line is absorbed by a twisted normal construction in the same target
(Theorem~\ref{global:line-exact}).

\subsection*{Logical dependence}
Steps~1 and~2 are independent of each other and of Step~3. Step~3 is
used in Steps~4, 7 and~9, Step~1 in Step~9 and in the cases $n\le15$,
and Step~2 in Step~7. Steps~6 and~8 use no analytic input from
Steps~1--4.

\section{Notation and conventions}
\label{global:inputs}

All manifolds, bundles, metrics, and maps are smooth unless another
regularity is specified.  A closed manifold is compact and has no
boundary.  We write
\[
 s_d=\frac{d(d+1)}2,\qquad j_d=d+s_d,\qquad
                  J(E)=E\oplus\Sym^2E.
\]
The trivial real bundle of rank $a$ is denoted by $\varepsilon^a$.
Inner products identify duals when no ambiguity can result.
Symmetric powers carry their induced inner products; changing their
normalization changes only positive constants in singular value
estimates.

Let $E\subset TX$ be an integrable distribution.  A torsion-free
connection along its leaves defines the \emph{complete column map}
of a map $F:X\to\R^N$ by
\[
 J_EF(v,S)=d_EF(v)+\operatorname{Hess}_EF(S).
\]
The map is \emph{$E$-free} if this bundle map is injective.
Changing the leaf connection adds first columns to second columns;
the resulting triangular operation preserves injectivity and gives a
homotopy through injections.  The \emph{complete free class} is the
homotopy class of the injection $J_EF$, including its first
columns.  A prescribed formal free class is a given bundle
monomorphism $J(E)\to\varepsilon^N$.  Relative classes agree with
the actual complete jet on a neighborhood of the prescribed closed
set.

For an integrable rank-$n$ distribution $D$, $n\ge2$, put
\[
 \gamma_D(F)=d_DF^*d_DF,
 \qquad
 B_F=\Pi_{d_DF(D)^\perp}\operatorname{Hess}_DF.
\]
The second expression is independent of the leaf connection.
A $D$-immersion is \emph{phase regular} if at every point there is
a nonzero covector $\xi\in D^*$ such that
$B_F|_{\Sym^2\ker\xi}$ is injective.  Such a covector is
called \emph{good}.  With fixed auxiliary tangent norms, the
\emph{best-phase margin} is
\[
 \mu(F,x)=\max_{|\xi|=1}
            \sigma_{\min}\bigl(B_F(x)|_{\Sym^2\ker\xi}\bigr).
\]
It is a continuous positive function for a phase-regular map.
No continuous choice of a maximizing covector is required.  Norms
of a partial map include all source derivatives, including slow
parameters and directions transverse to the leaf distribution,
unless a fiber norm is indicated.

\begin{theorem}[Parametric relative open ample theorem]
\label{global:ample}
Let a first-order differential relation for sections of a smooth
fibration be open and ample in its principal affine slices.  Then a
formal solution is homotopic through formal solutions to a
holonomic solution.  The statement holds for compact parameter
families and relative to a neighborhood where the family is
already holonomic.
\end{theorem}

We use this theorem in the form of
\cite[Theorem~18.4.1]{EM2002}.  Each application below checks the
principal affine slices.  The corresponding higher-order ample
theorem is used only in the free-realization argument, with the
slice check in Lemma~\ref{foundationF:holonomic}; see
\cite[Chapter~VIII, Theorem~8.12]{Spring1998}.

The foundational results are proved in the next four sections.
Theorem~\ref{foundationF:realization} realizes
a complete formal free class with its prescribed leaf metric and
actual relative data.  Theorem~\ref{hopf:main} constructs exact
free Hopf blocks in $\R^{j_d+1}$.
Theorems~\ref{foundation:metric-repair} and
\ref{foundation:polynomial-repair} give exact metric correction,
including all parameter derivatives and polynomially degenerating
phase margins.  Theorems~\ref{foundation:selector-assembly} and
\ref{foundation:embedding-upgrade} pass from a bundle selector
to an isometric immersion and then to an embedding.
Their dimension bounds are checked at each use.

A \emph{bundle selector} is defined as follows.  For a
Euclidean subbundle $W\subset B\times\R^s$, let $Y_j$
be the period-one Hopf generators on $(S^{2h-1})^s$ and let
\[
              Y_w=\sum_{j=1}^s w_jY_j\qquad(w\in W_b).
\]
These vectors define an integrable distribution on
$B\times(S^{2h-1})^s$, since their coefficients are constant
along each Hopf product.  A selector is an actual map whose
Gram matrix on this distribution is the given metric of $W$ and
whose best-phase margin is positive.  The coefficient bundle,
its inclusion, and the number of sphere factors are fixed
before the sphere dimension is chosen.

\section{Relative realization of free leaf metrics}
\label{foundationF:section}

Let $D\subset TX$ be an integrable distribution of rank $d$ and put
$j_d=d+d(d+1)/2$. A torsion-free connection adapted to $D$ identifies
the complete leaf derivative of $f:X\to\R^N$ with
\[
 J_Df:D\oplus\Sym^2D\longrightarrow\varepsilon^N,
 \qquad J_Df(v,S)=d_Df(v)+\operatorname{Hess}_Df(S).
\]
We call $f$ \emph{$D$-free} when this map is injective. Changing the
adapted connection adds first columns to second columns and therefore
preserves freeness and the complete formal class. Write
$\gamma_D(f)=(d_Df)^*d_Df$.

In this section we show that a free map with prescribed leaf
metric exists in every complete formal free class, relative to
prescribed data and in families. The proof combines the higher-order
open ample theorem
\cite[Chapter VIII, Theorem 8.12 and its relative extension construction]{Spring1998}
with a parametrized form of G\"unther's local metric modification;
the threshold $N\ge j_d+5$ is that of \cite[Satz~3.3]{Gunther1989}.
Subsection~\ref{foundationF:primitive-subsection} proves the local
modification, with its dependence on transverse variables, and the
last subsection proves that the complete class is preserved.

\begin{theorem}[Relative free realization]
\label{foundationF:realization}
Let $\pi:X\to B$ be a smooth submersion of compact smooth manifolds,
with $\partial X=\pi^{-1}(\partial B)$ when a boundary is present,
and let $D\subset\ker d\pi$ be integrable of rank $d\ge1$.
Suppose $N\ge j_d+5$, and let $h$ be a positive smooth metric on $D$.
Let $A\subset B$ be closed and contain $\partial B$. On
$\pi^{-1}(U)$, for a neighborhood $U$ of $A$, prescribe a smooth
$D$-free map $f_A$ with $\gamma_D(f_A)=h$.

Suppose that a bundle monomorphism
\[
 J:D\oplus\Sym^2D\longrightarrow\varepsilon^N
\]
agrees with $J_Df_A$ near $\pi^{-1}(A)$. Then there is a smooth
$D$-free map $g:X\to\R^N$ such that
\[
 \gamma_D(g)=h,\qquad g=f_A\quad\hbox{near }\pi^{-1}(A),
\]
and $J_Dg$ is homotopic to $J$ through bundle monomorphisms,
relative to a neighborhood of $\pi^{-1}(A)$.

If $J=J_Df$ for an actual global $D$-free map $f$ extending the
prescribed data, $f$ and $g$ can be joined by an actual smooth path
of $D$-free maps with the same relative condition. These conclusions
hold for compact smooth families without increasing $N$; prescribed
family data are retained wherever they are already free and induce
the prescribed metric.
\end{theorem}

\subsection{Realizing the complete formal free class}

\begin{lemma}[Holonomic free columns]
\label{foundationF:holonomic}
Let $D\subset TX$ be integrable of rank $d$, let $X$ be compact,
and suppose $N\ge j_d+1$. A monomorphism
$J:D\oplus\Sym^2D\to\varepsilon^N$ that agrees
with the complete derivative of a smooth map $f$ near a closed set
$K$ is homotopic, relative to a neighborhood of $K$, to $J_DF$
for a smooth $D$-free map $F$. One may require $F=f$ near $K$
and arbitrary $C^0$ approximation to $f$. If the first component of
$J$ is $d_Df$ on all of $X$, one may require $C^1$ approximation.
When $X$ has boundary, $K$ contains a boundary collar.
\end{lemma}
\begin{proof}
Choose an adapted torsion-free connection and a complement
$TX=D\oplus C$. Such a connection is obtained by combining the
coordinate connections of foliation charts with a partition of unity:
torsion-freeness and preservation of $D$ in its own directions are
affine conditions. Write $J=(j_1,j_2)$ and extend its first component
to a formal full derivative by
\[
 L(v+c)=j_1(v)+df(c),\qquad v\in D,\ c\in C.
\]
Its value component is $f$. A formal covariant Hessian is freely
specifiable as a symmetric tensor on $TX$; extend $j_2$ by the
actual Hessian of $f$ on summands with an argument in $C$.
These are full formal jets with the prescribed actual jets near $K$.

Consider the open first-order relation of derivatives injective on
$D$. In a principal affine slice the derivative varies by
$\zeta\otimes u$, $u\in\R^N$. If $\zeta|_D=0$,
the slice is either empty or unrestricted. Otherwise choose a basis
$v_1,\ldots,v_d$ of $D$ with $\zeta(v_i)=0$ for $i<d$
and $\zeta(v_d)=1$. Only the last first column varies. In a
nonempty slice its forbidden values form an affine subspace of
codimension $N-d+1\ge2$. Its complement is connected and its
convex hull is the whole affine space. The relation is therefore
ample in every full-source principal direction.

The relative first-order open ample theorem
\cite[Theorem 18.4.1]{EM2002} gives a formal first-jet homotopy
$(f_t,L_t)$ to the derivative of a map $f_1$, preserving injectivity
on $D$ and the prescribed neighborhood. Relative smoothing makes
this homotopy smooth and stationary near its endpoints; openness
preserves its rank conditions. Put $j_{1,t}=L_t|_D$, let
$j_{1,t}^{+}$ be its smooth metric left inverse, and solve
\[
 \dot T_t=(\dot j_{1,t})j_{1,t}^{+}T_t,\qquad T_0=\operatorname{Id}.
\]
The solution is invertible and satisfies $T_tj_1=j_{1,t}$ by
uniqueness. It is the identity on the protected neighborhood.
Consequently $(j_{1,t},T_tj_2)$ remains a monomorphism throughout.
At the endpoint its first component is $d_Df_1$.

Now consider the open second-order relation of complete free leaf
columns. Its principal variation fixes the full first jet and adds
$\zeta^2\otimes u$ to the covariant Hessian. If $\zeta|_D=0$,
the slice is again empty or unrestricted. Otherwise, in the basis
just used, only the $(v_d,v_d)$ Hessian column changes. A nonempty
slice fixes $j_d-1$ independent other columns; its forbidden affine
subspace has codimension $N-j_d+1\ge2$. Thus this relation is
ample in every principal direction, including directions with
transverse components.

We use the higher-order theorem only in its $C^{1}$-dense form with
holonomic lower jet \cite[Chapter VIII, Theorem 8.12 and its relative
extension construction]{Spring1998}: if $\mathcal R\subset J^2(X,\R^N)$
is open and ample in every principal direction, then every section
$\alpha$ of $\mathcal R$ whose $1$-jet component is holonomic,
$\alpha=(j^1f_1,\mathsf H)$, is homotopic through sections of
$\mathcal R$, relative to a neighborhood where it is already holonomic,
to a holonomic section $j^2F$, with $j^1F$ arbitrarily $C^0$-close to
$j^1f_1$. The holonomy of the lower jet is needed: for formal
sections without it the second-order statement fails in general. The
relation $\partial_\theta f>0$ in $J^2(S^1,\R)$ has
unrestricted top-order slices and formal sections, but no solution.
The first-order part is the relation already treated. Since
$N\ge j_d$, an injective $L|_D$ extends to injective complete columns
by choosing $\mathsf H|_{\Sym^2D}$ with values in a
complement of $L(D)$, which has dimension
$N-d\ge j_d-d=\dim\Sym^2D$. Hence the projection of the
complete-column relation to $J^1$ is the partial-immersion relation
$\{L:L|_D\text{ injective}\}$. Its slices were checked above, and it
has the actual solution $j^1f_1$. The principal subspaces are
intrinsic: the fiber of $J^2\to J^1$ is affine over
$\Hom(\Sym^2TX,\R^N)$, and
$\mathsf H\mapsto\mathsf H+\zeta^2\otimes u$ does not depend on the
adapted connection. Hence the slice computation above gives the ampleness
in coordinate directions required in \cite[Chapter VIII]{Spring1998}.

Apply this to $\alpha=(j^1f_1,\mathsf H)$, where
$\mathsf H=T_1j_2$ on $\Sym^2D$ and $\mathsf H$ is the
actual Hessian of $f_1$ on pairs with an argument in $C$. The section
lies in the relation because $(d_Df_1,T_1j_2)$ is a monomorphism.
Near $K$ one has $f_1=f$, $T_1=\operatorname{Id}$ and $j_2$ equal to
the leaf Hessian of $f$, so $\alpha=j^2f$ there. The theorem gives a
homotopy $\alpha_t$ of formal free second jets, relative to the
protected neighborhood, ending at $j^2F$, with $F$ arbitrarily close
to $f_1$ in $C^1$, hence to $f$ in $C^0$. The complete columns of
$\alpha_t$ give a path of monomorphisms from $(d_Df_1,T_1j_2)$ to
$J_DF$, and concatenation with $(j_{1,t},T_tj_2)$ proves the homotopy
assertion. A relative $C^2$ smoothing keeps the open freeness
condition and its complete class. If $j_1=d_Df$ initially, omit the
first-order step and apply this argument directly with lower jet
$j^1f$. Then $F$ is $C^1$-close to $f$. On a manifold with boundary,
work on the interior while fixing the boundary collar. The principal
directions above are directions of the full source, including the
parameters of a compact family; for parameter directions
$\zeta|_D=0$ and the slice is unrestricted. The family and transverse
regularity statements therefore follow by applying the theorem on the
total space.
\end{proof}

\subsection{A supported metric primitive with parameters}
\label{foundationF:primitive-subsection}

In this subsection $B\subset\R^d$ is an open ball,
$\mathsf P$ is a compact convex parameter box, and all maps are
smooth on a neighborhood of $\mathsf P\times\overline B$. Derivatives
$\partial_i$ are taken in $x\in B$. For a map $F(p,x)$ let $M_F$ be the
$N$ by $j_d$ matrix of the columns $\partial_iF$ $(1\le i\le d)$ and
$\partial_i\partial_jF$ $(1\le i\le j\le d)$, and write
\[
 \lambda_F(V)=M_F^tV=\bigl(\langle\partial_iF,V\rangle;
 \langle\partial_i\partial_jF,V\rangle\bigr)\in\R^{j_d}
\]
for the pairings of $V\in\R^N$. If $F$ is free in $x$, its
algebraic pairing inverse is
\[
 \mathcal E_F=M_F(M_F^tM_F)^{-1},\qquad
 \lambda_F\circ\mathcal E_F=\operatorname{Id}.
\]
We write $\mathcal E_F(h,f)$ when the first and second pairings are
prescribed separately. Fix $0<\alpha<1$, and let $\|\cdot\|_r$ be the
$C^{r,\alpha}(\overline B)$ norm, applied entrywise to vectors and
matrices. On the convex set $\overline B$ one has
$\|\cdot\|_2\le C\|\cdot\|_{C^3}$.

\begin{lemma}[Supported quadratic correction]
\label{foundationF:perturbation}
Let $\chi,\zeta\in C^\infty_c(B)$ with $\zeta=1$ near
$\operatorname{supp}\chi$. There is $K_0>0$, depending only on
$B,\chi,\zeta,\alpha,d,N$, with the following property. Let $P(p,x)$
be free in $x$, and let $e(p,x)$ be a smooth family of symmetric
$d$ by $d$ matrices whose $x$-support lies in the interior of
$\{\chi=1\}$. Put
$\eta(p)=\|\mathcal E_{P(p)}\|_2$ and
$\varrho(p)=\|\mathcal E_{P(p)}(0,e(p))\|_2$, and suppose
\begin{equation}
 K_0\,\eta(p)\,\varrho(p)\le\tfrac14\qquad(p\in\mathsf P).
 \label{foundationF:smallness}
\end{equation}
Then there is a jointly smooth $v$ with $\|v(p)\|_2\le\varrho(p)$,
with $v(p,\cdot)=0$ whenever $e(p,\cdot)=0$, and with
\[
 \gamma_x(P+\chi v)=\gamma_x(P)+e .
\]
\end{lemma}
\begin{proof}
Let $T=\R^d/\ell\Z^d$ with $\ell$ so large that
$\overline B$ lies in one fundamental domain; functions supported in
$B$ are regarded as functions on $T$. Put $L=\Delta-1$ and $W=L^{-1}$.
The periodic Schauder estimate gives bounded maps
$W:C^{r,\alpha}(T)\to C^{r+2,\alpha}(T)$ for all $r\ge0$. The operator
$W$ is a Fourier multiplier; it commutes with $x$-derivatives, and on
smooth families it commutes with parameter derivatives. For
$z,z'\in C^{2,\alpha}(T,\R^N)$ define symmetric bilinear
expressions
\begin{align*}
 n_i(z,z')={}&-\tfrac12W\bigl[\langle\partial_iz,\Delta z'\rangle
              +\langle\partial_iz',\Delta z\rangle\bigr],\\
 m_{ij}(z,z')={}&\tfrac12W\Bigl[\sum_k\bigl(
   \langle\partial_i\partial_kz,\partial_j\partial_kz'\rangle
  +\langle\partial_i\partial_kz',\partial_j\partial_kz\rangle\bigr)
  -\langle\Delta z,\partial_i\partial_jz'\rangle
  -\langle\Delta z',\partial_i\partial_jz\rangle\\
  &\hspace{10mm}
  -\tfrac12\bigl(\langle\partial_iz,\partial_jz'\rangle
  +\langle\partial_iz',\partial_jz\rangle\bigr)\Bigr].
\end{align*}
Their $C^{2,\alpha}(T)$ norms are at most $C\|z\|\,\|z'\|$, with the
$C^{2,\alpha}(T)$ norms on the right. Write $n_i(z)=n_i(z,z)$ and
$m_{ij}(z)=m_{ij}(z,z)$. The Leibniz rule gives
\[
 \Delta\langle\partial_iz,\partial_jz\rangle
 =\partial_i\langle\partial_jz,\Delta z\rangle
 +\partial_j\langle\partial_iz,\Delta z\rangle
 -2\langle\Delta z,\partial_i\partial_jz\rangle
 +2\sum_k\langle\partial_i\partial_kz,\partial_j\partial_kz\rangle .
\]
Hence $L$ maps $\partial_in_j(z)+\partial_jn_i(z)-2m_{ij}(z)$ and
$-\langle\partial_iz,\partial_jz\rangle$ to the same distribution.
Since $L$ is injective on distributions on $T$,
\begin{equation}
 \partial_in_j(z)+\partial_jn_i(z)-2m_{ij}(z)
 =-\langle\partial_iz,\partial_jz\rangle .
 \label{foundationF:periodic-identity}
\end{equation}

For $v\in C^{2,\alpha}(\overline B,\R^N)$ put $z=\zeta v$,
extended by zero, and
\begin{align*}
 A_i(v)&=\chi\,n_i(z)-\tfrac12\partial_i\chi\,|v|^2,\\
 B_{ij}(v)&=\chi\,m_{ij}(z)+\partial_i\chi\,n_j(z)
            +\partial_j\chi\,n_i(z)-\tfrac12\partial_i\partial_j\chi\,|v|^2,\\
 \Phi_p(v)&=\mathcal E_{P(p)}\bigl(A(v),\,-\tfrac12e(p)+B(v)\bigr).
\end{align*}
Suppose $v=\Phi_p(v)$ and put $U=\chi v$. Then
$\langle\partial_iP,v\rangle=A_i$ and
$\langle\partial_i\partial_jP,v\rangle=-\frac12e_{ij}+B_{ij}$. Since
$\langle\partial_iP,\partial_jU\rangle
=\partial_j\langle\partial_iP,U\rangle-\langle\partial_i\partial_jP,U\rangle$,
\[
 \gamma(P+U)_{ij}-\gamma(P)_{ij}
 =\partial_j\langle\partial_iP,U\rangle+\partial_i\langle\partial_jP,U\rangle
 -2\langle\partial_i\partial_jP,U\rangle
 +\langle\partial_iU,\partial_jU\rangle .
\]
Here $\langle\partial_iP,U\rangle=\chi^2n_i-\frac14\partial_i(\chi^2)|v|^2$
and
\[
 \langle\partial_iU,\partial_jU\rangle=\chi^2\langle\partial_iv,\partial_jv\rangle
 +\tfrac14\bigl(\partial_i(\chi^2)\partial_j|v|^2
 +\partial_j(\chi^2)\partial_i|v|^2\bigr)
 +\partial_i\chi\,\partial_j\chi\,|v|^2 .
\]
The first derivatives of $|v|^2$ cancel, and
\[
 \gamma(P+U)_{ij}-\gamma(P)_{ij}=\chi e_{ij}
 +\chi\Bigl[\chi\bigl(\partial_in_j+\partial_jn_i
 +\langle\partial_iv,\partial_jv\rangle\bigr)
 +2\partial_i\chi\,n_j+2\partial_j\chi\,n_i
 -\partial_i\partial_j\chi\,|v|^2-2B_{ij}\Bigr].
\]
On $\operatorname{supp}\chi$ one has $z=v$ near each point, so
\eqref{foundationF:periodic-identity} replaces the first parenthesis
by $2m_{ij}$. The bracket is then zero by the definition of $B_{ij}$.
Finally $\chi e=e$.

Write $\Phi_p(v)=-\frac12\mathcal E_{P(p)}(0,e(p))+\mathfrak B_p(v,v)$
with $\mathfrak B_p$ symmetric bilinear. The Schauder bound and the
algebra property of $C^{2,\alpha}$ give
$\|\mathfrak B_p(v,w)\|_2\le K_0\eta(p)\|v\|_2\|w\|_2$, with $K_0$ as
stated. By \eqref{foundationF:smallness}, $\Phi_p$ maps the closed ball
of radius $\varrho(p)$ into itself and has Lipschitz constant at most
$2K_0\eta\varrho\le\frac12$ there. Put $v_0=0$ and
$v_{k+1}=\Phi_p(v_k)$. The iterates converge in $C^{2,\alpha}$,
uniformly in $p$, to a fixed point $v(p)$ with
$\|v(p)\|_2\le\varrho(p)$. If $e(p,\cdot)=0$, every iterate vanishes.

Each $v_k$ is jointly smooth on $\mathsf P\times\overline B$. Let
$\partial^\gamma$ be a derivative in $(p,x)$. Since $W$ commutes with
$\partial^\gamma$,
\[
 \partial^\gamma v_{k+1}=2\mathfrak B_p(v_k,\partial^\gamma v_k)
 +\mathfrak r_{\gamma,k},
\]
where $\mathfrak r_{\gamma,k}$ is a finite sum of derivatives of
$\mathcal E_P(0,e)$ and of bilinear expressions of the same type in
$\partial^{\gamma_1}v_k,\partial^{\gamma_2}v_k$ with
$|\gamma_1|,|\gamma_2|<|\gamma|$; their coefficients are derivatives
of $\mathcal E_P,\chi,\zeta$. Since
$2K_0\eta\|v_k\|_2\le\frac12$, induction on $|\gamma|$ bounds
$\|\partial^\gamma v_k(p)\|_2$ uniformly in $k$ and $p$. Thus for every
$r$ the sequence is bounded in $C^{r+1}(\mathsf P\times\overline B)$.
It converges uniformly, so by the Arzel\`a--Ascoli theorem its limit
$v$ lies in $C^r$ for every $r$.
\end{proof}

This is G\"unther's quadratic perturbation identity. In
\cite[\S5]{Gunther1989} it is solved with the Dirichlet inverse of
the ball and a correction $a^2v$ (Lemma~5.3 and Satz~5.5 there, with the
same smallness form \cite[(5.14)--(5.16)]{Gunther1989}). The periodic
resolvent and the first-power cutoff used above give the same
conclusion.

Let $F$ be free in $x$. Let $\Pi_U$ be the orthogonal projection onto
\[
 U_F=\Span\{\partial_iF\ (1\le i\le d),\ \partial_k\partial_lF\
 (2\le k\le l\le d)\},
\]
the span of the columns not containing $\partial_1$ twice or in a
first column; put $\Pi_H=\operatorname{Id}-\Pi_U$ and $H=U_F^\perp$. Let
$L_F$ be the orthogonal complement of all free columns. Put
\[
 e_j=\Pi_H\partial_1\partial_jF\qquad(1\le j\le d),\qquad
 E=\Span\{e_1,\ldots,e_d\}.
\]
A relation $\sum c_je_j=0$ would put
$\sum c_j\partial_1\partial_jF$ in $U_F$; by freeness the $e_j$ are
linearly independent. Since each $e_j$ lies in the column span,
$H=E\oplus L_F$ orthogonally. The projection defining $e_j$ omits the
columns $\partial_1\partial_jF$; projecting away all free columns
would make every $e_j$ vanish. This is the subspace $\mathfrak F_x$
of \cite[proof of Satz~3.3]{Gunther1989}.

\begin{lemma}[Oscillating normal pair]
\label{foundationF:oscillator}
Suppose $N\ge j_d+5$. There are smooth orthonormal fields $u,v$ on
$\mathsf P\times\overline B$ with values in $H$ such that, with
\[
 c_t=\cos t\,u+\sin t\,v,\qquad \tau_t=\partial_tc_t=-\sin t\,u+\cos t\,v,
\]
the following hold at every point.
\begin{enumerate}
\item The free columns of $F$, together with $u$ and $v$, are
linearly independent.
\item For every $t\in\R$ and $s\ge0$, the $d+1$ vectors
$e_j+s\,\Pi_H\partial_j\tau_t$ $(2\le j\le d)$, $u$, $v$ are linearly
independent.
\end{enumerate}
\end{lemma}
\begin{proof}
The bundle $L_F$ has rank at least five and is the image of the smooth
projection $\operatorname{Id}-M_F(M_F^tM_F)^{-1}M_F^t$. Choose an
orthonormal $5$-frame of $L_F$ at one point of the convex set
$\mathsf P\times\overline B$ and transport it along segments from that
point by the connection given by this projection. This gives smooth
orthonormal sections $f_1,\ldots,f_5$ of $L_F$. If $d=1$ take
$u=f_4$, $v=f_5$; (1) holds because $L_F$ is orthogonal to the
columns, and (2) is vacuous.

Let $d\ge2$, $m=d-1$, and write $x'=(x_2,\ldots,x_d)$. We first
construct a $2\pi$-periodic immersion
$g=(g_1,\ldots,g_{m+1}):\R^m\to\R^{m+1}$ with
\begin{equation}
 \partial_{y_i}g_l=0\qquad(l<i).
 \label{foundationF:triangular}
\end{equation}
Put $g^{(1)}(y_1)=(\cos y_1,2+\sin y_1)$. If
$g^{(k-1)}=(g_1,\ldots,g_k)$ is a periodic immersion in
$y_1,\ldots,y_{k-1}$ with $g_k\ge1$, put
\[
 g^{(k)}=\bigl(g_1,\ldots,g_{k-1},\,g_k\cos y_k,\,A_k+g_k\sin y_k\bigr),
 \qquad A_k=1+\max g_k .
\]
The last coordinate is at least one. If
$\sum_{i<k}\beta_i\partial_ig^{(k)}+\beta_k\partial_kg^{(k)}=0$, the last
two coordinates give
$(\sum_{i<k}\beta_i\partial_ig_k)(\cos y_k,\sin y_k)
+\beta_kg_k(-\sin y_k,\cos y_k)=0$; hence $\beta_k=0$ and then all
$\beta_i=0$. Thus $g^{(k)}$ is an immersion. Its coordinate of index
$l\le k$ depends only on $y_1,\ldots,y_l$, which is
\eqref{foundationF:triangular}. Take $g=g^{(m)}$. This is the
triangularity condition \cite[(3.2)]{Gunther1989}.

Let $b_i=e_{i+1}$ for $1\le i\le m$, and $b_{m+i}=f_i$ for
$i=1,2,3$. For $0<\delta\le1$ put
\[
 u_0=f_4+\delta\sum_{l=1}^{m+1}g_l(x'/\delta^2)\,b_{l+1},\qquad
 v_0=f_5+\delta\sum_{l=1}^{m+1}g_l(x'/\delta^2)\,b_{l+2},
\]
and let $u,v$ be the Gram--Schmidt orthonormalization of $u_0,v_0$.
All vectors involved lie in $H$, and $f_4,f_5$ are orthogonal to every
$b_i$. Hence $|u_0|^2=1+O(\delta^2)$ and
$\langle u_0,v_0\rangle=O(\delta^2)$, while the $x$-derivatives of
these two functions are $O(1)$. Consequently $u=f_4+O(\delta)$,
$v=f_5+O(\delta)$, and for $2\le j\le d$,
\begin{equation}
 \Pi_H\partial_j\tau_t=\delta^{-1}\sum_{l=1}^{m+1}
 \partial_{y_{j-1}}g_l(x'/\delta^2)\,
 \bigl(-\sin t\,b_{l+1}+\cos t\,b_{l+2}\bigr)+R_j .
 \label{foundationF:fast-part}
\end{equation}
Here, and below, $O(\cdot)$ and the bound $|R_j|\le A$ are uniform in
$(p,x,t)$ and $\delta\in(0,1]$. Statement (1) follows for small
$\delta$, since the columns together with $f_4,f_5$ are uniformly
independent.

For (2), work with coefficients in the basis
$b_1,\ldots,b_{m+3},f_4,f_5$; its Gram matrix and inverse are uniformly
bounded. For $\nu\in[0,1]$, $t\in\R$ and $y\in\R^m$
define $\Lambda=\Lambda_{\nu,t,y}:\R^m\times\R^2\to
\R^{m+3}\times\R^2$ by
\[
 \Lambda(c,w)=\Bigl((1-\nu)\sum_ic_i\varepsilon_i+\nu\,S_t\,Dg(y)c,\ w\Bigr),
 \qquad S_t\varepsilon_l=-\sin t\,\varepsilon_{l+1}+\cos t\,\varepsilon_{l+2},
\]
where $\varepsilon_l$ is the standard basis and $S_t$ maps
$\R^{m+1}$ to $\R^{m+3}$. By
\eqref{foundationF:triangular}, the $i$th column of $S_tDg$ has
nonzero entries only in rows $k\ge i+1$. Hence for $\nu<1$ the first
component of $\Lambda$ is lower triangular in $c$ with diagonal
$1-\nu$, and $\Lambda$ is injective. For $\nu=1$, $Dg(y)$ is injective,
and so is $S_t$: for $\xi\in\R^{m+1}$ with first nonzero coordinate
$\xi_l$, if $\sin t\ne0$ row $l+1$ of $S_t\xi$ is $-\sin t\,\xi_l\ne0$,
and if $\sin t=0$ the map is a shift.
Compactness of $[0,1]\times(\R/2\pi)\times(\R/2\pi)^m$
gives $\kappa>0$ with $|\Lambda(c,w)|\ge\kappa(|c|+|w|)$.

Let $s\ge0$, $\mu=s/\delta$ and $\nu=\mu/(1+\mu)$. By
\eqref{foundationF:fast-part},
\[
 \sum_{j=2}^dc_j\bigl(e_j+s\Pi_H\partial_j\tau_t\bigr)+w_1u+w_2v
 =X+\sum_jc_jsR_j+w_1(u-f_4)+w_2(v-f_5),
\]
where the coefficient vector of $X$ is
$(1+\mu)\Lambda_{\nu,t,y}\bigl(c,w/(1+\mu)\bigr)$ with $y=x'/\delta^2$.
Therefore $|X|\ge\kappa'((1+\mu)|c|+|w|)$, while the remaining terms
have norm at most $\mu\delta A|c|+C\delta|w|$. For small $\delta$
the sum is nonzero unless $c=0$ and $w=0$. Fix such a $\delta$.
\end{proof}

Lemma~\ref{foundationF:oscillator} is the variant, for the directions
$x_2,\ldots,x_d$ and $s\ge0$, of \cite[Lemma~3.1]{Gunther1989}.

Fix $u,v$ as in Lemma~\ref{foundationF:oscillator}. Let $\Pi_{uv}$ be
the orthogonal projection onto $\{u,v\}^\perp$. By
Lemma~\ref{foundationF:oscillator}(1), $M_F^t\Pi_{uv}M_F$ is invertible,
and
\[
 \mathcal R=\Pi_{uv}M_F(M_F^t\Pi_{uv}M_F)^{-1}
\]
is a smooth right inverse of $\lambda_F$ with values orthogonal to $u$
and $v$. We use two-scale functions $h(p,x,t)$, $2\pi$-periodic in
$t$, and put $h^\epsilon(p,x)=h(p,x,x_1/\epsilon)$. With
$D^\epsilon_i=\partial_i+\epsilon^{-1}\delta_{i1}\partial_t$ one has
$\partial_i(h^\epsilon)=(D^\epsilon_ih)^\epsilon$. Let
$\langle h\rangle$ be the $t$-mean, and for $\langle h\rangle=0$ let
$\mathcal Ih$ be the primitive of $h$ in $t$ with zero mean. Both
operators are linear, act fiberwise in $(p,x)$, and commute with
$(p,x)$-derivatives.

\begin{lemma}[Two-scale expansion]
\label{foundationF:expansion}
Let $a(p,x)$ be smooth with $x$-support in a fixed compact
$K_a\subset B$, and let $K\ge2$. There are smooth two-scale maps
$V_1,\ldots,V_K$ with the following properties.
\begin{enumerate}
\item $V_1=a^2c_t+Z_1$, where $Z_1$ is independent of $t$ and
orthogonal to $u,v$; for $m\ge2$, $V_m$ is orthogonal to $u,v$.
\item $V_m(p,x,t)=0$ for $x\notin\operatorname{supp}a(p,\cdot)$, and
$V_m(p,\cdot,\cdot)=0$ whenever $a(p,\cdot)\equiv0$.
\item $|\partial_tV_2|+|\partial_t^2V_2|\le C|a|$.
\item There are smooth two-scale $\mathfrak G_m$, $K\le m\le2K$, such
that $P_\epsilon=F+\sum_{m=1}^K\epsilon^mV_m^\epsilon$ satisfies
\[
 \gamma_x(P_\epsilon)=\gamma_x(F)+a^4dx_1^2
 +\sum_{m=K}^{2K}\epsilon^m\mathfrak G_m^\epsilon .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
For a two-scale $V$ write $\lambda_F(V)=(\alpha;\beta)$. Since
$\langle\partial_iF,D^\epsilon_jV\rangle
=D^\epsilon_j\langle\partial_iF,V\rangle-\langle\partial_i\partial_jF,V\rangle$,
\begin{equation}
 \langle D^\epsilon_i(F+V),D^\epsilon_j(F+V)\rangle
 -\langle\partial_iF,\partial_jF\rangle
 =D^\epsilon_j\alpha_i+D^\epsilon_i\alpha_j-2\beta_{ij}
 +\langle D^\epsilon_iV,D^\epsilon_jV\rangle .
 \label{foundationF:two-scale-identity}
\end{equation}
Insert $V=\sum_{m=1}^K\epsilon^mV_m$, with
$\lambda_F(V_m)=(\alpha_m;\beta_m)$, $V_0=0$, $V_{K+1}=0$. Put
$D_{i,a}=\partial_iV_a+\delta_{i1}\partial_tV_{a+1}$. The coefficient of
$\epsilon^m$ in \eqref{foundationF:two-scale-identity} is
\[
 \mathfrak G_{m,ij}=\partial_j\alpha_{i,m}+\partial_i\alpha_{j,m}
 +\delta_{j1}\partial_t\alpha_{i,m+1}+\delta_{i1}\partial_t\alpha_{j,m+1}
 -2\beta_{ij,m}+\sum_{a+b=m}\langle D_{i,a},D_{j,b}\rangle ,
\]
and these vanish for $m>2K$. It suffices to arrange that $\mathfrak G_0$ has the single nonzero
entry $\mathfrak G_{0,11}=a^4$ and that $\mathfrak G_m=0$ for
$1\le m\le K-1$; then (4) holds with $\mathfrak G_m$ for $m\ge K$.

We construct $V_m$ and $\alpha_{m+1}$ recursively, starting from
$\alpha_1=0$. Note $\lambda_F(c_t)$ has only the entries
$\langle\partial_1\partial_jF,c_t\rangle$, which have zero mean.
At step $m\ge1$, $V_1,\ldots,V_{m-1}$ and $\alpha_m$ are known. Put
\[
 \beta'_{ij,m}=\tfrac12\Bigl(\partial_j\alpha_{i,m}+\partial_i\alpha_{j,m}
 +\sum_{a+b=m,\ a,b\ge1}\langle\partial_iV_a,\partial_jV_b\rangle\Bigr)
 \qquad(2\le i\le j\le d),
\]
let $V'_m=\mathcal R(\alpha_m;\beta'_m)+\delta_{m1}a^2c_t$, with the
entries $\beta_{1j}$ of the argument set to zero, and put
\[
 S_{1j}=\partial_j\alpha_{1,m}+\partial_1\alpha_{j,m}
 +\sum_{a=0}^{m-1}\langle D_{1,a},\partial_jV_{m-a}\rangle ,\qquad
 S_{11}=2\partial_1\alpha_{1,m}+\sum_{a+b=m}\langle D_{1,a},D_{1,b}\rangle ,
\]
for $2\le j\le d$. In $S$ the term $\partial_tV_{m+1}$ occurs only
paired with $D_{1,0}=\partial_tV_1=a^2\tau_t$, and this pairing vanishes
for every map orthogonal to $u,v$; we omit it. Let $S'$ denote $S$
computed with $V'_m$ in place of $V_m$. Define the $t$-independent
$\widehat\beta_{1j,m}=\frac12\langle S'_{1j}\rangle$
$(1\le j\le d)$, and
\[
 V_m=V'_m+\mathcal R(0;\widehat\beta_m),
\]
where $\widehat\beta_m$ has only the entries $\widehat\beta_{1j,m}$.
Then $S-S'$ equals $\langle a^2\tau_t,\partial_j\mathcal R(0;\widehat\beta_m)\rangle$,
respectively twice that with $j=1$. Its mean is zero, because $\tau_t$
has zero mean and the other factor is independent of $t$. Hence
$\langle S_{1j}\rangle=2\widehat\beta_{1j,m}=2\langle\beta_{1j,m}\rangle$.
Put
\[
 \alpha_{j,m+1}=\mathcal I\bigl(2\beta_{1j,m}-S_{1j}\bigr)\quad(j\ge2),
 \qquad
 \alpha_{1,m+1}=\tfrac12\mathcal I\bigl(2\beta_{11,m}-S_{11}\bigr).
\]
By construction $\lambda_F(V_m)=(\alpha_m;\beta_m)$ with
$\beta_{ij,m}=\beta'_{ij,m}$ for $i,j\ge2$; also $\alpha_1=0$ and
$Z_1=\mathcal R(0;\widehat\beta_1)$ is independent of $t$.

Now $\alpha_1=0$ and $D_{i,0}=\delta_{i1}a^2\tau_t$, so the only
nonzero entry of $\mathfrak G_0$ is $a^4|\tau_t|^2=a^4$. For
$1\le m\le K-1$, the entries with $i,j\ge2$ vanish by the definition
of $\beta'_m$; the entries $(1,j)$ and $(1,1)$ equal
$S_{1j}+\partial_t\alpha_{j,m+1}-2\beta_{1j,m}$ and
$S_{11}+2\partial_t\alpha_{1,m+1}-2\beta_{11,m}$, which vanish by the
definition of $\alpha_{m+1}$. This proves (4), and (1) holds by
construction. Every quantity is obtained from $a$ by differentiation,
multiplication by smooth functions of $(p,x,t)$, $\langle\cdot\rangle$,
$\mathcal I$ and products, with no term independent of $a$; this gives
(2). For (3), $\partial_t\alpha_2$ is $a^2$ times a smooth function,
so is $\alpha_2$, and $\partial\alpha_2$ and $\partial V_1$ are $a$
times smooth functions. Thus $\beta'_2$ is $a$ times a smooth function,
and $\partial_t^rV_2=\mathcal R(\partial_t^r\alpha_2;\partial_t^r\beta'_2)$
for $r=1,2$.
\end{proof}

The construction involves no division by the amplitude: the increment
is written as $a^4dx_1^2$, and the right inverse $\mathcal R$ has image
orthogonal to the oscillation plane. G\"unther's finite construction
\cite[Satz~3.3, Satz~4.1, (4.2)--(4.5)]{Gunther1989} instead uses
pairing systems against the oscillating columns, which lead to
quotients by $a^2$; these do not occur in
Lemma~\ref{foundationF:expansion}.

\begin{lemma}[Finite primitive estimates]
\label{foundationF:finite}
In Lemma~\ref{foundationF:expansion}, put
$e_\epsilon=\gamma_x(F)+a^4dx_1^2-\gamma_x(P_\epsilon)$. There are
$\epsilon_0,c_0>0$ and constants $C_r$ such that, for
$0<\epsilon\le\epsilon_0$ and all $p$,
\begin{align}
 \det(M_{P_\epsilon}^tM_{P_\epsilon})&\ge c_0,\qquad
 \|\partial_x^\gamma M_{P_\epsilon}\|_{C^0}\le C_{|\gamma|}\epsilon^{-1-|\gamma|},
 \label{foundationF:finite-growth}\\
 \|P_\epsilon-F\|_{C^0}&\le C_0\epsilon,\qquad
 \|e_\epsilon\|_{C^3}\le C_3\epsilon^{K-3}.
 \label{foundationF:finite-error}
\end{align}
\end{lemma}
\begin{proof}
The last three bounds follow from
$\|h^\epsilon\|_{C^r}\le C_r\epsilon^{-r}\|h\|_{C^r}$ and
Lemma~\ref{foundationF:expansion}(4). Using
$\partial_tV_1=a^2\tau_t$, $\partial_t^2V_1=-a^2c_t$ and the
$t$-independence of $Z_1$, the columns of $P_\epsilon$ are
\begin{align*}
 \partial_iP_\epsilon&=\partial_iF+\delta_{i1}a^2\tau+O(\epsilon),&
 \partial_1\partial_jP_\epsilon&=\partial_1\partial_jF+\partial_j(a^2\tau)+O(\epsilon)
 \ (j\ge2),\\
 \partial_k\partial_lP_\epsilon&=\partial_k\partial_lF+O(\epsilon)\ (k,l\ge2),&
 \partial_1^2P_\epsilon&=-\epsilon^{-1}a^2c+g+O(\epsilon),
\end{align*}
evaluated at $t=x_1/\epsilon$, where
$g=\partial_1^2F+2\partial_1(a^2\tau)+\partial_t^2V_2$. Let $\mathcal C$
be the list of all columns except $\partial_1^2P_\epsilon$, and
$\mathcal C_0$ the same list without the $O(\epsilon)$ terms.

We claim that $\mathcal C_0$ and $c$ are linearly independent at
every $(p,x,t)$. Suppose a combination with coefficients $x_i$ for the
first columns, $y_j$ for $\partial_1\partial_jF+\partial_j(a^2\tau)$,
$z_{kl}$, and $w$ for $c$ vanishes. Apply $\Pi_H$; it kills $U_F$ and
fixes $\tau,c\in H$. One obtains
\[
 \sum_{j\ge2}y_j\bigl(e_j+a^2\Pi_H\partial_j\tau\bigr)
 +\bigl(x_1a^2+\textstyle\sum_jy_j\partial_j(a^2)\bigr)\tau+wc=0 .
\]
By Lemma~\ref{foundationF:oscillator}(2) with $s=a^2$, $y=0$, $w=0$ and
$x_1a^2=0$. The remaining relation lies in $U_F$, and freeness of $F$
gives $x=0$, $z=0$. The Gram determinants of $\mathcal C_0$ and of
$\mathcal C_0\cup\{c\}$ are continuous and positive on the compact set
of $(p,x,t)$, hence bounded below. Similarly the free columns of $F$
and $c$ are uniformly independent by
Lemma~\ref{foundationF:oscillator}(1).

The Gram determinant of all columns equals
$\det\operatorname{Gram}(\mathcal C)\cdot
\operatorname{dist}(\partial_1^2P_\epsilon,\Span\mathcal C)^2$, and
the first factor is bounded below for small $\epsilon$. Where
$a^2\ge\epsilon^{1/2}$, the distance is at least
$\epsilon^{-1/2}\operatorname{dist}(c,\Span\mathcal C)-C\ge1$. Where
$a^2\le\epsilon^{1/2}$, one has $|a|\le\epsilon^{1/4}$; by
Lemma~\ref{foundationF:expansion}(3), $g=\partial_1^2F+O(\epsilon^{1/4})$
and $\mathcal C$ is within $O(\epsilon^{1/4})$ of the corresponding
columns of $F$. The distance is then at least
$\operatorname{dist}(\partial_1^2F,\Span(\mathcal C\cup\{c\}))
-C\epsilon^{1/4}$, which is bounded below. Both cases give $c_0$.
\end{proof}

Set $b=8j_d+2$. In Lemma~\ref{foundationF:finite}, the Gram matrix
$G$ of $P_\epsilon$ has $C^r$ norms $O(\epsilon^{-2-r})$, its adjugate
$O(\epsilon^{-2(j_d-1)-r})$, and $\det G\ge c_0$ gives
$\|1/\det G\|_{C^3}=O(\epsilon^{-6j_d-3})$. Hence
\begin{equation}
 \|\mathcal E_{P_\epsilon}\|_2\le C\epsilon^{-b}.
 \label{foundationF:inverse-growth}
\end{equation}
Since $\det G\ge c_0$ and the largest singular value of
$M_{P_\epsilon}$ is $O(\epsilon^{-1})$, its least singular value is at
least $c\,\epsilon^{j_d-1}$.

\begin{lemma}[Parametrized supported primitive]
\label{foundationF:primitive}
Let $\mathsf P$ be a compact convex parameter box and $B_x$ a
coordinate ball. Let $F(p,x)$ be smooth on a neighborhood of
$\mathsf P\times\overline B_x$ and free in the $x$ directions. Suppose
$N\ge j_d+5$, and let $a(p,x)$ be smooth with leaf support in a fixed
compact subset of $B_x$. There is a jointly smooth map $G$ such that
\[
 \gamma_x(G)=\gamma_x(F)+a^4dx_1^2,
\]
with $G$ free in $x$, equal to $F$ outside a fixed larger compact
leaf support, and arbitrarily close to $F$ in $C^0$. At a parameter
where $a(p,\cdot)\equiv0$, the construction gives
$G(p,\cdot)=F(p,\cdot)$. In particular it extends by $F$ across
a parameter boundary collar on which $a$ vanishes.

For a fixed input $F$ it can give a smooth free path $G_s$,
$0\le s\le1$, from $F$ to such a $G$, with metric
$\gamma_x(F)+s^4a^4dx_1^2$ and the same support condition.
\end{lemma}
\begin{proof}
Write $B=B_x$ and let $K_a$ contain all leaf supports of $a$. Choose
$\chi,\zeta\in C^\infty_c(B)$ with $\chi=1$ near $K_a$ and $\zeta=1$
near $\operatorname{supp}\chi$, and let $K_0$ be the constant of
Lemma~\ref{foundationF:perturbation}. Fix $u,v$ by
Lemma~\ref{foundationF:oscillator}, take $K=2b+4$ in
Lemma~\ref{foundationF:expansion}, and let $P_\epsilon$, $e_\epsilon$
be as in Lemma~\ref{foundationF:finite}. The $x$-support of $e_\epsilon$
lies in $K_a$. By \eqref{foundationF:finite-error} and
\eqref{foundationF:inverse-growth}, uniformly in $p$,
\[
 \varrho\le C\epsilon^{-b}\epsilon^{K-3}=C\epsilon^{b+1},\qquad
 K_0\eta\varrho\le C\epsilon^{-2b}\epsilon^{K-3}=C\epsilon .
\]
Choose $\epsilon$ so small that \eqref{foundationF:smallness} holds,
that $C\epsilon^{b+1}$ is smaller than the least singular value
$c\epsilon^{j_d-1}$ of $M_{P_\epsilon}$ divided by the constant in
$\|\chi v\|_{C^2}\le C\|v\|_2$, and that $C_0\epsilon$ is below a
prescribed $C^0$ tolerance. Lemma~\ref{foundationF:perturbation} gives
a jointly smooth $v$, and
\[
 G=P_\epsilon+\chi v
\]
satisfies $\gamma_x(G)=\gamma_x(P_\epsilon)+e_\epsilon
=\gamma_x(F)+a^4dx_1^2$. It is free, because the change of its columns
is smaller than the least singular value of $M_{P_\epsilon}$. It
equals $F$ outside $\operatorname{supp}\chi$. If $a(p,\cdot)\equiv0$
then $P_\epsilon(p,\cdot)=F(p,\cdot)$ and $e_\epsilon(p,\cdot)=0$ by
Lemma~\ref{foundationF:expansion}(2), so $v(p,\cdot)=0$ and
$G(p,\cdot)=F(p,\cdot)$. Hence $G$ extends by $F$ across the spatial
boundary and across each zero-amplitude parameter collar.

For the path replace $a$ by $sa$ and include $s\in[0,1]$ in the
parameter box. All constants above are uniform on the enlarged box.
At $s=0$ the output is $F$, which gives the actual free path. A smooth
reparametrization makes it stationary at its endpoints when paths are
concatenated.
\end{proof}

\subsection{Global metric completion and complete classes}

\begin{lemma}[Finite positive decomposition]
\label{foundationF:decomposition}
For a smooth positive metric $\Delta$ on $D$ over a compact
source, there are finitely many foliation boxes, supported smooth
amplitudes $a_\nu$, and noncritical linear leaf phases $\phi_\nu$
in those boxes such that
\[
 \Delta=\sum_\nu a_\nu^4(d_D\phi_\nu)^2.
\]
For a tensor $\beta^4\Delta$ with smooth $\beta$, the amplitudes
can all be multiplied by $\beta$.
\end{lemma}
\begin{proof}
At the center of a small foliation box choose a constant coframe
$\theta_1,\ldots,\theta_d$ with
$\Delta_0=\sum_i\theta_i^2$. For $d\ge2$, choose $\tau>0$
with $2\tau(d-1)<1$. The tensors $\theta_i^2$ and
$(\theta_i\pm\theta_j)^2$ span the symmetric tensors and express
$\Delta_0$ with positive coefficients $1-2\tau(d-1)$ and $\tau$,
respectively. A fixed right inverse of this linear spanning map
gives smooth positive coefficients $c_{\ell j}$ for nearby
$\Delta$. For $d=1$ one coefficient suffices. Each constant
covector is $d_D\phi_{\ell j}$ for a linear noncritical leaf phase.

Choose finitely many supported smooth bumps $\psi_\ell$ subordinate
to these boxes, with $S=\sum_\ell\psi_\ell^4>0$. Then
\[
 a_{\ell j}=\psi_\ell S^{-1/4}c_{\ell j}^{1/4}
\]
gives the identity. The coefficients are positive near each bump
support, so zero extension is smooth; in particular no root of a
vanishing nonnegative function is taken. A finite refinement and a constant
linear leaf coordinate change put each phase in the form $x_1$,
with its support inside a contractible coordinate product. Multiplying
the amplitudes by $\beta$ proves the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{foundationF:realization}]
Suppose first that $A$ is nonempty and not all of $B$. Shrink
its prescribed neighborhood and choose nested neighborhoods
$V_0,V_1,V_2,V_3$ of $A$, each closure contained in the next,
such that $J$ equals the actual complete jet of $f_A$ near
$\pi^{-1}(\overline V_3)$. A base cutoff extends $f_A$ to a
global smooth map $f$ agreeing with it there.
Lemma~\ref{foundationF:holonomic} gives a global free map $F$
in the specified complete class, with the same equality. If an
actual global free input was supplied, take it as $F$ and omit
this step.

Choose $M\ge1$ with $\gamma_D(F)\le Mh$, and a constant
$\lambda_0>0$ with $\lambda_0^2M<1/2$. Set
$\beta_0=(1-\lambda_0^2)^{1/4}$. Choose a smooth
$\beta:B\to[0,\beta_0]$ that is zero near $\overline V_1$
and is $\beta_0$ outside $V_2$. Put
\[
 \lambda=(1-(\beta\circ\pi)^4)^{1/2},\qquad F_0=\lambda F.
\]
Because $D\subset\ker d\pi$, all first and second leaf columns
are multiplied by $\lambda>0$. Thus $F_0$ is free, agrees
with $f_A$ near the protected set, and is joined to $F$ by
the actual free path $((1-t)+t\lambda)F$.

Where $\beta\circ\pi\ne0$, define
\[
 \Delta=\frac{h-\lambda^2\gamma_D(F)}{(\beta\circ\pi)^4},
\]
and on its zero set put $\Delta=h$. This is a smooth positive
metric. Wherever $\beta$ is not its constant outer value, one
has $F=f_A$ and the quotient is identically $h$. Elsewhere
the numerator is at least $h/2$. Consequently
\begin{equation}
 h-\gamma_D(F_0)=(\beta\circ\pi)^4\Delta.
 \label{foundationF:relative-deficit}
\end{equation}

Apply Lemma~\ref{foundationF:decomposition} using a foliation cover
subordinate to the open cover
\[
 \pi^{-1}(V_1),\qquad X\setminus\pi^{-1}(\overline V_0).
\]
The amplitudes in boxes of the first type are zero. Every nonzero
primitive is supported away from a fixed neighborhood of
$\pi^{-1}(A)$, and there are only finitely many primitives.

Apply Lemma~\ref{foundationF:primitive} successively. Each input
is the actual free output of the preceding step, and its metric
increases by the corresponding fixed summand in
\eqref{foundationF:relative-deficit}. These summands add up to the
deficit. The resulting $g$ is smooth in all variables, free,
induces $h$, and equals $f_A$ on a common protected neighborhood.
Concatenating the actual free paths of the primitive lemma,
with stationary endpoint reparametrizations, preserves the complete
class. Together with the scaling path and the formal homotopy
from Lemma~\ref{foundationF:holonomic}, this proves the assertion
about $J_Dg$. For an actual initial free map all these paths
are paths of actual free maps.

If $A=\varnothing$, use the holonomic lemma with any value map,
a sufficiently small positive constant scaling, and the same finite
metric completion. If $A=B$, the prescribed map already solves
the problem. Boundary collars are in the protected region, so all
modifications are interior.

For a compact smooth family, include its parameter manifold in the
slow base and in the full source. The distribution remains vertical
and integrable with rank $d$. The principal-slice counts in
Lemma~\ref{foundationF:holonomic} do not involve source dimension,
and Lemma~\ref{foundationF:primitive} includes all additional
variables in its compact parameter product. Thus the proof gives
one jointly smooth family with the same target dimension and
relative equality on prescribed parameter collars. Products with
boundary have corners only in protected collars; one performs the
interior construction while keeping those collars fixed.
\end{proof}

\begin{remark}
The relative condition requires the prescribed maps to induce $h$.
The amplitude homotopies of Lemma~\ref{foundationF:primitive}
preserve the complete free class and are stationary on every
protected parameter subfamily. They also give the asserted paths
of actual free maps.
\end{remark}

\section{Exact free maps on products of Hopf spheres}
\label{hopf:section}

In this section we construct exact free maps on products of Hopf
spheres, by induction on the number of factors.

Write \(s_d=d(d+1)/2\) and \(j_d=d+s_d\).  The Hopf action on
\(S^{2h-1}\subset\C^h\) is
\(R_tz=e^{2\pi it}z\), with period-one generator \(X\).
For a function on a Hopf sphere, possibly with additional parameters,
write
\[
 \overline a(z)=\int_0^1 a(R_tz)\,dt,\qquad
 I_Xa(z)=\int_0^1t\,a(R_tz)\,dt\quad\text{if }\overline a=0.
\]
Integration by parts gives \(XI_Xa=a\) and
\(\overline{I_Xa}=0\).  These definitions require no choice of origin on
an orbit.  An orbit-invariant function is called \emph{basic}.

\begin{theorem}[Exact free Hopf blocks]\label{hopf:main}
Let \(d\ge1\) and \(h_1,\ldots,h_d\ge2\).  On
\[
 \mathcal X_d=\prod_{i=1}^d S^{2h_i-1}
\]
let \(X_1,\ldots,X_d\) be the commuting period-one Hopf generators.
There is a smooth map
\[
 H_d:\mathcal X_d\longrightarrow\R^{j_d+1}
\]
such that \(\langle X_iH_d,X_jH_d\rangle=\delta_{ij}\) and all
\(j_d\) vectors
\[
 X_iH_d,\qquad X_iX_jH_d\quad(1\le i\le j\le d)
\]
are independent at every point.  Their orthogonal complement has a
global smooth unit section.  The map is defined on the full sphere
product, so its restrictions to coordinate subsphere products are
restrictions of a single map.  The derivative bounds may depend on the
fixed sphere dimensions.
\end{theorem}

The proof uses the first-order open ample theorem
\cite[Theorem~18.4.1]{EM2002} for two auxiliary immersions.  The exact
metric step rests on the periodic quadratic identity underlying
G\"unther's method \cite{GuntherPerturbation1989,Gunther1991}.
The section does not depend on the global isometric realization or
metric-repair theorems.

\subsection{Auxiliary immersions and normalized plane curves}

\begin{lemma}[Immersion along a framed distribution]
\label{hopf:partial-immersion}
If a smooth manifold has a framed rank-\(b\) distribution, it admits a
smooth map to \(\R^{b+1}\) whose differential is injective on
that distribution.
\end{lemma}
\begin{proof}
A formal derivative sends the given frame to the first \(b\) coordinate
vectors; extend it to the tangent bundle using any complementary
distribution.  The relation requiring this restricted derivative to be
injective is open and ample.  A principal affine derivative
slice fixes the derivative on a hyperplane.  If that hyperplane contains
the distribution, a nonempty allowed slice is the whole slice.
Otherwise it fixes a \((b-1)\)-plane in the distribution.  On a nonempty
allowed slice the fixed images of that plane are independent, and the
excluded free derivative is an affine \((b-1)\)-plane in
\(\R^{b+1}\).  Its complement is connected and its convex hull
is the whole slice, since the excluded plane has codimension two.
The open ample theorem for sections of a fibration therefore gives the
required smooth map, also when the source is closed.
\end{proof}

\begin{lemma}[A reflection-symmetric planar selector]
\label{hopf:planar}
For \(h\ge2\) there is a smooth map
\(f:S^{2h-1}\to\R^2\), real analytic on each Hopf orbit,
such that
\[
 |Xf|=1,\qquad f(-z)=\operatorname{diag}(1,-1)f(z),\qquad
 \overline{f_1Xf_2-f_2Xf_1}=0.
\]
Write \(v=Xf=(s,t)\), \(u=Jv=(-t,s)\), and \(Xv=\kappa u\).
Then \(\kappa\) is analytic and not identically zero on any orbit,
has both signs on every orbit, and has only finitely many zeros there.
\end{lemma}
\begin{proof}
Over \(\R P^{2h-1}=S^{2h-1}/\{z\sim-z\}\), consider the flat
rank-two bundle associated to the reflection
\(\operatorname{diag}(1,-1)\).  The Hopf field descends to the quotient.
For sections \(g\) the relation \(\nabla_Xg\ne0\) is open ample:
in a principal slice not fixing \(X\), its excluded set is one point
in a two-dimensional affine space.  There is a formal solution with
value zero and derivative \(\beta\otimes e_1\), where \(\beta(X)=1\)
and \(e_1\) is the invariant first coordinate.  The same open ample
theorem gives a section whose lift satisfies
\(g(-z)=\operatorname{diag}(1,-1)g(z)\) and \(Xg\ne0\).

Approximate this lift in \(C^1\) by a finite Fourier sum for the circle
action.  The Fourier coefficients are global smooth functions; pairing
opposite frequencies preserves reality, and the finite sum preserves
the reflection symmetry.  Smoothness and integration by parts in the
circle variable give \(C^1\) convergence.  Choose the sum close enough
that its orbit derivative remains nonzero, and still call it \(g\).

Set \(a=|Xg|\), \(\ell=\overline a>0\), and
\(q=a/\ell-1\).  The orbit-preserving map
\[
 \Psi(z)=R_{I_Xq(z)}z
\]
has derivative \(1+XI_Xq=a/\ell>0\) along every orbit and has degree
one on each orbit, so it is a global smooth diffeomorphism.  It commutes
with the half-period involution because \(a\) and \(I_Xq\) do.
The map \(f=(g\circ\Psi^{-1})/\ell\) has unit orbit speed and the
required reflection symmetry.  Each orbit reparametrization is analytic
with positive derivative and analytic inverse, so \(f\) is analytic
on every orbit.  The signed area integrand changes sign under the
half-period involution, so it has zero mean.

The sphere is simply connected, so the circle-valued map \(v\) has a
smooth real angle lift \(\beta\).  Thus \(\kappa=X\beta\) has zero
mean.  If \(\kappa\) vanished identically on an orbit, \(v\) would be
a constant unit vector there, contradicting \(\overline{Xf}=0\).
Analyticity and zero mean now give finitely many zeros and both signs.
\end{proof}

\begin{lemma}[A free space-curve selector]\label{hopf:curve}
There is a smooth map \(c:S^{2h-1}\to\R^3\) with
\(|Xc|=1\) and with \(Xc,X^2c\) independent everywhere.
\end{lemma}
\begin{proof}
For the planar map above, put \(g=(f,|f|^2/2)\).  Its two derivatives
are
\[
 Xg=(v,\langle f,v\rangle),\qquad
 X^2g=(Xv,1+\langle f,Xv\rangle).
\]
If \(Xv\ne0\), their planar components are independent.  If
\(Xv=0\), the second vector is \((0,0,1)\), still independent of
the first.  Apply the same orbitwise speed normalization to \(g\).
Reparametrization and basic positive target scaling multiply the first
derivative by a nonzero scalar and replace the second by a nonzero
multiple of itself plus a multiple of the first, so independence is
preserved.  The normalized cross product supplies a smooth unit
binormal.
\end{proof}

\subsection{Orthogonal matrix primitives with prescribed moments}

\begin{lemma}[Uniform orbitwise oscillation]\label{hopf:oscillation}
For the map in Lemma~\ref{hopf:planar} and every fixed smooth amplitude
\(a\),
\[
 \overline{a e^{iTt}}\longrightarrow0
\]
uniformly over the Hopf quotient as \(T\to+\infty\).
\end{lemma}
\begin{proof}
The function \(t\) is nonconstant on every orbit.  A constant
component of the unit vector \((s,t)\) would have zero mean, hence be
zero, and continuity would make the other component a constant unit
vector, contradicting \(\overline v=0\).  Consequently the
analytic function \(Xt\) has a zero set of orbit measure zero.
Choose cutoffs decreasing to its zero-set indicator, equal to one on
\(|Xt|\le\delta\) and supported in \(|Xt|<2\delta\).  Their averages
are continuous on the compact quotient and decrease pointwise to zero,
so they converge uniformly to zero.  On their complements, integration
by parts using
\(Xe^{iTt}=iT(Xt)e^{iTt}\) bounds the integral by
\(O_\delta(T^{-1})\).  We first choose \(\delta\) small and then
\(T\) large.  The same proof applies to any finite list of amplitudes.
\end{proof}

\begin{lemma}[Orthogonal primitive and scalar moments]
\label{hopf:orthogonal-primitive}
For every \(h\ge2\) and \(p\ge2\), there are smooth maps on
\(S^{2h-1}\)
\[
 f:\ S^{2h-1}\to\R^2,\qquad
 P:\ S^{2h-1}\to\operatorname{Mat}_{p,p}(\R),\qquad
 \eta:\ S^{2h-1}\to\R
\]
with the planar properties of Lemma~\ref{hopf:planar}, such that, for
\(Q=XP\),
\begin{gather}
 Q\in\operatorname{SO}(p),\qquad
 \overline Q=0,\qquad \overline{P^tQ}=0,
 \label{hopf:matrix-moments}\\
 XQ=0\ \text{on }\{\kappa=0\},\qquad
 \overline\eta=0,\qquad
 \overline{\eta^2Q^tXQ}=0.
 \label{hopf:scalar-moments}
\end{gather}
The function \(\eta-|f|^2/2\) is flat on \(\{\kappa=0\}\);
in particular \(X^2\eta=1\) there.
\end{lemma}
\begin{proof}
We construct the three-dimensional matrix, then the matrices of every
dimension, and finally the scalar.  Put \(b=\langle f,u\rangle\) and
\[
 \rho_0=\begin{cases}e^{-1/\kappa^2},&\kappa\ne0,\\0,&\kappa=0.
             \end{cases}
\]
This is smooth, positive off the curvature-zero set, and flat on that
set.  The two functions \(1,s\) are independent on every orbit, and
so are \(t,b\).  For the latter pair, a relation
\(b=c t\) would make \(f+(c,0)\) parallel to \(v\) everywhere.
At a maximum of \(|f+(c,0)|^2\) its derivative is zero; the parallel
vector must then vanish, so the maximum would be zero, contradicting
\(|Xf|=1\).  A relation with zero coefficient of \(b\) would force
\(t\equiv0\), already excluded.  Since the curvature zeros are finite
on each orbit, these independence statements remain true after
restriction to \(\kappa\ne0\).

\emph{The three-dimensional matrix.}
Regard \(v,u\) as planar vectors in \(\R^3\), and set
\[
 Q_3(\theta)=
 \bigl[v,\ e_3\cos\theta-u\sin\theta,
               -e_3\sin\theta-u\cos\theta\bigr].
\]
Its columns form a positively oriented orthonormal frame.  For
\(\theta_0=Tt\) consider the four constraints
\[
 G(\theta)=
 \overline{(\cos\theta,\ t\sin\theta,
                    s\cos\theta,\ b\sin\theta)}
\]
and their derivative vector
\[
 F_T=(-\sin\theta_0,\ t\cos\theta_0,
                    -s\sin\theta_0,\ b\cos\theta_0).
\]
Use the four variations \(h_a=\rho_0(F_T)_a\), with coefficients
\(\alpha_a\) constant on each orbit.  The derivative at zero of
\(\alpha\mapsto G(\theta_0+\sum_a\alpha_ah_a)\) is
\(\overline{\rho_0F_TF_T^t}\).  By
Lemma~\ref{hopf:oscillation} it converges uniformly, after permuting
coordinates, to the direct sum of one half the weighted Gram matrices
of \((1,s)\) and \((t,b)\).  Both are positive definite, with uniformly
positive smallest eigenvalues on the compact quotient.
Also \(G(\theta_0)\to0\) uniformly, and the second derivatives in
\(\alpha\) are uniformly bounded since the values of the variations
are bounded independently of \(T\).

For all sufficiently large \(T\), the finite-dimensional implicit
function theorem therefore gives a unique small solution
\(\alpha_T\), tending uniformly to zero.  Uniformity follows by
multiplying the equation by the inverse of its derivative at zero and
applying the contraction theorem on a ball of radius a fixed multiple
of \(|G(\theta_0)|\), on which the derivative remains invertible.  The solutions are smooth basic functions by the ordinary
implicit function theorem and uniqueness.  Put
\(\theta=\theta_0+\sum_a(\alpha_T)_ah_a\).  Then
\begin{equation}
 \|\theta-Tt\|_{C^0}
       +T^{-1}\|X(\theta-Tt)\|_{C^0}\longrightarrow0.
 \label{hopf:angle-error}
\end{equation}
Here \(X\alpha_T=0\) and \(Xh_a=O(T+1)\).

Under the half-period involution, \(s\) is even and \(t,b\) are odd.
Each \(h_a\) is odd and flat on \(\kappa=0\).  Consequently
\(\theta(-z)=-\theta(z)\), and \(X\theta=0\) on that zero set.
The reflection identity is
\[
 Q_3(-z)=R Q_3(z)D,\qquad
 R=\operatorname{diag}(1,-1,1),\quad
 D=\operatorname{diag}(1,1,-1).
\]
Reflection kills all means of the last two columns except their first
and third, respectively second, components.  These three remaining
means are the first three constraints in \(G=0\).
The first column has mean zero because it equals \(Xf\).  Therefore
\(\overline{Q_3}=0\) and \(P_3=I_XQ_3\) is defined globally.
The matrix \(\Omega=\overline{P_3^tQ_3}\) is skew by integrating
\(X(P_3^tP_3)\).  Its reflection law
\(\Omega=D\Omega D\) kills entries \(13,23\) in ordinary
one-based matrix notation.  The remaining entry is
\(-\overline{b\sin\theta}=0\): the first column of \(P_3\) is
\(f-\overline f\), and the second column of \(Q_3\) has mean zero.
Thus \(\overline{P_3^tQ_3}=0\).  Finally \(Xv=Xu=X\theta=0\)
on \(\kappa=0\), hence \(XQ_3=0\) there.

\emph{The required positive cone.}
If necessary, we increase \(T\) before fixing these matrices.  We claim
that the values on each orbit, away from \(\kappa=0\), of
\begin{equation}
 a_T=(\kappa\sin\theta,\ \kappa\cos\theta,
                            T^{-1}X\theta,\ \kappa)
 \label{hopf:positive-cone-vector}
\end{equation}
positively span \(\R^4\).
On a fixed orbit the real angle \(\beta\) of \(v\) is a nonconstant
periodic analytic function.  Choose a regular level strictly between
its minimum and maximum, away from angles where either sine or cosine
vanishes.  The periodic function crosses that level with both signs of
derivative.  Hence there are two inverse branches over a common
small interval of angle values, with \(\kappa\) of opposite signs and
\(|\kappa|,|\cos\beta|\) bounded below.  The branches and their
bounds persist on a quotient neighborhood.

Choose two interior angle values with different cosines \(c_1,c_2\).
For each of them and for large \(T\), the monotone function
\(T\sin\beta\) attains the phases
\(0,\pi/2,\pi,3\pi/2\) modulo \(2\pi\) at angle values within
\(O(T^{-1})\) of the chosen value.  Use the same angle values on the
two inverse branches.  Before the correction in
\eqref{hopf:angle-error}, the corresponding normalized vectors
\(a_T/|\kappa|\) approach the sixteen vectors
\[
 \pm(\sin\varphi,\cos\varphi,c_a,1),\qquad
 a=1,2,\quad\varphi=0,\pi/2,\pi,3\pi/2.
\]
They span \(\R^4\): phase differences span the first two
coordinates, and phase sums give the independent vectors
\((0,0,c_1,1)\), \((0,0,c_2,1)\).  Their symmetric convex hull
contains a neighborhood of zero.  By \eqref{hopf:angle-error} the
correction changes these vectors by \(o(1)\), so this property persists.
A finite collection of the quotient neighborhoods covers the compact
base; choose one \(T\) above their finitely many thresholds.  This
proves the claim uniformly, without a global choice of inverse branches.

\emph{Every matrix dimension.}
In dimension two set
\[
 P_2=f_1 I+f_2J,\qquad Q_2=sI+tJ.
\]
Then \(XP_2=Q_2\in\operatorname{SO}(2)\),
\(\overline{Q_2}=0\), and
\[
 \overline{P_2^tQ_2}
 =\overline{\langle f,v\rangle}I
       +\overline{f_1t-f_2s}J=0.
\]
Also \(Q_2^tXQ_2=\kappa J\) and \(XQ_2=0\) where \(\kappa=0\).
For even \(p\), take repeated two-by-two blocks; for odd \(p\ge3\),
take one three-by-three block followed by two-by-two blocks.
This gives \eqref{hopf:matrix-moments} and the first assertion of
\eqref{hopf:scalar-moments}.

Let \(A=Q^tXQ\), viewed in its fixed coefficient space
\(V\subset\mathfrak{so}(p)\).  For even \(p\) this is the common
repeated \(J\)-line; for \(p=3\) it is \(\mathfrak{so}(3)\); for
odd \(p\ge5\) it is \(\mathfrak{so}(3)\) plus the common repeated
\(J\)-line.  The independent entries of \(Q_3^tXQ_3\) are
\(\kappa\sin\theta,\kappa\cos\theta,-X\theta\).
Thus the values of \(A\), restricted to \(\kappa\ne0\), positively
span \(V\) on every orbit.  For even \(p\) use the two signs of
\(\kappa\); for odd \(p\) use \eqref{hopf:positive-cone-vector},
deleting its fourth coordinate when \(p=3\).  Fixed invertible
changes and rescalings of coefficient coordinates preserve this
property.  All matrices and their derivative bounds are now fixed.

\emph{Smooth positive densities with prescribed vector moment.}
Identify \(V\) with \(\R^r\).  For every smooth basic vector
\(y\) there is a nonnegative smooth function \(\rho\), positive
where \(\kappa\ne0\) and flat where \(\kappa=0\), with
\[
 \overline{A\rho}=y,
 \qquad \sqrt\rho\text{ smooth and flat on }\{\kappa=0\}.
\]
The construction is finite-dimensional.  Choose finitely many global
smooth functions \(h_a\), including \(h_0=1\), such that
\(v_a=\overline{A\rho_0^2h_a^2}\) positively span \(\R^r\)
at every base point.  Locally choose narrow bumps about finitely many
orbit points whose \(A\)-values positively span; their weighted
integrals remain positive spanning when the bumps are sufficiently
narrow.  Multiply by base cutoffs supported in a local trivialization
and positive on a smaller neighborhood.  A finite cover gives the
global list.  Adding its other vectors and \(h_0\) preserves positive
spanning.

Minimize over \(\lambda\in\R^r\) the function
\[
 \Phi(\lambda)=\sum_a e^{\langle\lambda,v_a\rangle}
                         -\langle\lambda,y\rangle.
\]
Its Hessian is positive definite, and compactness and positive spanning
give a uniform \(c>0\) such that
\(\max_a\langle e,v_a\rangle\ge c\) for every unit \(e\).
Thus \(\Phi(\lambda)\ge e^{c|\lambda|}-|\lambda||y|\), so it has
a unique minimizer, which depends smoothly on the base point by
the implicit function theorem and uniqueness.  Its equation is
\(\sum_a e^{\langle\lambda,v_a\rangle}v_a=y\).  Therefore
\[
 \rho=\rho_0^2\sum_a e^{\langle\lambda,v_a\rangle}h_a^2
\]
has the required moment.  The sum is everywhere strictly positive
because \(h_0=1\), so its square root has the asserted regularity.

\emph{The final scalar.}
Let \(\eta_* =|f|^2/2\), and set
\[
 \eta_b=\eta_*-\rho_0\frac{\overline{\eta_*}}{\overline{\rho_0}}.
\]
The denominator is positive on the compact quotient.  Then
\(\overline{\eta_b}=0\), and \(\eta_b-\eta_*\) is flat on
\(\kappa=0\).  Apply the density construction to
\(y=-\overline{A\eta_b^2}\), and define, for a second large frequency,
\[
 \eta_L=\eta_b+\sqrt{2\rho}\cos(Lt).
\]
Lemma~\ref{hopf:oscillation} gives
\(\overline{\eta_L}\to0\) and
\(\overline{A\eta_L^2}\to0\) uniformly.  To make both moments
vanish, we use the \((r+1)\) variations given by the components of
\(\rho_0 f_L\), where \(f_L=(1,2A\eta_L)\), with basic coefficients.
The derivative matrix of these constraints at zero is
\(\overline{\rho_0 f_L f_L^t}\).  Its limit has quadratic form
\[
 \overline{\rho_0(c+2\eta_b\langle b',A\rangle)^2}
       +4\overline{\rho_0\rho\langle b',A\rangle^2},
 \qquad (c,b')\in\R\times\R^r.
\]
It is positive definite: the second term is positive when \(b'\ne0\)
because the \(A\)-values span \(V\) and the weights are positive off
\(\kappa=0\); when \(b'=0,c\ne0\), the first term is positive.
The eigenvalue lower bound is uniform by compactness.  The second
derivatives of the constraints in the coefficients are uniformly bounded
in \(L\), since all values of \(\eta_L\) and the variations are
uniformly bounded.  For a fixed sufficiently large \(L\), the same
uniform implicit function argument gives a smooth basic correction
with both moments zero.
Every correction of \(\eta_*\) is flat on \(\kappa=0\).  Finally
\[
 X^2\eta_*=|Xf|^2+\langle f,X^2f\rangle=1
 \quad\text{where }\kappa=0.
\]
This completes the proof.
\end{proof}

\subsection{A normalized exact metric correction on a torus bundle}

\begin{lemma}[Quadratic correction with a singularly scaled inverse]
\label{hopf:quadratic-correction}
Let \(\mathcal X\) be a compact principal \(\mathbb T^b\)-bundle with
commuting period-one generators \(D_1,\ldots,D_b\).  Let
\(P_\epsilon:\mathcal X\to\R^N\) be a smooth family with
\[
 \gamma(P_\epsilon)_{ab}
 :=\langle D_aP_\epsilon,D_bP_\epsilon\rangle
 =\delta_{ab}+\epsilon^3(S_3)_{ab}+\epsilon^4(S_4)_{ab},
\]
where \(S_3,S_4\) are smooth, also at \(\epsilon=0\).
For \(\epsilon\ne0\), suppose that the full pairing map
\[
 z\longmapsto
 \bigl(\langle D_aP_\epsilon,z\rangle,
        \langle D_aD_bP_\epsilon,z\rangle\bigr)_{a,\,a\le b}
\]
has a smooth right inverse \(C_\epsilon\), and that
\(\widetilde C_\epsilon=\epsilon C_\epsilon\) extends smoothly
through zero.  Then, on one sufficiently small interval in
\(\epsilon\), there is a jointly smooth correction \(U_\epsilon\)
such that
\[
 \gamma(P_\epsilon+U_\epsilon)=I_b,\qquad
 \|U_\epsilon\|_{C^2(\text{each fiber})}=O(\epsilon^2)
\]
uniformly over the base.  The inverse need not have its image in the
span of the original columns.
\end{lemma}
\begin{proof}
On each period-one torus put
\(L=\sum_aD_a^2-1\) and \(W=L^{-1}\).  The periodic Schauder
estimate gives a bounded map
\(W:c^{0,\alpha}\to c^{2,\alpha}\), where \(0<\alpha<1\) and
\(c^{r,\alpha}\) denotes the closure of smooth functions in the
H\"older norm.  The operator commutes with derivatives and translations.
All torus fibers have the same periods, so the operator and its
bound are independent of the base point.  Since the transition
functions are translations, it defines a global fiber operator.  This is the
fixed periodic resolvent used in the classical quadratic correction
\cite{GuntherPerturbation1989,Gunther1991}.

For target-valued functions \(v,w\), define symmetric bilinear data
\begin{align}
 Q_a(v,w)={}&\tfrac12W\bigl[\langle Lv,D_aw\rangle
                           +\langle Lw,D_av\rangle\bigr],
 \label{hopf:Q-first}\\
 Q_{ab}(v,w)={}&W\Bigl[
 \sum_c\bigl(\langle D_aD_cv,D_bD_cw\rangle
              +\langle D_aD_cw,D_bD_cv\rangle\bigr)
 \notag\\[-2pt]
 &\hspace{13mm}
 +\tfrac12\bigl(\langle D_av,D_bw\rangle
                  +\langle D_aw,D_bv\rangle\bigr)
 -\langle Lv,D_aD_bw\rangle-\langle Lw,D_aD_bv\rangle\Bigr].
 \label{hopf:Q-second}
\end{align}
They are bounded bilinear maps from two copies of \(c^{2,\alpha}\)
to \(c^{2,\alpha}\): every product inside \(W\) uses at most two
derivatives, and the resolvent gains two derivatives.
For \(v=w\), applying \(L\) and using the product rule and the
commutation of the \(D_a\), we obtain
\begin{equation}
 D_aQ_b(v,v)+D_bQ_a(v,v)+Q_{ab}(v,v)
       =\langle D_av,D_bv\rangle.
 \label{hopf:quadratic-identity}
\end{equation}
Indeed, the derivatives of
\(\langle Lv,D_bv\rangle\) provide the third-derivative terms;
the other terms in \eqref{hopf:Q-second} cancel
\(2\langle Lv,D_aD_bv\rangle\) and supply
\(2\sum_c\langle D_aD_cv,D_bD_cv\rangle
 +\langle D_av,D_bv\rangle\).
The result is \(L\langle D_av,D_bv\rangle\), and injectivity of
\(L\) proves the identity.  Smooth approximation extends it to the
little H\"older space.

Set \(Q_{\mathrm{data}}=(-Q_a,Q_{ab}/2)\), using the same ordering
as the pairing map.  Solve on each fiber
\begin{equation}
 v=\widetilde C_\epsilon
       \bigl(0,(\epsilon S_3+\epsilon^2S_4)/2\bigr)
       +\widetilde C_\epsilon Q_{\mathrm{data}}(v,v).
 \label{hopf:fixed-point}
\end{equation}
The smooth multiplication operators \(\widetilde C_\epsilon\)
have uniformly bounded norms on \(c^{2,\alpha}\).  Thus on a fixed
small ball the fixed-point map is a contraction, uniformly over the compact base and small \(\epsilon\).
The forcing is
\(O(\epsilon)\), so the unique solution satisfies
\(\|v\|_{c^{2,\alpha}}=O(|\epsilon|)\).

Set \(U_\epsilon=\epsilon v\).  The exact right-inverse property
gives
\begin{align*}
 \langle D_aP_\epsilon,U_\epsilon\rangle
     &=-Q_a(U_\epsilon,U_\epsilon),\\
 \langle D_aD_bP_\epsilon,U_\epsilon\rangle
     &=\tfrac12(\epsilon^3S_3+\epsilon^4S_4)_{ab}
                         +\tfrac12Q_{ab}(U_\epsilon,U_\epsilon).
\end{align*}
Substitution in the identity
\begin{align*}
 \gamma(P+U)_{ab}-\gamma(P)_{ab}
  ={}&D_a\langle D_bP,U\rangle+D_b\langle D_aP,U\rangle
       -2\langle D_aD_bP,U\rangle
       +\langle D_aU,D_bU\rangle
\end{align*}
and then \eqref{hopf:quadratic-identity} cancel the metric error.

It remains to prove joint smoothness; the base may have large
dimension.  In a local bundle chart the quadratic operator is one fixed
torus operator.  Its linearization in the unknown in
\eqref{hopf:fixed-point} is
\[
 I-2\widetilde C_\epsilon Q_{\mathrm{data}}(v,\cdot),
\]
invertible by the same uniform Neumann bound.  The Banach implicit
function theorem gives smooth dependence into \(c^{2,\alpha}\) on
all transverse parameters and on \(\epsilon\), on this same
interval.  For the vertical variables, translate the smooth
coefficients and forcing by a torus parameter; they depend smoothly
on that parameter into \(c^{2,\alpha}\).  The resulting solution
depends smoothly on it by the same theorem; uniqueness and translation
invariance of \(Q_{\mathrm{data}}\) identify it with the translate
of \(v\).  Hence all vertical derivatives exist in
\(c^{2,\alpha}\), together with all mixed transverse derivatives,
and the solution is jointly smooth.  Uniqueness glues it across the
translation transition functions.  Increasing the derivative order
imposes no new smallness condition.
\end{proof}

\subsection{The rank-one-complement induction}

\begin{proof}[Proof of Theorem~\ref{hopf:main}]
For \(d=1\), use Lemma~\ref{hopf:curve}; its target is
\(\R^3=\R^{j_1+1}\), and its binormal supplies the
complementary unit vector.

Suppose the result holds for \(m\), and write \(H=H_m\),
with old Hopf fields \(Y_1,\ldots,Y_m\).  Let \(\nu\) be the
oriented unit complement to its ordered first and symmetric second
columns.  On the new sphere use
Lemma~\ref{hopf:orthogonal-primitive} with \(p=m+1\), and retain
its notation \(f,P,Q,\eta,v,\kappa\).  Put
\begin{equation}
 F_0=(H,f,0_m),\qquad
 D=j_m+1+2+m=s_m+2m+3=j_{m+1}+1.
 \label{hopf:induction-target}
\end{equation}
This map has exact partial Gram \(I_{m+1}\).

Inside the old target and the \(m\) new constant coordinates, the
orthogonal complement to the old free columns is a rank-\((m+1)\)
bundle \(E\) with orthonormal frame
\(T_y=(\nu,e_1,\ldots,e_m)\).  Its induced connection along each
\(Y_i\) is zero, since the new vectors are constant and orthogonal
to the old target, and \(\langle\nu,Y_i\nu\rangle=0\).
Thus projection of \(Y_i(T_y a)\) to \(E\) has coordinates \(Y_i a\).
The components of \(Y_i\nu\) in the old free-column span remain
in the full derivatives, although their pairings with vectors in \(E\)
vanish.

By Lemma~\ref{hopf:partial-immersion}, choose
\(A:\mathcal X_m\to\R^{m+1}\) with independent columns
\(Y_iA\).  Let \(n\) be their oriented unit cofactor normal.
For a small positive constant \(\delta\), to be fixed before any
metric-correction parameter, set
\begin{equation}
 Z(y,z)=T_y\bigl(P(z)A(y)+\delta\eta(z)Q(z)n(y)\bigr).
 \label{hopf:displacement}
\end{equation}
The field \(Z\) is perpendicular to every first column and every pure
old or pure new second column of \(F_0\); the mixed second columns
of \(F_0\) are zero.  Hence the linearized metric satisfies
\(D\gamma_{F_0}Z=0\) in every row.

\emph{Every mixed period is zero.}
Since \(XZ\in E\), only the \(E\)-projection of \(Y_iZ\)
contributes to their pairing.  With \(C=\delta\eta Qn\), the pairing
is, in coordinates,
\[
 \langle Y_iZ,XZ\rangle
   =\langle P Y_iA+Y_iC,\ QA+XC\rangle.
\]
The mean of the term quadratic in \(A\) is
\((Y_iA)^t\overline{P^tQ}A=0\).
Integration by parts gives
\[
 \overline{\langle P Y_iA,XC\rangle}
       =-\delta\overline\eta\,\langle Y_iA,n\rangle=0,
 \qquad
 \overline{\langle Y_iC,QA\rangle}
       =\delta\overline\eta\,\langle Y_in,A\rangle=0.
\]
The first equality also vanishes pointwise after integration by parts
because \(Y_iA\perp n\); the second uses the separate condition
\(\overline\eta=0\).  The remaining term is
\[
 \langle Y_iC,XC\rangle
 =\delta^2\eta X\eta\,\langle Y_in,n\rangle
   +\delta^2\eta^2(Y_in)^tQ^tXQn.
\]
Its first summand is zero pointwise, and the second has zero mean by
\eqref{hopf:scalar-moments}.  Consequently
\begin{equation}
 \overline{\langle Y_iZ,XZ\rangle}=0
 \quad\text{for every old point and every new orbit}.
 \label{hopf:mixed-period}
\end{equation}

\emph{Mixed rank and the pure new column.}
The \(E\)-coordinates of \(Y_iXZ\) are
\[
 M_i=QY_iA+\delta\bigl((X\eta)Q+\eta XQ\bigr)Y_in.
\]
For sufficiently small \(\delta\), these \(m\) columns are
independent everywhere, with a uniform margin.  Let \(n_\delta\)
be the projection of \(Qn\) to their orthogonal complement.  The
projection formula \(M(M^tM)^{-1}M^t\) gives
\(n_\delta=Qn+O(\delta)\) uniformly.

At \(\kappa=0\), one has \(XQ=0\) and \(X^2\eta=1\), so
\[
 X^2(PA+\delta\eta Qn)
       =\delta\bigl(Q+\eta X^2Q\bigr)n.
\]
Twice differentiating \(Q^tQ=I\) shows that \(Q^tX^2Q\) is
skew at these points.  It follows that
\[
 \langle Qn,X^2(PA+\delta\eta Qn)\rangle=\delta.
\]
The second vector has norm \(O(\delta)\) on that compact zero set.
Replacing \(Qn\) by \(n_\delta\) changes the pairing by
\(O(\delta^2)\).  Fix a positive \(\delta\) small enough that
mixed independence holds and this pairing is at least \(\delta/2\)
on the zero set.  Compactness supplies a fixed \(d_0>0\) for which
it is at least \(\delta/4\) throughout \(|\kappa|<d_0\).
Thus the \(m\) mixed columns and the pure new second column add
\(m+1\) independent \(E\)-directions on this region.

\emph{Cancellation through second order.}
Set \(e=|XZ|^2\) and \(k_2=\overline{\kappa^2}>0\); the latter
is basic with a positive minimum.  Define
\[
 b=\frac{\kappa\overline e}{2k_2},\qquad
 u=I_X(-e/2+\kappa b),\qquad
 w_i=I_X\bigl(-\langle Y_iZ,XZ\rangle-Y_i u\bigr).
\]
The first primitive has zero-mean input by construction, and the
others by \eqref{hopf:mixed-period}, since \(Y_i\) commutes with
averaging and \(\overline u=0\).
In the old free-column span choose the unique vector \(W_H\) with
\[
 \langle Y_iH,W_H\rangle=w_i,\qquad
 \langle Y_iY_jH,W_H\rangle
    =\tfrac12\bigl(Y_iw_j+Y_jw_i+\langle Y_iZ,Y_jZ\rangle\bigr).
\]
The induction hypothesis provides the smooth pairing inverse.  Put
\(W_{\rm pl}=uv+bJv\) in the new plane and
\(W=(W_H,W_{\rm pl},0_m)\).  The pure old rows of
\(D\gamma_{F_0}W\) are \(-\langle Y_iZ,Y_jZ\rangle\);
the mixed rows are \(Xw_i+Y_i u=-\langle Y_iZ,XZ\rangle\);
and the pure new row is \(2Xu-2\kappa b=-e\).
Therefore \(D\gamma_{F_0}W=-\gamma(Z)\) in every row.

The actual polynomial family
\[
 P_\epsilon=F_0+\epsilon Z+\epsilon^2W
\]
has the exact expansion
\begin{equation}
 \gamma(P_\epsilon)=I+\epsilon^3S_3+\epsilon^4S_4,
 \qquad
 \begin{aligned}
 (S_3)_{ab}&=\langle D_aZ,D_bW\rangle
                         +\langle D_aW,D_bZ\rangle,\\
 (S_4)_{ab}&=\langle D_aW,D_bW\rangle,
 \end{aligned}
 \label{hopf:metric-expansion}
\end{equation}
where \(D_a\) runs through \(Y_1,\ldots,Y_m,X\).
All its coefficients are fixed smooth functions on the compact
product.

\emph{A globally normalized pairing inverse.}
Near \(|\kappa|<d_0\), let \(\Pi\) be projection away from the
planar normal \(Jv\), acting as the identity in the other target
blocks.  Project all first and second columns of \(P_\epsilon\) by
\(\Pi\), divide each mixed second column and the pure \(XX\)
column by \(\epsilon\), and leave the other columns unscaled.
Call the resulting \(D\)-by-\((D-1)\) matrix \(T_{\rm near}\).
It extends smoothly through \(\epsilon=0\): the mixed base columns
vanish, and \(\Pi(\kappa Jv)=0\) identically.  At zero its unscaled
columns are the old free columns and \(v\).  Its remaining columns
have the \(m+1\) independent \(E\)-projections established above.
Thus its columns are independent, with a positive margin, on any
slightly smaller closed region.

The matrix
\(T_{\rm near}(T_{\rm near}^tT_{\rm near})^{-1}\), applied to
pairing data whose normalized entries have also been divided by
\(\epsilon\), is an exact right inverse \(C_{\rm near}\) for the
original pairing map.  Its image lies in \(\operatorname{im}\Pi\),
so pairing with an original column equals pairing with its projection.
Multiplying the inverse by \(\epsilon\) turns every data multiplier
into \(\epsilon\) or one.  Hence
\(\epsilon C_{\rm near}\) extends smoothly through zero.

On \(|\kappa|>d_0/3\), use the unprojected columns and divide only
the mixed second columns by \(\epsilon\).  At zero, the old free
columns, \(v\), and \(\kappa Jv\) are independent, and the mixed
columns add their independent \(E\)-projections.  The same formula
gives \(C_{\rm far}\) and a smooth extension of
\(\epsilon C_{\rm far}\).

Choose a fixed smooth cutoff equal to one for \(|\kappa|\le d_0/2\)
and zero for \(|\kappa|\ge3d_0/4\).  Use the near inverse on
\(|\kappa|\le7d_0/8\) and the far inverse on
\(|\kappa|\ge d_0/3\).  Their cutoff-weighted sum is an exact right
inverse \(C_\epsilon\), because the right-inverse identities are
linear and the weights sum to one.  The products extend by zero outside
their buffered domains.  On one common small interval,
\(\epsilon C_\epsilon\) is smooth in all variables through zero.

For a fixed sufficiently small positive \(\epsilon\),
Lemma~\ref{hopf:quadratic-correction} now gives a smooth exact map
\(H_{m+1}=P_\epsilon+U_\epsilon\).  The correction \(U_\epsilon\) is
\(O(\epsilon^2)\) in the vertical \(C^2\) norm, so it changes the
unscaled normalized columns by \(O(\epsilon^2)\) and the divided
columns by \(O(\epsilon)\), and the positive margins in the two
regions persist.  All \(j_{m+1}=D-1\) first and symmetric second
columns are independent, and their Gram is exactly \(I_{m+1}\).
Their oriented unit cofactor supplies the global complementary unit
vector.  This completes the induction.
\end{proof}

\begin{remark}[The role of the extra coordinate]
\label{hopf:planar-obstruction}
The curvature-zero set in this construction cannot be discarded.
On a simply connected Hopf sphere a unit planar tangent has a real
angle lift, so its signed curvature has zero orbit average and must
vanish on every orbit.  Hence there is no free planar selector.
The space-curve lift handles the initial case, and the pure new
second column in the induction replaces the planar curvature at its
zeros.  Orthogonal products alone would have zero mixed second
columns; the displacement \eqref{hopf:displacement} produces these
columns, and its moment identities permit exact correction.
The Gauss equation is not imposed separately; it holds for the
actual exactly isometric map just constructed.
\end{remark}

\section{Exact metric correction with full source regularity}
\label{foundation:repair}

We prove the metric correction used later.  We need its quantitative
form because the phase margin in the finite completion tends to zero.
The proof uses finite differential formulas followed by one smooth
iteration; smooth dependence on transverse variables is part of the
construction.

Let $D\subset TX$ be an integrable rank-$n$ distribution on a compact
smooth manifold.  We first take $X$ closed.  In a foliated chart write
$(y,z)$, where $D$ is spanned by $\partial_{y_1},\ldots,
\partial_{y_n}$.  Set
\[
 \gamma_D(F)_{ij}=\langle F_i,F_j\rangle,\qquad
 \Pi_F=I-d_DF\,\gamma_D(F)^{-1}(d_DF)^*,\qquad
 B_{ij}=\Pi_F F_{ij}.
\]
Throughout this section $i,j$ denote leaf derivatives.  The full source
need not be immersed.  Under a foliated change of coordinates the extra
terms in $F_{ij}$ are first leaf derivatives, which $\Pi_F$ kills;
hence $B$ is a well-defined tensor on $D$.  The normal bundle is
$d_DF(D)^\perp$.  For $\xi\ne0$ the transverse pairing
\[
 \beta_\xi:d_DF(D)^\perp\longrightarrow
                  \Sym^2(\ker\xi)^*,\qquad
 \beta_\xi(v)(S)=\langle B(S),v\rangle
\]
is onto if and only if $\xi$ is a good phase covector.  Its kernel has
dimension $N-s_n$, which is positive for $N\ge s_n+1$.

All $C^m$ norms below contain derivatives in both $y$ and $z$.  We use
the maximum of the chart norms rather than their sum.  An admissible
atlas has fixed inner coordinate balls with larger buffers, controlled
transition maps and inverse maps, and a bounded degree for the
intersection graph of enlarged supports.  The number of charts is
unrestricted.

\begin{theorem}[Uniform exact metric correction]
\label{foundation:metric-repair}
Fix $n\ge2$, $\dim X\ge n$, $N\ge s_n+1$, an admissible atlas class,
sequences of reference-map and transition derivative bounds,
leaf ellipticity bounds, and a positive lower bound $c_0$ for the
best-phase margin.  Given a sufficiently small full $C^2$ radius
$\rho>0$, there are a finite reference order $J_*$ and a number
$\varepsilon_*>0$ with the following property.  If $F_0$ is a smooth
$D$-immersion with the specified reference bounds through $J_*$ and
best-phase margin at least $c_0$, then every smooth positive partial
metric $h$ with
\[
       \|h-\gamma_D(F_0)\|_{C^{440}}<\varepsilon_*
\]
is induced by a smooth $D$-immersion $F$ in the same $\R^N$,
with $\|F-F_0\|_{C^2}<\rho$ and best-phase margin at least $c_0/2$.
The initial constants use only finitely many of the prescribed
reference and atlas bounds and are independent of the number of
charts.  The solution is the limit of a single sequence, which
converges in every full source smooth norm.  Higher derivatives of
an individual input affect only finite waiting times within that
sequence.
\end{theorem}

\subsection{Positive phases and supported finite corrections}

We first record the geometric preparation.  In a leaf frame put
$q=n(n-1)/2$ and
\[
 P_\xi=|\xi|^2I-\xi\xi^t,\qquad
 D_B(\xi)=\sum\bigl(\text{$q$-minors of }
                            B\circ\Sym^2P_\xi\bigr)^2.
\]
This nonnegative homogeneous polynomial has degree $8q$ and is positive
exactly on good nonzero covectors.  At a phase-regular jet it is not
identically zero.  A polynomial vanishing on an open set is zero, as
follows by successive restriction to coordinate lines.  Hence good
covectors form an open dense set.

A positive metric has a positive rank-one square basis with good
directions.  For a convenient basis, identify $\R^n$ with the
zero-sum hyperplane in $\R^{n+1}$ and use the edge roots
$(e_i-e_j)/\sqrt{n+1}$.  Their squares sum to the identity.  They are
linearly independent: a relation gives a graph Laplacian that vanishes
both on that hyperplane and on the constant vector, so all its
off-diagonal coefficients vanish.  Apply a square root of the
metric and a generic orthogonal rotation.  Each of the finitely many
directions is good because the bad rotations have empty interior.
The inverse of the square basis and its positive coefficients persist
on a neighborhood.  Extend the directions as differentials of
coordinate-linear leaf phases, and shrink the full chart, including
the transverse variables.

Choose covering bumps and divide them by the square root of the sum
of their squares.  This gives cutoffs $\chi_\nu$ and pointwise linear
functionals $\ell_\nu$ such that, for tensors $A$ in a fixed
neighborhood of $h_0=\gamma_D(F_0)$,
\begin{equation}
 A=\sum_\nu b_\nu(A)^2\,d_D\phi_\nu^2,
 \qquad b_\nu(A)=\chi_\nu\sqrt{\ell_\nu(A)}.
 \label{foundation:positive-squares}
\end{equation}
The square-root arguments have a positive lower bound near their
cutoff supports.  We obtain a local unit vector
$n_\nu\in\ker\beta_{d\phi_\nu}$ by projecting a fixed ambient
coordinate vector and normalizing; one of these projections has
length at least $1/\sqrt N$ at a center.  The projection is
\[
 \Pi_F-\beta^*(\beta\beta^*)^{-1}\beta\Pi_F.
\]
It depends smoothly on the actual partial two-jet on fixed margins.

Multiply successive phase labels by sufficiently separated positive
constants and divide their square coefficients by the squares of
those constants.  This preserves \eqref{foundation:positive-squares}.
Every interacting sum or difference, divided by its larger weight,
is close to the dominant good covector.  Thus the primary phases,
their doubles, and all interacting sums and differences are
noncritical and good.  Each needed phase $\psi$ has a finite adapted
foliated cover with $y_1=\psi$: keep $z$ and the other leaf
coordinates fixed and use a leaf partial derivative bounded away from
zero.  By strict monotonicity this change of coordinates is injective
on a sufficiently small rectangle, and differentiating the inverse
identity bounds the derivatives of its inverse.  All constructions
persist in one $C^2$ neighborhood of $F_0$.

For a tensor or coefficient $a$ write
\[
 |a|_{m,\ell}=\sum_{j=0}^m\ell^j\|a\|_{C^j}.
\]
For a map, the partial two-jet norm also includes its value and its
first and second leaf derivatives, before the full observation
derivatives are taken.  Each leaf derivative costs at most
$\ell^{-1}$ at the next weighted order.  Products and smooth matrix
operations on fixed positive margins obey the corresponding weighted
product and chain estimates.

\begin{lemma}[A finite positive increment]
\label{foundation:finite-increment}
Fix the preceding phase data, inner and outer positive-decomposition
neighborhoods, and weighted bounds $D_j$ for the partial two-jet of
$F$ and for the input tensor $H$.  Assume that $F$ lies in the
prepared partial two-jet domain and $H$ lies in the inner positive
neighborhood.  Let $Q\ge1$ be an integer.  For
$0<\delta\le\tau\le\ell\le1$ and $\eta=\tau/\ell$ sufficiently
small there is a real smooth displacement $U$, given by a fixed
finite differential formula, such that for every full observation
order $m$,
\begin{align}
 |U|_{m,\tau}&\le C_m\delta\tau,\label{foundation:increment-size}\\
 |\gamma_D(F+U)-\gamma_D(F)-\delta^2H|_{m,\tau}
    &\le C_m\left(\delta\eta^Q+\frac{\delta^3}{\tau}\right).
       \label{foundation:increment-error}
\end{align}
The smallness condition uses only finitely many $D_j$, independently
of $m$, and each $C_m$ uses finitely many further bounds.  The
formula is smooth in auxiliary parameters, and every summand is
supported in a primary cutoff support or in a pairwise intersection
of such supports.
\end{lemma}

\begin{proof}
We write out the finite solver, including the coefficients of its
mixed rows.  Complexify the coefficient spaces.  In coordinates with
$y_1=\psi$, write an ambient amplitude as
\[
 Z=d_DF(g^{-1}u)+v,\qquad g=\gamma_D(F),\quad v\perp d_DF(D).
\]
The Gram identity gives
\[
 F_{ij}=\Gamma_{ij}^{k}F_k+B_{ij},\qquad
 (D\gamma_D)_F Z_{ij}
 =\partial_i u_j+\partial_j u_i-2\Gamma_{ij}^ku_k-2\langle B_{ij},v\rangle.
\]
Conjugation by $e^{i\psi/\tau}$ adds
$(i/\tau)(\delta_{i1}u_j+\delta_{j1}u_i)$.  For $a,b\ge2$ put
\[
 T(u)_{ab}=\tfrac12(\partial_a u_b+\partial_bu_a)-\Gamma_{ab}^ku_k,
 \qquad J=\beta_\psi^*(\beta_\psi\beta_\psi^*)^{-1}.
\]
For a mode target $h$ and a chosen $v_f\in\ker\beta_\psi$, set
\[
                     v=v_f+JT(u)-\tfrac12Jh_H.
\]
This solves all transverse rows exactly.  The remaining equation is
$(i/\tau+L)u=k$, where
\begin{align*}
 (Lu)_1&=\partial_1u_1-\Gamma_{11}^ku_k-\langle B_{11},JT(u)\rangle,\\
 k_1&=\tfrac12h_{11}+\langle B_{11},v_f\rangle
                          -\tfrac12\langle B_{11},Jh_H\rangle,\\
 (Lu)_a&=\partial_1u_a+\partial_au_1-2\Gamma_{1a}^ku_k
                          -2\langle B_{1a},JT(u)\rangle,\\
 k_a&=h_{1a}+2\langle B_{1a},v_f\rangle
                          -\langle B_{1a},Jh_H\rangle.
\end{align*}
Note that the last coefficient is $-1$, whereas in the divided
$11$ row it is $-1/2$.  A residual $e$ in this tangent system gives
the residual $2e_1$ in the $11$ metric row, $e_a$ in the $1a$ row,
and zero in every transverse row.

For $p\ge1$ use the finite Neumann polynomial
\begin{equation}
 u_p=\frac{\tau}{i}\sum_{l=0}^{p-1}
                   \left(-\frac{\tau}{i}L\right)^l k.
 \label{foundation:finite-mode}
\end{equation}
Its residual is exactly
$(-1)^{p-1}(\tau/i)^pL^pk$.  Since $L$ has leaf order one,
this is bounded by $C_m\eta^p$ times finitely many higher weighted
norms of $h,v_f$.  The reconstruction has a fixed finite derivative
loss.  If $h=0$, it also gives
\[
                 Z=v_f+O_{m,\ell}(\eta\,v_f),
\]
where the notation means the preceding weighted estimate with a
finite higher input order.  All operations are differential and
preserve supports.  When an adapted phase needs more than one chart,
split the amplitudes by subordinate cutoffs; the leading free
amplitudes recombine because these cutoffs sum to one.

Take $p=Q+2$.  For a trial tensor $A$ use homogeneous primary modes
with
\[
 v_{f,\nu}=\sqrt2\,\delta\tau\,b_\nu(A)n_\nu,
 \qquad U_1(A)=\sum_\nu\Re(e^{i\phi_\nu/\tau}Z_\nu(A)).
\]
Then $|U_1|_{m,\tau}\le C_m\delta\tau$,
$|(D\gamma_D)_F U_1|_{m,\tau}\le C_m\delta\tau\eta^p$, and
$|d_DU_1|_{m,\tau}\le C_m\delta$.  Before the exponentials are
inserted, the leading first-derivative coefficient is
$i\sqrt2\delta b_\nu n_\nu d_D\phi_\nu$; all remaining coefficients
carry a factor $\eta$.

Expand the exact quadratic tensor $\gamma_D(U_1)$.  Its formal
zero-phase coefficient is
\[
                 \delta^2\bigl(A+\mathcal T(A)\bigr),
              \qquad \mathcal T(A)=O_{m,\ell}(\eta).
\]
This is the extraction of a coefficient from a finite oscillatory
expression; no integration or ergodic averaging is involved.  The
only zero pairs are a primary label and its conjugate.  The leading
mean follows from \eqref{foundation:positive-squares}.  Every other
mean term contains one of the coefficient errors just estimated.
The product rule and the positive lower bound in the square roots
also give
\begin{equation}
 |\mathcal T(A)-\mathcal T(\bar A)|_{m,\ell}
      \le C_m\eta\,|A-\bar A|_{m+l,\ell}
 \label{foundation:mean-difference}
\end{equation}
for a fixed finite loss $l$.  This can be checked term by term:
after the leading $A-\bar A$ cancels, every remaining product
contains a factor $(\tau/i)L$, the term $JT(u_p)$,
or a slow derivative multiplied by $\tau$, and each of these
contributes $\tau/\ell$.

Define $A_0=H$ and $A_{j+1}=H-\mathcal T(A_j)$ for
$0\le j<Q$.  These are finitely many substitutions rather than an
infinite inverse series.  Working backward through their finite
derivative orders, we bound the weighted norms required at each step
by finitely many earlier ones.  Since the initial tensor lies in the
inner positive neighborhood, taking $\eta$ small keeps all $A_j$ in
the outer one.  This domain check uses a fixed finite list and does
not depend on the observation order.  Applying
\eqref{foundation:mean-difference} repeatedly gives
\[
        A_Q+\mathcal T(A_Q)-H=O_{m,\ell}(\eta^{Q+1}).
\]
Once the finite formulas are defined, their higher estimates require
no further smallness condition.

Each nonzero quadratic coefficient is $O_{m,\ell}(\delta^2)$
and carries one of the prepared doubled or sum/difference phases.
Solve its negative by \eqref{foundation:finite-mode}, now with
$v_f=0$, and let $U_2$ be the sum of the real corrections.  The
reconstructed normal term $-Jh_H/2$ has size $O(\delta^2)$, and
\[
 |U_2|_{m,\tau}\le C_m\delta^2,
 \qquad
 |(D\gamma_D)_FU_2+(\gamma_D(U_1)-\text{its mean})|_{m,\tau}
          \le C_m\delta^2\eta^p.
\]
Set $U=U_1+U_2$.  The exact quadratic expansion of $\gamma_D$
leaves the errors
\[
 C_m\left(\delta\tau\eta^p+\delta^2\eta^{Q+1}
       +\delta^2\eta^p+\frac{\delta^3}{\tau}
       +\frac{\delta^4}{\tau^2}\right).
\]
Since $\delta\le\tau$ and $p=Q+2$, these imply
\eqref{foundation:increment-size}--\eqref{foundation:increment-error}.
All estimates use full observation derivatives.  These derivatives
commute with the finite formulas by the product rule, and derivatives
of an exponential in any source direction cost at most one
$\tau^{-1}$ per order.  This also proves the assertion about
parameters.
\end{proof}

\subsection{Smoothing at the true map and one smooth limit}
\label{foundation:repair-iteration}

For each integer $r$ choose a compactly supported smooth convolution
kernel with integral one and vanishing moments of degrees $1$ through
$r$.  Such a kernel is a linear combination of $r+1$ distinct dilates
of one integral-one kernel: the equations for the coefficients are
the nonsingular Vandermonde equations for the dilation powers
$0,\ldots,r$.  A multivariate moment scales according to its total
degree, so the same equations cancel every required moment.
Localize in buffered foliated charts, convolve in all $(y,z)$
coordinates, multiply by secondary cutoffs equal to one near the
localized supports, and sum.  This defines a smoothing operator
$S_\ell$ on maps and partial symmetric tensors.

Let $\mathcal J_D^2G$ denote the value and the first two leaf
derivatives in these charts, and write
\[
 W_m(t;G,H)=\sum_{j=0}^m t^j
       \bigl(\|\mathcal J_D^2G\|_{C^j}+\|H\|_{C^j}\bigr).
\]
Under a foliated transition the transverse coordinate is independent
of the leaf coordinate.  Consequently two leaf derivatives of a
localized convolution can be assigned to the input using only
$\mathcal J_D^2G$, rather than two arbitrary full derivatives.
Further observation derivatives are assigned to the kernel, and
derivatives of cutoffs and transition coefficients use lower partial
jet terms.  The product rule and Taylor's formula with the cancelled
moments therefore give, if $W_r(t;G,H)\le B$ and
$0<\tau\le\ell\le t\le1$,
\begin{align}
 |\mathcal J_D^2S_\ell G|_{m,\ell}+|S_\ell H|_{m,\ell}
       &\le C_{m,r}B,\label{foundation:smooth-bound}\\
 |\mathcal J_D^2(G-S_\ell G)|_{m,\tau}
       +|H-S_\ell H|_{m,\tau}
       &\le C_{m,r}\left[
          B(\ell/t)^r+W_m(t;G,H)(\tau/t)^r\right].
          \label{foundation:smooth-tail}
\end{align}
Indeed, an observation order $j\le r$ contributes at most
$CBt^{-r}\ell^{r-j}\tau^j\le CB(\ell/t)^r$.
For $j>r$, the boundedness of smoothing in the inherited $C^j$ norm
gives the second term, because $(\tau/t)^j\le(\tau/t)^r$.
The same arguments prove the estimates for bundle tensors once the
fixed frame derivatives are included.  The estimates involve all
transverse derivatives.

Fix $h_0=\gamma_D(F_0)$ and a $C^2$ neighborhood on which the
prepared phase data are valid.  Make its radius $\rho_1$ smaller
than $\rho/2$ and small enough to retain the phase margin $c_0/2$.
Choose $B$ greater than four times
$\|\mathcal J_D^2G\|_{C^0}+\|h_0\|_{C^0}$ throughout that
neighborhood.  At an integer amplitude stage $k\ge10$ use
\begin{equation}
 \delta=t^k,\qquad \ell=t^{11/10},\qquad
 \tau=t^{6/5},\qquad r=Q=40(k+1),\qquad
 H=\delta^{-2}(h-\gamma_D(G)).
 \label{foundation:iteration-scales}
\end{equation}
Assume $W_r(t;G,H)\le B$ and that $H$ lies in a smaller
positive-decomposition neighborhood of $h_0$.  The next reserve
$\delta_+$ will be either $\tau^k$ or $\tau^{k+1}$.
Apply Lemma~\ref{foundation:finite-increment} at the smoothed map
$\widetilde G=S_\ell G$, with
\[
       H_{\mathrm{tar}}=S_\ell H-(\delta_+/\delta)^2h_0.
\]
For $t$ sufficiently small, the smoothing tail keeps $\widetilde G$
in the same geometric domain and $H_{\mathrm{tar}}$ in the inner
positive neighborhood.  All finite weighted inputs are bounded
by \eqref{foundation:smooth-bound}.  Thus the finite formula gives
an increment $U$ with constants depending on $k,B$ and the fixed
phase data, but not on uncontrolled higher norms of the current
map or target.

Update the true map, $G_+=G+U$, and define
$H_+=\delta_+^{-2}(h-\gamma_D(G_+))$.  With the polarized metric
term
\[
 \operatorname{Cross}_D(V,W)_{ij}
   =\langle V_i,W_j\rangle+\langle V_j,W_i\rangle
\]
we have the exact identity
\begin{equation}
 \delta_+^2(H_+-h_0)
   =\delta^2(H-S_\ell H)-E
            -\operatorname{Cross}_D(G-S_\ell G,U),
 \label{foundation:true-map-identity}
\end{equation}
where $E=\gamma_D(\widetilde G+U)-\gamma_D(\widetilde G)
-\delta^2H_{\mathrm{tar}}$.  In particular, no square of the
smoothing defect remains.  Full derivatives of this identity are
estimated by the ordinary product rule.

For the smaller choice $\delta_+=\tau^{k+1}$, the six powers of
$t$ obtained from the finite error and the two smoothing tails,
after division by $\delta_+^2$, are
\[
 \frac{13k+8}{5},\quad \frac{3k-18}{5},\quad
 \frac{18k+8}{5},\quad \frac{38k+28}{5},\quad
 \frac{13k+8}{5},\quad \frac{33k+28}{5}.
\]
For example, the quadratic interaction gives
$3k-6/5-12(k+1)/5=(3k-18)/5$, and the linear finite-accuracy
term gives $k+Q/10-12(k+1)/5=(13k+8)/5$.
The remaining terms are, respectively,
$\delta^2B(\ell/t)^r$, $\delta^2W_m(\tau/t)^r$,
$\delta B(\ell/t)^r$, and $\delta W_m(\tau/t)^r$.
All powers are positive for $k\ge10$, with minimum $12/5$.
The larger reserve requires a weaker division.  Hence the same
increment satisfies, for every full order $m$,
\begin{align}
 |H_+-h_0|_{m,\tau}
       &\le C_m(k)t^{1/5}(1+W_m(t;G,H)),\label{foundation:defect-recurrence}\\
 W_m(\tau;G_+,H_+)
       &\le\|\mathcal J_D^2G\|_{C^0}+\|h_0\|_{C^0}
          +C_m(k)t^{1/5}(1+W_m(t;G,H)).
          \label{foundation:all-order-recurrence}
\end{align}
For the second estimate, the inherited positive-order map terms gain
$\tau/t=t^{1/5}$, the partial two-jet of the increment is
$O_m(\delta/\tau)$, and the positive-order terms of the fixed
$h_0$ gain a factor $\tau$.  The coarse exponent $1/5$ is
smaller than every exponent needed above.

Choose a finite stage threshold so that the geometric domain, the
positive cone, and the controlled $W_r$ bound are preserved for
both choices of reserve.  At that stage also impose
\begin{equation}
          \|U\|_{C^{\lfloor k/2\rfloor}}\le\rho_1t/8.
          \label{foundation:summable-increments}
\end{equation}
This is possible because
$k+(6/5)(1-\lfloor k/2\rfloor)>1$.
The bound controls full source derivatives, not only leaf
derivatives.

For the initialization take $k=10$ and first choose $t_0$ small for
the stage thresholds, for the finite reference norms through order
$442$ and any further finite orders used by the fixed phase
formulas, for the scaling distance, and so that
$\sum_{j\ge0}t_0^{(6/5)^j}<1$.  Put
\[
 \delta_0=t_0^{10},\qquad
 G_0=\sqrt{1-\delta_0^2}\,F_0,\qquad
 H_0=h_0+\delta_0^{-2}(h-h_0).
\]
This is the normalized defect of the scaled map.  After $t_0$ is
fixed, choose $\varepsilon_*$ so that the $C^{440}$ bound in the
theorem puts $H_0$ in the smaller positive cone and gives
$W_{440}\le B$.  No higher derivative of $h$ enters this initial
choice.

At each step replace $t$ by $t^{6/5}$.  Hold $k$ fixed while
waiting for the next controlled order $40(k+2)$.  For any fixed
$m$, \eqref{foundation:all-order-recurrence} has the form
\[
       x_{j+1}\le B/4+c_j(1+x_j),\qquad
                 c_j=C_m(k)t_j^{1/5}\longrightarrow0.
\]
Every $x_j$ is finite.  Once $c_j\le1/4$, the sequence is
bounded by a geometric recurrence, and its upper limit is then at
most $B/4$.  It therefore enters $x_j<B$ after finitely many steps.
The finitely many scale thresholds of the next stage also hold
eventually.  At a step where both conditions hold, choose
$\delta_+=\tau^{k+1}$ in the formula.  The recurrence places the new
normalized defect in the next controlled bound.  Thus every stage is
finite and $k\to\infty$.

The initial scaling and \eqref{foundation:summable-increments}
keep all maps within $\rho_1/4$ of $F_0$ in full $C^2$.
For any fixed $m$, eventually $\lfloor k/2\rfloor\ge m$,
so the same sequence is absolutely summable in $C^m$.  It
converges to a smooth map $F$ in all full source norms.
The normalized defects remain bounded in $C^0$ and
$\delta=t^k\to0$, whence $\gamma_D(F)=h$.
Positivity makes $F$ a $D$-immersion, and the retained phase
neighborhood gives the asserted margin and displacement.

\subsection{Uniformity and transverse parameters}

We now justify the uniform assertions in
Theorem~\ref{foundation:metric-repair}; they do not follow from
qualitative openness alone.  Bounded partial two-jets, ellipticity,
and a positive best-phase margin give a compact jet set.  The good
positive-square bases above give a finite template cover of this set
with uniform margins, inverse-basis bounds, and positive coefficient
reserves.  A fixed full $C^3$ bound permits a fixed refinement mesh,
and the projected coordinate normal fields then have uniform
normalization denominators.

The refined enlarged support graph still has bounded degree.
Color it with its degree plus one colors, and label a wave by its
color and square-basis index.  At most a fixed number $L$ of
labels occur, independently of the number of charts.  Supports with
the same label are disjoint.  Give label $a$ the weight $\Lambda^a$
for one sufficiently large fixed $\Lambda$.  The transition bounds
and phase margins imply that all interacting sums and differences
are uniformly good.  Their adapted foliated charts have uniform
inverse bounds and need only a bounded number of rectangles per
overlap.  Squared partitions have uniform derivative bounds
because only a bounded number of terms meet at any point.

Every expression in Lemma~\ref{foundation:finite-increment}
consists of a fixed finite number of differentiations, products,
positive square roots, inverse matrices on fixed margins, and
locally bounded sums.  Its constants and its finite backward
list of derivative orders therefore depend on the accuracy and
the local overlap degree, not on the total number of charts.  The
same holds for the moment-smoothing estimates.  At initial
accuracy $440$ choose $J_*$ larger than all reference and transition
derivative orders in this finite list, in the phase preparation,
and in the initialization through $442$.  The initial scale and
error threshold in the preceding proof are then uniform, and
higher input derivatives enter only the subsequent finite waits.
This completes the proof of
Theorem~\ref{foundation:metric-repair}.

In particular, for a compact parameter manifold $P$ use
$X=M\times P$ and $D=TM$.  The construction smooths in
both position and parameters, while the metric differentiates
only in $M$.  It yields one jointly smooth exact family rather
than a selection of unrelated exact solutions at each parameter.
Parameter sets with boundary can be placed in a compact parameter
manifold using a slightly larger collar.  The leafwise construction
also applies over a compact slow base with boundary: extend its
smooth data across a slow collar, make them constant in the outer
collar, and double.  This retains partial immersion and phase
margins, since they involve leaf derivatives only.  A small target
difference extends by a smooth collar extension bounded in each
fixed $C^j$ norm, as in Seeley's extension theorem~\cite{Seeley};
take the doubled target to be the extended reference metric plus
that difference.  Restriction gives the desired correction.  We do
not require the correction to be fixed on a prescribed source
region.

\subsection{Polynomially degenerating phase margins}

\begin{theorem}[Polynomial metric correction from finite reference bounds]
\label{foundation:polynomial-repair}
Fix $n\ge2$, $\dim X\ge n$, $N\ge s_n+1$,
an admissible buffered foliated atlas class,
and uniform leaf ellipticity bounds for both the reference and
target metrics.  There is a finite reference
order $J_*\ge442$, independent of the growth exponents and of a later
approximation order, with the following property.  For every
$a,b\ge0$ and $d_0>0$ there is a finite integer $K$ such that
smooth $D$-immersions $f_\epsilon$ and positive partial metrics
$h_\epsilon$ satisfying
\begin{align}
 \|f_\epsilon\|_{C^{J_*}}
       +\|h_\epsilon\|_{C^{J_*}}
       +\|h_\epsilon^{-1}\|_{C^{J_*}}
       &\le C\epsilon^{-a},\label{foundation:polynomial-reference}\\
 \inf_X\max_{|\xi|=1}
       \sigma_{\min}\bigl(B_{f_\epsilon}|_{\Sym^2\ker\xi}\bigr)
       &\ge c\epsilon^b,\label{foundation:polynomial-phase}\\
 \|h_\epsilon-\gamma_D(f_\epsilon)\|_{C^{440}}
       &\le C'\epsilon^K\label{foundation:polynomial-defect}
\end{align}
admit exact smooth solutions $F_\epsilon$ in the same target with
\[
 \gamma_D(F_\epsilon)=h_\epsilon,\qquad
                  \|F_\epsilon-f_\epsilon\|_{C^2}\le\epsilon^{d_0}
\]
for all sufficiently small $\epsilon>0$.  The finite reference
bound includes any coefficient fields used to describe $D$ and
the partial metric in the specified charts.  The exponent $K$
depends on the growth exponents and the fixed atlas class, not
on the positive prefactors $C,c,C'$, the number of charts, or input
norms above $J_*$; these may affect the final smallness threshold
and the subsequent finite waits.  No smoothness in $\epsilon$ is
required.
\end{theorem}

\begin{proof}
We quantify the finite construction just given.  A qualitative
openness radius alone would not give a power bound.  All controlled
norms $W_m$ and initial defect norms are measured in the original
admissible atlas.  The phase-adapted charts are used only in the
finite mode formulas, and their derivative losses are included in
the power bounds for those formulas.  Thus the initial
$C^{440}$ error condition requires no additional coordinate-change
factor.

First we choose good positive-square directions quantitatively.
The polynomial $D_B$ has degree $8q$.  At a unit good covector
with restricted singular values at least $c\epsilon^b$, it is
at least $c_1\epsilon^{2qb}$.  Since evaluation on the unit sphere
is bounded by the coefficient norm in this fixed-dimensional
polynomial space,
\[
                       \|D_B\|_{\rm coeff}\ge c_2\epsilon^{2qb}.
\]
The coefficient-normalized nonnegative homogeneous polynomials
of degree $8q$ form a compact set.  For each such polynomial and
each positive metric in the fixed ellipticity interval, a generic
rotation of the edge-root square basis avoids its zero set in
all directions simultaneously.  Indeed, the direction obtained
from a fixed nonzero root, a rotation, and a positive square root
of the metric ranges over the sphere after normalization, so the
preimage of the zero set is a proper real analytic subset of each
component of $O(n)$.  For finitely many roots the complement of
these preimages is nonempty.  The function
\[
    (D,h)\longmapsto
       \max_{R\in O(n)}\min_\nu D(h^{1/2}Rw_\nu)
\]
is continuous, by uniform continuity on compact sets, and positive
on the compact parameter space of polynomials and metrics, so it
has a positive minimum.  The resulting square basis has uniformly
bounded inverse and positive coefficients, and
$D_B(\alpha_\nu)\ge c_3\epsilon^{2qb}$ for every selected
direction.

The other $q-1$ singular values are at most
$C\|B\|\le C\epsilon^{-a}$.  Taking a square root of the
minor sum and using the equivalence of the fixed exterior-power
norms therefore gives
\begin{equation}
 \sigma_{\min}\bigl(B|_{\Sym^2\ker\alpha_\nu}\bigr)
       \ge c_4\epsilon^{a_0},\qquad
                      a_0=qb+(q-1)a.
 \label{foundation:selected-phase-power}
\end{equation}
Before phase-frequency rescaling, the tensor neighborhood of
the positive decomposition has a radius independent of
$\epsilon$, and on it the arguments $\ell_\nu$ of the square roots
have a lower bound $c_\ell>0$, independent of $\epsilon$, near their
cutoff supports.  Rescaling a phase by a factor $\lambda$ and its
coefficient functional by $\lambda^{-2}$ does not change that
neighborhood, since $\ell_\nu(A)\ge c_\ell$ is equivalent to
$\lambda^{-2}\ell_\nu(A)\ge c_\ell\lambda^{-2}$.  It does change the
lower bound.  For the label weights $\lambda=\epsilon^{-Wl}$ chosen
below, with $l\le L_0$ for the fixed number $L_0$ of labels, the
rescaled functionals satisfy only
$\lambda^{-2}\ell_\nu\ge c_\ell\epsilon^{2WL_0}$.  Their square roots
have lower bound $c_\ell^{1/2}\epsilon^{WL_0}$, and by the chain rule
every fixed derivative of $\chi_\nu\lambda^{-1}\sqrt{\ell_\nu}$ is
bounded by a power of $\epsilon^{-1}$.  These powers depend on $W$ and
$L_0$ and are among the finite power bounds collected below.  We use
no uniform lower bound for the rescaled coefficients.

The true normal projection, the transverse Gram matrices and
their inverses, and the local free-normal projections now have
polynomial bounds through every fixed initial derivative order.
This follows from the product rule and
$D(Q^{-1})=-Q^{-1}(DQ)Q^{-1}$, using ellipticity and
\eqref{foundation:selected-phase-power} for the denominators.
The same holds for the normalized normal fields and the positive
square roots.  Choose a grid of diameter $\epsilon^{A_1}$,
where $A_1$ exceeds the finitely many first-derivative growth
and margin exponents.  Freeze the selected linear phases at
its centers.  The choices are made independently at each center,
and no continuous maximizing rotation is needed.  A projected
ambient coordinate vector has length at least $1/\sqrt N$ at the
center, and refinement keeps its length at least $1/(2\sqrt N)$ on
the cell.  The mean value theorem preserves half of the
phase margin on enlarged cells.  The local enlarged degree is
bounded independently of the number of cells, and every fixed
cutoff derivative is bounded by a power of $\epsilon^{-1}$.

Color this enlarged graph and give a wave label the weight
$\epsilon^{-Wl}$, where the number of labels is fixed.
Choose $W$ so that lower frequencies divided by a dominant
one are smaller than the angular margin of the good directions.
All quadratic interaction phases then remain good.  Their
adapted leaf-coordinate Jacobians and inverse derivatives
have polynomial bounds: use a dominant leaf partial
derivative with a power lower bound, and differentiate the
inverse identity.  Subdivision into smaller rectangles with
subordinate cutoffs preserves bounded local degree; even
when the number of such rectangles grows, each local sum
has bounded multiplicity.  Thus the data are valid throughout
a full $C^2$ radius
\begin{equation}
                         r_\epsilon\ge c_5\epsilon^{A_2}
                         \label{foundation:valid-radius-power}
\end{equation}
for a finite $A_2$.  Assigning a new frequency level to each
individual chart would not give this conclusion; the fixed
color labels keep all exponents finite.

Choose $J_*$ larger than the maximal differential order in the
initial $Q=440$ formula, its finite backward domain checks,
the phase preparation, and the initialization through $442$.
This finite list is determined before $a,b,d_0$ or an
approximation precision are chosen.  These later choices
alter grid sizes and numerical exponents but do not
increase any differentiation order in the list.  All its
operations are finite products, differentiations, smooth
matrix inverses with power lower bounds, and positive
square roots with power lower bounds.  Therefore all
initial constants and inverse margins are bounded by
$C\epsilon^{-P}$ for some finite exponent $P$.

For the iteration choose
\[
 B_\epsilon=C_B\epsilon^{-(a+1)},\qquad
                \rho_\epsilon=\epsilon^{A_2+d_0+2}.
\]
For a sufficiently large fixed $C_B$, this bounds the zero-order
partial two-jet and reference tensor with the required strict
reserve.  For small $\epsilon$ the displacement budget is less
than $r_\epsilon/4$ and at most $\epsilon^{d_0}$.  We include
its reciprocal among the finite power bounds.

Consequently every initial stage condition has the form
\[
          C\epsilon^{-P_i}t^{\theta_i}\le c_i\epsilon^{Q_i},
                             \qquad \theta_i>0,
\]
for a fixed finite list.  Choose $\mu$ so large that
$\mu\theta_i>P_i+Q_i+1$ for this list, and also
\[
           \mu>2a+2,\qquad 20\mu-a>A_2+d_0+3.
\]
Now set $t_0=\epsilon^\mu$, $\delta_0=t_0^{10}$, and
\[
 G_0=\sqrt{1-\delta_0^2}\,f_\epsilon,\qquad
 H_0=\gamma_D(f_\epsilon)
       +\delta_0^{-2}(h_\epsilon-\gamma_D(f_\epsilon)).
\]
The initial scaling has $C^2$ size
$O(\epsilon^{20\mu-a})=o(\rho_\epsilon)$.
For $1\le j\le440$ the weighted reference-map terms are
$O(\epsilon^{\mu j-a})$ and the reference metric terms are
$O(\epsilon^{\mu j-2a})$, so they tend to zero.  Finally choose
an integer $K>20\mu+1$.  The normalized initial metric
difference in $C^{440}$ is
$O(\epsilon^{K-20\mu})$, so it lies in the fixed tensor
neighborhood and satisfies the controlled initial norm.
The order of choices is $J_*$, the finite power bounds,
$\mu$, $K$, and only then the smallness threshold in
$\epsilon$.  The positive prefactors affect only that last
threshold.

Fix a sufficiently small $\epsilon$.  All particular higher
derivatives and all phase data are now fixed finite smooth
quantities.  Apply the true-map iteration of
Section~\ref{foundation:repair-iteration}, with the budget
$\rho_\epsilon$ in \eqref{foundation:summable-increments}.
Its later constants may depend on those higher derivatives,
but the finite-wait argument works at every stage because
$C_m(k,\epsilon)t_j^{1/5}\to0$.  Thus one sequence converges
in all full source norms to an exact metric solution, within
the prescribed phase-valid radius and displacement bound.
The bounded-degree arguments are unchanged for varying
scaled atlases in the fixed class.  This proves the theorem.
\end{proof}

\section{From selectors to isometric embeddings}
\label{foundation:assembly}

In this section we construct an isometric immersion from an exact
bundle selector and then separate its double points without changing
the metric.  A colored partition keeps the number of Hopf coordinates
fixed while the source mesh is refined, so the assembly uses a selector
on one fixed, sufficiently large Hopf product.

\begin{theorem}[Direct assembly of a bundle selector]
\label{foundation:selector-assembly}
Let $n\ge2$, $N\ge s_n+1$, and let
$W\subset B\times\R^s$ be a rank-$n$ Euclidean subbundle
over a closed smooth base.  Suppose that for every sufficiently large
integer $C$ there is a smooth map
\[
 S_C:B\times(S^{2C-1})^s\longrightarrow\R^N
\]
whose Gram matrix on the coefficient distribution determined by $W$ is
the given Euclidean metric of $W$, and whose best-phase margin is
positive on this compact source.  The bundle, the coefficient inclusion,
and the number $s$ are fixed before $C$ varies.

Let $M$ be a closed smooth $n$-manifold, let $f:M\to B$ be smooth,
and fix a bundle isomorphism $TM\cong f^*W$.  Then every smooth
positive metric $g$ on $M$ is induced by a smooth phase-regular
immersion $M\to\R^N$ whose image lies in any prescribed ball about
the origin.
\end{theorem}

\begin{proof}
The analytic input is the atlas-uniform ordinary case of
Theorem~\ref{foundation:metric-repair}.

\emph{A fixed coefficient matrix.}
There is a smooth map $\phi:M\to\R^d$ with injective
derivative for some finite $d$.  For example, take a finite
coordinate cover and smooth functions $\beta_i$ supported in its
charts, with at least one $\beta_i>0$ at every point, and use all
functions $\beta_i$ and $\beta_i x_i^a$ as coordinates of $\phi$.
If $d\phi(v)=0$, a chart with $\beta_i>0$ gives first
$d\beta_i(v)=0$ and then $\beta_i\,dx_i^a(v)=0$ for every $a$,
so $v=0$.

Normalize the given isomorphism by a positive square root to obtain
an isometry $J:(TM,g)\to f^*W$: if its initial
pullback metric is $g_0$, the positive $g_0$-self-adjoint square root
$P$ satisfying $g(v,w)=g_0(Pv,Pw)$ gives $J=J_0P$.
Let $L:TM\to\varepsilon^s$ be $J$ followed by the coefficient
inclusion and put $A=d\phi$.  With any fixed auxiliary metric, set
\[
 A^+=(A^*A)^{-1}A^*,\qquad R_x=L_xA_x^+.
\]
These are global smooth bundle maps, and $R_xA_x=L_x$.
In particular $L_x^*L_x=g_x$.

\emph{A fixed number of colors.}
Fix an auxiliary Riemannian metric on $M$.  For each sufficiently
large $K$, take a maximal $r/K$-separated net, with $r>0$ fixed
and small; it gives a covering by balls of radius $r/K$.
Choose bumps on the balls of radius $2r/K$ and normalize them
by the square root of the sum of their squares.  The resulting
$\chi_i$ satisfy
\[
 \sum_i\chi_i^2=1,\qquad
 \|\nabla^j\chi_i\|_\infty\le C_jK^j.
\]
The constants are uniform in $K$.  Disjoint balls of
radius $r/(3K)$ around neighboring centers fit inside a ball of
radius a fixed multiple of $r/K$, and uniform volume comparison in compact
coordinate charts bounds their number.  This also bounds the degree
of the graph of intersecting closed support balls.  We color that graph
with a fixed number of colors, so that closed supports of the same color are
disjoint, and increase the number of colors, by empty colors if
necessary, to an integer $C$ for which $S_C$ is available.
We choose this one selector now.  Its derivatives and its positive phase
margin are independent of all subsequent $K,T$.

\emph{One actual global approximate map.}
Let $x_i$ be the center of the $i$th support and put $R_i=R_{x_i}$.
For $T\ge K$ define, in slot $\ell$ and color $a$,
\begin{equation}
 z_{\ell,a}(x)=
   \sum_{i\text{ of color }a}
   \chi_i(x)\exp\bigl(2\pi iT(R_i\phi(x))_\ell\bigr).
 \label{foundation:direct-selector-coordinates}
\end{equation}
Each phase in this formula is a global real function, so no lattice
rounding is needed.  Since supports of the same color are disjoint,
$\sum_a|z_{\ell,a}|^2=1$ for every $\ell$.  Thus
$z_\ell(x)\in S^{2C-1}$ and
\[
                    F_{K,T}(x)=S_C(f(x),z_1(x),\ldots,z_s(x))
\]
is a smooth global map.  Its values are bounded by
$\sup|S_C|$, so its $C^0$ norm does not grow with $K$ or $T$.

On the support centered at $x_i$,
\[
                    E_i(x)=R_iA_x-L_x=O(K^{-1}).
\]
Every positive-order derivative of $E_i$ in coordinates scaled by
$T^{-1}$ is $O(T^{-1})$, hence $O(K^{-1})$, since
derivatives of $R_i$ vanish and the remaining coefficient
maps belong to one fixed smooth family.
For a bounded local tangent field $v$, differentiating
\eqref{foundation:direct-selector-coordinates} gives
\[
 T^{-1}v(z_{\ell,a})
 =2\pi i(L_xv)_\ell z_{\ell,a}
 +\sum_{i\text{ of color }a}
  \left(T^{-1}v(\chi_i)
       +2\pi i\chi_i(E_i v)_\ell\right)
       e^{2\pi iT(R_i\phi)_\ell}.
\]
The first term is the standard Hopf action with coefficient
$L_xv$, and the remaining terms are
$O(K/T+K^{-1})$.

These bounds hold in every fixed derivative order in the
$T^{-1}$-scaled charts.  Indeed, each derivative of a cutoff
contributes $K/T\le1$, each positive-order derivative of a phase
$T(R_i\phi)$ contributes a bounded factor
$T^{1-j}R_i\partial^j\phi$, and every differentiated slow
coefficient gains $T^{-1}$.  Every error term retains an
$E_i$ factor, a differentiated $E_i$, or a factor $K/T$, and
only a bounded number of supports meet any point.  Repeating the
calculation for two leaf derivatives gives, for every fixed
$J$, the same error bound in $C^J$ for both the first and
second columns.  The additional derivatives of local tangent frames
and of $f$ carry a factor $T^{-1}$.

Choose $g$-orthonormal local frames.  Dropping these errors gives the
first and second coefficient derivatives of the fixed selector at
the point $(f(x),z(x))$, under the isometry $J_x$.
Their first Gram matrix is the identity and their best-phase margin has a
fixed positive lower bound.  The normal projector is a smooth
function of the first columns on a fixed ellipticity interval.
Consequently the actual maps have a uniform positive best-phase
margin once $K^{-1}+K/T$ is small, and
\begin{equation}
 \|\gamma(F_{K,T})-T^2g\|_{C^J_{\mathrm{scaled}}}
       \le C_J(K^{-1}+K/T).
 \label{foundation:direct-selector-error}
\end{equation}
The tensor norm here uses the scaled coordinate fields, in which the
components of $T^2g$, their inverses, and every fixed derivative
are uniformly bounded.

\emph{Uniform atlases and repair.}
Use exponential coordinate balls
$x=\exp_p(y/T)$ of fixed buffered $y$-radii, with centers in a
maximal net of spacing proportional to $T^{-1}$.  Compactness gives
a positive injectivity radius and uniform coordinate estimates.
Transitions and inverse transitions have uniformly bounded
derivatives: derivatives of order $j\ge2$ gain $T^{1-j}$,
and first derivatives have bounded condition numbers.  The
packing argument bounds the enlarged overlap degree.  Hence these
atlases lie in one class covered by
Theorem~\ref{foundation:metric-repair}.

Take $K=T^{1/2}$.  All reference derivatives of $F_{K,T}$ are
uniformly bounded in these atlases, its phase and ellipticity margins
are fixed, and the error in \eqref{foundation:direct-selector-error}
is $O(T^{-1/2})$ in $C^{440}$.  Fix a sufficiently small
scaled $C^2$ displacement tolerance.  The uniform theorem supplies
a positive error threshold independent of $T$ and of the number of
charts; we choose $T$ large enough to meet it.  The repaired map $F^*$
has metric $T^2g$ and is phase regular, so $F^*/T$ has
metric $g$.  Its phase margin remains positive because multiplication
by a nonzero scalar does not change rank.  Finally
\[
            \|F^*/T\|_\infty\le(\|S_C\|_\infty+\rho)/T,
\]
where $\rho$ is the fixed repair tolerance.  Taking $T$ sufficiently
large gives the stated bound on the image.
\end{proof}

\subsection{Exact families with controlled value and second-form responses}
\label{foundation:probes}

The passage from immersions to embeddings requires smooth families
along which the metric is exactly fixed; the existence of nearby
repaired maps does not provide such families.  The following lemma
uses the finite increments and the full-parameter iteration of the
metric-repair proof.

\begin{lemma}[Paired exact-metric probes]
\label{foundation:paired-probes}
Let $n\ge2$, $N\ge s_n+1$, and let
$F_0:M\to\R^N$ be a smooth phase-regular immersion of a
closed manifold.  Put $h_0=\gamma(F_0)$.  Supply a finite list
of waves
\[
 A_\ell=\chi_\ell\nu_\ell\otimes d\psi_\ell^2,
\]
where $\chi_\ell$ is compactly supported in a coordinate chart,
$d\psi_\ell$ is nonzero and good on a neighborhood of its support,
and $\nu_\ell$ is a smooth normal field perpendicular to
$B_{F_0}(\Sym^2\ker d\psi_\ell)$ there.
The fields $\nu_\ell$ may vanish.

There are fixed positive weights $\lambda_\ell$ and a fixed ball
$|u|<\rho$ with two parameters $u_{\ell,1},u_{\ell,2}$ for
each wave such that, for every sufficiently small $t>0$, a jointly
smooth family $F_{t,u}$ on this ball satisfies
$\gamma(F_{t,u})=h_0$ and is phase regular.
Put
\[
 \tau=t^{6/5},\qquad \sigma=t^{44/5},\qquad a=t^{56/5},
 \qquad c_{\ell,1}=\cos(\lambda_\ell\psi_\ell/\tau),\quad
 c_{\ell,2}=\sin(\lambda_\ell\psi_\ell/\tau).
\]
There are smooth orthogonal identifications of its normal bundles
with the normal bundle of $F_0$ such that the identified second fundamental form
$\widetilde B_{t,u}$ has parameter derivatives
\begin{align}
 \partial_{u_{\ell,j}}\widetilde B_{t,u}
     &=\sigma A_\ell c_{\ell,j}+R^B_{\ell,j},\label{foundation:probe-B}\\
 \partial_{u_{\ell,j}}F_{t,u}
     &=-a\lambda_\ell^{-2}\chi_\ell\nu_\ell c_{\ell,j}
       +R^V_{\ell,j}.\label{foundation:probe-V}
\end{align}
Uniformly on the fixed parameter ball,
\[
 |R^B_{\ell,j}|\le \sigma(\eta_B(t)+C|u|),\qquad
 |R^V_{\ell,j}|\le a(\eta_V(t)+C|u|),
\]
where $\eta_B(t),\eta_V(t)\to0$.  Moreover,
\[
 \|F_{t,u}-F_0\|_{C^2}\le C\sigma,\qquad
 \|\partial_uF_{t,u}\|_{C^1}\le Ct^{10},\qquad
 \|\partial_uF_{t,u}\|_{C^2}\le C\sigma .
\]
All norms are taken in fixed finite charts.  The family need not be
regular in $t$, need not satisfy $F_{t,0}=F_0$, and need not have
prescribed support.  The remainders in the two response formulas are global.
\end{lemma}

\begin{proof}
We record the parameter and tail estimates, which are stronger
than the qualitative conclusion of metric repair.

\emph{The first finite increment.}
Adjoin the given probe phases to the positive-square background
phases of Lemma~\ref{foundation:finite-increment}, and give every
probe and every background wave a distinct primary label, even
when their unweighted phase functions coincide.  Choose successively
large positive weights for this finite list.  On a common compact
support, a sum or difference of two weighted covectors, divided by
the larger weight, is as close as desired to the corresponding good
covector.  Thus primary, doubled, and interacting sum and difference
phases are nonzero and good with fixed margins.
Scaling $\psi_\ell$ by $\lambda_\ell$ and $\nu_\ell$ by
$\lambda_\ell^{-2}$ leaves $A_\ell$ unchanged.

Set
\[
 \delta=t^{10},\quad \ell_0=t^{11/10},\quad \tau=t^{6/5},
 \quad \delta_1=\tau^{10},\quad
 G_0=\sqrt{1-\delta^2}\,F_0.
\]
The homogeneous finite mode solver of
Lemma~\ref{foundation:finite-increment} is linear in its chosen
free normal amplitude.  Give its $\ell$th probe the complex amplitude
\[
 -\delta\tau\,\chi_\ell\lambda_\ell^{-2}\nu_\ell
                       (u_{\ell,1}-iu_{\ell,2}).
\]
Its leading real displacement is the corresponding combination of
cosine and sine.  Its formal quadratic mean, divided by $\delta^2$, is
\[
 H_{\mathrm{pr},\ell}(u)
   =\frac{\chi_\ell^2|\nu_\ell|^2
              (u_{\ell,1}^2+u_{\ell,2}^2)}
           {2\lambda_\ell^2}\,d\psi_\ell^2.
\]
Subtract their sum from
$H_{\mathrm{first}}=(1-(\delta_1/\delta)^2)h_0$ before
performing the positive-square background decomposition.  For a
sufficiently small fixed parameter ball, this tensor remains in
its positive decomposition neighborhood for all small $t$.

For the all-parameter correction, place the parameter ball inside a
coordinate chart of a compact parameter torus, and compose its coordinate
map with a smooth cutoff into the small ball that equals the original
coordinates on a smaller ball.  Every expression then extends
smoothly to the compact parameter space, and the conclusions are
restricted back to the smaller ball.

We now describe the dependence of the mean correction on $u$.
The formal zero-phase mean is
\[
 \delta^2\left[A_{\mathrm{tr}}+
       H_{\mathrm{pr}}(u)+T_{\mathrm{mean}}(A_{\mathrm{tr}},u)\right].
\]
The last term satisfies the finite difference estimate with factor
$\tau/\ell_0$ proved in the finite-increment lemma.
Only a primary label and its conjugate contribute to the zero phase.
Consequently the background terms are independent of $u$ when
$A_{\mathrm{tr}}$ is fixed, and the probe terms are quadratic in
$u$.  Starting from $A_0=H_{\mathrm{first}}-H_{\mathrm{pr}}$,
the finite substitutions
\[
 A_{j+1}=H_{\mathrm{first}}-H_{\mathrm{pr}}
                        -T_{\mathrm{mean}}(A_j,u)
\]
therefore give $\partial_uA_j=O(|u|)$, uniformly in every required
finite weighted slow norm.  This also follows by induction:
the iterates are even near zero, their second parameter derivatives
are bounded by the finite formulas, and integration along the segment
from $0$ to $u$ bounds their first derivatives.
Their positive domains persist by the finite backward derivative
estimates of the same lemma.

Take finite accuracy $440$ and solve for the nonzero quadratic modes.
The first actual increment $U_{0,u}$ and its error satisfy
\[
 |U_{0,u}|_{r,\tau}\le C_r\delta\tau,\qquad
 |E_{0,u}|_{r,\tau}
 \le C_r\left[\delta(\tau/\ell_0)^{440}+\delta^3/\tau\right],
\]
where the norms count all spatial and parameter derivatives, and
\[
 E_{0,u}=\gamma(G_0+U_{0,u})-\gamma(G_0)
                                      -\delta^2H_{\mathrm{first}}.
\]
Parameter derivatives commute with the spatial mode equations and
do not differentiate the oscillatory phases, so these are
the finite estimates already proved, with parameters included.

Differentiating the leading probe twice in space yields
$\sigma A_\ell c_{\ell,j}$; differentiating its slow coefficients
instead costs a factor $\tau/\ell_0$.  The background parameter response is
$O(|u|\sigma)$ by the even-mean argument, and secondary quadratic
corrections have parameter $C^2$ norm $O(\delta^2/\tau^2)
=O(\sigma^2)$.  The first increment therefore has the required
second-derivative response up to
$O(\sigma\tau/\ell_0+\sigma^2+|u|\sigma)$.
Its parameter $C^1$ response is $O(\delta)$.
At the level of values the leading response is the principal
term in \eqref{foundation:probe-V}, with finite errors
$O(a\tau/\ell_0+a|u|+\delta^2)$.

\emph{One joint exact correction with a negligible tail.}
Put $G_{1,u}=G_0+U_{0,u}$ and start the iteration at scale
$t_1=\tau$.  Its normalized defect is
\[
 H_{1,u}=\delta_1^{-2}(h_0-\gamma(G_{1,u}))
                          =h_0-\delta_1^{-2}E_{0,u}.
\]
After division by $\delta_1^2$, the two error terms displayed above
have powers $t^{30}$ and $t^{24/5}$.  Thus the controlled initial
weighted norms are bounded uniformly on the compact parameter space
for all small $t$.

Apply the full-parameter iteration of
Section~\ref{foundation:repair-iteration} on the product of $M$
with this parameter space.  The metric operator differentiates only
in the $M$ directions, while the smoothing and observation norms include all
directions.  The iteration is therefore a single joint construction
rather than a separate choice of solutions at different parameter values.
It gives exact metric $h_0$ and joint smooth convergence.

The finite increment at stage $k_j$ and scale $t_j$ has total-order
$r$ bound
\[
                 C_r(k_j)t_j^{\,k_j+(6/5)(1-r)}.
\]
At entry to every stage $k>10$, add the finitely many waiting
conditions
$C_r(k)t_j^{k-10}\le C_*$ for $r=1,2,3$.
They are eventually satisfied during the preceding stage, so they
do not affect the finite termination of each wait.  Choose
$C_*\ge\max_{r=1,2,3}C_r(10)$.  Since
$t_{j+1}=t_j^{6/5}$ starts at $t_1=t^{6/5}$, summing the tail
against a geometric majorant gives
\begin{align}
 \|\mathrm{Tail}\|_{C_x^2C_u^1}
      &\le 2C_*t^{228/25}=o(\sigma),\label{foundation:probe-tail-B}\\
 \|\mathrm{Tail}\|_{C_x^1C_u^1}
      &\le 2C_*t^{264/25}=o(\delta),\label{foundation:probe-tail-first}\\
 \|\partial_u\mathrm{Tail}\|_{C^0}
      &\le 2C_*t^{12}=o(a).\label{foundation:probe-tail-value}
\end{align}
These follow from total orders $3,2,1$, respectively.
The spatial $C^2$ norm of the tail is also $O(t^{264/25})=o(\sigma)$.
All constants are independent of the initial $t$, because every stage
uses the same controlled input bound and the same geometric margins;
the finite waiting conditions provide this uniformity.

\emph{The true normal form.}
For the exact family the Christoffel symbols of $h_0$ are fixed:
\[
 B_{F_{t,u},ij}=\partial_i\partial_jF_{t,u}
                             -\Gamma_{ij}^{k}(h_0)\partial_kF_{t,u}.
\]
The parameter derivative of the connection term is $O(\delta)$.
The maps and their first parameter derivatives are $C^1$-close to
$F_0$ at scale $O(\delta)$, so their normal projectors $\Pi_{t,u}$
differ from $\Pi_0$ by $O(\delta)$ and have parameter
derivatives of the same size.  If $\iota$ is the inclusion of the old normal
bundle in the ambient bundle, then
\[
 R_{t,u}=\Pi_{t,u}\iota
                  (\iota^*\Pi_{t,u}\iota)^{-1/2}
\]
is a smooth isometry from the old normal bundle to the new one.
Its inverse on the new normal bundle gives the stated identification.
Its parameter derivative is $O(\delta)$, so applying and
differentiating it changes the second-form response by $o(\sigma)$.

Combining the estimates proves \eqref{foundation:probe-B} with,
for example, an error function bounded by a constant times
$t^{1/10}+t^{44/5}+t^{6/5}+t^{8/25}$, plus $C|u|$.
For \eqref{foundation:probe-V}, use
$\delta^2/a=\sigma$ and
\eqref{foundation:probe-tail-value}; the corresponding error is
bounded by a constant times $t^{1/10}+t^{44/5}+t^{4/5}$, plus
$C|u|$.  All of these tend to zero.  The bounds on the first increment
and on the tail also give the asserted uniform $C^1$ and $C^2$ estimates.
Only the principal waves have the prescribed supports; the
remainders are global.
\end{proof}

\subsection{The available normal value directions}

\begin{lemma}[A quadratic saturation bound]
\label{foundation:quadratic-saturation}
Let $V$ be a real $n$-dimensional Euclidean space and
$B:\Sym^2V\to W$ a linear map.  Write
$K=\ker B$, $d=\dim K$, and suppose the contraction
$K\to V$, $Q\mapsto Q\xi$, is injective on a nonempty open
cone $\mathcal O\subset V^*$.  For $\xi\in\mathcal O$ put
\[
 E_\xi=\bigl(B(\Sym^2\ker\xi)\bigr)^\perp.
\]
If $d\ge1$, then
\[
              \dim\operatorname{span}_{\xi\in\mathcal O}E_\xi
                        \ge \dim W-\frac{d(d-1)}2 .
\]
If $d=0$, these spaces span $W$.
\end{lemma}

\begin{proof}
Choose a basis $Q_1,\ldots,Q_d$ of $K$ and let
$\mathcal R(K)$ be the space of symmetric matrices $P$ satisfying
\[
             Q_1\xi\wedge\cdots\wedge Q_d\xi\wedge P\xi=0
                         \quad\hbox{for every }\xi.
\]
Let $\Omega$ be the open set where the first $d$ vectors are
independent; it contains $\mathcal O$.
Define $a_i(\xi)=Q_i(\xi,\xi)$ and $a=(a_1,\ldots,a_d)$.
The map $a$ is a submersion on $\Omega$ because
$Da_i=2Q_i\xi$.  Choose $\xi_0\in\Omega$ with
$a(\xi_0)\ne0$; such a point exists, since a nonzero quadratic
polynomial cannot vanish on an open set.

For $P\in\mathcal R(K)$ put $p_P(\xi)=P(\xi,\xi)$.
Its derivative lies in the row span of $Da$ on $\Omega$.
In submersion coordinates $(a,z)$ near $\xi_0$ it is therefore
independent of $z$, so $p_P=f_P\circ a$ locally.
The map $P\mapsto Dp_P(\xi_0)$ on $\mathcal R(K)$ has image
of dimension $d$: the image lies in the row span of $Da(\xi_0)$ and
contains that span because $K\subset\mathcal R(K)$.
Let $\mathcal L_0$ be its kernel and write $J=Da(\xi_0)$.
For $P\in\mathcal L_0$, the chain rule gives
\[
 Df_P(a(\xi_0))=0,\qquad
 D^2p_P(\xi_0)=J^*C_PJ,
 \qquad C_P=D^2f_P(a(\xi_0)).
\]
Homogeneity gives $J\xi_0=2a(\xi_0)=:h\ne0$ and
$D^2p_P(\xi_0)(\xi_0,\cdot)=Dp_P(\xi_0)=0$.
Since $J$ is surjective, $C_Ph=0$.
The assignment $P\mapsto C_P$ is linear and injective:
$J^*C_PJ$ determines $C_P$, and the constant Hessian determines
the quadratic polynomial $p_P$.  Symmetric forms on $\R^d$
annihilating a fixed nonzero vector form a space of dimension $d(d-1)/2$.
Thus
\[
       \dim\mathcal R(K)\le d+\frac{d(d-1)}2=\frac{d(d+1)}2.
\]

The annihilator of the span in the statement is
\[
   \left(\operatorname{span}_{\xi\in\mathcal O}E_\xi\right)^\perp
                                                  =B(\mathcal R(K)).
\]
Indeed, a vector in the left side belongs to
$B(\Sym^2\ker\xi)$ for every good $\xi$.
Choose one preimage $P$.  For each such $\xi$ there is $Q\in K$
with $(P-Q)\xi=0$.  The defining wedge polynomial for
$\mathcal R(K)$ therefore vanishes on an open set, hence
identically.  Conversely, its vanishing and the independence of the
$Q_i\xi$ give such a $Q$ for every $\xi\in\mathcal O$.
A symmetric form annihilating $\xi$ lies in
$\Sym^2\ker\xi$, which proves the equality.
Since $K\subset\mathcal R(K)$ is the kernel of $B$,
$\dim B(\mathcal R(K))\le d(d-1)/2$, as required.
For $d=0$, the same argument gives a unique preimage $P$
annihilating every $\xi$ in an open set; hence $P=0$.
\end{proof}

\subsection{Isometric approximation by embeddings}

\begin{theorem}[Isometric approximation by embeddings]
\label{foundation:embedding-upgrade}
Let $n\ge2$, $N\ge s_n+2$, and let $F:M\to\R^N$
be a smooth phase-regular immersion of a closed smooth manifold.
For every $\varepsilon>0$ there is a smooth phase-regular embedding
$G:M\to\R^N$ satisfying
\[
                  G^*\delta=F^*\delta,\qquad
                  \|G-F\|_{C^2}<\varepsilon.
\]
The manifold need not be connected or orientable.
\end{theorem}

\begin{proof}
Put $q=n(n-1)/2=s_n-n$ and $m=N-n$.  Phase regularity gives
$\rank B_F\ge q$ everywhere.
It is an open $C^2$ condition with a uniform positive
best-phase margin on the compact manifold: finitely many local good
covectors and their singular-value margins give such a neighborhood.

We use an elementary parameter-avoidance observation.  Let
$D:P\times Y\to\R^b$ be smooth, where
$P\subset\R^p$ is open and $\dim Y=a$.
If the joint derivative in source and parameter has rank at least
$k>a$ at every relevant zero, then the parameters admitting such a zero
form a set of measure zero.  At each zero choose $k$ component equations
with independent derivatives.  Their zero set is locally a manifold
of dimension $p+a-k<p$ containing the incidence set.  Its projection
to $P$ has measure zero: on countably many compact coordinate cubes
the projection is Lipschitz, and covering a $d$-cube by
$O(h^{-d})$ cubes gives total $p$-volume $O(h^{p-d})\to0$
when $d<p$.  Countably many charts suffice.  The same argument
applies to equations for an incidence submanifold in local coordinates.

\emph{Raising the minimal rank of the second fundamental form.}
At a rank-$q$ point let $K=\ker B_F$, of dimension $n$, and
$U=(\operatorname{im}B_F)^\perp$, of dimension $N-s_n\ge2$.
The normal space to the rank-$q$ stratum is
$\Hom(K,U)$, of dimension
$n(N-s_n)>n$.  To see this, choose an invertible
$q$-by-$q$ block and write the remaining rank condition as
the vanishing of a Schur complement; its derivative is the $K$-to-$U$
block.

For every good $\xi$ at this point,
$B_F(\Sym^2\ker\xi)=\operatorname{im}B_F$,
so its free normal space is $U$.  A legal wave
$\nu\otimes\xi^2$ induces on the normal space of the rank stratum the map
$Q\mapsto Q(\xi,\xi)\nu$.  Evaluation at covectors in any open
good cone spans $K^*$, since a quadratic polynomial vanishing on
an open set is zero.  Hence finitely many such waves span
$\Hom(K,U)$.

Extend the covectors as coordinate-linear phases on small charts,
extend their normals by smooth projection onto the free normal
spaces, and use compactly supported cutoffs equal to one on smaller
charts.  These projections are smooth because the restricted second
form has an inverse Gram matrix on a fixed positive singular-value
margin.  Since the rank-$q$ locus is compact, a finite collection of such
charts and waves has a common spanning margin.

Apply Lemma~\ref{foundation:paired-probes}.
After division by $\sigma$, each pair of second-form parameter
columns has principal terms $A_\ell\cos\theta_\ell$ and
$A_\ell\sin\theta_\ell$, whose contribution to the column Gram matrix
is $A_\ell A_\ell^*$, independent of the angle.
First shrink the fixed parameter ball and then take $t$ small.
The global normalized remainders and the small changes in the Schur
coordinates preserve the spanning margin at every actual rank-$q$
incidence near the original locus.  Away from this neighborhood
the $(q+1)$st singular value has a positive minimum, which small
$C^2$ changes preserve, and no rank below $q$ can occur.
The avoidance observation, with source dimension $n$ and normal
rank $n(N-s_n)>n$, yields a parameter with no rank-$q$ point.
This gives an immersion $F_1$ with the same metric, arbitrarily
$C^2$-close to $F$, with $\rank B_{F_1}\ge q+1$
everywhere.  If the original locus is empty, take $F_1=F$.

\emph{Legal normal value directions.}
At any point of $F_1$, put $K=\ker B_{F_1}$ and $d=\dim K$.
The rank preparation gives $d\le n-1$.  A covector is good
if and only if $Q\mapsto Q\xi$ is injective on $K$, so
Lemma~\ref{foundation:quadratic-saturation} applies and gives
\[
 \dim\operatorname{span}_{\xi\ {\rm good}}E_\xi
 \ge m-\frac{d(d-1)}2
 \ge (q+2)-\frac{(n-1)(n-2)}2=n+1.
\]
For $d=0$ the conclusion follows from the last clause of that
lemma and the same lower bound on $m$.  Choose $n+1$ independent
vectors, each in some $E_\xi$, and extend them locally as legal
normal waves as above.  This requires no global good covector or
normal frame.

\emph{Separating the remaining pairs.}
There is an open neighborhood $V_{\rm diag}$ of the diagonal in
$M\times M$ on which no map sufficiently $C^1$-close to
$F_1$ has coincidences other than at identical points.  To see this,
take convex source balls on which the projection of $F_1$ to its
tangent plane at the center has derivative close to a fixed invertible
matrix.  The same property holds for nearby maps, and
integration along a straight segment gives a uniform lower bound for the
displacement.  Finitely many smaller balls and a Lebesgue number give the
assertion.  Put $K_{\rm pair}=(M\times M)\setminus V_{\rm diag}$,
which is compact and disjoint from the diagonal.

At each old coincidence $(x,y)\in K_{\rm pair}$ choose disjoint
source neighborhoods.  Choose $n+1$ independent legal normal
vectors at $x$, with cutoffs equal to one near $x$ and supported
away from the neighborhood of $y$.  These normal vectors and
the $n$ tangent vectors of $F_1$ at $x$ are independent,
and remain so on a smaller product neighborhood.
Finitely many such neighborhoods cover the compact coincidence set
and give one finite wave list with uniform margins.

Apply Lemma~\ref{foundation:paired-probes} at $F_1$ to this list
and consider
\[
               D_t(u,x,y)=F_{1,t,u}(x)-F_{1,t,u}(y).
\]
Divide its parameter columns by $a=t^{56/5}$.  On a selected
product neighborhood, their principal paired terms at $x$ span
the chosen $n+1$ normal directions, and their principal terms at $y$
vanish.  The fixed nonzero weights $\lambda_\ell^{-2}$ preserve
independence, and the sine-cosine pairing makes the spanning margin
independent of every fast angle.  The global remainder of the difference
is bounded by $2(\eta_V(t)+C|u|)$ and is included in the
estimate.  The $x$-source columns converge to $dF_{1,x}$.
After first shrinking a fixed parameter ball and then taking $t$
small, the joint derivative has rank at least $2n+1$ throughout
these neighborhoods.  The target dimension allows this, since
$s_n+2\ge2n+1$ for $n\ge2$.

The complement of these neighborhoods in $K_{\rm pair}$ has a
positive old separation margin, and uniform $C^0$ closeness excludes
new coincidences there.  The avoidance observation, now with
source dimension $2n$ and rank $2n+1$, gives a parameter with
no coincidence in $K_{\rm pair}$.  The fixed $C^1$ neighborhood
handles $V_{\rm diag}$.  The resulting map is globally
injective, including between distinct components.

Each modification preserves the original metric.  We divide the
$C^2$ tolerance between the rank preparation and the pair separation,
while preserving the phase margin and the prepared rank margin.
The result is an injective smooth immersion within the asserted
distance of $F$, and compactness of $M$ makes it an embedding.
Every construction used only local frames, so nonorientable manifolds
are included.
\end{proof}

\begin{corollary}[Selector assembly in the embedding range]
\label{foundation:selector-embedding}
Under the selector hypotheses of
Theorem~\ref{foundation:selector-assembly}, if $N\ge s_n+2$,
then for every closed $M$ with a given isomorphism $TM\cong f^*W$ and every
positive smooth metric on $M$ there is a smooth phase-regular isometric
embedding in the same $\R^N$, with image
arbitrarily small.  In particular, this range includes the target
$s_n+28$ used in the main construction.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{foundation:selector-assembly} and then
Theorem~\ref{foundation:embedding-upgrade}.  For a prescribed image
radius, assign half the radius to the first map and half to the
$C^0$ part of the second approximation.
\end{proof}

\section{The corank-one source and its complete boundary class}
\label{global:source-bundles}

In this section we derive the source constructions needed below from
bundle transversality, including the clutching map on first and second
columns.  No metric realization theorem is used.  As before,
$s_d=d(d+1)/2$, $j_d=d+s_d$, and
$J(E)=E\oplus\Sym^2E$.

\begin{lemma}[Relative rank avoidance]
\label{global:source-rank-avoidance}
Let $U$ and $W$ be smooth Euclidean bundles of ranks $u$ and $w$,
$w\ge u$, over a compact smooth base of dimension $b$.
If $w-u+1>b$, there is a smooth isometric injection $U\to W$.
It can be chosen relative to an injection prescribed near a
closed subset, with equality on a possibly smaller neighborhood of
that subset. If $w-u+1>b+1$, any two
isometric injections are joined by a homotopy through isometric
injections that is constant on collars of the two parameter endpoints.
The relative version of this homotopy statement also holds.
\end{lemma}
\begin{proof}
In the space of $w$-by-$u$ matrices, the stratum of matrices of rank
$u-\ell$ has codimension $\ell(w-u+\ell)$.  Indeed, on a chart
with an invertible $(u-\ell)$-minor, the Schur complement is a
$(w-u+\ell)$-by-$\ell$ matrix whose vanishing is the rank
condition; this also shows that each fixed-rank stratum is smooth.
The least codimension among the noninjective strata is $w-u+1$.

The required transversality can be obtained in a
finite-dimensional family.  Choose finitely many bundle charts
and subordinate cutoffs such that the associated local matrix
perturbations span every fiber of $\Hom(U,W)$ on
the compact set where perturbation is needed.  Adding these
perturbations with independent real coefficients makes the
evaluation map a submersion there.  Sard's theorem, applied to the
inverse images of the finitely many rank strata, gives a parameter
for which the resulting section is transverse to each stratum.
The cutoffs vanish on the prescribed neighborhood, and a sufficiently
small perturbation preserves the positive injectivity margin on a
compact collar of that neighborhood.  A transverse preimage of a
stratum whose codimension exceeds the base dimension is empty.

For a homotopy, start with any smooth interpolation of the two
bundle maps, constant near the endpoints, and apply the same argument
on the cylinder, of dimension $b+1$, relative to its endpoint
collars.  Finally, replace every injective map $z$ by
$z(z^*z)^{-1/2}$.  This smooth polar normalization preserves
isometric prescribed data and gives all the assertions.
\end{proof}

\begin{proposition}[Two source transports and complete extension]
\label{global:source-transports}
Let $k\ge2$ be even and $m\ge1$.  Let $P$ be a closed smooth
manifold of dimension $q\le k-1$, let
$K\subset P\times\R^k$ be a metric line bundle, and let
$Q\to P$ be a Euclidean bundle of rank $m+1$.  Put
\[
 \mathcal N=\Hom(K,Q),\qquad
 C=S(\mathcal N),\qquad d=q+m,
 \qquad a=k-1,\qquad R=(m+1)a+s_a,
\]
and assume $R>d$ and $j_m>d$.  Fix an orthogonal complex structure
$J_c$ on $\R^k$ and define
\[
 L=J_cK,\quad B_0=(K\oplus L)^\perp,\quad
 A=K\oplus B_0,\quad H=Q\oplus B_0.
\]
A point $v\in C$ is a unit isometry $K\to Q$.  Set
$E_v=(vK)^\perp\subset Q$ and identify
$H|_C=E_v\oplus A$ by using $v$ on the $K$ summand of $A$.
There are a rank-$j_m$ Euclidean bundle $J_0\to P$ and smooth
isometries
\[
                   \kappa_v:J(E_v)\longrightarrow J_0,
\]
constructed from source bundles alone, with the following properties.

Define the bundle
\[
 S_+=A\oplus(Q\otimes A)\oplus\Sym^2A
\]
over $P$.  For every Euclidean target bundle $W\to P$ and every
pair of monomorphisms
\[
 U_0:J_0\longrightarrow W,\qquad A_+:S_+\longrightarrow W
\]
with orthogonal images, the boundary map
\begin{equation}
 B_v(x+s)=U_0\kappa_v(x)+A_+(s),\qquad
 x\in J(E_v),\quad
 s\in A\oplus(E_v\otimes A)\oplus\Sym^2A,
 \label{global:source-boundary}
\end{equation}
extends to a smooth monomorphism
$J(H)\to W$ over $D(\mathcal N)$ which equals the radial
pullback of \eqref{global:source-boundary} on a boundary collar.
All bundles over the disk in this assertion are pulled back from $P$.
If an additional injection $\ell:L\to W$ has image perpendicular to
$U_0(J_0)+A_+(S_+)$, the extension of $J(H)\oplus L$ can keep
$\ell$ fixed.

If $B_{\mathrm{ext}}$ is a compact manifold with boundary $C$ and
$E_{\mathrm{ext}}\to B_{\mathrm{ext}}$ is a rank-$m$ bundle
identified with $E_v$ on a product boundary collar, there is a smooth
rank-$j_m$ bundle on
$B_{\mathrm{ext}}\cup_C D(\mathcal N)$ satisfying
\begin{equation}
 J_{\mathrm{ext}}|_{B_{\mathrm{ext}}}=J(E_{\mathrm{ext}}),
 \qquad J_{\mathrm{ext}}|_{D(\mathcal N)}=J_0.
 \label{global:source-clutched}
\end{equation}
Its transition map on $C$ is $\kappa_v$.  This bundle, like
$\kappa_v$, is chosen before any target data.
\end{proposition}

\begin{proof}
All bundles on $C$ not indexed by $v$ are pulled back from $P$.
We construct the two transports in turn.

\emph{First transport.}
Let $Z=K\otimes A$, of rank $a$.  The map $v$ defines an
isometric injection $z_v:Z\to S_+$ into the $Q\otimes A$
summand, with orthogonal complement
\[
 S_v=A\oplus(E_v\otimes A)\oplus\Sym^2A.
\]
Thus $\rank S_+=R+a$ and
$\rank S_v=R$.  By
Lemma~\ref{global:source-rank-avoidance}, choose an isometric
injection $z_0:Z\to S_+$ over $P$ and write
$S_0=z_0(Z)^\perp$.  The two injections $z_v$ and $z_0$ over
$C$ have rank gap $R>d=\dim C$, so the same lemma on
$C\times[0,1]$ gives an isometric path $z_t$ from $z_v$ to
$z_0$, constant near $t=0,1$.

We use the following orthogonal lifting formula twice.  If
$z_t$ is a path of isometric injections, put
\begin{equation}
 C_t=z_t^*\dot z_t,\qquad
 \Omega_t=\dot z_tz_t^*-z_t\dot z_t^*-z_tC_tz_t^*.
 \label{global:source-skew-ode}
\end{equation}
Differentiating $z_t^*z_t=\operatorname{Id}$ shows that $C_t$
and $\Omega_t$ are skew-adjoint and that
$\Omega_tz_t=\dot z_t$.  The solution of
$\dot R_t=\Omega_tR_t$, $R_0=\operatorname{Id}$, is therefore
orthogonal and satisfies $R_tz_v=z_t$.  This is a global linear
ordinary differential equation on a compact parameter family, so
$R_t$ depends smoothly on all parameters.  In particular,
\[
           \psi_v=R_1|_{S_v}:S_v\longrightarrow S_0
\]
is an isometry.

\emph{Second transport.}
The splitting $H|_C=E_v\oplus A$ induces
\[
                  J(H)|_C=J(E_v)\oplus S_v.
\]
With the usual normalized inclusion of mixed symmetric tensors,
this is an orthogonal decomposition.  Its summands have ranks $j_m$ and
$R$; in particular $\rank J(H)=j_m+R$.
Over $P$, rank avoidance gives an isometric injection
$i_0:S_0\to J(H)$, since the rank gap $j_m$ exceeds $q$.
Put $J_0=i_0(S_0)^\perp$.  Over $C$, define
$i_v:S_0\to J(H)$ as $\psi_v^{-1}$ followed by the inclusion
of $S_v$.  The gap $j_m>d$ gives an isometric homotopy from
$i_v$ to $i_0$, and formula~\eqref{global:source-skew-ode} lifts it
to orthogonal maps $T_t$ of $J(H)$ with
$T_0=\operatorname{Id}$ and $T_1i_v=i_0$.  Taking orthogonal
complements yields the required isometry
\[
                    \kappa_v=T_1|_{J(E_v)}.
\]
Neither transport involves $W$ or a target map.

\emph{Extension of the complete injection.}
Starting from \eqref{global:source-boundary}, use the path
\[
       x+s\longmapsto U_0\kappa_v(x)+A_+R_t(s).
\]
It consists of injections because its two summands lie in the fixed
orthogonal subbundles $U_0(J_0)$ and $A_+(S_+)$.
Define an injection independent of $v$ by
\[
 F_0(y+i_0z)=U_0y+A_+z,\qquad y\in J_0,\quad z\in S_0.
\]
The preceding path ends at $F_0T_1$: on $J(E_v)$ this follows
from the definition of $\kappa_v$, and on $S_v$ from
$i_v\psi_v=\operatorname{Id}_{S_v}$ and $T_1i_v=i_0$.
Follow this path by the reverse path $F_0T_t$ from $F_0T_1$ to
$F_0$.  Reparametrize both paths to be constant near their endpoints
and place their concatenation in a radial annulus of $D(\mathcal N)$.
Keep $B_v$ radially constant on an outer collar and use the pullback
of $F_0$ near the zero section.  The latter is independent
of the angular variable $v$, so the resulting extension is smooth
at the zero section.  Its image lies in
$U_0(J_0)+A_+(S_+)$, which proves the assertion about $\ell$.

Finally, use $\kappa_v$ as the transition isomorphism between
$J(E_{\mathrm{ext}})$ and the pullback of $J_0$ on product
collars.  Gluing bundle charts along this
smooth invertible transition gives the bundle in
\eqref{global:source-clutched}, with the stated restrictions.
This construction is independent of $U_0,A_+$, and $W$.
\end{proof}

\begin{proposition}[A generic frame with an exact normal form]
\label{global:prepared-source}
Let $V\to B$ be a rank-$n$ Euclidean bundle over a closed smooth
$n$-manifold.  Write $n=m+k$ with $m\ge1$ and $k\ge2$ even,
and assume
\begin{equation}
 2(m+2)>n,\qquad (m+1)(k-1)+s_{k-1}>n-1,\qquad j_m>n-1.
 \label{global:source-inequalities}
\end{equation}
There is a smooth bundle map
$\varphi:B\times\R^k\to V$ whose rank defects
form a closed smooth corank-one locus $P$ of dimension $k-1$,
possibly empty.  Its kernel line $K$, cokernel bundle $Q$,
and normal bundle have ranks $1$, $m+1$, and $m+1$, respectively,
and the derivative identifies its normal bundle canonically
with $\Hom(K,Q)$.

After a modification of $\varphi$ in a tubular neighborhood that
introduces no new rank defects, its expression on a smaller tube is
\[
                       \operatorname{diag}(A_{\mathrm{iso}},\sigma),
\]
where $A_{\mathrm{iso}}:K^\perp\to\operatorname{im}(\varphi|_P)$
is a radially pulled-back isometry and
$\sigma\in\Hom(K,Q)$ is the actual normal
coordinate.  The exterior old bundle
$E_{\mathrm{ext}}=(\operatorname{im}\varphi)^\perp$ has
rank $m$ and boundary restriction $E_v$.
With $L,B_0,A,H$ as in Proposition~\ref{global:source-transports},
the line $A_{\mathrm{iso}}L$ is a surviving line in $V$, its
orthogonal complement is identified with $H=Q\oplus B_0$,
and that proposition supplies the complete transports, the bundle
$J_{\mathrm{ext}}$, and the complete boundary extension.
\end{proposition}

\begin{proof}
Apply the finite-dimensional transversality argument of
Lemma~\ref{global:source-rank-avoidance} to a section of
$\Hom(\varepsilon^k,V)$.  The stratum of corank
$\ell$ has codimension $\ell(n-k+\ell)$.
For $\ell\ge2$ this is at least $2(m+2)>n$, so these strata
are avoided.  The corank-one stratum has codimension $m+1$,
so its transverse inverse image is the stated $P$.
The kernel $K$, image $I$, and orthogonal cokernel $Q$ vary
smoothly over $P$.  The normal space to the corank-one stratum at
a map is canonically $\Hom(K,Q)$, as the Schur complement in the
rank formula shows, and the derivative
identifies the normal bundle of $P$ with this bundle.

Choose a tubular neighborhood, radial identifications of its
domain and target bundles with their restrictions to $P$, and the
splittings $K^\perp\oplus K$ and $I\oplus Q$.  On a
sufficiently small tube the upper-left block $A$ is invertible.
Writing the remaining blocks as $b,c,d_0$, the Schur complement
\[
                         \sigma=d_0-cA^{-1}b
\]
is a fiberwise defining coordinate for $P$.  Its normal derivative
is an isomorphism, so, after shrinking the tube, the map taking a
point to its footpoint and $\sigma$ is a diffeomorphism onto a
neighborhood of the zero section in $\Hom(K,Q)$.
This is the inverse function theorem along a compact submanifold;
injectivity follows by taking a common sufficiently small tube.
We use $\sigma$ as the fiber coordinate.  The exact factorization is
\begin{equation}
 \varphi=
 \begin{pmatrix}1&0\\cA^{-1}&1\end{pmatrix}
 \begin{pmatrix}A&0\\0&\sigma\end{pmatrix}
 \begin{pmatrix}1&A^{-1}b\\0&1\end{pmatrix}.
 \label{global:source-schur}
\end{equation}
Multiply the off-diagonal entries of the two shear matrices by a
radial cutoff equal to zero on an inner tube and to one near the outer
edge.  Both shears remain invertible, so the only rank defect is
still $\sigma=0$.

Let $A_{\mathrm{iso}}$ be the polar isometry of $A$ on $P$,
pulled back radially.  On $P$ the operator
$A_{\mathrm{iso}}^*A$ is positive definite, and on a smaller tube
its symmetric part remains positive definite.  Consequently every
convex combination of $A$ and $A_{\mathrm{iso}}$ is invertible:
after multiplication by $A_{\mathrm{iso}}^*$, its symmetric
part is a convex combination of positive definite operators.
Another radial cutoff therefore changes $A$ to
$A_{\mathrm{iso}}$ on the inner tube, keeps the old map
near the outer edge, and introduces no new rank defect.
This proves the exact normal form.

Since $J_c$ is orthogonal and $J_c^2=-\operatorname{Id}$,
$J_cK$ is orthogonal to $K$ and canonically isomorphic to it;
no orientation or unit section of $K$ is needed.  The isometry
$A_{\mathrm{iso}}$ identifies
$K^\perp=L\oplus B_0$ with $I$, and hence identifies
$V$ on the inner tube with $L\oplus(Q\oplus B_0)$.
At a boundary direction $v$, the span of the frame is
$A_{\mathrm{iso}}(K^\perp)\oplus vK$, with complement
$E_v$.  Polar normalization of the frame on the exterior gives
the same orthogonal identification, including a product collar.
On this collar, use radial metric connections preserving the orthogonal summands
$E_v$, $A$, and $L$, and write $I_{r,r'}$ for their
radial isometric transports.  Before fixing the coefficient model,
choose a smooth function $\rho(r)$ equal to the boundary value on
a smaller collar and equal to $r$ outside a larger one, and replace
each coefficient injection $C_r$ there by
$C_{\rho(r)}I_{r,\rho(r)}$.  Make the same pullback choice for
the complete formal data, using
$I\oplus\Sym^2I$ on complete columns, and take the
leaf connection to be a radial pullback.  These choices preserve all
boundary values, injection ranks, the protected hyperplane, and the
given fiber metric, and they are homotopic to the original choices
relative to the boundary and the complement of the collar.  Thus
the coefficient data are product data on a fixed smaller
collar.
Here $q=k-1$ and $\dim S(\Hom(K,Q))=n-1$,
so the last two inequalities of
\eqref{global:source-inequalities} are the two hypotheses
of Proposition~\ref{global:source-transports}.  If $P$ is empty,
the exterior is all of $B$ and no core extension is required.
\end{proof}

\begin{lemma}[Isometric coefficient extension]
\label{global:source-coefficients}
In the setting of Proposition~\ref{global:source-transports}, fix
an isometric injection $I_Q:Q\to\varepsilon^b$ over $P$.
The boundary coefficient injection
\[
 H=E_v\oplus vK\oplus B_0\longrightarrow
 \varepsilon^b\oplus\varepsilon^k,
\]
equal to $I_Q$ on $E_v$, $v^*$ on $vK$, and the inclusion on
$B_0$, extends isometrically over $D(\mathcal N)$ with a
radial boundary collar.  The extension can keep the
surviving $L$ coefficient as the unchanged inclusion in
$\varepsilon^k$.
\end{lemma}
\begin{proof}
For $0\le t\le\pi/2$, $q_1\in Q$, and $b_1\in B_0$,
define on the sphere bundle
\begin{equation}
 C_t(q_1+b_1)=
 \bigl(I_Q(P_{E_v}q_1+\cos t\,P_{vK}q_1),
       \sin t\,v^*q_1+b_1\bigr).
 \label{global:source-coefficient-rotation}
\end{equation}
The two terms in the second coordinate lie in the perpendicular
subbundles $K$ and $B_0$ of $\varepsilon^k$, so the squared
norm is
\[
 |P_{E_v}q_1|^2+\cos^2t\,|P_{vK}q_1|^2
 +\sin^2t\,|P_{vK}q_1|^2+|b_1|^2
 =|q_1|^2+|b_1|^2.
\]
By polarization, $C_t$ preserves inner products.
At $t=\pi/2$ it is the stated boundary map, and at $t=0$
it is $(I_Qq_1,b_1)$, independent of $v$.
Let $t$ be a smooth radial function equal to zero near the zero
section and to $\pi/2$ on a boundary collar.  Formula
\eqref{global:source-coefficient-rotation} then gives a smooth
isometric extension over the disk.  Its second component lies in
$K\oplus B_0$, which is perpendicular to $L$, so appending
the unchanged inclusion of $L$ preserves isometry.  The formulas
involve only $v,v^*$ and orthogonal projectors, and hence remain valid
under sign changes of the possibly nonorientable line $K$.
\end{proof}

Propositions~\ref{global:source-transports} and
\ref{global:prepared-source} provide the source data for the
global construction.  The extension they give is an extension of a complete
formal injection.  To apply a relative exact free realization,
the actual incoming complete jet must first be connected to
\eqref{global:source-boundary} by a homotopy through injections.
This homotopy is supplied by the protected activity and the
complete-class arguments below, and is not constructed here for an
arbitrary actual boundary map.

\section{A flat coefficient model with seven labels}
\label{ext:seed-section}

This section constructs the coefficient model of the exterior
construction and proves its ordinary and curvature regularity. We work
with a Euclidean vector bundle $E$ of rank $M$; its base dimension is
specified in each avoidance argument. All incidence dimensions are
computed after complexification, while the actual bundle maps and
metrics are real. We write $\Sym(E)$ for selfadjoint endomorphisms and
use algebraic transposes after complexification. A subspace of
$E_{\C}$ need not be nondegenerate for its restricted bilinear form.

\subsection{The coefficient space and its flat Gram tensor}

Let $e_0,e_1,e_2$ be the standard basis of $\R^3$, and put
\[
\begin{aligned}
p_1&=e_0\otimes(e_0-e_1),&
p_2&=(e_0-e_1)\otimes e_2,\\
p_3&=e_2\otimes(e_1-e_2),&
p_4&=(e_1-e_2)\otimes e_0,\\
p_5&=(e_0+e_1+e_2)\otimes(e_0+e_1+e_2).
\end{aligned}
\]
These five tensors are mutually orthogonal. Their orthogonal complement,
identified with a space of $3$ by $3$ matrices, is
\begin{equation}
\mathcal S=\left\{C(u,v,w,z)=
\begin{pmatrix}
u&u&v\\ w&-2(u+v+w+z)&v\\w&z&z
\end{pmatrix}:u,v,w,z\in\R\right\}.
\label{ext:tiles-matrix}
\end{equation}
The orthogonal projection onto $\mathcal S$ is
\[
P=I-\frac12\sum_{i=1}^4p_ip_i^t-\frac19p_5p_5^t.
\]
Choose an isometry $\mathcal S\simeq\R^4$ and let
$L:\R^3\otimes\R^3\to\R^4$ be the
resulting quotient map, so that $L^*L=P$. Write
$L_{i\rho b}$ for its entries and $B_\rho=L(e_\rho\otimes-)$.
The identity and each product projector are invariant under partial
transpose. Consequently,
\begin{equation}
\sum_iL_{i\rho b}L_{i\sigma c}
=\sum_iL_{i\rho c}L_{i\sigma b}.
\label{ext:flat-gram}
\end{equation}
This is the coefficient flatness identity.

\begin{lemma}[The coefficient seed]\label{ext:seed}
The complexification of $\mathcal S$ has dimension four and contains no
nonzero rank-one matrix. For each nonzero $\lambda\in\C^3$, the
evaluation $C\mapsto C\lambda$ has rank at least two. It has rank two
at exactly six projective directions,
\begin{equation}
[1:-1:0],\ [0:0:1],\ [0:1:-1],\ [1:0:0],\
[1:1:1],\ [-2:1:-2],
\label{ext:six-directions}
\end{equation}
and has rank three elsewhere. There are exactly six constant-row-space
coefficient pencils and exactly six constant-column-space coefficient
pencils; all are real.
\end{lemma}

\begin{lemma}[The determinant cubic]\label{ext:cubic}
The surface $\Sigma=\{[C]\in\mathbb P\mathcal S_{\C}:\det C=0\}$
is a smooth cubic surface. In particular, its set of projective lines
is finite.
\end{lemma}
\begin{proof}
In the coordinate order $(u,v,w,z)$ its equation is
\begin{equation}
f=-2u^2z-3uvz-3uwz-2uz^2+3uvw+2v^2w+2vw^2+3vwz.
\label{ext:cubic-polynomial}
\end{equation}
Smoothness has the following finite exact certificate. List monomials in
ascending lexicographic exponent order. Form the $56$ by $80$ integer
matrix whose columns are the coefficients of each of the four partial
derivatives of $f$ multiplied by each degree-three monomial, in degree
five. Its square minor on zero-based columns
\[
\begin{gathered}
0,1,2,3,4,5,6,7,8,9,10,11,12,13,14,15,16,17,18,19,\\
20,21,22,23,24,25,26,27,28,29,32,34,35,37,38,39,40,41,\\
42,43,44,45,47,48,49,55,58,59,60,61,62,63,64,65,69,79
\end{gathered}
\]
is $152546$ modulo the prime $1000003$. All entries are determined by
\eqref{ext:cubic-polynomial}, so Gaussian elimination in this finite field
is an exact rational-rank certificate. Hence the Jacobian ideal
contains every degree-five monomial over $\Q$, so its generators
have no common nonzero complex zero, and the surface is smooth. This also proves
that $\mathcal S_{\C}$ has no nonzero rank-one matrix: all cofactors,
and hence all four partial derivatives of $f$, vanish at such a matrix.

By adjunction, a line on a smooth cubic surface has self-intersection
$-1$, and its normal bundle in the surface is
$\mathcal O_{\mathbb P^1}(-1)$. Hence its embedded infinitesimal
deformation space is zero, and the projective scheme parametrizing lines
is zero dimensional, hence finite.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{ext:seed}]
It remains to prove the assertions about evaluations and pencils. For
$a=(x,y,z)$ and $\lambda=(p,q,r)$, the equations
$a^tC\lambda=0$ for every $C\in\mathcal S$ are
\[
x(p+q)=2yq,\quad r(x+y)=2yq,\quad
z(q+r)=2yq,\quad p(y+z)=2yq.
\]
If $yq=0$, the nonzero projective tensor solutions are
$e_0\otimes(1,-1,0)$, $(1,-1,0)\otimes e_2$,
$e_2\otimes(0,1,-1)$, and $(0,1,-1)\otimes e_0$.
If $yq\ne0$, normalize $y=q=1$. Elimination gives
$p^2+p-2=0$ and the two solutions
$(1,1,1)\otimes(1,1,1)$ and
$(-2,1,-2)\otimes(-2,1,-2)$. The eliminated denominators are
nonzero by the displayed equations, so the list is exhaustive.

An evaluation of rank at most one would have a kernel of dimension
at least three inside $3$ by $2$ matrices. Its projective plane would
meet the rank-one Segre variety $\mathbb P^2\times\mathbb P^1$
in $\mathbb P^5$, contrary to the first assertion. Therefore the
six drops have rank exactly two, and each gives a two-dimensional kernel
pencil with a fixed row space. Conversely, every constant-row-space
pencil has a common right kernel and occurs in this list. The transpose
argument gives the constant-column-space pencils, and all factors in
the list are real.
\end{proof}

\subsection{Graphs, labels, and regularity}

For $A_1,A_2,A_3\in\Sym(E)$ define
\begin{equation}
S_{ib}=\sum_{\rho=1}^3L_{i\rho b}A_\rho,
\qquad
J_A(Y)=\left(-\sum_{b=1}^3S_{ib}y_b\right)_{i=1}^4\oplus Y,
\quad Y=(y_1,y_2,y_3).
\label{ext:graph}
\end{equation}
Let $V$ have rank $M+C$, let $D:E\otimes\R^3\to V$, and put
$K=J_A(\ker D)\subset E\otimes\R^7$. Its complex bad-label set is
\begin{equation}
\mathcal B_K=\{H\in\operatorname{Gr}_5(\C^7):
K_{\C}\cap(E_{\C}\otimes H)\ne0\}.
\label{ext:bad-labels}
\end{equation}
Equivalently, one may use the normal two-plane $U=H^\perp$, of complex
parameter dimension ten. The weak condition we require is
$\dim_{\C}\mathcal B_K\le4$.

The corresponding seven maps $T_a:E\to E^4\oplus V$ are the four
canonical inclusions and the three maps $(S_{ib})_i\oplus D_b$.
Their ordinary operator is
\[
\mathcal L_T:(E^4\oplus V)^7\longrightarrow
E\otimes\Lambda^2\R^7,
\qquad(v_a)\longmapsto(T_a^*v_b-T_b^*v_a)_{a<b}.
\]
The curvature tensor is $\Omega(T)_{ab}=T_a^*T_b-T_b^*T_a$.
For the top blocks, \eqref{ext:flat-gram} gives
\[
\Phi(S)_{bc}=\sum_i[S_{ib},S_{ic}]=0.
\]

\begin{lemma}[Full coefficient evaluation]\label{ext:full-evaluation}
The map
\[
\Sym_3^3\longrightarrow\operatorname{Mat}_{4,3},
\qquad(H_1,H_2,H_3)\longmapsto\sum_\rho B_\rho H_\rho
\]
is onto. The map
\[
\mathfrak{so}(3)^3\longrightarrow\operatorname{Mat}_{4,3},
\qquad(X_1,X_2,X_3)\longmapsto\sum_\rho B_\rho X_\rho
\]
is injective. In particular, for any two distinct coefficient basis
directions, the map $(X,Y)\mapsto B_\rho X+B_\sigma Y$ on
$\mathfrak{so}(3)^2$ is injective.
\end{lemma}
\begin{proof}
Use the integer coefficient basis in the order $(u,v,z,w)$ before
Gram normalization. Order the symmetric basis by
$(00),(01),(02),(11),(12),(22)$, using entries one in both positions
off the diagonal. Flatten the $4$ by $3$ output row by row.
The square minor of the evaluation matrix on zero-based columns
$0,1,2,4,5,6,7,8,9,10,13,14$ has determinant $20$.
For the skew statements, order the skew basis by $(01),(02),(12)$
and use zero-based output-row indices. The twelve-by-nine matrix of
the triple map, with columns ordered first by $\rho=0,1,2$ and then by
the skew basis, has the nine-row minor on rows
$0,1,2,3,4,5,6,7,10$ of determinant $-4$. The pairs
$(0,1),(0,2),(1,2)$ also have nonzero six-row minors on
$(0,1,2,3,4,5)$, $(0,2,3,6,7,10)$, and $(0,2,3,6,7,10)$, of
respective determinants $-4,-1,-4$.
Invertible Gram normalization of the four output rows preserves all
these ranks.
\end{proof}

\begin{lemma}[Ordinary and curvature regularity]
\label{ext:regularity}
Let $A=(A_1,A_2,A_3)\in\Sym(E)^3$ and let $S=S(A)$,
$S_{ib}=\sum_\rho L_{i\rho b}A_\rho$, be as in \eqref{ext:graph}.
\begin{enumerate}
\item The real bad locus of symmetric triples with a common nonzero
commutator-kernel vector is closed and has codimension at least
$2M-3$. Outside this locus the seven-map ordinary operator is onto
for every $D$.
\item The selfadjoint curvature differential
\[
D\Phi_S:\Sym(E)^{4\times3}\longrightarrow
\Lambda^2\R^3\otimes\mathfrak{so}(E),\qquad
(\dot S_{ib})\longmapsto
\Bigl(\sum_i\bigl([\dot S_{ib},S_{ic}]+[S_{ib},\dot S_{ic}]\bigr)\Bigr)_{b<c},
\]
is onto if and only if $A_1,A_2,A_3$ have no nonzero common
skew-adjoint commutant. The triples for which it fails form a closed
semialgebraic set of codimension at least $2M$. A triple whose first
two operators have no nonzero common skew-adjoint commutant lies
outside this set; in particular so does a regular pair with the third
coefficient operator set to zero. Surjectivity of $D\Phi_{S'}$
persists for all selfadjoint arrays $S'$ near $S$.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first count, fix a line $\R v$, put $d=M-1$, and write
$A_i=\left(\begin{smallmatrix}a_i&b_i^t\\b_i&C_i\end{smallmatrix}\right)$.
The equations $[A_i,A_j]v=0$ are
$C_ib_j-C_jb_i=a_ib_j-a_jb_i$. If the three $b_i$ span an
$h$-plane, their rank condition costs $(d-h)(3-h)$ equations.
For $h=0,1,2,3$, the linear equations in the $C_i$ have respective
ranks $0,2d,3d-1,3d-1$. For $h=3$ their only relation is the
cyclic symmetry relation among the three outputs; the smaller cases
follow by one- and two-column symmetric evaluation. After returning
the $d$ parameters of the line, the four codimension bounds are
$2d,3d-2,3d-3,2d-1$, each at least $2M-3$.
The locus is the projection of a closed set along the unit sphere of
$E$, hence closed.

An adjoint witness for $\mathcal L_T$ is a skew-label array $z_{ab}$
with $\sum_bT_bz_{ab}=0$. These equations take values in
$E^4\oplus V$, and their $E^4$ component is the witness system for
$D=0$, so it suffices to treat $D=0$. The last-label equations
determine the top--last entries of the witness, and the top-label
equations determine its top--top entries. Skew symmetry of the latter
leaves
\[
\sum_{b<c}([S_{jb},S_{ic}]+[S_{ib},S_{jc}])z_{bc}=0
\qquad(1\le i\le j\le4).
\]
The coefficients of $[A_\rho,A_\sigma]z_{bc}$ form a $10$ by $9$
matrix. With lexicographic pair order and the integer basis above,
its first nine rows have determinant $448$. Hence every $z_{bc}$
belongs to the common kernel of the three commutators, proving
ordinary regularity.

For the curvature statement, pair $D\Phi_S(\dot S)$ with a skew array
$z_{bc}=-z_{cb}$ of skew-adjoint operators by
$\sum_{b<c}\operatorname{tr}(z_{bc}^tY_{bc})$. Since
$\operatorname{tr}(z[X,Y])=\operatorname{tr}(X[Y,z])$ and both arrays
are skew in $(b,c)$, the pairing equals
$-\sum_{i,b}\operatorname{tr}(\dot S_{ib}W_{ib})$, where
\[
W_{ib}=\sum_c[S_{ic},z_{bc}]
=\sum_\rho\sum_cL_{i\rho c}[A_\rho,z_{bc}]
\]
is selfadjoint. As $\dot S$ is arbitrary, $z$ is an adjoint witness
exactly when $W=0$. Put $(X_\rho)_{cb}=[A_\rho,z_{bc}]$; then
$X_\rho\in\mathfrak{so}(3)\otimes\Sym(E)$ and
$W=\sum_\rho B_\rho X_\rho$. The triple injectivity of
Lemma~\ref{ext:full-evaluation}, tensored with
$\Sym(E)$, gives $X_\rho=0$. Hence every $z_{bc}$ is a
common skew-adjoint commutant of $A_1,A_2,A_3$, and the witness
vanishes when no nonzero one exists. Conversely, a nonzero common
skew-adjoint commutant $K$ gives the witness $z_{01}=-z_{10}=K$,
with all other entries zero.

A nonzero common skew commutant has a nonzero
frequency space of real dimension $2s$ carrying an orthogonal complex
structure. The parameters for that space and structure have dimension
$2s(M-2s)+s(s-1)$. Each symmetric operator preserving it and commuting
with the complex structure has codimension
$2s(M-2s)+s(s+1)$. The projected pair locus therefore has codimension
$s(2M-3s+3)\ge2M$. The triple locus lies in the product of this pair
locus with the third factor, so its codimension is at least $2M$.
It is the projection of a closed semialgebraic set along the unit
sphere of $\mathfrak{so}(E)$, hence closed and semialgebraic.
Surjectivity is open.
\end{proof}

\section{Symmetric evaluation and the incidence estimates}
\label{ext:incidence-section}

This section bounds the cokernels of symmetric evaluation without
nondegeneracy assumptions and derives from these bounds the incidence
estimates used in the exterior count.

\subsection{Cokernels without nondegeneracy assumptions}

\begin{lemma}[Symmetric evaluation]\label{ext:symmetric-evaluation}
If $T\subset\C^R\otimes W$ has dimension $t$ and
$\dim W=h$, evaluation of $R$ symmetric old operators on $T$
has cokernel dimension at most
\begin{equation}
\chi(t,h)=\left\lfloor\frac th\right\rfloor\binom h2+
\binom{t-h\lfloor t/h\rfloor}{2}.
\label{ext:chi}
\end{equation}
In particular this is at most $\binom t2$.
\end{lemma}
\begin{proof}
The cokernel is the tensor intersection
$(T\otimes W)\cap(\C^R\otimes\Lambda^2W)$; indeed, by alternating
symmetry, once one old factor lies in $W$ so does the other. Choose a diagonal one-parameter subgroup on the coefficient
and old factors with distinct weights on all coordinate tensors.
The Grassmann limit is a coordinate subspace
$\bigoplus_\rho e_\rho\otimes W_\rho$. Intersection dimension is
upper semicontinuous, so the desired dimension is at most
$\sum_\rho\binom{\dim W_\rho}{2}$. Given total dimension $t$ and
each summand dimension at most $h$, convexity gives \eqref{ext:chi}.
The argument applies equally to an isotropic $W$.
\end{proof}

Let $B_1,\ldots,B_R:\C^u\to\C^h$ be jointly
injective and define
\[
\mathcal Z=\{Z\in\operatorname{Mat}_{h,u}:B_\rho Z^t
\text{ is alternating for every }\rho\}.
\]
Let $r$ be its maximum matrix rank. If $r>0$, compatible base changes
put a maximum-rank witness in diagonal form and give
\begin{equation}
B_\rho=\begin{pmatrix}K_\rho&D_\rho\\0&F_\rho\end{pmatrix},
\qquad Z=\begin{pmatrix}A&U\\V&0\end{pmatrix},
\qquad K_\rho^t=-K_\rho.
\label{ext:blocks}
\end{equation}
The zero block follows from maximality of the rank in every pencil.
The $K_\rho$ are jointly injective, and their images span the first
$r$-plane. The off-diagonal equations determine $V$ from $U$.

\begin{lemma}[Cokernel bounds]\label{ext:cokernel-caps}
No nonzero member of $\mathcal Z$ has rank one. For maximum rank
$r\ge2$,
\begin{align}
\dim\mathcal Z&\le ru-\frac{r(r+1)}2,\label{ext:quadratic-cap}\\
\dim\mathcal Z&\le r(u-2)+1.\label{ext:linear-cap}
\end{align}
Furthermore, on putting $K_r=\binom r2$,
\begin{equation}
\dim\mathcal Z\le\Phi_R(r,h,u):=
\max_{0\le b\le r}\min\{b\max(r,u-r)+K_r,
(r-b)\max(r,h-r)+R K_r\}.
\label{ext:bidirectional-cap}
\end{equation}
\end{lemma}
\begin{proof}
A rank-one alternating matrix is zero; hence a rank-one witness would
contradict joint injectivity. In \eqref{ext:blocks}, the homogeneous
$A$-fiber for fixed $U$ has dimension at most $\binom r2$ by
Lemma~\ref{ext:symmetric-evaluation}, giving
$r(u-r)+\binom r2$. For \eqref{ext:linear-cap}, one nonzero
$K_\rho$ of rank $s\ge2$ makes the symmetric part of $K_\rho A^t$
have rank $sr-s(s-1)/2\ge2r-1$ as a linear function of $A$.

Let $b,c$ be the maximum ranks of the $U,V$ block spaces. A generic
matrix attains both, and a block minor gives rank at least $b+c$;
thus $b+c\le r$. Flanders' bound for rectangular matrix spaces
\cite{Flanders} gives dimensions at most $b\max(r,u-r)$ and
$c\max(r,h-r)$ for these two projected spaces. The kernel of
projection onto $U$ has dimension at most $K_r$. In the kernel of
projection onto $V$, all outputs lie in the first old $r$-plane.
The injective map $Z\mapsto(B_\rho Z^t)_\rho$ takes it into
$R$ copies of that plane's alternating tensors, giving dimension
at most $R K_r$. Taking both bounds and $c\le r-b$ proves
\eqref{ext:bidirectional-cap}.
\end{proof}

When $R=4$, $h\ge u$ and $1\le r\le u/2$, set $x=u-r$,
$y=h-r$. A weighted average of the two projection bounds gives
\begin{equation}
\dim\mathcal Z\le F_{h,u}(r):=
\frac{rxy}{x+y}+\binom r2\frac{4x+y}{x+y}.
\label{ext:continuous-cap}
\end{equation}
This function is increasing on the stated interval, since
\[
\left(\frac{rxy}{x+y}\right)'
\ge\frac{x^2(y-x)}{(x+y)^2}\ge0,
\]
while $\kappa=(4x+y)/(x+y)$ satisfies $\kappa\ge1$ and
$\kappa'\ge-3/(2r)$, giving
$(\binom r2\kappa)'\ge(r+1)/4>0$.

\begin{lemma}[A single coefficient evaluation]\label{ext:single-evaluation}
Suppose every witness in $\mathcal Z$ has rank at most $2L$.
For a coefficient combination $B_d$ put $a=\dim\ker B_d$.
Then
\begin{equation}
\dim\mathcal Z\le\binom a2+
\max\left\{\binom{2L+1}{2},\frac{L(2(u-a)-L-1)}2\right\}.
\label{ext:single-evaluation-bound}
\end{equation}
\end{lemma}
\begin{proof}
The image of $Z\mapsto B_dZ^t$ lies in
$\Lambda^2(\operatorname{im}B_d)$ and has upper rank $2L$.
The alternating bounded-rank theorem \cite[Theorem~1.3]{Pazzis}
gives the maximum in \eqref{ext:single-evaluation-bound}. If
$2L\ge u-a$, its first term bounds the whole alternating space. In the kernel, $\operatorname{im}Z^t\subset\ker B_d$.
The joint coefficient input restricted to that kernel has dimension
$a$, so Lemma~\ref{ext:symmetric-evaluation} bounds this kernel
by $\binom a2$. Rank-nullity proves the assertion.
\end{proof}

\subsection{Dominating tuples and overlap dimensions}

We permit an independent positive metric coefficient $A_0$ in the
exterior count. A normal label $(z,\xi)\in\C^4\oplus\C^3$
then has augmented coefficient matrix $(C_z;-\xi)$, and its equation
is $\sum_\rho C_{z,\rho b}A_\rho y_b-\sum_b\xi_bA_0y_b=0$.
Congruence by $A_0^{-1/2}$ returns the standard metric. Thus this
device adds an algebraic symmetric parameter but no target coordinate.
The same bound applies to the three top-operator coefficients before
normalization. In the core row-expansion arguments the metric
coefficient is retained as a fourth augmented direction, as specified
in the core section and in Lemma~\ref{ext:saturation}.

Take an irreducible component of the incidence of
$([X],U)$ with $[X]\in\mathbb P K$ and $U$ annihilating $X$,
whose normal-label image has dimension $d$. Choose a projective
tuple of length $\ell$ spanning its matrix span together with its
complex conjugate. The allocation of tuple entries between the two
components is fixed on a finite stratum. Independence is an open
condition in the product, whose fiber has dimension at least
$\ell d$. All subsequent ranks are generic ranks on a dominating
stratum of this product. The qualification is needed, since the
$\ell d$ parameters cannot be returned after the product is replaced
by an arbitrary smaller subvariety.

For real data the total column spans of the component and its
conjugate are complexifications of real spaces. Their Euclidean
forms are nondegenerate. This justifies the orthogonal block
coordinates in the disjoint count below; the individual witness
spaces need not be nondegenerate.

Write
\begin{gather}
r_i=\rank Y_i=3-\gamma_i,\quad
l_i=\dim(U_i\cap\C^3),\quad t_i=2-l_i,\quad t=\sum_it_i,
\label{ext:tuple-ranks}\\
e=\sum_i(\gamma_i-l_i),\quad
h=\dim\sum_i\operatorname{col}Y_i,\quad
\delta=\sum_ir_i-h,\quad\tau=\delta+e.
\nonumber
\end{gather}
Let $E_i$ be abstract copies of the last-column spaces,
$E_{\rm abs}=\bigoplus_iE_i$, and let $N\subset E_{\rm abs}$
be the relation space of dimension $\delta$. The abstract
coefficient input has dimension $t$. Its maps into $E_{\rm abs}$
are denoted by $B_\rho$. Let $J$ be the kernel of their joint
map after quotienting by $N$, and set
\[
j=\dim J,\quad W_J=\sum_\rho B_\rho(J),\quad
w=\dim W_J,\quad u=t-j,\quad L=\tau-j.
\]

\begin{lemma}[Weighted coefficient expansion]\label{ext:weighted-expansion}
Outside the exceptional normal families described below, restriction
through every last matrix is injective on the coefficient input and
\begin{equation}
\dim\sum_\rho B_\rho(J')\ge\frac32\dim J'-e
\label{ext:expansion}
\end{equation}
for every input subspace $J'$. Consequently
$w\ge3j/2-e$, $3j\le2\tau$, and every symmetric-evaluation
cokernel witness has rank at most $2\tau-3j=2L-j$.
\end{lemma}
\begin{proof}
For a full-last block a one-dimensional coefficient input has
output dimension at least two, and a two-dimensional input has
joint output dimension at least three. For a rank-two last block
the one-dimensional quotient can lose at most one, charged by
$\gamma_i-l_i$. When $\gamma_i=l_i=1$, exclusion of
$\mathcal E_1$ ensures that the remaining one-dimensional input
still has output rank two, so no loss is charged in that case. The
inequality for a direct sum follows inductively
by projection onto the first summand and then intersection with the
remaining summands. Since $W_J\subset N$, this proves the first
two consequences. For a cokernel witness of rank $s$, skewness
puts the coefficient images of its $s$-dimensional transpose image
in its $s$-dimensional output. Lift the input back across $J$ and
apply \eqref{ext:expansion}. Quotienting by $N$ loses at most
$\delta$ dimensions, so $3(j+s)/2-e-\delta\le s$.
\end{proof}

For a fixed last matrix the normal-plane parameter cost is
\begin{equation}
d_i=(2-l_i)5+l_i(\gamma_i-l_i),\qquad
\Delta_i=10-d_i,
\qquad r_i\gamma_i-\Delta_i
=(3-\gamma_i)\gamma_i-l_i(5-\gamma_i+l_i).
\label{ext:normal-cost}
\end{equation}
Indeed, one chooses the pure-last plane in the last kernel, its
projected top plane, and its lift. The respective costs are
$l_i(\gamma_i-l_i)$, $(2-l_i)(4-(2-l_i))$, and
$(2-l_i)(3-l_i)$.

\begin{proposition}[Raw and complementary incidence bounds]
\label{ext:raw-incidence}
Put $\Lambda=C-10+d+1$. On a dominating positive-overlap stratum
the projected bad-data codimension is at least
\begin{equation}
LM+\ell\Lambda-\sum_i(r_i\gamma_i-\Delta_i)
-(\delta-w)h-j(t-j)-\dim\mathcal Z.
\label{ext:raw-bound}
\end{equation}
If the normal contractions are onto, a second bound on the same
stratum is $\ell\Lambda$.
\end{proposition}
\begin{proof}
Choose $J$ at cost $j(t-j)$. Its abstract output $W_J$ is fixed;
choosing $N$ containing it costs $(\delta-w)h$. The quotient
injection $E_{\rm abs}/N\to E$ costs $Mh$. The abstract last
matrices, modulo their block general-linear changes and their
individual projectivizations, cost $\sum_i r_i\gamma_i-\ell$.
Thus the total last-matrix cost is
$Mh+(\delta-w)h+\sum_i r_i\gamma_i-\ell+j(t-j)$.
The independent symmetric equations cost $(t-j)M-\dim\mathcal Z$.
The residual equations $DY_i=0$ cost $\ell(M+C)$ because the
$Y_i$ are independent. Subtract the normal cost $\sum_i d_i$
and return the fiber dimension $\ell d$. The identity
$t+\ell-h=\delta+e$ gives \eqref{ext:raw-bound}.

For the complementary estimate fix the top operators and normals.
An onto normal contraction from $E^3$ to $E^2$ has projective
kernel dimension $M-1$. Hence the tuple parameters cost at most
$\ell(M-1+10)$. The same independent residual equations and
fiber return give $\ell(M+C)-\ell(M+9)+\ell d=\ell\Lambda$.
Both counts refer to the same dominating stratum.
\end{proof}

\begin{proposition}[Disjoint input spaces]\label{ext:disjoint}
If $\tau=0$, let $g$ be the dimension of the total old-column
span of the graphs. Then the bad-data codimension is at least
\begin{equation}
(5\ell-g)(M-g)+\ell\Lambda,
\qquad g\le5\ell-1
\label{ext:disjoint-bound}
\end{equation}
when the label image is positive dimensional. If each graph has
rank four, one may instead use $g\le4\ell$.
\end{proposition}
\begin{proof}
The last-column spaces are disjoint and $\gamma_i=l_i$.
For the positive metric gauge, fix the total column plane $G$ and
restrict $A_0$ to be block diagonal for $G\oplus G^\perp$.
Normalization preserves $G$ and maps this augmented incidence
submersively onto the ordinary one. The inside-$G$ metric block
remains free, while the off-diagonal top equations are unchanged.
Hence the augmented coefficient evaluation may be used in this count.
Choose their containing old $g$-plane at cost $g(M-g)$ and their
projective last matrices at cost $hg+\sum_i r_i\gamma_i-\ell$.
Off that plane, free rectangular symmetric blocks impose
$4\ell(M-g)$ independent top-column equations. Within it,
normal evaluation costs $tg$: Lemma~\ref{ext:weighted-expansion}
gives zero cokernel at $\tau=j=0$. Include the residual equations
and the normal costs as before. Since $t+\ell=h$, the result is
\eqref{ext:disjoint-bound} minus
$\sum_i(r_i\gamma_i-\Delta_i)$, a nonpositive correction.

If all graphs have rank five and $g=5\ell$, their column spaces
are disjoint. A linear combination then has rank at most five
only when its active summands have the same row space. The rank-five
locus in their projective span is a finite union of coordinate
projective subspaces with constant labels. An irreducible component
with positive-dimensional label image cannot lie there. This proves
the strict inequality. Rank-four graphs give the alternative directly.
\end{proof}

\begin{lemma}[Saturated single overlap]\label{ext:saturation}
If all last matrices have rank three, every normal has top rank two,
$j=0$, and $\delta=1$, a nonzero cokernel implies that one tuple
top pencil is a line on $\Sigma$. This holds for both the three-coefficient
family and the augmented four-coefficient family. Thus, on a component
not contained in that pencil locus, the cokernel is zero.
\end{lemma}
\begin{proof}
Its maximum witness rank is two. In \eqref{ext:blocks} all the
$2$ by $2$ skew blocks are scalar multiples of one invertible
alternating form. If $W$ is the two-dimensional transpose input,
the actual coefficient maps on $W$ have the form $\lambda_\rho T$
with $T$ injective. Lift across the relation line $N=\C n$:
\[
\widetilde B_\rho|_W=\lambda_\rho\widetilde T+n\mu_\rho.
\]
For each block $i$, let $p_i:W\to U_i$ be its input projection,
$n_i$ the block projection of $n$, and $\widetilde T_i$ that of
$\widetilde T$. For every $w\in W$, its coefficient matrix in
this block is the sum
$\lambda\otimes\widetilde T_i(w)+\mu(w)\otimes n_i$,
of rank at most two. If some $p_i$ has rank two, its whole augmented
normal pencil, hence its top pencil, has rank at most two, as required.

Suppose all nonzero $p_i$ have rank one. For such a block $n_i\ne0$,
since otherwise each nonzero coefficient matrix in the block would
have rank one. For $k\in\ker p_i$, the displayed tensor is zero,
so $\mu(k)\in\C\lambda$. The maps $p_i$ are jointly
injective; thus two nonzero ones have distinct kernel lines in $W$.
Consequently the induced map $W\to\C^R/\C\lambda$
from $\mu$ is zero. All block coefficient matrices now have rank
at most one, again a contradiction. Therefore a rank-two block
exists. A generic tuple from a component not contained in this
real-defined closed pencil locus avoids it in every entry,
which proves the final assertion.
\end{proof}

\section{The exterior tensor construction with reserve ten}
\label{ext:exterior-section}

This section proves that at reserve ten the parameters of the
seven-label family can be chosen, relative to prescribed data near a
closed set, so that the weak bad-label bound, ordinary regularity, and
surjectivity of the curvature differential hold everywhere.

\subsection{Exceptional normals and initial rank conditions}

A normal $U\in\operatorname{Gr}_2(\C^7)$ has pure-last
rank $l=\dim(U\cap\C^3)$. Let $\mathcal E_1$ be the
top-rank-one normals whose top matrix belongs to $\Sigma$ and whose
pure-last line lies in its row plane. Its dimension is at most
$2+1+2=5$. Let $\mathcal P_0$ be the normals whose top pencil is
one of the six constant-row-space pencils and whose two last lifts
lie in its common row plane. Its dimension is four. Outside these
families, two augmented coefficient inputs have joint row dimension
at least three. Restriction through a last matrix of rank at least
two is injective on $\mathcal S$, since its kernel would otherwise
be a rank-one coefficient matrix. These facts give the
block expansion used in Lemma~\ref{ext:weighted-expansion}.

\begin{lemma}[Constant-column pencils]\label{ext:column-pencils}
At reserve $C$ the incidence of a bad-label component of dimension
at least five whose generic top pencil has constant column space
has codimension at least $M+C$, after excluding a locus of
codimension $2M$ in the symmetric parameters.
\end{lemma}
\begin{proof}
For one of the six real pencils, real changes of coefficient,
pencil, and last-coordinate bases put its contraction in the form
\[
\begin{pmatrix}
A-q_{11}I&B-q_{21}I&-q_{31}I\\
-q_{12}I&A-q_{22}I&B-q_{32}I
\end{pmatrix}.
\]
To obtain this form, remove the common zero coefficient row. A
$2$ by $3$ pencil of constant rank two has a quadratic right kernel
with independent coordinates; otherwise a regular square block
would drop rank somewhere on $\mathbb P^1$. The two linear syzygies
of $(s^2,st,t^2)$ give the displayed form.

For independent old vectors $v,w$, the map
$(A,B)\mapsto(Av,Bv+Aw,Bw)$ is onto. Indeed, prescribing
$(x,y,z)$ and putting $h=Aw$ leaves just
$\langle v,h\rangle=\langle w,x\rangle$ and
$\langle w,h\rangle=\langle w,y\rangle-\langle v,z\rangle$,
two independent equations even for isotropic spans. A projective
rank-two adjoint witness and the six lifts therefore give
codimension at least $3M-(2M-1)-6=M-5$.

The locus where $A,B$ have a common eigenspace of dimension at least
two has codimension $2M$: fixing the plane and two eigenvalues
costs $2(2M-1)$ equations and $2(M-2)+2$ parameters. Away from
it there are finitely many common eigenlines. A rank-one witness
$(\alpha v,\beta v)$ forces $Av=av$, $Bv=bv$, and three
independent equations on the six lifts. Allowing
$[\alpha:\beta]$ gives a label set of dimension at most four.
Thus a component of dimension $d\ge5$ generically has a rank-two
adjoint witness. On the exact adjoint-corank-$s$ stratum, return
its projective witness fiber $s-1$; residual failure costs
$\max(C-s+1,0)$; the label fiber returns $d$. The result is
\[
M-5+(s-1)+\max(C-s+1,0)+d\ge M+C.
\]
\end{proof}

\begin{lemma}[Singular rectangular pencils]\label{ext:singular-pencil}
For $1\le d\le M$, pairs of $M$ by $d$ complex matrices $(P,Q)$
whose pencil $P+tQ$ has deficient column rank for every $t$ have
codimension at least $2M-d+1$.
\end{lemma}
\begin{proof}
Choose a nonzero polynomial kernel vector of smallest degree,
$x(t)=x_0+\cdots+x_jt^j$, with $x_0\ne0$. Its coefficients are
independent. Indeed, a first dependence
$x_h=\sum_{i<h}a_ix_i$ gives the shorter chain
$y_k=x_k-\sum_{a=1}^k a_{h-a}x_{k-a}$, $0\le k<h$,
satisfying $Py_0=0$, $Py_k=-Qy_{k-1}$ and $Qy_{h-1}=0$.
Thus $j<d$. A fixed coefficient frame imposes $M(j+2)$
independent linear equations, whereas frames modulo scale have
$d(j+1)-1$ parameters. The difference is
$M(j+2)-d(j+1)+1\ge2M-d+1$. There are finitely many possible
minimal degrees.
\end{proof}

\begin{lemma}[Exceptional lifts]\label{ext:exceptional-lifts}
The parameter locus on which the actual bad labels in $\mathcal E_1$
have dimension five has codimension at least $M+C-2$.
\end{lemma}
\begin{proof}
Fix the top direction and pure-last line $(z,k)$, at a cost of
three parameters. Choose last coordinates with
$K_z=\operatorname{span}(e_0,e_1)$ and $k=\C e_0$.
A last matrix killing $k$ is $(w,Y_2)\in E^2$. On the lift line
$\xi=e_2+t e_1$ its remaining normal equation is
$A_bw-Y_2-tw=0$. The map
$(w,Y_2)\mapsto(A_bw-Y_2,-w)$ is an invertible linear map of
$E^2$. Let the restriction $D':E^2\to V$ have target corank
$s$ and kernel dimension $d=M-C+s$. Its rank-stratum cost is
$sd$. A framed kernel therefore gives an unrestricted pair of
$M$ by $d$ matrices for the displayed pencil.

If $0<d\le M$, Lemma~\ref{ext:singular-pencil} adds
$2M-d+1=M+C-s+1$ equations when every lift on that line is bad.
The sum is $M+C+1+s(d-1)\ge M+C+1$. If $d=0$ there is no
bad lift. If $d>M$, then $s\ge C+1$ and the rank-stratum cost
alone is at least $(C+1)(M+1)>M+C+1$. Returning $(z,k)$ gives
$M+C-2$.

A five-dimensional bad-label component inside the five-dimensional
$\mathcal E_1$ fills one of its irreducible components. For generic
$(z,k)$ every lift in that component is then bad, so the chosen
pencil is bad. The preceding exclusion rules this out. The
projective boundary and lower-dimensional coefficient strata
already have dimension at most four. A finite coefficient-chart
cover makes the construction algebraic.
\end{proof}

\begin{lemma}[The preliminary exterior exclusions]\label{ext:gates}
For $C=10$ and $M\ge9$, parameters can be chosen so that any
bad-label component of dimension $d\ge5$ has generic onto normal
contraction, last rank two or three, and graph rank four or five.
For rank four its dominating tuple length satisfies $\ell\ge d-1$;
for rank five it satisfies $\ell\ge d+1$.
\end{lemma}
\begin{proof}
The counts below, including the exceptional ones, specify the
part of the parameter space that is removed. The exact normal parameter dimension is ten.
Outside $\mathcal E_1$, $\mathcal P_0$, and the constant-column
pencils, two adjoint witnesses with total old-column dimension
$h\le4$ have coefficient span at least $h+2$. For $h=4$ this
comes from two disjoint two-column spaces; for $h=3$ the constant-rank
Kronecker pencil supplies $3+2$ coefficient dimensions: after
basis changes its two witnesses are
$e_1\otimes u_1+e_2\otimes u_2$ and
$e_2\otimes u_1+e_3\otimes u_2$. If the joint coefficient
rank is $t_0\ge3$, their two coefficient spaces intersect in
at most $t_0-2$ dimensions, since the intersection is supported
on the middle old line. Their sum has dimension at least
$t_0+2\ge5$. For $h=2$
a rank-one pencil member and projection away from its old line
supply $2+2$; for $h=1$ a failure to supply three would be a
constant-column pencil. The same augmented argument handles top
rank one. Symmetric evaluation minus the witness-plane cost gives
\[
(t-h)M+(h-2)^2-\chi(t,h)\ge2M-3.
\]

For a single old-rank-two adjoint witness the coefficient span has
dimension three and its cokernel is at most one. A nonzero cokernel
contains a coefficient line tensored with the old two-plane, which
forces the augmented top pencil onto the determinant surface.
There are only finitely many such projective pencils, so their
two lifts cost six, not ten. This gives
$(3M-1)-(2M-1)-6=M-6$. In the zero-cokernel case it gives
$3M-(2M-1)-10=M-9$. For an old-rank-one witness, coefficient rank
at least three is stronger; at rank two its top direction lies in
$\Sigma$, returning one parameter and again giving $M-9$.
The lower-dimensional top-rank-one normal stratum is no worse.

At exact corank one, residual failure and a label fiber of dimension
$d\ge5$ thus give $M-9+C+5=M+C-4$. At exact corank
$s\ge2$, return the Grassmannian witness fiber $2(s-2)$ in
the two-witness estimate; the result is
\[
2M-3-10+2(s-2)+\max(C-s+1,0)+5.
\]
At $C=10$ this has minimum $2M+1$. Constant-column pencils
are covered by Lemma~\ref{ext:column-pencils}.

Lemma~\ref{ext:exceptional-lifts} supplies the bound $M+C-2$
on $\mathcal E_1$. The family $\mathcal P_0$ already has the
allowed dimension four.

For rank-one last matrices $Y=v\otimes\lambda$, the maximal graph
row space is $\operatorname{im}L_\lambda\oplus\C\lambda$.
At ordinary $\lambda$ it has dimension four, and its supporting
normal family has dimension two; allowing $\lambda$ adds two.
At one of the six exceptional directions its row rank is three,
and the supporting normal family is $\operatorname{Gr}_2(\C^4)$,
also of dimension four. These maximal-rank graphs are harmless.
A rank drop costs $M+C-4$ at an ordinary direction and $M+C-1$
at an exceptional direction.

For last rank $t=2,3$, graph rank at most $\rho$ has codimension at least
\begin{equation}
(M-\rho)(4+t-\rho)-\varepsilon_t+M+C-t(M+3-t)+1,
\qquad\varepsilon_2=3,\quad\varepsilon_3=0.
\label{ext:graph-rank-gate}
\end{equation}
To see this, choose a projective rank-$t$ last matrix, choose its
containing old $\rho$-plane, and impose the four top columns modulo
that plane. The full-rank evaluation loss is zero by
Lemma~\ref{ext:full-evaluation}; at rank two it is at most
$3\dim\Lambda^2\C^2=3$. The residual equation then gives
\eqref{ext:graph-rank-gate}. For $\rho=3$ the two bounds are
$2M+C-13$ and $2M+C-11$.

Thus the relevant lower bounds at $C=10$ are
\[
\begin{array}{c|c}
\text{failure}&\text{codimension lower bound}\\\hline
\text{ordinary/exceptional rank-one graph drop}&M+6,\ M+9\\
\text{exceptional lift pencil}&M+8\\
\text{last-rank-two/three low graph rank}&2M-3,\ 2M-1\\
\text{actual nononto contraction}&M+6,\ 2M+1\\
\text{constant-column pencil}&M+10\\
\text{ordinary and curvature regularity}&2M-3,\ 2M
\end{array}
\]
Every number exceeds $M+5$ when $M\ge9$. A rank-four graph has
a two-dimensional normal-label fiber, giving $\ell-1\ge d-2$.
A rank-five graph has a unique label, giving $\ell-1\ge d$.
\end{proof}

\subsection{The single-evaluation improvement}

\begin{lemma}[The pure full-last overlap strata]\label{ext:pure-overlap}
At reserve ten, every positive-overlap stratum with
$\gamma_i=l_i=j=0$ and $\ell\ge4$ has codimension greater
than $M+5$ whenever $M\ge6\ell-5$.
\end{lemma}
\begin{proof}
Here $\delta=L$, $h=3\ell-L$, $u=2\ell$, and
$E_{\rm abs}=\bigoplus_iE_i$ with $\dim E_i=3$. Choose one
coefficient direction $d$ that evaluates each two-dimensional
normal input injectively into its last block. If all evaluations
of a block had rank at most one, their linear matrix space would
have a common image or common kernel. The former contradicts
minimum coefficient rank two, the latter joint injectivity.
Thus each block has a nonzero quadratic minor in $d$. The product
of chosen minors is a nonzero polynomial of degree at most
$2\ell$ in each of four coordinates. The fixed grid
$\{0,1,\ldots,2\ell\}^4$ meets its nonzero locus, by iterated
one-variable interpolation. This is a finite choice, with no
continuous parameter cost.

Fix the normal data and that direction before choosing the relation
plane $N$. The unquotiented evaluation has an image $I$ of dimension
$2\ell$ in the $3\ell$-dimensional last direct sum. Stratify by
$a=\dim(N\cap I)=\dim\ker B_d$. If $1\le L\le\ell$, this
stratum has codimension
\begin{equation}
a(\ell-L+a)
\label{ext:schubert-saving}
\end{equation}
in $\operatorname{Gr}_L(\C^{3\ell})$. This cost is additional:
the raw relation expense is $Lh$ and $j=e=w=0$, so the
coefficient-kernel conditions remove none of it.
The quotient injection is unaffected, and further open conditions
cannot increase this stratum's dimension.

At $M=6\ell-5$ the raw excess over $M+5$, before its cokernel
subtraction, is $3L\ell+L^2-5L$. Apply
Lemma~\ref{ext:single-evaluation} and add
\eqref{ext:schubert-saving}. Subtracting the two possible branches
gives, respectively,
\begin{align}
E_1&=L(3\ell-L-6)+a(\ell-L)+\frac{a(a+1)}2>0,
\label{ext:E1}\\
E_2&=L(\ell-3)+\frac{3L(L-1)}2+a\ell+\frac{a(a+1)}2>0.
\label{ext:E2}
\end{align}
These inequalities hold for $\ell\ge4$, $1\le L\le\ell$,
and $0\le a\le L$. If $L>\ell$, the crude cokernel cap
$\binom{2\ell}{2}$ gives excess at least $2\ell^2+\ell-4$,
attained at $L=\ell+1$. The excess has slope $L-1\ge0$ in
$M$, which covers the remaining range.
\end{proof}

\subsection{All tuple lengths and all old ranks}

\begin{theorem}[Reserve-ten exterior avoidance]\label{ext:exterior}
Let $E$ have rank $M\ge9$ over a compact smooth manifold $X$, possibly
with boundary, of dimension at most $M+5$, and let $V$ have rank
$M+10$. Call parameters $(A,D)$ at $x\in X$, with
$A\in\Sym(E_x)^3$ and $D:E_x\otimes\R^3\to V_x$,
\emph{good} if the structured seven-label family satisfies the weak
bound $\dim_{\C}\mathcal B_K\le4$, ordinary regularity, and
surjectivity of the curvature differential $D\Phi_{S(A)}$ of
Lemma~\ref{ext:regularity}. Let $X_0\subset X$ be closed, possibly
empty, and let $(A^0,D^0)$ be a smooth good family on an open
neighborhood of $X_0$. Then there is a smooth good family over $X$
that coincides with $(A^0,D^0)$ on a neighborhood of $X_0$. The only
hypothesis on $(A^0,D^0)$ is goodness.
Positive residual scaling and sufficiently small normalized curvature
corrections preserve the selected compact open activity conditions.
\end{theorem}
\begin{proof}
After Lemma~\ref{ext:gates}, a forbidden component has $d\ge5$
and an onto generic contraction. Thus $\Lambda=d+1\ge6$ and
$\ell\ge4$. The complementary bound excludes every length with
$6\ell>M+5$. It remains to work at $M\ge6\ell-5$. Since
\eqref{ext:raw-bound} minus $M+5$ has slope $L-1\ge0$, it
suffices to examine the endpoint $M=6\ell-5$.

\emph{Long tuples.}
Suppose $\ell\ge16$. Generic last and pure-last ranks are
constant on the irreducible component and its conjugate, leaving
$(\gamma,l)=(0,0),(1,0),(1,1)$. For the first two cases set
$\epsilon=0,1$ respectively. Then
\[
h=3\ell-L-j,\quad u=2\ell-j,\quad r_*=2L-j,
\]
and $\delta-w\le L-j/2$. The raw excess before subtracting
the cokernel is at least
\begin{equation}
3L\ell-\frac{j\ell}{2}+L^2+\frac{Lj}{2}+\frac{j^2}{2}
-5L-2\epsilon\ell.
\label{ext:long-raw}
\end{equation}
For $L\le\ell/2$, the hypotheses of \eqref{ext:continuous-cap}
hold, and monotonicity gives
\[
\dim\mathcal Z\le\frac65(2L-j)(\ell-L)
+\frac{11}{10}(2L-j)(2L-j-1).
\]
When $r_*\le1$ the cokernel is zero, so the same inequality
is harmless. The resulting excess is at least
\begin{equation}
L\left(\frac35\ell-L-\frac{14}5\right)
+j\left(\frac7{10}\ell+\frac{37}{10}L-
\frac35j-\frac{11}{10}\right)-2\epsilon\ell.
\label{ext:new-long}
\end{equation}
The quadratic bound \eqref{ext:quadratic-cap}, valid for
$L\le\ell$, alternatively gives
\begin{equation}
L(3L-\ell-4)+j\left(\frac32\ell+\frac12L-\frac12\right)
-2\epsilon\ell.
\label{ext:old-long}
\end{equation}

For $\epsilon=0$ the $j$ coefficients are positive. If
$3L>\ell+4$, use \eqref{ext:old-long}; otherwise
$L\le(\ell+4)/3<(3\ell-14)/5$, and use
\eqref{ext:new-long}. For $\epsilon=1$, $L+j\ge\ell$ and
$j\le2L$ give $\ell/3\le L\le\ell/2$, $j\ge\ell/2$.
The first term in \eqref{ext:new-long} is at least
$\ell^2/20-7\ell/5$, and its $j$ coefficient is at least
$23\ell/15-11/10$. Hence the excess is at least
$\ell(49\ell-237)/60>0$. For $\ell/2<L\le\ell$,
\eqref{ext:old-long} is strictly greater than
$\ell^2/4-4\ell\ge0$. For $L>\ell$, use
$\dim\mathcal Z\le2\ell^2-\ell$ in \eqref{ext:long-raw};
the result is at least $2\ell^2-6\ell>0$.

For $(\gamma,l)=(1,1)$ one has
$h=2\ell-L-j$, $u=\ell-j$, and normal loss $-3\ell$.
If $L\le\ell/2$, the quadratic cap gives excess at least
\[
(2L+j+3)\ell+3L^2+\tfrac12Lj-4L-\tfrac12j>0.
\]
If $L>\ell/2$, the crude cap $\binom\ell2$ gives a value
strictly greater than $7\ell^2/4+\ell$. This treats all
positive-overlap long tuples.

\emph{The finite short range.}
For $4\le\ell\le15$ enumerate
\[
\begin{gathered}
(\gamma,l)=(0,0),(1,0),(1,1),\quad
0\le\delta<(3-\gamma)\ell,\quad0\le j\le(2-l)\ell,\\
e=(\gamma-l)\ell,\quad t=(2-l)\ell,\quad
h=(3-\gamma)\ell-\delta,\quad\tau=\delta+e,\\
L=\tau-j\ge1,\quad 3j\le2\tau,\quad
w=\max\{0,\lceil(3j-2e)/2\rceil\}\le\delta.
\end{gathered}
\]
The family $\gamma=l=j=0$ is already proved by
Lemma~\ref{ext:pure-overlap}. For every other row put $u=t-j$,
$r_* =2\tau-3j$, and bound its cokernel by
\begin{equation}
\max_{2\le r\le\min(r_*,h,u)}
\min\left\{ru-\frac{r(r+1)}2,\ r(u-2)+1,\ \Phi_4(r,h,u)\right\},
\label{ext:finite-cap}
\end{equation}
where an empty maximum is zero. Use the exact normal loss
$(3-\gamma)\gamma-l(5-\gamma+l)$ in \eqref{ext:raw-bound}.
This is a finite integer calculation, with the following row totals
and minima:
\[
\begin{array}{c|r|r|r}
\ell&\text{direct rows}&\text{symbolic rows}&
\text{minimum direct excess}\\\hline
4&108&11&7\\5&170&14&9\\6&246&17&11\\7&335&20&13\\
8&439&23&15\\9&556&26&17\\10&687&29&19\\11&832&32&21\\
12&991&35&23\\13&1163&38&25\\14&1350&41&27\\15&1550&44&29
\end{array}
\]
There are $8427$ direct rows and $330$ symbolic rows. The
enumeration formula specifies every operation, and the accompanying
certificate uses only integer arithmetic. Every row has nonnegative
slope in $M$, so these finite checks cover the short-length range for
every old rank $M$.

\emph{Zero overlap.}
For generic graph rank five, $\ell\ge6$. If $5\ell\le M$,
\eqref{ext:disjoint-bound} is at least $M+\ell+1>M+5$;
otherwise integrality gives $6\ell>M+5$. For graph rank four,
the only remaining range is $M\ge6\ell-5>4\ell$.
The excess from \eqref{ext:disjoint-bound} is at least
\[
\ell(M-4\ell)+6\ell-M-5\ge\ell(2\ell-5)>0.
\]
This treats every length and every rank stratum.

\emph{Smooth choices and curvature.}
The complex incidence strata and their projected fiber-dimension
conditions are defined over the reals. Their complex codimension
bounds imply at least the same real codimension on real parameters. In the disjoint count, the
nondegenerate open tuple stratum contains the component-and-conjugate
spanning tuples and retains their full returned fiber dimension.

Let $\mathcal P_x=\Sym(E_x)^3\oplus
\Hom(E_x\otimes\R^3,V_x)$, and let
$\mathcal N_x\subset\mathcal P_x$ be the set of parameters that are not
good. It is the union of three sets. The incidence set
$\{\dim_{\C}\mathcal B_K\ge5\}$ is closed, since projectivity of
the bad-label incidence makes the fiber dimension upper semicontinuous.
It is the real part of a constructible set, hence semialgebraic. By
Lemma~\ref{ext:gates} and the preceding counts it lies in a finite union
of semialgebraic sets of codimension greater than $M+5$, so its own
codimension exceeds $M+5$. The ordinary failure set is closed, since
surjectivity is open. By Lemma~\ref{ext:regularity}(1) it lies in a locus
of codimension at least $2M-3>M+5$. The curvature failure set is closed
of codimension at least $2M>M+5$, by
Lemma~\ref{ext:regularity}(2). All three sets are invariant under
$O(E_x)\times O(V_x)$, since $L$ is fixed. Over a chart $U$ with
orthonormal frames, therefore, $\mathcal N|_U=U\times\mathcal N_0$ for one
closed semialgebraic set $\mathcal N_0$ of codimension greater than
$M+5\ge\dim X$. A semialgebraic set is a finite union of smooth
submanifolds of no larger dimension. Thus $\mathcal N$ is covered by
finitely many submanifolds of open subsets of $\mathcal P$, each of
codimension greater than $\dim X$.

Choose closed neighborhoods $N_1\subset\operatorname{int}N_2$ of $X_0$
with $N_2$ inside the domain of $(A^0,D^0)$. Choose a cutoff equal to
one on $N_2$ and supported in that domain, and let $p$ be the product
of the cutoff with $(A^0,D^0)$, extended by zero. Choose a smooth
$\psi\ge0$ with $\psi^{-1}(0)=N_1$, and smooth sections
$\sigma_1,\ldots,\sigma_K$ of $\mathcal P$ spanning every fiber. Put
$p_c=p+\psi\sum_kc_k\sigma_k$. On $(X\setminus N_1)\times\R^K$
and on $(\partial X\setminus N_1)\times\R^K$ the map
$(x,c)\mapsto p_c(x)$ is a submersion to $\mathcal P$. By the parametric
transversality theorem, for almost every $c$ the section $p_c$ is
transverse on both sets to each of the finitely many submanifolds
covering $\mathcal N$. Their codimension exceeds the dimension, so
$p_c$ misses $\mathcal N$ on $X\setminus N_1$. On $N_1$ it equals
$(A^0,D^0)$, which is good. Hence $(A,D)=p_c$ is a smooth good family
over $X$ that coincides with $(A^0,D^0)$ on
$\operatorname{int}N_1\supset X_0$. For $X_0=\emptyset$ this is the
absolute statement.

Put $S=S(A)$. By goodness and compactness, $D\Phi_S$ is onto on $X$
with a uniformly bounded right inverse. Replace $D$ by $\eta D$,
$\eta>0$; this leaves its kernel fixed and introduces only the
last--last curvature error $\eta^2\Omega(D)$. The surjective
differential $D\Phi_S$ corrects that error by $S_\eta=S+O(\eta^2)$.
After normalizing the residual target by $\eta^{-1}$, the graphs
converge to the chosen graph. Projectivity of the bad-label
incidence makes its fiber-dimension upper bound open; in particular
the fixed compact activity and boundary homotopy margins survive.
Block elimination shows $D\Omega_T$ is onto: first prescribe
top--top entries, then top--last entries using skew parts, and
last--last entries through $D\Phi_{S_\eta}$. Scaling the whole
map and applying the finite-dimensional implicit-function theorem
similarly accommodates a prescribed bounded background curvature.
These are tensor corrections; the realization and assembly theorems
proved above pass from them to an actual isometric map.
\end{proof}

\section{The core tensor construction with reserve five}
\label{sec:core}

The exterior construction must be supplemented by data on a core whose
dimension is bounded independently of the dimension of the manifold.
In this section we construct such data on a core of dimension at most
five.  The required improvement concerns the actual symmetric matrix
parameters; it does not follow by treating the columns of a structured
graph as independent.

We use the Tiles coefficient space of Lemma~\ref{ext:seed}.  Put
\(A=\C^3\), let \(P=\C^4\) denote its coefficient space,
and write \(E=\C^r\).  The label space is \(P\oplus A\).
We denote by \(X(Y)\) the structured graph of a last matrix
\(Y:A\to E\); it is an actual kernel graph if and only if \(DY=0\), where
\[
 D:E\otimes A^*\longrightarrow V,\qquad \dim V=r+c.
\]
Signs in the top columns play no role in the counts.  In the
coefficient calculation we permit the positive metric gauge: the last
columns are then \(A_0Y\), where \(A_0\) is positive definite, and there
are three independent symmetric top operators.  Normalizing the metric
returns the original family without changing its target dimension.
Whenever a row-expansion argument uses the last lifts, we retain the
four augmented coefficient directions, including \(A_0\).

We work with normal two-planes instead of their annihilating
five-planes.  Thus
\[
 \mathcal B=\{U\in\operatorname{Gr}_2(P\oplus A):
       X(Y)|_U=0\text{ for some }0\ne Y\in\ker D\}.
\]
For a real normal three-plane \(Z\), the corresponding Schubert fiber
is \(\mathcal B\cap\operatorname{Gr}_2(Z_{\C})\).  We call it
\emph{complete} when it equals that projective plane.

\begin{proposition}[Core tensor family]\label{core:main}
Let \(r\ge12\), \(c=5\), and let the slow parameter space have
dimension at most five.  In the structured real Tiles family the
following finite-dimensional conditions can be imposed simultaneously:
\begin{enumerate}
\item the complex bad-normal set has dimension at most four;
\item the Schubert fiber over every real normal three-plane is finite
      or complete;
\item the prescribed standard activity is safe;
\item ordinary regularity and the full selfadjoint curvature
      differential are surjective, as are the residual ordinary
      operator and the top curvature differential;
\item the ordinary and curvature conditions required on every
      rank-\((r-1)\) compression hold simultaneously.
\end{enumerate}
The relative version used below fixes the regular collar constructed
in Section~\ref{global:collar}.  Normalization and preservation of
the complete boundary class are established in
Lemma~\ref{global:normalized-collar}.
\end{proposition}

\subsection{A rank-two symmetric-evaluation lemma}

The first estimate sharpens a graph-rank exclusion at the endpoint.
All duals and transposes in its proof are algebraic; in particular,
an isotropic complex old subspace causes no exception.

\begin{lemma}\label{core:rank-two-evaluation}
Let \(S\subset\operatorname{Mat}_{3\times3}(\C)\) have
dimension four and contain no nonzero matrix of rank one.  If
\(Y:\C^3\to E\) has rank two, the four-column symmetric
evaluation associated with \(S\) and \(Y\) has cokernel dimension
at most one.
\end{lemma}
\begin{proof}
Every nonzero left evaluation \(C\mapsto a^tC\) on \(S\) has
rank at least two.  Otherwise its kernel has dimension at least
three and, after changing rows, lies in
\(\operatorname{Mat}_{2\times3}\).  By the projective dimension
theorem its projective plane meets the rank-one variety
\(\mathbb P^1\times\mathbb P^2\subset\mathbb P^5\), a
contradiction.  The same holds for right evaluation.

Put \(W=\operatorname{im}Y\).  The restricted coefficient map
\(S\to\C^3\otimes W\) is injective, since a kernel element has
all rows in the one-dimensional last kernel and hence has rank at
most one.  Denote its four-dimensional image by \(T\).  Symmetric
duality identifies the cokernel with
\[
 (T\otimes W)\cap(\C^3\otimes\Lambda^2W).
\]
Because \(\dim W=2\), its dimension is the dimension of
\[
 K=\{a\in\C^3:a\otimes W\subset T\}.
\]
If \(\dim K\ge2\), then \(T=K_0\otimes W\) for a two-plane
\(K_0\subset\C^3\).  A nonzero covector annihilating
\(K_0\) would send every original seed matrix into the
one-dimensional kernel of \(Y\), contradicting the left
evaluation bound.  Therefore \(\dim K\le1\).
\end{proof}

For last rank three the symmetric evaluation is onto by
Lemma~\ref{ext:full-evaluation}.  If the full graph has rank at
most \(\rho\), choose a \(\rho\)-plane containing
\(\operatorname{im}Y\).  For last rank \(t=2,3\), the resulting
projected incidence codimension is at least
\begin{equation}
 (r-\rho)(4+t-\rho)-\epsilon_t+r+c-t(r+3-t)+1,
 \qquad \epsilon_2=1,\quad\epsilon_3=0.
 \label{core:graph-cutoff}
\end{equation}
Here the extra containing plane costs
\((\rho-t)(r-\rho)\), the four-column evaluation outside it
costs at least \(4(r-\rho)-\epsilon_t\), a projective last
matrix costs \(t(r+3-t)-1\), and \(DY=0\) costs \(r+c\).
At \(\rho=4\) the bounds are \(r+c-10\) and \(r+c-11\),
which equal seven and six at \((r,c)=(12,5)\).

\subsection{Preparations and exceptional normal planes}

For a last direction \(\lambda\in\mathbb P(A)\), write
\(D_\lambda(v)=D(v\otimes\lambda)\).  Two distinct directions
with nonzero kernels have projected incidence codimension
\(2c-2\): select two independent projective rank-one matrices,
each costing \(r+1\) parameters, and impose their independent
residual equations, of total rank \(2(r+c)\).
A two-dimensional kernel at one direction costs
\(2(c+2)-2\), and failure of injectivity at one fixed direction
costs \(c+1\).  At \(c=5\) all these quantities exceed five.
Consequently there is at most one bad last direction at each slow
point, its kernel is a line, and all six exceptional last directions
of the Tiles seed can be made injective.

At an ordinary direction, a rank-one graph has maximal rank four.
Its rank-drop incidence has codimension \(r+c-4\): the residual
rank-one incidence costs \(c-1\), and the drop of the three
independent top evaluations modulo the last vector costs \(r-3\).
Thus the only remaining rank-one graph contributes a complete
plane \(\operatorname{Gr}_2(W_\lambda)\), for a normal
three-plane \(W_\lambda\).  Its intersection with
\(\operatorname{Gr}_2(Z)\) is empty, a point, or that whole
plane.  By \eqref{core:graph-cutoff}, every other bad graph has
rank five and determines a unique bad normal.

We retain the notation \(\mathcal E_1\) and \(\mathcal P_0\)
from the exterior coefficient analysis.  The set
\(\mathcal E_1\) consists of normals with a one-dimensional top
projection \(z\) on the determinant surface, a pure-last line
\(k\) in the two-dimensional row space of \(C_z\), and a last
lift.  Its dimension is at most \(2+1+2=5\).
The locus \(\mathcal P_0\) consists of normals whose top projection
is one of the six constant-row pencils and whose lifts both lie in
its fixed row two-plane; its dimension is four.

We treat the constant-column pencils before counting actual
ordinary normals.  Their canonical operator has two independent
symmetric coefficients.  By the symmetric evaluations in the
exterior proof, a common eigenline costs \(r-1\) and a rank-two
adjoint costs \(r-5\).  Both costs exceed five at \(r=12\).
Outside the two exceptional normal loci and these column pencils,
the projected single-adjoint bound is \(r-9\).  Requiring an
actual residual witness on the corank-one stratum adds \(c\)
conditions.  The actual nononto-normal bound is therefore
\begin{equation}
 r+c-9.\label{core:actual-one}
\end{equation}
For exact adjoint corank \(s\ge2\), the two-witness bound,
normal parameters, witness-fiber return and residual equations give
\begin{equation}
 2r+2s-17+\max(c+1-s,0)\ge2r+c-14.
 \label{core:actual-many}
\end{equation}
Both bounds exceed five, the dimension of the core.  Hence the
contraction is onto at every actual ordinary bad normal; surjectivity
at an arbitrary normal is not claimed.

\begin{lemma}\label{core:weak}
The preceding preparations allow \(\dim_{\C}\mathcal B\le4\).
\end{lemma}
\begin{proof}
The rank-one graph planes have dimension two and
\(\mathcal P_0\) has dimension four.  On the generic lift stratum
of \(\mathcal E_1\), the last two-vector equation has an identity
coefficient.  For a fixed normal, its top equation and residual
equation have projected codimension \(c+1\).  A five-dimensional
fiber returns the five normal parameters, and the codimension is still
\(c+1=6\).  The remaining lift stratum has dimension at most four.

A forbidden component of dimension \(d\ge5\) therefore has
generically onto contractions and rank-five graphs with unique
normal labels.  A dominating independent tuple spanning this
component and its conjugate has length \(\ell\ge d+1\).
The complementary residual count of the exterior argument is
\[
 \ell(c-10+d+1)=\ell(c+d-9)\ge6.
\]
This exceeds the core dimension and excludes the component.
\end{proof}

We next give the exceptional Schubert counts.  They do not improve
as \(r\) increases and hence matter at reserve five.
A proper fiber cannot contain a nonzero actual graph killing
\(Z\).  Consequently the restriction to \(Z\) is injective on
the span of its supporting actual graphs, and distinct normals
require independent graph witnesses.

For \(\mathcal E_1\), write \(B_z=\operatorname{row}C_z\).
Over a bad rank-one direction there is no additional actual witness
unless it kills \(B_z\): the independent rank-one witness costs
\(r-1\), a second projective matrix killing its last line costs
\(2r-1\), the two residual equations cost \(2(r+c)\), the
remaining top equation costs \(r\), and the normal parameters cost
five.  The difference is \(2c-3>5\).

For two independent witnesses with nonzero restrictions to
\(B_z\), the combined top-equation and last-parameter cost is at
least the cost of \(2r-1\) top equations.  If their old evaluation
vectors are independent, this is symmetric evaluation on two
independent vectors.  If they are proportional, their parameters
lose \(r-1\), while one top equation still costs \(r\).
Together with the residual equations this gives \(2c+1\) before
we allow the common plane \(Z\).

If \(Z\) has top rank one, put \(B=Z\cap A\).  When
\(B\ne B_z\), its parameters cost five and its exceptional
normals form a pencil; two prescribed points give \(2c-4\).
When \(B=B_z\), the common-plane parameters cost three.
A component with fixed pure-last line adds one parameter and gives
\(2c-3\).  When that line varies, two general choices and the return
of the two-dimensional actual choice fiber give the same bound.
If \(Z\) has top rank two, its top projective line lies on the
smooth determinant cubic, which contains finitely many lines.
The common last line is determined on a nonconstant-row pencil;
on a constant-row pencil it costs one parameter.  The lifts cost
four.  Thus the common-plane family costs at most five, and the
two-point bound is again \(2c-4\).  At a pure-last normal, the
supporting last matrix has rank at most one.  Its contribution is
therefore one of the complete rank-one graph planes treated above,
and it creates no additional proper positive-dimensional component.
Since the minimum of these bounds is six, a proper exceptional
component is excluded.

\begin{lemma}[Constant-row two-point evaluation]\label{core:row-pencils}
For each constant-row Tiles pencil, its restriction to the common
row two-plane is equivalent to the symmetric two-by-two coefficient
space.  If two independent old-vector pairs \((x_i,y_i)\),
\(i=1,2\), have total span of dimension \(h\), their two-point
symmetric evaluation has coefficient dimension four for \(h\ge2\)
and three for \(h=1\).  The respective cokernel bounds for
\(h=4,3,2,1\) are \(1,3,2,0\).
\end{lemma}
\begin{proof}
We use the canonical rational kernel bases specified in
Section~\ref{cert:canonical-pencils}.  For the six exceptional
directions, the annihilators of the coefficient hyperplanes in
\(\operatorname{Mat}_{2\times2}\), read row by row, are
\[
\begin{array}{c|c|c}
\lambda&H&\det H\\\hline
(1,-1,0)&(7/2,1,-1,1)&9/2\\
(0,0,1)&(1,-1,0,1)&1\\
(0,1,-1)&(-1,-2/7,2/7,1)&-45/49\\
(1,0,0)&(1,0,-1,1)&1\\
(1,1,1)&(2,1,-1,1)&3\\
(-2,1,-2)&(1/2,1,-1,1)&3/2.
\end{array}
\]
They are obtained by substituting the four seed matrices, restricting to
\(\lambda^\perp\), and solving the three coefficient equations.
Every displayed annihilator is invertible.  Invertible changes of
the two bases carry it to the standard alternating matrix, so its
annihilator hyperplane becomes the symmetric matrices.

In this form the four coefficient vectors are
\(e_1x_i+e_2y_i\) and \(e_2x_i+e_3y_i\).
A coefficient relation of rank one would make the two old-vector
pairs dependent.  A rank-two relation can be put into the form
\(x_1=0,\ y_1+x_2=0,\ y_2=0\), which forces \(h=1\).
This proves the stated coefficient dimensions.  For \(h=4\),
the dual equations are
\[
 \operatorname{sym}\sum_i x_i\otimes\alpha_i=0,\qquad
 \operatorname{sym}\sum_i(y_i\otimes\alpha_i+x_i\otimes\beta_i)=0,
 \qquad \operatorname{sym}\sum_i y_i\otimes\beta_i=0.
\]
The first and last equations give
\(\alpha_1=t x_2,\alpha_2=-t x_1\) and
\(\beta_1=u y_2,\beta_2=-u y_1\), and the middle equation forces
\(t=u\).  Hence the cokernel has dimension one.  For \(h=3,2,1\)
the general symmetric-evaluation estimate gives
\(\chi(4,3)=3\), \(\chi(4,2)=2\), and \(\chi(3,1)=0\).
All calculations are tensorial and remain valid on isotropic spans.
\end{proof}

For a proper curve in \(\mathcal P_0\), the common \(Z\) has
the fixed top pencil, a last line inside its row plane, and lifts
inside its row plane modulo that line.  Its parameter cost is
\(1+2=3\).  Choose two points by fixing two distinct values of
a nonconstant affine lift coordinate; one lift parameter remains
at each point.  The restrictions of the two witnesses to the row
plane are independent, since the complementary exceptional last
line is residual-injective.  If their four old columns span an
\(h\)-plane, their parameter space loses \((4-h)(r-h)\).
Lemma~\ref{core:row-pencils}, two independent residual equations,
the three common-plane parameters, and the two remaining lift
parameters give
\begin{equation}
\begin{array}{c|cccc}
h&4&3&2&1\\\hline
\text{codimension}&2c-4&r+2c-9&2r+2c-9&2r+2c-6.
\end{array}
\label{core:p0-cost}
\end{equation}
For \(h\ge2\), for example, this is
\(2c-3-\chi(4,h)+(4-h)(r-h)\), with the sharper loss one
at \(h=4\).  Every bound is greater than five.  The curve need not
attain every fixed affine value: we use a countable dense collection
of pairs, and a nonconstant algebraic map misses only finitely many
generic values.

\subsection{The common-plane incidence and its finite rows}

After the exceptional reductions, a remaining proper Schubert
component has ordinary rank-five graphs.  Let \(\ell\) be the
dimension of the span of the component and its conjugate, and choose
a generic independent tuple from them.  The complementary
estimate with the common three-plane charged once is
\(c\ell-12\), because
\(\dim\operatorname{Gr}_3(\C^7)=12\).
For \(c=5\) it excludes every \(\ell\ge4\).  It remains to
consider \(\ell=2,3\).

Write \(\gamma\in\{0,1\}\) for the last corank and \(l\) for
the pure-last normal rank, and use the generic ranks
\begin{equation}
\begin{gathered}
 0\le l\le\gamma,\qquad e=\ell(\gamma-l),\qquad
 h=\ell(3-\gamma)-\delta,\\
 u=\ell(2-l)-j,\qquad L=\delta+e-j,\qquad
 w=\max\{0,\lceil3j/2-e\rceil\}.
\end{gathered}
\label{core:ranks}
\end{equation}
Here \(\delta\) is the dimension of the relation space among
the last images, \(j\) is the joint coefficient-kernel dimension,
and \(w\) is a lower bound for its unquotiented row span.
The admissible positive-overlap rows satisfy
\begin{equation}
\begin{gathered}
0\le\delta\le(\ell-1)(3-\gamma),\quad
0\le j\le\ell(2-l),\quad L\ge1,\quad j\le2L,\quad w\le\delta.
\end{gathered}
\label{core:row-range}
\end{equation}
Put \(R=\min(2L-j,u,h)\).  The skew-cokernel bound permits
\begin{equation}
 \chi=0\quad(R\le1),\qquad
 \chi=Ru-\frac{R(R+1)}2\quad(R\ge2).
 \label{core:chi}
\end{equation}
The raw projected incidence codimension is at least
\begin{equation}
 Lr+c\ell-12-\ell\gamma(3-\gamma)+2l
       -(\delta-w)h-ju-\chi.
 \label{core:raw}
\end{equation}

We count parameters, including the projection fiber.
The last matrices and their coefficient kernel cost at most
\[
 rh+(\delta-w)h+\ell(3-\gamma)\gamma-\ell+ju.
\]
There are \(ru-\chi\) independent symmetric equations and
\(\ell(r+c)\) independent residual equations.  The normal planes
inside \(Z\) cost \(2\ell\), and the choice of \(Z\) costs twelve.
Each dominating choice lies on a positive-dimensional component,
so its actual projection fiber returns at least \(\ell\)
parameters.  When \(l=1\), the pure-last condition saves two
common-plane parameters.  Subtracting gives
\eqref{core:raw}.  The dominating stratum is needed here: the
fiber return fails for an arbitrary tuple subvariety.

At \((r,c)=(12,5)\), the only raw rows at most five are
\begin{equation}
\begin{array}{c|rrrr|rrrr|r}
\ell&\gamma&l&\delta&j&L&h&u&\chi&\text{raw}\\\hline
2&0&0&1&0&1&5&4&5&0\\
2&1&0&0&1&1&4&3&0&3\\
2&1&0&1&2&1&3&2&0&2\\
2&1&1&1&0&1&3&2&1&4\\\hline
3&0&0&1&0&1&8&6&9&-2\\
3&0&0&2&0&2&7&6&14&-1\\
3&1&0&0&2&1&6&4&0&1\\
3&1&0&1&2&2&5&4&5&3\\
3&1&1&1&0&1&5&3&3&3.
\end{array}
\label{core:critical-rows}
\end{equation}
There are seventeen pair rows and forty-seven triple rows in
\eqref{core:row-range}.  The endpoint certificate enumerates all
of them; the table lists every row that needs a geometric
refinement.

\subsection{Pencils, conics, and one-relation saturation}

The following facts concern the restriction of the span of actual
graphs to \(Z\).  Properness makes this restriction injective.
Every graph from the component restricts to a rank-one map, and
the kernels vary with the normal planes.

\begin{lemma}\label{core:restriction-geometry}
If a proper component and its conjugate span a two-dimensional
restriction space, its maps have common image.  If their total
span has dimension three, the component is a nonsingular conic
whose image vectors span a two-plane.  Thus three general
generators satisfy one output relation with all coefficients
nonzero, at a projective parameter cost of two.
\end{lemma}
\begin{proof}
A line of rank-one matrices has common image or common kernel;
otherwise independent image vectors and independent covectors
produce a rank-two generic sum.  Varying kernels exclude the
second alternative.

Suppose the component spans a projective plane.  The rank-one
locus is cut out by quadratic minors.  If all these minors vanish
on the plane, a linear space of rank-one maps has common image
or common kernel.  A common kernel contradicts varying labels;
a common image identifies the three-dimensional space with all
covectors on \(Z\), making the fiber complete.  Therefore some
quadratic minor does not vanish on the plane.  An irreducible
nondegenerate plane curve contained in its zero set is a conic.
Both Segre projections of the conic are nonconstant.  Since the
hyperplane degree is two, their degrees are \((1,1)\), and its image
vectors span a two-plane.  Three general image vectors have a unique
projective dependence with all coefficients nonzero.

Finally, a line component and a different conjugate line cannot
span a proper projective plane.  The lines intersect, and their
nonzero intersection map forces their two common image lines
to coincide.  Their span then consists of one image vector
times all covectors on \(Z\), again making the fiber complete.
\end{proof}

Lemma~\ref{ext:saturation} applies to the present four augmented
coefficient directions, including the metric coefficient \(A_0\).
Its proof uses the actual one-dimensional relation space, so no
coefficient direction is deleted and no reduction from four augmented
directions to three is made.

On a dominating tuple stratum, a generic block lying in the finite
set of cubic pencils forces its irreducible normal component into one
such pencil.  The common \(Z\) then has top rank two, since top
rank three would determine a unique two-plane in \(Z\) with
that fixed top projection.  Consequently \(Z\cap A\) is a
line.  The reality of \(Z\) also identifies the fixed top plane
of the conjugate component.

\subsection{Coefficient-kernel exclusions and the corank-one rows}
\label{core:kernel-refinements}

If \(\gamma=1,l=0,\delta=0\), the last images are disjoint.
Since the seed contains no rank-one matrices, its restriction through
each rank-two last map is injective.  Therefore
\(j=0\), and all rows with \(j>0\) in this case are impossible.

If \(\gamma=1,l=0,\delta=1,j=2\), let \(N\) be the relation
line and \(J\) the two-dimensional coefficient kernel.  Choose
a block with nonzero projection of \(N\).  The projection of \(J\)
to that normal input is injective: a zero component would make
every coefficient row in \(N\) vanish, and joint injectivity
would then kill the vector.  Hence it is an isomorphism.  The
augmented rows of the whole normal pencil lie in one line in
the restricted last image.  Restoring its last kernel places
all top and lift rows in a fixed two-plane in \(A\).  This is
the locus \(\mathcal P_0\), already excluded.  The argument
allows zero projections of \(N\) on other blocks.

Consider next \(\gamma=l=1,\delta=1,j=0\).  Each old
coefficient input is a line with output span two.  For any
\(s\)-dimensional subspace of their direct sum, projection to
one block followed by passage to its kernel shows that the
unquotiented row span has dimension at least \(2s\).  The
one-dimensional relation reduces this by at most one.  A rank-\(s\)
skew witness would require \(2s-1\le s\).  Rank-one witnesses
are impossible, so the cokernel vanishes.  At length three the
raw value rises from three to six.

At length two it rises from four to five.  If \(Z\cap A\)
is a line, the last kernels coincide, saving two parameters
relative to two independent points of \(\mathbb P(A)\).
This saving is separate from the common-plane saving already
charged: the diagonal kernel choice and a common \(Z\) meeting \(A\)
may be counted independently, which only overcounts.  If
\(D_Z=Z\cap A\) has dimension two, the proper restriction
pencil has common image, so its nonzero images of \(D_Z\)
coincide.  The last relation line lies in
\((D_Z/k_1)\oplus(D_Z/k_2)\), a fixed two-plane in the
four-dimensional abstract last sum.  This saves two parameters
in its relation-line fiber, and no additional common-plane saving
is charged in this branch.  Both cases give seven.  Intersection
dimension three would contradict \(l=1\).

\subsection{Free rectangular blocks and the remaining positive overlaps}

For full last rank and \(l=j=0\), put
\[
 \widetilde H=\bigoplus_{i=1}^{\ell}E_i,\qquad \dim E_i=3,
 \qquad H=\widetilde H/N,\qquad \dim H=3\ell-\delta.
\]
The total last span of a component and its conjugate is real and
therefore nondegenerate for the positive old metric.  Write
\(E=H\oplus Q\) and hold \(A_0\) fixed.  The three top
symmetric operators have arbitrary rectangular blocks
\(H\to Q\), independent of their symmetric blocks inside
\(H\).  Last matrices whose images lie in \(H\) do not sample
the transposed blocks.

For fixed \(Z\) and fixed last matrices, let
\[
 F:\bigoplus_i Z\longrightarrow\C^3\otimes H
\]
be the expanded top coefficient map.  If it is injective,
the rectangular blocks prescribe all \(Q\)-valued evaluations
on \(\bigoplus_i Z\) independently.  After the old normal
equations on \(\bigoplus_iU_i\), the new outputs
\(\pi_QX_i z_i\), with chart vectors \(z_i\in Z\setminus U_i\),
are independent arbitrary vectors in \(Q\).  Contributions of
\(A_0\) are affine right-hand sides.  The old skew allowance
concerns the symmetric blocks inside \(H\), so the new output
conditions impose additional codimension in the correct actual
parameter fiber.  The full graph-image span is not fixed here.

\emph{Two generators and one relation.}
\label{core:pair-one-relation}
The raw value is zero and \(h=5\).  If \(Z\cap A=0\),
the map \(F\) is injective: a kernel vector would put all
unquotiented rows of a nonzero block seed matrix in the projection
of the relation line, giving rank at most one.  Its top coefficient
must therefore vanish, and transversality of \(Z\) makes the
whole block vector vanish.  By Lemma~\ref{core:restriction-geometry}
the two new \(Q\)-outputs must be proportional.  The
rank-at-most-one locus in \(\operatorname{Mat}_{(r-5)\times2}\)
has codimension \(r-6\), which equals six at the endpoint.
We retain the old allowance \(\chi=5\).

If \(Z\cap A=\C k\), this common-plane position has
codimension two, which has not been charged before because \(l=0\).
The nonzero vectors \(Y_1k,Y_2k\) are proportional.  Hence
the relation line lies in their fixed abstract two-plane inside
\(\C^6\), saving four further parameters.  The two
costs occur successively, first in \(Z\) and then in the relation
fiber at fixed \(Z\), and together give six.  A larger last
intersection is incompatible with \(U_i\cap A=0\).

\emph{Three generators and one relation.}
\label{core:triple-one-relation}
The raw value is \(-2\) and the old allowance is nine.  A
nonzero skew witness has rank at most two.  Lemma~\ref{ext:saturation}
therefore either removes the cokernel, giving seven,
or forces the component into a fixed cubic pencil.  In the latter
case \(Z\cap A=\C k\).  By the conic conclusion of
Lemma~\ref{core:restriction-geometry}, the three nonzero
vectors \(X_i k=A_0Y_i k\) are dependent.  Since \(A_0\) is
invertible, the relation line lies in the fixed three-plane
\(\bigoplus_i\C(Y_i k)\subset\C^9\).
Its position saves six parameters in \(\mathbb P^8\), and
the last-line condition on \(Z\) saves two.  Keeping the old
allowance nine gives \(-2+6+2=6\).  We add no separate
single-evaluation position saving here.

\emph{Three generators and two relations.}
\label{core:triple-two-relations}
Now \(h=7\), \(u=6\), and the raw value is \(-1\) with
allowance fourteen.  The relation plane varies in
\(\operatorname{Gr}_2(\C^9)\), of dimension fourteen.
There are three exhaustive branches.

First suppose \(Z\cap A=0\) and \(F\) is injective.
Choose a coefficient direction whose evaluation on every old
normal input is injective before quotient.  If the quotient
evaluation has kernel dimension \(a=0,1,2\), its relation-plane
position costs \(a(a+1)\).  The one-evaluation skew estimate
from the exterior proof gives the respective cokernel caps
\(10,10,11\); after the position saving their maximum is ten.
The three new \(Q\)-outputs are arbitrary.  The conic relation
forces their matrix to have rank at most two, a condition of
codimension \(r-9\).  At \(r=12\) the total bound is
\[
 -1+14-10+3=6.
\]
The relation-position cost concerns only last and normal data, while
the three extra equations concern independent rectangular operator
blocks over each such stratum.

Second suppose \(Z\cap A=0\) and \(F\) is not injective.
A projective kernel vector belongs to
\(\mathbb P(\bigoplus_iZ)=\mathbb P^8\).  Its
unquotiented row span lies in \(N\) and, since some block seed
matrix is nonzero, has dimension at least two.  It therefore equals
\(N\) and determines that relation plane uniquely.
The bad relation locus has dimension at most eight, hence
codimension at least six.  In this branch we do not also charge
the preceding relation-position saving.  The uniform
one-evaluation cap before that saving is eleven, giving
\[
 -1+14-11+6=8.
\]

Finally suppose \(Z\cap A=\C k\).  Its position
saves two.  By the conic, the three nonzero vectors
\(Y_i k\) are dependent, so \(N\) meets their fixed abstract
three-plane.  The condition
\(\dim(N\cap\C^3)\ge1\) has Schubert codimension
five in \(\operatorname{Gr}_2(\C^9)\).  At fixed
\(Z\) this is a new relation-position condition.  Retaining
the old allowance fourteen gives \(-1+2+5=6\), and no
competing relation-position cost is added.  These three branches
settle the last row requiring a full-last refinement.

\subsection{Zero overlap: independent shared-output equations}

At zero overlap the last images are disjoint, and
\(\gamma=l\).  If \(\gamma=1\), the generic last kernels
of the component and its conjugate coincide for \(\ell\le3\),
because a combination of last matrices with disjoint old images has
last rank two only when its active summands share the same row plane.
A positive-dimensional component in each distinct kernel group would
therefore require at least two independent generators.  Equating the
kernels saves \(2(\ell-1)\), and requiring \(Z\) to contain their
line saves two.  This cancels the raw last-kernel loss \(2\ell\).
For either last rank the disjoint-graph estimate is therefore
\begin{equation}
 (5\ell-g)(r-g)+5\ell-12,\qquad
 5\le g\le\min(r,5\ell-1),
 \label{core:zero-raw}
\end{equation}
where \(g\) is the dimension of the full graph-image span.  The strict
upper bound \(g<5\ell\) holds because independent full graph images
would make every irreducible rank-five combination have a
constant normal label.

Lemma~\ref{core:restriction-geometry} gives the extra equation
\begin{equation}
 \sum_{i=1}^{\ell}\theta_iX_i z_i=0,\qquad \theta_i\ne0,
 \label{core:shared}
\end{equation}
at projective coefficient cost \(\ell-1\).  We prove that it
adds \(g\) independent equations in the symmetric parameter
fiber; arbitrary graph-column freedom is not assumed.

In full last rank, \(Z\cap A=0\).  Otherwise the images of
a nonzero pure-last vector under the \(\ell\) graphs would
be nonzero vectors in disjoint old last spaces, contradicting
the common image line for \(\ell=2\) or the common image
two-plane for \(\ell=3\).  In last rank two the same argument
gives \(Z\cap A=k\), the common last kernel.  We work on \(Z\)
or \(Z/k\), respectively.

On each expanded coefficient block every subspace has row span
of dimension at least its own dimension.  On every nonzero subspace
of an old normal input the expansion is strict.  For full last rank
these statements follow from minimum seed rank two and the exclusion
of \(\mathcal P_0\).  A three-dimensional subspace of the
seed cannot have rows in a fixed two-plane, since its projective
plane in \(\mathbb P\operatorname{Mat}_{3\times2}\) would meet
the rank-one Segre variety.  For last rank two, injectivity of
the restricted seed gives weak expansion, and the exclusion of
\(\mathcal E_1\) gives strict expansion on the old normal line.

Adjoin to the old direct sum one shared scalar input, projecting
to \(\theta_i z_i\) in every block, and call the resulting
input \(V'\).  Let \(B_\rho\) be its augmented coefficient
maps.  Suppose a nonzero dual symmetric-evaluation witness
\(\zeta\) exists.  Set \(J=\operatorname{im}\zeta^t\),
\(W=\operatorname{im}\zeta\), and \(s=\dim J=\dim W\).
Skewness gives
\begin{equation}
 \sum_\rho B_\rho(J)\subset W,\qquad
 \dim\sum_\rho\C B_\rho j\le s-1
 \quad(0\ne j\in J).
 \label{core:pointwise-skew}
\end{equation}
For the second assertion, write \(j=\zeta^t\alpha\).
Then \(\alpha\) does not vanish on \(W\), while
\(\alpha(B_\rho\zeta^t\alpha)=0\).  This argument pairs
vectors with covectors and requires no nondegeneracy of the
restriction of the old metric to \(W\).

If a block projection of \(J\) has a nonzero kernel \(K\),
the shared scalar vanishes on \(K\), so this kernel lies in the
other old normal inputs.  Projection followed by kernel
induction gives strict row expansion there, of at least
\(\dim K+1\).  The chosen block projection gives weak
expansion of at least its own dimension.  Counting that output
projection and its kernel gives total row dimension at least
\(s+1\), contradicting \eqref{core:pointwise-skew}.
This count cannot be replaced by adding the dimensions of
two correlated output projections.

Every block projection of \(J\) is therefore injective.
In full last rank, \(s\le3\), and minimum seed rank two
excludes \(s\le2\).  If \(s=3\), a block projection fills
\(Z\), whose top coefficient space is three-dimensional.
This space contains an invertible matrix, since a smooth cubic surface
contains no projective plane.  Its three independent coefficient
outputs contradict the bound \(s-1=2\).
In last rank two, \(s\le2\).  Joint injectivity excludes
\(s=1\), while for \(s=2\) we project to the old normal
line.  Its coefficient rank is two outside \(\mathcal E_1\),
again contradicting \eqref{core:pointwise-skew}.
Thus the combined symmetric evaluation is onto.

Fix the real \(g\)-dimensional full graph span and choose the
positive metric gauge block diagonal with respect to it and its
orthogonal complement.  The off-diagonal equations place all graph
images in that span.  Its inside symmetric blocks remain free, and the
preceding surjectivity applies there.  Equation
\eqref{core:shared} therefore adds exactly \(g\) independent
equations after the old normal equations.  Returning its
\(\ell-1\) projective coefficients improves
\eqref{core:zero-raw} by \(g-(\ell-1)\).

At \(r=12\) the final bounds are
\begin{align}
 &(10-g)(12-g)+g-3>5 &&(5\le g\le9),\label{core:zero-pair}\\
 &(15-g)(12-g)+g+1>5 &&(5\le g\le12).\label{core:zero-triple}
\end{align}
Their minima are nine and thirteen.  For larger \(r\), every
fixed row increases.  The newly allowed triple values
\(g=13,14\) satisfy \(r\ge g\) and have bound at least
\(g+1>5\).  The value \(g=15\) does not occur for a proper
dominating tuple.

\subsection{Completion of the core proposition}

The finite endpoint enumeration of \eqref{core:row-range}, using
only the refinements just proved, gives
\[
\begin{array}{c|r|r|r|r}
\ell&\text{all rows}&\text{impossible}&\text{retained}&
       \text{minimum positive-overlap bound}\\\hline
2&17&2&15&6\\
3&47&3&44&6.
\end{array}
\]
Together with \eqref{core:zero-pair}--\eqref{core:zero-triple}
this excludes every proper positive-dimensional Schubert fiber.
Each positive-overlap bound has positive coefficient \(L\)
in \(r\), and all added output costs are constant or increasing.
The exceptional and preliminary bounds also persist for all
\(r\ge12\).

The endpoint margins are collected below.  The listed numbers are
projected codimensions, that is, codimensions after the witnesses
are allowed to vary.
\[
\begin{array}{l|c}
\text{excluded failure at }(r,c)=(12,5)&\text{codimension lower bound}\\\hline
\text{two distinct bad last directions}&8\\
\text{higher kernel at one last direction}&12\\
\text{one fixed exceptional last direction}&6\\
\text{rank-one graph rank drop}&13\\
\text{rank-two / rank-three graph rank at most four}&7\ /\ 6\\
\text{column-pencil common eigenline / rank-two adjoint}&11\ /\ 7\\
\text{actual ordinary corank one / higher corank}&8\ /\ 15\\
\text{additional exceptional graph above a bad last direction}&7\\
\text{proper exceptional Schubert fiber}&6\\
\text{ordinary Schubert tuple of length at least four}&8
\end{array}
\]

Choose a real unit vector \(\eta\in\R^7\) whose top
coefficient \(C_\eta\) is invertible, and fix an isometry
\(I:\R^6\to\eta^\perp\).  For the prescribed
rank-five subbundle \(A\subset\varepsilon^6\), the normal
two-plane of \(I(A)\) contains \(\eta\) and varies only over
the slow base.  We verify injectivity on \(E\otimes I(A)\)
for this formal standard activity.

For a fixed such normal plane, an old-rank-two adjoint witness has
three independent coefficient inputs.  A nonzero symmetric-evaluation
cokernel would force its whole top normal pencil onto the determinant
cubic, which is impossible because the pencil contains
\(C_\eta\).  There are therefore \(3r\) equations and
\(2r-1\) projective witness parameters, giving the bound
\(r+1\).  For an old-rank-one witness, the top coefficient
has rank three except at finitely many zeros of the nonzero
determinant polynomial on the pencil.  A rank-two zero costs no
coefficient-direction parameter; its \(2r\) equations and
\(r-1\) old-vector parameters again give \(r+1\).
At a rank-three direction the witness equations have rank $3r$,
and the parameters are the $r-1$ old-vector parameters and one
coefficient direction in the normal pencil.  These $3r$ equations and
$r$ parameters give the stronger bound $2r\ge r+1$.

A pure-last direction cannot support a nonzero witness, because the
metric coefficient \(A_0\) is invertible.

Once the contraction is onto, its kernel has dimension \(r\).
Restriction of the free residual map to this kernel is onto the
space of all maps from that kernel to the rank-\((r+c)\)
residual target.  Its noninjective locus has codimension
\(c+1=6>5\).  The fixed-normal failure bound \(r+1>5\)
and this residual bound are therefore avoided over the whole slow
core.  This proves that the prescribed formal standard activity is
safe, before the later actual activity is chosen.

Finally, Lemma~\ref{ext:regularity} applies to the Tiles family at old
rank \(r\): its ordinary and curvature failure loci are closed, of
codimensions at least \(2r-3\) and \(2r\).  The residual ordinary
adjoint is a nonzero skew-label witness of label rank \(s=2\) or
\(3\).  Fixing its label image and projective coefficients, its
equations on the free residual maps have rank \(s(r+c)\), and its
parameters cost at most
\(r\binom{s}{2}+s(3-s)-1\).  Thus residual ordinary failure has
codimension at least
\[
 \min_{2\le s\le3}\left\{s(r+c)-r\binom{s}{2}-s(3-s)+1\right\}
 =\min(r+2c-1,3c+1)\ge16>5.
\]
It too can be avoided simultaneously.  Every compression has old rank
\(r-1\).  To include all hyperplanes, we parametrize them by
\(\operatorname{Gr}_{r-1}(E)\), of dimension \(r-1\); together with
the five-dimensional slow core the joint parameter dimension is at most
\(5+(r-1)=r+4\).  For each fixed real hyperplane \(H\subset E\),
the restriction map
\[
 \Sym(E)^3\longrightarrow\Sym(H)^3,
 \qquad (A_\rho)_\rho\longmapsto(P_HA_\rho|_H)_\rho,
\]
is surjective: extend each selfadjoint operator on \(H\) by zero on
\(H^\perp\).  Lemma~\ref{ext:regularity} therefore applies on every
fiber with old rank \(r-1\).  Ordinary
failure costs \(2r-5\), and curvature-pair failure costs
\(2r-2\).  At \(r=12\) these are \(19>16\) and
\(22>16\); their excesses are \(r-9\) and \(r-6\),
respectively, and remain positive for every \(r\ge12\).
For fixed \(H\), the triples whose compression to \(H\) lies in a
failure locus of Lemma~\ref{ext:regularity} form the preimage of that
closed locus under the surjective restriction map.  The union over
\(H\in\operatorname{Gr}_{r-1}(E)\) is the projection of a closed set
along a compact Grassmannian.  It is therefore closed, of codimension
at least \((2r-2)-(r-1)=r-1\) for curvature and
\((2r-5)-(r-1)=r-4\) for the ordinary operator; both exceed five.
We apply the relative genericity principle to the full symmetric
triple and the residual maps, as in the proof of
Theorem~\ref{ext:exterior}, with base dimension at most five, and
avoid these closed loci, the full-rank failure loci above, and the
ordinary and incidence bad loci counted above.  All required
conditions then hold for the same parameters, relative to any collar
on which they already hold.  The finite-or-complete property is used
to select the compact activity homotopy before the normalized small
corrections.  These later corrections retain its open injection and
regularity margins; the finite-or-complete condition itself need not
be open under arbitrary perturbations.  This proves
Proposition~\ref{core:main}.

\section{The active block and the shared normal coordinate}
\label{global:active}

Theorem~\ref{hopf:main} provides the metric and free columns of the active
block.  In this section we prove the additional complete-class statement
needed on the core, without adding a coordinate.

\begin{lemma}[High homotopy groups of the orthogonal frame group]
For $D\ge2$, the group $\pi_i(\operatorname{SO}(D))$ is finite whenever
$i>2D-3$.
\end{lemma}
\begin{proof}
For $D=2$ the group is a circle and its higher homotopy groups vanish.
For the induction step we use the fiber bundle
$\operatorname{SO}(D-1)\to\operatorname{SO}(D)\to S^{D-1}$.
By Serre's finiteness theorem~\cite{Serre}, $\pi_i(S^{D-1})$ is finite for
$i>2D-3$.  This range lies above $2(D-1)-3$, so the left group in the
homotopy exact sequence is finite by induction.  The middle group is
an extension of subquotients of these two finite groups, hence finite.
\end{proof}

\begin{lemma}[Coordinate powers kill maps to a finite Postnikov range]
Let $X=(S^{2c-1})^k$, based at $(e_1,\ldots,e_1)$, and let $Y$ be a
path-connected space such that
$\pi_{j(2c-1)}(Y)$ is finite for $1\le j\le k$.
For every continuous map $F:X\to Y$ there is a positive integer $K$
such that $F\circ P_K$ is nullhomotopic, where $P_K$ is the product of
\[
 p_K:S^{2c-1}\to S^{2c-1},\qquad
 p_K(z)=\frac{(z_1^K,\ldots,z_c^K)}
               {(\sum_\alpha|z_\alpha|^{2K})^{1/2}}.
\]
\end{lemma}

\begin{proof}
The map $p_K$ is smooth, fixes $e_1$, and has degree $K^c$: the degree
is the number $K^c$ of inverse images of a
regular value with all coordinates nonzero under the corresponding
complex polynomial map, and every local sign is positive.  Moreover
$p_Kp_L=p_{KL}$.

Put $d=2c-1$.  The product CW structure of $X$ has cells only in
dimensions $0,d,2d,\ldots,kd$.  The based product map $P_K$ preserves
every skeleton and induces multiplication by $K^{cj}$ on each
$jd$-cell of the quotient $X^{(jd)}/X^{((j-1)d)}$.
We first homotope the map at the zero cell to a fixed base point of $Y$.
Suppose inductively that its restriction to $X^{((j-1)d)}$ is constant.
Then its restriction to $X^{(jd)}$ factors through a wedge of $jd$-spheres.
Choose $K_j$ divisible by the exponent of the finite group
$\pi_{jd}(Y)$.  After precomposition with $P_{K_j}$ all these sphere
classes vanish, so the restriction is nullhomotopic relative to the
lower skeleton.  By the homotopy extension property this homotopy extends
to $X$, and we obtain a representative constant on $X^{(jd)}$.
We repeat this for $j=1,\ldots,k$.  The final map is nullhomotopic on all of
$X$, and its class is that of $F\circ P_K$, with
$K=K_1\cdots K_k$.  Throughout, we track homotopies of maps on the whole
product; the complete class is not replaced by the classes on the
individual sphere factors.
\end{proof}

\begin{proposition}[Exact active free block with one surplus coordinate]
\label{global:compressed-active} Put $D=j_k+1$ and let the common
sphere size satisfy $c\ge D$.
There is an actual smooth map
\[
 b:(S^{2c-1})^k\longrightarrow\R^{j_k+1}
\]
with exact standard partial Gram and independent complete first and
symmetric second Hopf columns, whose complete column map
is homotopic through injections to the standard constant injection
$\R^{j_k}\hookrightarrow\R^{j_k+1}$.
All coordinate-subsphere restrictions are literal restrictions of this
one map.  The integer $K$ may depend on $c$.
\end{proposition}

\begin{proof}
Let $H$ be the actual free exact unit-Gram map from Theorem~\ref{hopf:main}.
The ordered $j_k$ free columns have a canonical oriented unit cofactor
normal in $\R^D$.  Applying Gram--Schmidt to the columns and appending
that normal, we obtain a smooth complete frame map
$F:X\to\operatorname{SO}(D)$.
Since $2c-1\ge2D-1>2D-3$, every homotopy group of
$\operatorname{SO}(D)$ in the cell dimensions of $X$ is finite.
The preceding lemma gives an integer $K$ with $F\circ P_K$ nullhomotopic.

The coordinate powers intertwine each Hopf flow with its $K$-fold
speedup.  Thus, for the standard generators $Y_i$,
\[
 Y_i(H\circ P_K)=K(Y_iH)\circ P_K,\qquad
 Y_iY_j(H\circ P_K)=K^2(Y_iY_jH)\circ P_K.
\]
Define $b=K^{-1}H\circ P_K$.  Its first columns are the
composed first columns of $H$, so its partial Gram is the identity.
Its second columns are $K$ times the composed second columns of $H$,
so the full columns remain independent.  Multiplying the second
column group by a path of positive scalars from $K$ to $1$ gives a
homotopy through injections from its complete column map to that of
$H$ composed with $P_K$.  Orthogonalization and its inverse are likewise
homotopies through injections.  The nullhomotopy of $F\circ P_K$
therefore supplies the required complete homotopy to the standard frame.
Continuous frame homotopies may be smoothed relative to endpoint
collars; by compactness and openness of injectivity the smoothing preserves
their rank.
\end{proof}

For $k=6$ the target dimension is $j_6+1=28$, so every common
sphere size $c\ge28$ lies in the required topological range.
The integer $K$ and all derivative bounds may
depend on this fixed sphere size; the assembly does not require a uniform
choice across different sphere sizes.

\begin{proposition}[One shared normal coordinate]\label{global:shared-normal}
Let the principal model have target $V_0\oplus\R e$ of dimension
$D_P$, and let its old free map $H(x)$ take values in $V_0$, of dimension
$D_P-1$.  Suppose that the complete old class can be realized in $V_0$ and
that all normal-frame realizations and their curvature equations hold in the
model target $V_0\oplus\R e$.
Let $b(y):X_A\to\R^{j_k+1}$ be the actual exact active-free map
in the standard complete class and let $\eta(y)$ be its unit cofactor
normal.  Then the normal-frame perturbation, periodic mixed inverse,
finite metric completion, phase protection and complete boundary class
can all be realized in the physical target
\[
                 V_0\oplus\R^{j_k+1},
\]
whose dimension is $D_P+j_k$, one less than the unshared sum.
\end{proposition}

\begin{proof}
Put $F_0(x,y)=(H(x),b(y))$ and define an isometric fiber map
\[
 \Phi_y:V_0\oplus\R e\longrightarrow
              V_0\oplus\R^{j_k+1},\qquad
 \Phi_y(v+t e)=(v,t\eta(y)).
\]
It fixes $V_0$, is independent of the old fast variable $x$, and
satisfies
\begin{equation}
 \langle\Phi u,\partial_i\Phi v\rangle=0.
 \label{global:phi-orthogonal}
\end{equation}
This follows from $\langle\eta,\partial_i\eta\rangle=0$.
Moreover, since $\eta$ is perpendicular to the complete active jet,
\begin{equation}
 \langle\partial_i\eta,b_j\rangle
       =-\langle\eta,b_{ij}\rangle=0.
 \label{global:eta-first}
\end{equation}
The active free-jet complement is a line, so
$\partial_i\eta$ belongs to the span of the complete active columns.
Together with \eqref{global:eta-first}, this shows that all nonconstant parts of $\Phi$ are
pure active second-column components.

Let $\nu=(\nu_1,\ldots,\nu_q)$ be the model horizontal frame,
let $a(y)$ be the activity, and set
\[
                Z=\Phi_y(\nu(x)a(y)).
\]
The model frame is perpendicular to $J_EH$.  Equations \eqref{global:phi-orthogonal}--\eqref{global:eta-first},
together with this orthogonality, show that $Z$ pairs to zero with every
first and pure second column of $F_0$.  Its mixed base second columns
are zero.  Consequently $D\Gamma_{F_0}Z=0$ in every metric row.
For an old derivative $\partial_\alpha$ and an active derivative
$\partial_i$,
\[
 \partial_\alpha Z=\Phi(\partial_\alpha\nu\,a),\qquad
 \partial_iZ=\Phi(\nu\,\partial_i a)
                       +(\partial_i\Phi)(\nu a).
\]
The second summand is perpendicular to the image of $\Phi$, while the
first gives the original horizontal-frame pairing.  Hence
$\Gamma(Z)_{\alpha i}=0$, as in the unshared construction.
The pure active quadratic row changes, but the active free pairing
inverse cancels it in the second-order correction.

For a model residual normal field $v(x,y)$ we use the physical field
$\widehat v=\Phi_yv$.  It is orthogonal to the complete jet of $F_0$,
since $\Phi$ identifies the model old free-normal bundle with the
orthogonal complement of the old and active pure complete-column blocks.  Its old derivatives have no
$\partial_\alpha\Phi$ term, and \eqref{global:phi-orthogonal} cancels every new term in the
mixed quadratic cross expression.  Thus
\[
 \begin{split}
 \sigma(Z,\widehat v)_{\alpha i}
   &=\langle\partial_\alpha(\nu a),\partial_i v\rangle
      +\langle\nu\partial_i a,\partial_\alpha v\rangle\\
   &=\partial_i\langle\partial_\alpha\nu\,a,v\rangle
        -2\langle U(\partial_\alpha,\partial_i a),v\rangle.
 \end{split}
\]
This is the mixed recurrence used in
Proposition~\ref{global:finite-completion}, so the periodic operator
$B^*v+d_Af$ applies to the same model coefficient bundle.
Its unknowns may depend on active variables; \eqref{global:phi-orthogonal} still cancels their
new frame-derivative terms.

At every higher step we change $W_{r-1}$ only by such a field $\widehat v$.
The subsequent correction $W_r$ may lie in the direct sum of the old
and active complete-column spans, where its prescribed first and
second pairings are solvable by independent algebraic inverses.
It need not lie in the image of $\Phi$.  All its effects are included in
the next known error coefficient,
whereas the freedom used to cancel that coefficient is again a field
$\widehat v$. Thus the induction constructs all the finite coefficients
required in Proposition~\ref{global:finite-completion}.

For the phase calculation, the extra term
$(\partial_i\Phi)(\partial_\alpha\nu\,a)$ in a mixed second
column belongs to the complete active-column span by \eqref{global:eta-first}.  It need
not belong to the smaller second-column span of the selected active
hyperplane, so we do not eliminate using only those columns.
Instead we project onto the image under $\Phi$ of the model old normal
bundle.  This kills every complete active column and leaves
$\Phi U(\operatorname{Id}_E\otimes d_Aa)$ after eliminating old
components.  Its protected injectivity proves independence of the
actual mixed columns together with the pure columns.  It also allows a
formal homotopy multiplying all the extra active components by a scalar
from one to zero, while the projected mixed map is held fixed.  Thus all
the original phase margins and protected complete classes persist.
Theorem~\ref{foundation:polynomial-repair} applies in the resulting
target, whose dimension still exceeds $s_n+1$.

Finally we use the full orthogonal frame homotopy of $b$, including
$\eta$, to the standard frame, and carry $\Phi$ along this homotopy.
Throughout it the active complete columns are orthogonal to the image
of the model normal bundle.  At the standard endpoint $\Phi$ is one
fixed isometric inclusion, so the slow complete boundary injection
$U_0\kappa_v\oplus A_+$ of \eqref{global:source-boundary} is
obtained in the physical target.
The complete source transports of Proposition~\ref{global:source-transports}
and the relative hyperplane fill therefore
apply with no new class assumption.  This proves the proposition.
\end{proof}

\section{Protected activity, collars, and actual normal frames}
\label{global:collar}

In this section we select the protected activity, join the core and
exterior tensors along a collar, and realize the formal normal frame by
an actual horizontal frame.  The two tensor constructions have
different base dimensions.  The exterior tensor is chosen over an
$n$-dimensional slow base, and the tensor on the core over $P$, whose
dimension is at most five.  Once the slow choices are made, they are
pulled back to the whole Hopf source.  General position is never
applied as though this larger source had dimension five.

\subsection{Selecting the activity before perturbing the tensor}

On the prepared core let $A=K\oplus B_0$ be the rank-five
subbundle of the trivial active bundle $\varepsilon^6$.  The core
construction gives a tensor $T$ with a safe standard injection on
$Q^+\otimes A$, where $Q^+=Q\oplus\varepsilon$.
For each real four-plane $Z\subset\R^7$, its bad five-plane fiber
through $Z$ is either finite or the whole projective plane of
five-planes containing $Z$.

\begin{lemma}[Protected activity]
\label{global:protected-activity}
There is a partial immersion
$a_0$ from the six active Hopf factors to $\R^7$, independent
of the old fast variables, and a formal derivative homotopy
\[
 F_s:\R^6\longrightarrow\R^7,
 \qquad F_0=I,\quad F_1=d_Aa_0,
\]
such that $T$ is injective on $Q^+\otimes F_s(A)$ for every core
point, active point, and $s\in[0,1]$.  The activity and its formal
class extend over the exterior relative to an inner collar on which
they are unchanged.
\end{lemma}
\begin{proof}
Consider the injective linear maps $F:\R^6\to\R^7$
for which $T|_{Q^+\otimes F(A)}$ is injective.  This open relation
contains $I$; we show that it is ample.  Fix the derivative on a
principal hyperplane $C\subset\R^6$.  If $C=A$, the protected image is
fixed, and the immersion condition excludes an affine subspace of
codimension two.  Otherwise $Z=F(A\cap C)$ has dimension four.  A
nonempty admissible slice cannot have a whole bad fiber through $Z$,
since its existing safe five-plane belongs to that fiber; hence the bad
fiber is finite.  Each bad five-plane excludes an affine five-plane in
the seven-dimensional free derivative variable, and immersion excludes
at most one further affine subspace of codimension two.  The complement
is connected and its convex hull is the whole space.  If a principal
hyperplane of the full source contains all active directions, the
relation imposes no varying condition in that slice.  Hence the
relation is ample.

Apply Theorem~\ref{global:ample} with the core variables as parameters.
The resulting activity and homotopy have a positive compact
injection margin.  Pull them radially to an inner collar.  Extend
the underlying map by a cutoff, and extend its formal derivative by
running $F_s$ backwards to $I$ on a larger collar.  The ordinary
partial-immersion relation is open and ample, so its relative
realization gives the exterior extension.  Later perturbations of the
activity may be taken arbitrarily small in full $C^1$; straight-line
interpolation of their derivatives adds a short protected homotopy.
\end{proof}

The finite-or-complete fiber property need not be open, and it is used
only in this lemma.  Subsequent tensor perturbations preserve the
compact family of injective restrictions already selected.

\subsection{Normalized positive collar scaling}

\begin{lemma}[Collar compatibility in the counted complement]
\label{global:normalized-collar}
Suppose the algebraic tensor families on the core and the exterior have
the ordinary, selfadjoint, and curvature regularities and the relative
rank-avoidance properties proved in the preceding sections.  With
$r=M+1$, $c=5$, and $C_0=10=c+5$, they determine compatible
curvature-prescribed tensors that coincide on a protected collar and
retain the activity family of
Lemma~\ref{global:protected-activity}.  No additional target
coordinate is needed.
\end{lemma}
\begin{proof}
The counted normal bundle of the whole core has rank $5r+5$.  Choose
its four top copies of $Q^+$; their complement $V_Q$ has rank $r+5$.
On the boundary $Q^+=E_v^+\oplus vK$, so the normal bundle splits
as
\[
 (E_v^+)^4\oplus V_0\oplus V_Q,\qquad V_0=(vK)^4.
\]
Extend the four top copies of $E_v^+$ to the exterior.  Their
rank-failure codimension is $M+11>n=M+5$, so relative general
position supplies the extension, and polar normalization makes it
isometric.  Let $V_E$ denote its orthogonal complement.
On the boundary
\[
 V_E=V_0\oplus V_Q,\qquad
 \rank V_E=4+(r+5)=M+10.
\]
The summand $V_0$ is used only on the collar; we do not extend it
globally.

Compress the universally flat selfadjoint top array of the whole core
to $E_v^+$.  Its omitted rows give a map $D_0$ to $V_0$, and its
retained top array is denoted by $S^E$.  Orthogonality and the two flat
identities give $\Omega(D_0)=0$.  The total residual on the collar
is $D_{\rm full}=D_0\oplus D_Q$.  Its kernel is the restriction of
the kernel on the whole core, so the required weak-label bound
persists.  Since compression is linear in the symmetric operators,
$S^E=S(A^E)$ with $A^E_\rho=P_{E_v^+}A_\rho|_{E_v^+}$, a triple of
rank $r-1=M$.  By item~(5) of Proposition~\ref{core:main} this
compression avoids the ordinary and curvature failure loci of
Lemma~\ref{ext:regularity}.  By that lemma the ordinary operator with
residual $D_{\rm full}$ is onto, and $D\Phi_{S^E}$ is onto.  Thus
$(A^E,D_{\rm full})$ is good, in the sense of
Theorem~\ref{ext:exterior}, on an open collar.  Apply that theorem to
this $V_E$-valued residual and its top arrays, with $X_0$ a closed
collar inside the open one.  The resulting exterior family coincides
with $(A^E,D_{\rm full})$ near $X_0$.

Choose a slow cutoff $\eta$, equal to zero on the inner collar and to
one on a larger collar, and a small positive scalar $\delta$.  On the
collar use the physical residual
\[
 \delta^{\eta}D_0\oplus\delta D_Q;
\]
outside use $\delta D_{\rm full}$.  The two formulas agree where
$\eta=1$.  Normalize by the bundle automorphism that acts on the collar
as the identity on the top copies, as $\delta^{-\eta}$ on $V_0$, and as
$\delta^{-1}$ on $V_Q$, and outside as $\delta^{-1}$ on
$V_E$.  The normalized residual is then the fixed good residual
$D_{\rm full}$ everywhere.  Since both physical scales are positive,
the kernel is not enlarged.

First apply the selfadjoint top inverse on the whole core to remove
its $O(\delta^2)$ last-last flatness error.  The resulting changes
in its compressed top rows and omitted rows are $O(\delta^2)$.  Extend
them radially, and insert the change of the omitted rows as
$\delta^{\eta}\zeta\Delta D_0$, where $\zeta$ becomes zero
only after $\eta=1$.  Its normalized size is $O(\delta^2)$.
The change in the collar flatness equation is still
$O(\delta^2)$: the corrected omitted rows have alternating Gram
$O(\delta^2)$, and their rescaling multiplies that Gram by the factor
$\delta^{2\eta}-1$, whose absolute value is at most one.
The exterior selfadjoint inverse removes the remaining error and
vanishes on the protected inner band.

Hence the normalized correction tends to zero.  Choose $\delta$
after the protected compact activity family has been fixed; then its
positive injection margin, all ordinary regularities, and the
exterior weak bound survive.  In any prescribed finite norm the
additional cutoff losses are
$O(\delta^2|\log\delta|^a)$ and also tend to zero.

Transport the target data through the free homotopy of the old map,
and fix this positive $\delta$.  Multiply the flat tensor by $\lambda$
and solve the prescribed connection-curvature equation at size
$\lambda^{-2}$ with the full curvature inverse, first on
$Q^+$ and then on the exterior relative to the protected collar.
Rescaling back gives the required actual curvature.  For
$\lambda$ sufficiently large every normalized open margin is
preserved.  The corrections are small homotopies and preserve the
collar class.  The construction introduces neither an extra top copy
nor a separately extended $V_0$.
\end{proof}

\subsection{The fixed-base horizontal step}
\label{fr:fixed-base}

Let $X$ be the compact old source, $E\subset TX$ its integrable
coefficient distribution of rank $m$, and $H$ the old $E$-free map.
We may assume that $H$, $E$, and all data below are defined on an open
manifold $X'\supset X$.  Put $V=(\operatorname{im}J_EH)^\perp$, with
the target metric and the normal connection along $E$,
\[
 \nabla_uw=P_V(\partial_uw)\qquad(u\in E,\ w\in\Gamma(V)).
\]
It is a metric partial connection along $E$, with leafwise curvature
$R^V(u,u')=[\nabla_u,\nabla_{u'}]-\nabla_{[u,u']}$.

\emph{Microextension.}  Let $Y=X'\times\R$, with projection
$\mathrm{pr}$ to $X'$ and coordinate $t$.  Put
$E^+=(d\,\mathrm{pr})^{-1}(E)=E\oplus\R\partial_t$, an integrable
distribution of rank $m+1$, and pull $V$ and $\nabla$ back by
$\mathrm{pr}$.  Then $\nabla$ is a metric partial connection along $E^+$,
$\nabla_{\partial_t}=\partial_t$ in pulled-back frames, and
$R^V(\partial_t,\cdot)=0$.  In a foliated chart we use leaf coordinates
$\sigma=(\sigma^0,\ldots,\sigma^m)$, $\sigma^0=t$, spanning $E^+$, and
transverse coordinates $z$.  Greek indices run over leaf coordinates.
Multi-indices $I,J,K,L$ run over \emph{all} chart coordinates, and
$I+i$ raises the $i$-th entry by one.

\emph{Frames.}  A frame is a section $\nu$ of the Stiefel bundle
$\mathrm{St}(V)\to Y$ of orthonormal seven-frames, viewed as an isometry
$\nu:\R^7\to V$.  For $B_1,B_2\in\Hom(\R^7,V_p)$ let
$B_1^*B_2\in\End(\R^7)$ be the matrix
$(\langle B_1\epsilon_a,B_2\epsilon_b\rangle)$.  Put
$W_\nu=V\ominus\nu(\R^7)$ and, for $u\in E^+$,
\[
 \Theta(\nu)(u)=\nu^*\nabla_u\nu,\qquad
 U(\nu)_u=P_{W_\nu}\nabla_u\nu\in\Hom(\R^7,W_\nu).
\]
Thus $\Theta(\nu)_{ab}=\theta_{ab}=\langle\nu_a,\nabla\nu_b\rangle$, and
$\nabla_u\nu=\nu\,\Theta(\nu)(u)+U(\nu)_u$.  The frame is horizontal
along $E$ exactly when $\Theta(\nu)|_E=0$.

\emph{Pointwise algebra.}  For a frame $\nu$ at $p$ and
$T\in\Hom(E^+_p\otimes\R^7,W_\nu)$ write
$T_u=T(u\otimes\cdot)$ and $T_a=T(\cdot\otimes\epsilon_a)$.  Identify
$\Lambda^2\R^7$ with $\mathfrak{so}(7)$.  The ordinary operator
and the alternating Gram are, as after \eqref{ext:graph}
but over $E^+$,
\[
 \mathcal L_T:\Hom(\R^7,W_\nu)\to (E^+_p)^*\otimes\mathfrak{so}(7),
 \quad \mathcal L_T(v)(u)=T_u^*v-v^*T_u,
 \qquad
 \Omega(T)(u,u')=T_u^*T_{u'}-T_{u'}^*T_u ,
\]
so that $\mathcal L_T(v)_{ab}=T_a^*v_b-T_b^*v_a$ and
$\Omega(T)_{ab}=T_a^*T_b-T_b^*T_a$.  Call $T$ \emph{regular} if
$\mathcal L_T$ is onto, and then put
$R_T=\mathcal L_T^*(\mathcal L_T\mathcal L_T^*)^{-1}$.  It depends
smoothly on $T$ in the open regular set.  The pair $(\nu,T)$ is
\emph{compatible} if $\Omega(T)+\nu^*R^V_p\nu=0$ on $\Lambda^2E^+_p$.

Let $\mathcal P\to X'$ be the bundle of pairs $(\nu,T)$ as above, with
$E^+_x=E_x\oplus\R\partial_t$.  Pull it back to $Y$.  Let $G_x$ be
the group of $g\in GL(E^+_x)$ with $g(u)-u\in\R\partial_t$ for
$u\in E_x$ and $g(\partial_t)\in\R^\times\partial_t$.  It acts by
$(\nu,T)\mapsto(\nu,T\circ(g\otimes\Id))$.  An open set
$\mathcal O\subset\mathcal P$ is \emph{admissible} if it consists of
regular pairs and is $G$-invariant.  The following identities hold for
every $g\in GL(E^+_x)$:
\[
 \mathcal L_{T\circ(g\otimes\Id)}(v)(u)=\mathcal L_T(v)(gu),\qquad
 \ker(T\circ(g\otimes\Id))=(g^{-1}\otimes\Id)\ker T.
\]
Hence regularity, the weak-label bound for $\ker T$, and injectivity of
$T$ on $E^+\otimes\Pi$ for $\Pi$ in a prescribed compact family are
$G$-invariant.  These are the ordinary surjectivity, weak-label, and
whole-core protected injection conditions on $Q^+\otimes F_s(A)$ of
Lemma~\ref{global:protected-activity}.

\begin{lemma}[Linearization]\label{fr:linearization}
Let $\nu$ be a frame and $w\in\Gamma(\Hom(\R^7,W_\nu))$, a vertical
tangent field of $\mathrm{St}(V)$ along $\nu$.  Then
\[
 (D\Theta)_\nu(w)=-\mathcal L_{U(\nu)}(w).
\]
This expression contains no derivative of $w$.  Consequently, wherever
$U(\nu)$ is regular,
\[
 M_\nu(g)=-R_{U(\nu)}(g)\qquad(g\in\Gamma((E^+)^*\otimes\mathfrak{so}(7)))
\]
is a right inverse of $(D\Theta)_\nu$.  It is of order zero in $g$, has
values in $\Gamma(\nu^*T^{\mathrm{vert}}\mathrm{St}(V))$, and has
coefficients depending smoothly on the $1$-jet of $\nu$.
\end{lemma}
\begin{proof}
Since $\nu^*w=0$, the curve
$\nu_s=(\nu+sw)(1+s^2w^*w)^{-1/2}$ consists of frames and has velocity
$w$.  Hence
$(D\Theta)_\nu(w)(u)=w^*\nabla_u\nu+\nu^*\nabla_uw$.  As $\nu^*w\equiv0$
and $\nabla$ is metric, $\nu^*\nabla_uw=-(\nabla_u\nu)^*w$.  As $w$ takes
values in $W_\nu$, only $U(\nu)_u$ contributes to either term.  The
result is $w^*U(\nu)_u-U(\nu)_u^*w=-\mathcal L_{U(\nu)}(w)(u)$.
\end{proof}

For a section $\nu$ of $\Hom(\R^7,V)$, not necessarily a frame,
define $\Theta(\nu)(u)=\nu^*\nabla_u\nu\in\End(\R^7)$ and
\[
 \Psi(\nu)(u,u')=(\nabla_{u'}\nu)^*\nabla_u\nu
                -(\nabla_u\nu)^*\nabla_{u'}\nu-\nu^*R^V(u,u')\nu .
\]
Let $d_{E^+}$ denote the leafwise exterior derivative.

\begin{lemma}[Compatibility identities]\label{fr:compat}
For every section $\nu$ of $\Hom(\R^7,V)$,
\[
 \Psi(\nu)=-d_{E^+}\Theta(\nu),\qquad d_{E^+}\Psi(\nu)=0,\qquad
 \Theta(\nu)+\Theta(\nu)^*=d_{E^+}(\nu^*\nu).
\]
At a point where $\nu$ is a frame and $\Theta(\nu)=0$, one has
$\nabla\nu=U(\nu)$ and $\Psi(\nu)=-(\Omega(U(\nu))+\nu^*R^V\nu)$.
\end{lemma}
\begin{proof}
In leaf coordinates write $\Theta_\alpha=\Theta(\nu)(\partial_\alpha)$
and $\Psi_{\alpha\beta}=\Psi(\nu)(\partial_\alpha,\partial_\beta)$.
Since $\nabla$ is metric,
$\partial_\beta\Theta_\alpha=(\nabla_\beta\nu)^*\nabla_\alpha\nu
+\nu^*\nabla_\beta\nabla_\alpha\nu$.  Antisymmetrizing and using
$[\nabla_\alpha,\nabla_\beta]=R^V(\partial_\alpha,\partial_\beta)$ gives
$\partial_\beta\Theta_\alpha-\partial_\alpha\Theta_\beta=\Psi_{\alpha\beta}$,
which is the first identity.  The second follows from $d_{E^+}^2=0$, and
the third from
$\partial_\alpha(\nu^*\nu)=(\nabla_\alpha\nu)^*\nu+\nu^*\nabla_\alpha\nu$.
The last assertion follows from $\nabla_u\nu=\nu\Theta(u)+U(\nu)_u$.
\end{proof}

In particular, a horizontal frame on $Y$ satisfies the
connection-curvature equation $\Omega(U(\nu))+\nu^*R^V\nu=0$ on
$\Lambda^2E^+$.

\emph{Jet relations.}  Let $\mathcal O$ be admissible, and let
$A^1\subset J^1(\mathrm{St}(V))$ be the open set of $1$-jets whose pair
$(\nu,U(\nu))$ lies in $\mathcal O$.  For $k\ge0$ let
$Z_k\subset J^{k+1}(\mathrm{St}(V))$ be the set of $(k+1)$-jets at points
$p\in Y$ that lie over $A^1$ and satisfy
\[
 j^k_p\Theta=0\quad\text{and}\quad j^k_p\Psi=0 .
\]
This is well defined because $\Theta$ and $\Psi$ are of first order.  A
point of $Z_0$ is a compatible pair $(\nu,T)\in\mathcal O$, together with
the leaf derivatives $\nabla_u\nu=T_u$ and arbitrary transverse first
derivatives.  For $\alpha\ge1$ put
\[
 \mathcal R^\alpha=\{\,j^{\alpha+1}_p\nu:\ j^\alpha_p\Theta(\nu)=0,\
 j^1_p\nu\in A^1\,\}.
\]
Then $Z_\alpha\subset\mathcal R^\alpha$.  The $1$-jet projection of
$\mathcal R^\alpha$ lies in $Z_0$, since $\Psi=-d_{E^+}\Theta$ is
determined by $j^1\Theta$.

\begin{lemma}[Prolongation]\label{fr:prolong}
For every $k\ge1$ the projection $Z_k\to Z_{k-1}$ is onto.  Its fibres are
affine subspaces, of constant dimension, of the fibres of
$J^{k+1}\to J^k$, and it has a smooth section.  Consequently every
continuous section of $Z_0$ over a subset $S\subset Y$ lifts to a
continuous section of $Z_\alpha$ for every $\alpha\ge1$.  If such a lift
is prescribed over $S\cap N$, where $N$ is a neighborhood of a closed set
$C$, then the lift may be chosen to agree with it near $C$.
\end{lemma}
\begin{proof}
Fix $p$ and a $k$-jet $j\in Z_{k-1}$ at $p$.  Use a foliated chart and an
orthonormal frame of $V$ near $p$.  Sections of
$\Hom(\R^7,V)$ become matrix-valued maps, and
$\nabla_\alpha=\partial_\alpha+A_\alpha$ with $A_\alpha$ skew.  A
$(k+1)$-jet with $k$-jet $j$ is given by its top coefficients
$\hat\nu_I=\partial^I\nu(p)$, $|I|=k+1$.  Indexing by multi-indices
records the symmetry of mixed partial derivatives, and every array
$(\hat\nu_I)$ is realized by a polynomial map.  The jets of sections of
$\mathrm{St}(V)$ are those with $\partial^I(\nu^*\nu)(p)=0$ for
$|I|=k+1$.  Let $\nu=\nu(p)$, $T=U(\nu)(p)$, $W=W_\nu$, all determined by
$j$, and decompose
\[
 \hat\nu_I=\nu\,\omega_I+w_I,\qquad
 \omega_I\in\End(\R^7),\quad w_I\in\Hom(\R^7,W).
\]

Since $k+1\ge2$, the chain rule shows that the coefficients of order
$k+1$ enter linearly in $\partial^I$ of a zero-order expression with
$|I|=k+1$, and in $\partial^J$ of a first-order expression with
$|J|=k$.  Since $\Theta(p)=0$, we have $\nabla\nu(p)=T$.  Since
$\nu^*\nu=1$ and $\nu^*w_I=0=T_u^*\nu$, one obtains, on all matrix jets
with $k$-jet $j$,
\begin{align}
 \partial^I(\nu^*\nu)&=\omega_I+\omega_I^*+c_I, \tag{i}\\
 \partial^J\Theta_\alpha&=\omega_{J+\alpha}+e_{J,\alpha}, \tag{ii}\\
 \partial^K\Psi_{\alpha\beta}&=
   \mathcal L_T(w_{K+\alpha})(\partial_\beta)
  -\mathcal L_T(w_{K+\beta})(\partial_\alpha)+\psi_{K,\alpha\beta},
 \tag{iii}
\end{align}
for $|I|=k+1$ and $|J|=|K|=k$.  Here $c_I,e_{J,\alpha},\psi_{K,\alpha\beta}$
are the values at the jet with $k$-jet $j$ and $\hat\nu=0$, so they
depend only on $j$.  In (iii) the linear terms are
$T_{\partial_\beta}^*\hat\nu_{K+\alpha}-\hat\nu_{K+\alpha}^*T_{\partial_\beta}
-(\alpha\leftrightarrow\beta)$, and the parts $\nu\omega$ drop out
because $T^*\nu=0$.  Since $j\in Z_{k-1}$, a jet over $j$ lies in $Z_k$
exactly when the right sides of (i)--(iii) vanish.

\emph{The $\omega$-system.}  By the third identity of
Lemma~\ref{fr:compat},
$\partial^J\Theta_\alpha+(\partial^J\Theta_\alpha)^*
=\partial^{J+\alpha}(\nu^*\nu)$ on all matrix jets.  So the symmetric part
of (ii) is (i) for $I=J+\alpha$.  Suppose $I$ contains the leaf indices
$\alpha\ne\beta$, and put $L=I-\alpha-\beta$.  The two equations (ii)
indexed by $(L+\beta,\alpha)$ and $(L+\alpha,\beta)$ prescribe the same
$\omega_I$.  By the first identity of Lemma~\ref{fr:compat}, the
difference of their constant terms is
\[
 e_{L+\beta,\alpha}-e_{L+\alpha,\beta}
 =\partial^{L+\beta}\Theta_\alpha-\partial^{L+\alpha}\Theta_\beta
 =\partial^L\Psi_{\alpha\beta},
\]
a function of $j$ since $|L|=k-1$.  It vanishes because
$j\in Z_{k-1}$.  Hence (i) and (ii) determine $\omega_I$ uniquely and
consistently when $I$ contains a leaf index.  When $I$ contains no leaf
index they prescribe its symmetric part and leave its skew part free.
They do not involve $w$.

\emph{The $w$-system.}  Let $\xi=(\xi^\alpha,\xi^\mu)$ be polynomial
variables dual to the chart coordinates, and let $d_\xi$ be the
exterior derivative in the leaf variables $\xi^\alpha$ alone.  Identify
an array $(\tau_I)_{|I|=d}$ of leaf $q$-covectors with values in
$\mathfrak{so}(7)$ with the homogeneous polynomial leaf $q$-form
$\tau=\sum_I\tau_I\,\xi^I/I!$.  Then
\[
 (d_\xi\tau)_K(\partial_\alpha,\partial_\beta)
   =\tau_{K+\alpha}(\partial_\beta)-\tau_{K+\beta}(\partial_\alpha)
 \quad(q=1),\qquad
 (d_\xi\tau)_{K'}(\partial_\alpha,\partial_\beta,\partial_\gamma)
   =\sum_{\rm cyc}\tau_{K'+\gamma}(\partial_\alpha,\partial_\beta)
 \quad(q=2).
\]
Put $\Lambda(w)=\sum_{|I|=k+1}\mathcal L_T(w_I)\,\xi^I/I!$ and
$\psi=\sum_{|K|=k}\psi_K\,\xi^K/K!$, where
$\psi_K(\partial_\alpha,\partial_\beta)=\psi_{K,\alpha\beta}$.  The
vanishing of (iii) is then the single equation
\begin{equation}\label{fr:w-system}
 d_\xi\Lambda(w)=-\psi .
\end{equation}
All relations between the equations (iii) for different
$(K,\alpha,\beta)$ are contained in this form.

The right side is closed.  Indeed, by Lemma~\ref{fr:compat},
$\sum_{\rm cyc}\partial_\gamma\Psi_{\alpha\beta}=0$ for every
matrix-valued map.  Hence
$\sum_{\rm cyc}\partial^{K'+\gamma}\Psi_{\alpha\beta}$, $|K'|=k-1$,
vanishes at every $(k+1)$-jet of matrix maps.  Evaluating at the jet
with $k$-jet $j$ and $\hat\nu=0$ gives
\begin{equation}\label{fr:closed}
 d_\xi\psi=0 .
\end{equation}

Let $\rho=\sum_\alpha\xi^\alpha\partial_{\xi^\alpha}$.  On leaf
$q$-forms whose coefficients have degree $i$ in $\xi^\alpha$ and
arbitrary degree in $\xi^\mu$, the operator
$d_\xi\iota_\rho+\iota_\rho d_\xi$ acts as multiplication by $i+q$.  Both
$d_\xi$ and $\iota_\rho$ preserve $i+q$.  For $q\ge1$ put
$h\tau=\sum_i(i+q)^{-1}\iota_\rho\tau^{(i)}$, where $\tau^{(i)}$ is the
part of degree $i$ in $\xi^\alpha$.  Then $d_\xi h+hd_\xi=\Id$ on forms
of positive degree, and $h$ raises the total degree by one.  By
\eqref{fr:closed}, $\kappa=-h\psi$ is a homogeneous polynomial leaf
$1$-form of degree $k+1$ with $d_\xi\kappa=-\psi$.  Put
$w_I=R_T(\kappa_I)$.  Then $\mathcal L_T(w_I)=\kappa_I$, so
$\Lambda(w)=\kappa$ and \eqref{fr:w-system} holds.  Only the
surjectivity of $\mathcal L_T$ is used.

\emph{Structure of the fibres.}  The data above define a jet
$s_k(j)\in Z_k$ over $j$.  For $\omega_I$ with no leaf index take the
symmetric solution $-c_I/2$.  Since $c,e,\psi$ are polynomial in $j$ and
$R_T$ is smooth on regular tensors, $s_k$ is smooth.  The fibre over $j$
is $s_k(j)$ plus a linear space, which is the sum of two parts:
\begin{itemize}
\item the $\omega$ with $\omega_I+\omega_I^*=0$ for all $I$ and
  $\omega_I=0$ when $I$ has a leaf index;
\item the kernel of $w\mapsto d_\xi\Lambda(w)$.
\end{itemize}
The latter map is onto the space of closed polynomial leaf $2$-forms of
degree $k$, by the argument just given.  That space does not depend on
$j$, so the dimension of the fibre is constant.  For the last assertions
lift inductively with $s_k$.  To obtain the relative statement, replace
the lift at each stage by the fibrewise affine combination
$\phi\,\hat s+(1-\phi)\,s_k$, where $\hat s$ is the prescribed lift and
$\phi$ is a cutoff equal to one near $C$; the neighborhoods shrink
finitely many times.
\end{proof}

\begin{remark}\label{fr:vertical}
The unknown is a section over the fixed base $Y$; neither $H$ nor
$(V,\nabla)$ is varied.  Hence the top coefficients of a jet of order
$k+1$ range over an affine space modelled on
$\Sym^{k+1}T^*_pY\otimes T^{\rm vert}_\nu$, where
\[
 T^{\rm vert}_\nu=T_\nu\mathrm{St}(V_p)
 =\nu\cdot\mathfrak{so}(7)\oplus\Hom(\R^7,W_\nu).
\]
The first summand consists of the internal rotations, on which
$\theta|_{\mathrm{Vert}}$ is the identity of $\mathfrak{so}(7)$.  The
second consists of the normal variations, on which the contraction of
$d\theta$ with the leaf derivative is $\mathcal L_T$.  At top order the
two systems decouple.  The compatibility of the $\omega$-system is the
previous-order condition $\partial^L\Psi=0$; this is why $\Psi$ is
included in $Z_k$.  The compatibility of the $w$-system is
\eqref{fr:closed}.  No ordering of the multi-indices is used.  The base
and transverse coordinates enter only through the constants
$c,e,\psi$, which depend on lower jets.
\end{remark}

\begin{lemma}[Horizontal realization on the counted microextension]
\label{global:horizontal}
Let $\mathcal O\subset\mathcal P$ be admissible.  Let $(\nu^\circ,T^\circ)$
be a continuous section over $X'$ of compatible pairs with values in
$\mathcal O$, that is, a formal orthonormal seven-frame in $V$ on the
microextension, satisfying its connection-curvature equation, with
$\mathcal L_{T^\circ}$ onto.  Then there is a smooth frame $\nu$ on a
neighborhood of $X\times0$ in $Y$ with the following properties:
\begin{itemize}
\item $\Theta(\nu)=0$ and $(\nu,U(\nu))\in\mathcal O$;
\item $(\nu,U(\nu))|_{X\times0}$ is homotopic to
  $(\nu^\circ,T^\circ)|_X$ through continuous sections of compatible
  pairs in $\mathcal O$;
\item the frame $\nu_0=\nu|_{X\times0}$ is horizontal along $E$, with
  $U(\nu_0)=U(\nu)|_E$;
\item the old map $H$ is unchanged.
\end{itemize}
Relative version: let $C\subset X$ be closed, and let $\nu'$ be a
horizontal frame near $C\times0$ with $(\nu',U(\nu'))\in\mathcal O$ and
$(\nu^\circ,T^\circ)=(\nu',U(\nu'))|_{t=0}$ near $C$.  Then one may take
$\nu=\nu'$ near $C\times0$, with the homotopy constant near $C$.
\end{lemma}

Thus every open $G$-invariant condition imposed on the whole extended
domain holds for the actual frame.  This includes the protected family
of Lemma~\ref{global:protected-activity}.  The actual tensor
$U(\nu_0)$ is joined to the formal one within $\mathcal O$, but need not
coincide with it.

\begin{proof}
\emph{Infinitesimal inversion.}  Take the fibration
$\mathfrak X=\mathrm{St}(V)\to Y$, the vector bundle
$(E^+)^*\otimes\mathfrak{so}(7)$, and the first-order operator $\Theta$.
It is $\mathfrak{so}(7)$-valued on frames by Lemma~\ref{fr:compat}.  By
Lemma~\ref{fr:linearization}, $\Theta$ is infinitesimally invertible
over the open set $A^1$, with order $r=1$, inversion of order $s=0$,
and defect $d=1$.  Fix $\alpha\ge\max\{d+s,2r+2s\}=2$.  By
\cite[Theorem~2.12]{BD}, which is \cite[pp.~119--120]{Gromov1986},
the sheaf $\Phi$ over $Y$ of germs of smooth $A^1$-regular solutions of
$\Theta(\nu)=0$ is microflexible.  Moreover, the jet map
$J^{\alpha+1}$ from $\Phi$ to the sheaf of continuous sections of
$\mathcal R^\alpha$ is a local weak homotopy equivalence.

\emph{Sharp motion.}  Let $\delta(x,t)=(x,\varphi(x,t))$ with
$\partial_t\varphi\ne0$ be a local diffeomorphism.  These maps form the
fibre-preserving pseudogroup of \cite[Example~2.8(1)]{BD}, which sharply
moves $X'\times0$.  Since $\mathrm{pr}\circ\delta=\mathrm{pr}$, $\delta$
preserves $\mathrm{St}(V)$, the pulled-back connection, and
$E^+=(d\,\mathrm{pr})^{-1}E$.  Hence $\nu\circ\delta$ is a frame, with
\[
 \Theta(\nu\circ\delta)_p(u)=\Theta(\nu)_{\delta(p)}(d\delta_pu),\qquad
 U(\nu\circ\delta)_p=U(\nu)_{\delta(p)}\circ(d\delta_p\otimes\Id).
\]
On $E^+$, $d\delta_p$ is the element
$u\mapsto u+u(\varphi)\partial_t$,
$\partial_t\mapsto\partial_t\varphi\,\partial_t$ of $G_x$.  Since
$\mathcal O$ is pulled back from $X'$ and $G$-invariant, $\Phi$ is
invariant.  By \cite[Theorem~2.7]{BD} (\cite[p.~78]{Gromov1986}),
$\Phi_0=\Phi|_{X'\times0}$ is flexible.

\emph{Restriction to $t=0$.}  Let $\Phi_\flat$ be the sheaf over $X'$ of
continuous sections of $\mathcal R^\alpha|_{X'\times0}$.  It is flexible,
being a sheaf of sections of a subset of a fibre bundle.  All the
structures are invariant under the translations $\tau_c$ in $t$.  So
restriction from germs along $X'\times0$ of sections of
$\mathcal R^\alpha$ to $\Phi_\flat$ is a homotopy equivalence over every
open set: its inverse is the $t$-invariant extension, and the
contraction is $s\mapsto\tau_{(1-\lambda)t}\,s(x,\lambda t)$.  The
stalks of $\Phi_0$ at $x$ are those of $\Phi$ at $(x,0)$.  Hence the
composite $\Phi_0\to\Phi_\flat$ is a local weak homotopy equivalence of
flexible sheaves.  By the sheaf homomorphism theorem
\cite[Theorem~2.6]{BD} (\cite[p.~77]{Gromov1986}), it is a weak
homotopy equivalence over $X$.  The same holds relative to $C$: the
restriction maps to $\operatorname{Op}C$ are Serre fibrations, and the
homotopy sequences show that the induced map of fibres is a weak
homotopy equivalence.

\emph{The formal section.}  Fix a complement $F$ of $E$ in $TX'$ and a
metric connection $\nabla'$ on $V$ extending $\nabla$ along $E$, and
pull both back to $Y$.  At $(x,0)$ define the $1$-jet with value
$\nu^\circ(x)$ by $\nabla'_u\nu=T^\circ_u$ for $u\in E^+$ and
$\nabla'_f\nu=0$ for $f\in F$.  This is a jet of a section of
$\mathrm{St}(V)$, since $\nu^{\circ*}T^\circ=0$.  It has $\Theta=0$ and
pair $(\nu^\circ,T^\circ)$, so it lies in $Z_0$.  In the relative case
replace the transverse part by $\phi\,\nabla'_f\nu'$, where $\phi$ is a
cutoff equal to one near $C$.  This changes no condition defining
$Z_0$.  Lemma~\ref{fr:prolong} lifts this section of $Z_0$ over
$X'\times0$ to a continuous section $s$ of
$Z_\alpha\subset\mathcal R^\alpha$.  In the relative case $s$ equals
$j^{\alpha+1}\nu'$ near $C\times0$; this jet lies in $Z_\alpha$ because
$\Theta(\nu')\equiv0$ implies $\Psi(\nu')\equiv0$.

\emph{Conclusion.}  Surjectivity on $\pi_0$ of the fibre map gives an
$A^1$-regular solution $\nu$ near $X\times0$, equal to $\nu'$ near
$C\times0$.  It also gives a homotopy in $\Phi_\flat(X)$ from $s$ to
$j^{\alpha+1}\nu|_{X\times0}$ that is constant near $C$.  Its
projection to $1$-jets lies in $Z_0$, because $\alpha\ge1$.  It is
therefore a homotopy through compatible pairs in $\mathcal O$ from
$(\nu^\circ,T^\circ)$ to $(\nu,U(\nu))|_{X\times0}$.

\emph{Restriction to the old source.}  On $X'\times0$ the connection is
the original one along $E\subset E^+$.  Hence
$\Theta(\nu_0)=\Theta(\nu)|_E=0$ and $U(\nu_0)=U(\nu)|_E$.  Restriction
from $E^+$ to $E$ preserves the following open conditions:
\begin{itemize}
\item regularity, since $\mathcal L_{T|_E}$ is $\mathcal L_T$ followed
  by restriction;
\item the weak-label bound, since
  $\ker T|_{E\otimes\R^7}=\ker T\cap(E\otimes\R^7)$, so the
  bad-label set can only shrink;
\item injectivity on $E\otimes\Pi$.
\end{itemize}
Only $\nu$ was constructed, so $H$ is unchanged.  The auxiliary missing
core line is an algebraic derivative variable.  It is carried in the
normal complement and imposes no additional differential equation.
\end{proof}

The argument relies on the formal-to-actual theorem for an
infinitesimally invertible operator and on the sharp-motion theorem.
Invariance under the shears $(x,t)\mapsto(x,\varphi(x,t))$ requires
the open conditions to be imposed on all of $E^+$; conditions imposed
only on a smaller principal source slice would not be preserved.

\section{An activity with a periodic mixed differential inverse}
\label{analytic:setup}

Let $k=q-1\ge2$.  The active source is a product of $k$ Hopf spheres
with its free commuting $\mathbb T^k$ action.  Let $a$ be an actual
partial immersion into $\R^q$, independent of the old fast
variables; it may depend smoothly on the slow base.  For an actual
horizontal frame put
\[
 W=(\operatorname{im}J_EH+\operatorname{span}\nu)^\perp,
 \qquad U_a(u)=P_W\nabla_u\nu_a,
 \qquad B_y=U\circ(\operatorname{Id}_E\otimes d_Aa).
\]
The operator to be inverted on the compact active source is
\begin{equation}
 \mathcal Q(v,f)=B_y^*v+d_Af,
 \qquad v\in W,\quad f\in E^*.
 \label{analytic:eq-mixed-operator}
\end{equation}
The old bundles $E,W$, their local identifications, and $U$ are
pulled back from the old source and are independent of the active
variables. The moving physical isometry in
Proposition~\ref{global:shared-normal} identifies its mixed equation
with this fixed old-bundle model.

In this section we construct a differential right inverse on the periodic
source, with coefficients depending smoothly on all the old parameters. The
critical inequality is
\[\dim_{\C}\mathcal B_U\le q-3=k-2.\]
We first eliminate formal adjoint
solutions at selected points, and then eliminate the nonzero characteristic
variety throughout each active orbit.

\subsection{A finite-jet killing test}

Fix real vector spaces $E,W$ and a linear map
$X\mapsto UX$ from $E\otimes\R^q$ to $W$, with kernel $K$.
Write $e_u:E\otimes\R^q\to E$ for contraction by a label
covector $u$.  All spaces are complexified when convenient.  We assume
\begin{itemize}
\item[(H)] $\dim\mathcal B_K\le q-3$, and the ordinary frame adjoint
has zero kernel.
\end{itemize}
The second condition says that every skew tensor in
$E\otimes\Lambda^2\C^q$ whose label columns lie in $K_{\C}$
is zero; this holds over $\C$ because it holds over $\R$.
The incidence
\[
 \{(H,[\nu]):H\in\mathcal B_K,\ [\nu]\in\mathbb P(H^\perp)\}
\]
has dimension at most $q-2<q-1$.  We call a real covector $\nu\ne0$
\emph{good} if $[\nu]$ is not in its projection.  For good $\nu$ put
$K_\nu=\ker(e_\nu|_K)$.  Then $e_\xi$ is injective on $K_\nu$ for every
complex covector $\xi\notin\C\nu$; otherwise a nonzero tensor in
$K_\nu$ would be supported on $(\nu,\xi)^\perp$, a bad label plane
incident to $\nu$.

\emph{Graph charts.} Fix an orthonormal frame of $\R^q$ with
coordinates $(y_1,\ldots,y_k,z)$, coordinate covectors $u_1,\ldots,u_k,n$,
and $e_i=e_{u_i}$.  A leaf germ transverse to the $z$-axis is a graph
$z=f(y)$ with conormal $\nu(y)=n-\sum_if_i(y)u_i$, $f_i=\partial_if$.
We write the adjoint unknown as a densitized ambient flux
$X\in E\otimes\C^q$.  Its equations are
\begin{equation}
 UX=0,\qquad
 e_{\nu}X=e_nX-\sum_i f_i e_iX=0,
 \qquad \mathcal DX:=\sum_i e_i\partial_iX=0.
 \label{analytic:eq-graph-adjoint}
\end{equation}
Write $\mathcal P_fX$ for the triple on the left.  We keep the ambient
unknown, so no frame of $K$ is chosen, and $e_n$ need not be surjective.

\emph{Prolongation matrices.} By Taylor expansion we identify $m$-jets at
$0$ with polynomials of degree at most $m$.  For $N\ge0$ define
\begin{equation}
 P_N:J^{N+1}_0(E\otimes\C^q)\longrightarrow
 J^{N+1}_0(W)\oplus J^{N+1}_0(E)\oplus J^{N}_0(E),
 \qquad
 j^{N+1}_0X\longmapsto
 \bigl(j^{N+1}_0(UX),\,j^{N+1}_0(e_\nu X),\,j^{N}_0(\mathcal DX)\bigr).
 \label{analytic:eq-prolongation}
\end{equation}
The unknowns are the $\partial^\alpha X(0)$ with $|\alpha|\le N+1$.  The rows
are $\partial^\beta(UX)(0)$ and $\partial^\beta(e_\nu X)(0)$ for
$|\beta|\le N+1$, and $\partial^\beta(\mathcal DX)(0)$ for
$|\beta|\le N$.  By the Leibniz formula
\[
 \partial^\beta(f_ie_iX)(0)=\sum_{\gamma\le\beta}\binom\beta\gamma
 \,\partial^\gamma f_i(0)\,e_i\partial^{\beta-\gamma}X(0).
\]
Hence each row involves only derivatives of $X$ of order at most $N+1$, and
$P_N$ is well defined.  Its entries are linear in $U$ and affine in the
jet $j^{N+2}_0f$; the value $f(0)$ does not enter.  The same formula at
a point $y$ defines $P_N(y)$ from $j^{N+2}_yf$.  For every holomorphic
$X$,
\[
 P_N(y)\,j^{N+1}_yX=\bigl(j^{N+1}_y(UX),\,j^{N+1}_y(e_\nu X),\,
 j^N_y(\mathcal DX)\bigr).
\]

\begin{definition}\label{analytic:def-killing}
The data $(U,f)$ are \emph{killing at $y$ to order $N$} if $P_N(y)$ is
injective, that is, has full column rank.
\end{definition}

A formal solution of \eqref{analytic:eq-graph-adjoint} at $y$ is a power
series $X$ with $\mathcal P_fX=0$ formally.  Its $(N+1)$-jet lies in
$\ker P_N(y)$ for every $N$.  In general $\ker P_N(y)$ is larger than the
image of the formal solutions, because it contains truncated jets that
admit no extension.  The definition requires the truncated kernel
itself to vanish.  This condition is stronger than the absence of formal
solutions, and it is open.

\begin{lemma}[Killing gives a local left inverse]
\label{analytic:lem-killing-inverse}
Let $U$ and $f$ depend holomorphically on parameters $\theta$, and let
$P_N$ be injective at $(y_0,\theta_0)$.  Then $P_N(y,\theta)$ is injective
on a neighborhood $\Omega$ of $(y_0,\theta_0)$.  On $\Omega$ there is a
differential operator $L$ in $y$, of order at most $N+1$, with
holomorphic coefficients, such that $L\mathcal P_f=\operatorname{Id}$.
In particular the relative module presented by
\eqref{analytic:eq-graph-adjoint} vanishes on $\Omega$, and the system has
no nonzero formal solution at any point of $\Omega$.
\end{lemma}

\begin{proof}
Choose rows $I$ with $\det(P_N)_I(y_0,\theta_0)\ne0$, and shrink $\Omega$ so
that this minor does not vanish there.  Put
$\Lambda=(P_N)_I^{-1}\circ\mathrm{pr}_I$.  Then $\Lambda P_N=\operatorname{Id}$,
and the entries of $\Lambda$ are rational in the entries of $P_N$ with
denominator this minor.  Let $\Lambda_0$ be the block of $\Lambda$ that
returns the value $X(y)$.  By the identity preceding the definition,
\[
 X(y)=\Lambda_0(y,\theta)\bigl(j^{N+1}_y(UX),\,j^{N+1}_y(e_\nu X),\,
 j^N_y(\mathcal DX)\bigr)=:(L\mathcal P_fX)(y)
\]
for all polynomial, hence all holomorphic or formal, $X$.  The identity
$L\mathcal P_f=\operatorname{Id}$ expresses each generator of the
presented module as a differential combination of the relations.
\end{proof}

\begin{lemma}[Finite-jet killing]
\label{analytic:lem-finite-jet-killing}
Assume \textup{(H)} and fix a graph chart.  Let $c\in\R^k$ be such
that $\nu=n-\sum_ic_iu_i$ is good.  Then there exist $N$ and a real jet
$j^{N+2}_0f$ with $f(0)=0$ and $df(0)=c$ at which $P_N$ is injective.
Consequently, for each $N'\ge N$ the set
\[
 F_{\le N'}(U)=\{j^{N'+2}_0f:\ P_M \text{ is not injective for every }M\le N'\}
\]
is a proper real algebraic subset of the jet fiber.  It is contained in
the zero set of one maximal minor $\Phi$ of some $P_M$, $M\le N'$.  This
$\Phi$ is a polynomial in $(U,j^{N'+2}_0f)$ and is not identically zero in
the jet variables at this $U$.  Injectivity of $P_M$ is an open condition
in $(U,j^{M+2}_0f)$.
\end{lemma}

\begin{proof}
\emph{Step 1: detecting syzygies.}  Fix $c$ and good $\nu$.  For
$\xi\in\C^k\setminus0$ write $e_\xi=\sum_i\xi_ie_i$.  Since
$\xi\notin\C\nu$, the map
\[
 M_\xi:K_{\C}\to E\oplus E,\qquad M_\xi Y=(e_\nu Y,e_\xi Y)
\]
is injective.  Define
$\widehat T_\xi:K_\nu\to\operatorname{coker}M_\xi$ by
$X\mapsto[(e_\xi X,0)]$.  We claim that these maps have zero joint kernel.
Let $X$ lie
in every $\ker\widehat T_\xi$.  The unique $Y_\xi\in K_{\C}$ with
$e_\nu Y_\xi=e_\xi X$ and $e_\xi Y_\xi=0$ is given locally by Cramer's
rule with a nonvanishing maximal minor of $M_\xi$.  It is therefore
holomorphic on $\C^k\setminus0$ and homogeneous of degree one.
Since $k\ge2$, Hartogs extension makes it linear:
$Y_\xi=\sum_i\xi_iY_i$ with $Y_i\in K_{\C}$.  Define label columns
$R_\nu=X$ and $R_{u_i}=-Y_i$.  Then $e_\nu R_\nu=0$ and
$e_iR_\nu=e_iX=-e_\nu R_{u_i}$.  Comparing the coefficient of
$\xi_i\xi_j$ in $e_\xi Y_\xi=0$ gives $e_iR_{u_j}=-e_jR_{u_i}$.  Thus $R$
is a skew tensor with columns in $K_{\C}$.  By (H), $R=0$, and so
$X=0$.

Let $Z$ be the $\C[\zeta]$-module of pairs $(\lambda_1,\lambda_2)$
of $E^*$-valued polynomials with
$\lambda_1(\zeta)e_\nu+\lambda_2(\zeta)e_\zeta=0$ on $K_{\C}$.
Give $\lambda_1$ weight $\ell$ and $\lambda_2$ weight $\ell-1$.  The
weighted homogeneous parts of a syzygy are then syzygies, so $Z$ has
finitely many homogeneous generators
$(\lambda_1^{(s)},\lambda_2^{(s)})$, of weights $\ell_s\ge0$.  For
$\xi\ne0$, Cramer's rule near $\xi$ gives a rational basis of the left
null space of $M_\xi$ whose denominators do not vanish at $\xi$.
Clearing the denominators shows that the generators evaluated at $\xi$
span this null space.  Since $(e_\xi X,0)$ pairs with $(\lambda_1,\lambda_2)$
to $\lambda_1e_\xi X$,
\[
 \ker\widehat T_\xi=\{X\in K_\nu:\lambda_1^{(s)}(\xi)e_\xi X=0
 \text{ for all }s\}.
\]
These conditions are polynomial in $\xi$.  If they hold for all real
$\xi\ne0$, they hold for all complex $\xi$, and then $X=0$.  Since descending
chains of subspaces of $K_\nu$ are finite, there are distinct real
$\xi_1,\ldots,\xi_J\ne0$ such that
\[
 X\longmapsto\bigl(\lambda_1^{(s)}(\xi_j)e_{\xi_j}X\bigr)_{s,j}
 \quad\hbox{is injective on }K_\nu.
\]

\emph{Step 2: the flat truncated kernel.}  Let $f^0=c\cdot y$, so
$\nu(y)\equiv\nu$, and let $P^0_N$ be the corresponding matrix.  Write a
jet as $X=\sum_{m\le N+1}X_m$ with $X_m$ homogeneous of degree $m$.  The
rows of $P^0_N$ are $UX_m$ and $e_\nu X_m$ in degree $m\le N+1$, and
$\mathcal DX_m$ in degree $m-1\le N$.  All these rows lie in the
truncation range.  Hence
\begin{equation}
 \ker P^0_N=\bigoplus_{m\le N+1}V_m,\qquad
 V_m=\{X\in\C[y]_m\otimes K_\nu:\mathcal DX=0\}.
 \label{analytic:eq-flat-kernel}
\end{equation}
We show that $V_m=0$ for $m>d$, for some $d$.  Let $S=\C[\xi]$.  The
pairing $\langle p\otimes\lambda,X\rangle=\lambda\bigl((p(\partial)X)(0)\bigr)$
between $S_m\otimes K_\nu^*$ and $\C[y]_m\otimes K_\nu$ is perfect,
and $\langle\xi_i\varphi,X\rangle=\langle\varphi,\partial_iX\rangle$.  For
$\mu\in E^*$ put $\sigma_\mu(\xi)=\mu\circ e_\xi|_{K_\nu}\in S_1\otimes K_\nu^*$.
Then $\langle p\sigma_\mu,X\rangle=\langle p\otimes\mu,\mathcal DX\rangle$.
So $V_m$ is the annihilator of $I_m$, where $I$ is the submodule generated
by the $\sigma_\mu$, and $\dim V_m=\dim N_m$ for
$N=(S\otimes K_\nu^*)/I$.  The fiber of $N$ at $\xi$ is the cokernel of
$\mu\mapsto\sigma_\mu(\xi)$, which is dual to $\ker(e_\xi|_{K_\nu})$; it
vanishes for $\xi\ne0$.  By Nakayama's lemma and the Nullstellensatz,
$(\xi)^{d+1}N=0$ for some $d$.  Since $N$ is generated in degree zero,
$N_m=0$ for $m>d$.  Put $V=\bigoplus_{m\le d}V_m$.  This is the space of all
polynomial, equivalently all formal, solutions at the flat graph.  By
\eqref{analytic:eq-flat-kernel},
\[
 \ker P^0_N=V\qquad(N\ge d-1).
\]
Thus at the flat graph, and only there, the truncated kernels and the formal
solutions coincide.

\emph{Step 3: exponential perturbation at a finite order.}  Put
\[
 f_1=\sum_j\bigl(e^{\xi_j\cdot y}-1-\xi_j\cdot y\bigr),\qquad
 f_t=c\cdot y+tf_1 .
\]
Then $j^1_0f_t=j^1_0f^0$ and $P_N(t)=P^0_N+tA$ exactly, where
\[
 AX=\bigl(0,\,-j^{N+1}_0(g_X),\,0\bigr),\qquad
 g_X=\sum_i\partial_if_1\,e_iX=\sum_j\bigl(e^{\xi_j\cdot y}-1\bigr)e_{\xi_j}X.
\]
Let $\mathcal W$ be the span of the functions $e^{\xi_j\cdot y}y^\alpha$ and
$y^\alpha$ with $|\alpha|\le d$; it is finite dimensional.  The kernels of
its Taylor truncations to order $m$ decrease with $m$, and their
intersection is zero by analyticity.  Choose $m_0$ such that truncation
to order $m_0$ is injective on $\mathcal W$, and put
$N_1=\max\{d-1,\ m_0+\max_s\ell_s-1\}$.

We claim that for $N\ge N_1$ the induced map
$V\to\operatorname{coker}P^0_N$, $X_0\mapsto[AX_0]$, is injective.  Suppose
$X_0\in V$ and $P^0_NX_1=-AX_0$ with $\deg X_1\le N+1$.  Since the rows
cover all degrees of $X_1$, we get $UX_1=0$, $\mathcal DX_1=0$, and
$e_\nu X_1\equiv g_{X_0}$ modulo $(y)^{N+2}$.  As $X_1$ is
$K_{\C}$-valued and the operators have constant coefficients, the
syzygies give
\[
 \lambda_1^{(s)}(\partial)(e_\nu X_1)
 =-\lambda_2^{(s)}(\partial)(\mathcal DX_1)=0 .
\]
Hence $F_s:=\lambda_1^{(s)}(\partial)g_{X_0}$ vanishes modulo
$(y)^{N+2-\ell_s}$, so its Taylor coefficients vanish through order $m_0$.
Using $\lambda(\partial)(e^{\xi\cdot y}h)=e^{\xi\cdot y}\lambda(\partial+\xi)h$,
we find
\begin{equation}
 F_s=\sum_je^{\xi_j\cdot y}\,\lambda_1^{(s)}(\partial+\xi_j)(e_{\xi_j}X_0)
 -\lambda_1^{(s)}(\partial)\Bigl(\sum_je_{\xi_j}X_0\Bigr)\in\mathcal W .
 \label{analytic:eq-exp-identity}
\end{equation}
Therefore $F_s=0$.  The frequencies $\xi_1,\ldots,\xi_J,0$ are distinct,
and exponentials with distinct frequencies are independent over
polynomials.  Hence $\lambda_1^{(s)}(\partial+\xi_j)(e_{\xi_j}X_0)=0$ for
all $s,j$.  If $X_0\ne0$, let $X_0^{\rm top}$ be its top homogeneous part,
of degree $m$.  Every term of $\lambda_1^{(s)}(\partial+\xi_j)$ other than
$\lambda_1^{(s)}(\xi_j)$ lowers degree, so the degree-$m$ part of the
identity is $\lambda_1^{(s)}(\xi_j)e_{\xi_j}X_0^{\rm top}=0$.  Applied to
each $K_\nu$-valued monomial coefficient of $X_0^{\rm top}$, the detecting
rows of Step~1 force that coefficient to vanish, a
contradiction.  This proves the claim.

\emph{Step 4: full column rank.}  Fix $N\ge N_1$.  Choose a complement
$V'$ of $V=\ker P^0_N$ and a complement $C$ of $\operatorname{im}P^0_N$.
In block form from $V'\oplus V$ to $\operatorname{im}P^0_N\oplus C$,
\[
 P_N(t)=\begin{pmatrix}B+tA_{11}&tA_{12}\\ tA_{21}&tA_{22}\end{pmatrix}.
\]
Here $B$ is invertible and $A_{22}:V\to C$ is the injective map of Step~3.
If $(x',x)\in\ker P_N(t)$ and $t$ is small, the first row gives
$x'=-t(B+tA_{11})^{-1}A_{12}x$.  The second row then gives
$t\bigl(A_{22}-tA_{21}(B+tA_{11})^{-1}A_{12}\bigr)x=0$.  For small
$t\ne0$ the bracket is injective, so $x=0$ and $x'=0$.  The maximal minors
of $P_N(t)$ are polynomials in $t$, not all identically zero, so
$P_N(t)$ is injective for all but finitely many real $t$.  The jet
$j^{N+2}_0f_t$ is real and has first jet $c$.

\emph{Step 5: the algebraic consequences.}  The failure set of $P_M$ is
the common zero set of its maximal minors, which are polynomials in
$(U,j^{M+2}_0f)$.  So $F_{\le N'}(U)$ is real algebraic.  It omits the jet
found above, so it is proper.  Since the jet fiber is an affine space,
some maximal minor $\Phi$ of some $P_M$, $M\le N'$, is not identically zero
in the jet variables, and $F_{\le N'}(U)\subset\{\Phi=0\}$.  A nonzero
minor stays nonzero under perturbation, which gives openness.
\end{proof}

\emph{Uniformity and killing points.}  Let $\mathcal U$ be a compact set of
real matrices satisfying (H).  We use the finitely many coordinate frames
of $\R^q$.  At every point some frame has normal component at least
$q^{-1/2}$ along its $z$-axis, and so gives a graph chart.  For
$U_0\in\mathcal U$ the lemma gives one order $N$ and one real jet at which
$P_N$ is injective.  By openness, the same jet and the same $N$ serve
on a neighborhood of $U_0$.  Compactness gives one order $N_*$ such that
$F_{\le N_*}(U)$ is proper in every chart for every $U\in\mathcal U$.
A point of an active leaf is a \emph{killing point} for $U$ if, in a chart
of this kind, $P_M$ is injective there for some $M\le N_*$; here $P_M$
is computed from the graph representation of the activity.  By
Lemma~\ref{analytic:lem-killing-inverse}, the module presented by
\eqref{analytic:eq-graph-adjoint} then vanishes near the point, for all
nearby complex values of $y$, of the matrix entries and of the activity
coefficients.

The graph jet $j^{N_*+2}_0f$ is a rational function of the activity jet,
whose denominators are powers of the Jacobian of the chart projection and
are nonzero on the chart.  The map from activity jets to graph jets at a
fixed point is a submersion, as one sees by varying the activity along the
$z$-axis.  Hence
failure is contained in a proper algebraic subset of the activity jet
fiber.  After the chart denominators are cleared, it lies in the zero
set of a polynomial $\Phi$ in the vertical jet variables, smooth in the
old parameters and not identically zero at each of them.  This is the
form used in the orbitwise transversality argument below.  The argument
is unchanged when the
dimension of $K$ varies, since the ambient unknown $X$ and
the rows $UX=0$ are part of \eqref{analytic:eq-prolongation}.

\subsection{Finite complex Gauss germs}

\begin{lemma}[Finite Gauss germs]
\label{analytic:lem-finite-gauss}
An actual partial immersion on the active Hopf source can be
perturbed in any prescribed $C^1$ neighborhood so that, after finite
analytic approximation in the active variables, every complexified
leafwise Gauss-map germ at a real point is finite.  This can be done
jointly with finitely many open finite-jet conditions and compact
smooth slow parameters.
\end{lemma}

\begin{proof}
For $f\in\C[[y_1,\ldots,y_k]]$ let $\mu(f)$ be the
possibly infinite colength of its Jacobian ideal.  Let $Z_N$ be the
closed algebraic set of $(N+1)$-jets for which
\[
 \dim_{\C}\frac{\C[[y]]}
 { (\partial f)+(y)^{N+1}}\ge N+1.
\]
This condition is equivalent to $\mu(f)\ge N+1$ for every
extension of the jet.  Indeed, until the maximal-ideal filtration of a local
algebra ends, each successive quotient has positive dimension,
and if the filtration stabilizes, Nakayama's lemma makes that power zero.
This proves the equivalence and the nested inverse-image containment of the
$Z_N$.

Their codimensions tend to infinity.  Otherwise these
nondecreasing integer codimensions would stabilize at some $c$.  A
codimension-$c$ component at the next jet level would have to be the whole
affine jet cylinder over a codimension-$c$ component at the preceding
level.  There are finitely many minimal components at the first
stable level, so one of them would persist as a full cylinder to every
order.  But every finite Taylor polynomial $T$ has an extension
\[
                         T+\sum_i y_i^D
\]
with isolated critical points, for $D>\deg T$.  The leading
gradient terms $D y_i^{D-1}$ have no common projective zero, so the
gradient zero scheme is finite in affine space.  This contradicts
the existence of an infinite-colength cylinder.

For each real unit height vector $u$, the map from activity jets to
the scalar jet of $\langle a,u\rangle$ is a submersion; vary the
activity by $u\,\delta f$.  Choose $N$ so that the preceding
codimension exceeds the source dimension, the slow parameter
dimension, and $k$ for the height parameter.  Jet transversality
then gives every critical height jet finite Jacobian colength.
This is detected by open finite-order rank conditions, and compactness
gives one finite order and a common tolerance.

Approximation by polynomials in the ambient sphere coordinates,
with smooth coefficients in the slow variables, preserves these
conditions and partial immersion.  In a graph chart the Gauss map
is represented by $df$.  The fiber over the central normal is
the critical scheme of the corresponding height function.
Its finite colength makes the complex Gauss germ finite.  The germ may
branch; it need not be a local diffeomorphism.
\end{proof}

\subsection{A killing point on every active torus orbit}

Choose distinct $\vartheta_1,\ldots,\vartheta_r\in\mathbb T^k$,
where $r$ exceeds the dimension of the whole old--active parameter
product.  Since the action is free, their translates of any
active point are distinct, and activity jets there can be varied
independently.  For a fixed old matrix $U$, simultaneous failure of
the finite-jet test at all translates has codimension at least $r$.
Multijet transversality therefore gives an activity for which every
active orbit contains a killing point for every old parameter.

The same argument applies to a smooth old family. At a zero
of a nonzero polynomial in the vertical jet variables, we stratify by
a minimal-order nonzero vertical derivative. On that stratum the
preceding derivative vanishes and has nonzero vertical differential,
so the stratum lies in a smooth hypersurface. The fixed degree gives
finitely many derivative choices on each matrix chart. A single such
hypersurface need not contain the whole local polynomial
zero set. At distinct translates the corresponding vertical jet
variables, and hence these hypersurface differentials, are independent.
The resulting finite collection of smooth containing submanifolds has
codimension at least the number of translates. Parametric transversality,
with the whole smooth old family included in the base dimension,
then gives the required avoidance.

Both the orbit-killing property and the finite-Gauss property are
open on their compact real parameter products.  They can therefore
be imposed after horizontal actualization, inside the arbitrarily
small $C^1$ neighborhood allowed by the protected core homotopy.
One final finite polynomial approximation in active sphere
coordinates preserves them.  Its degree may depend on the fixed
source and on $n$; this does not affect the target count.

\section{Eliminating critical characteristic components}
\label{analytic:characteristics}

\subsection{A necessary Hessian identity}

Let $\mathcal B\subset\operatorname{Gr}_2(\C^{k+1})$ be an
algebraic family of projective lines in $\mathbb P^k$.  In a fixed affine
chart put
\[
 I_{\mathcal B}=\{(p,\ell):p\in\ell,\ \ell\in\mathcal B\},
 \qquad S=\bigcup_{\ell\in\mathcal B}\ell.
\]
For $f:\C^k\to\C$, write $g=df$.  A line $\ell$
through $p=g(y)$ gives a direction $[\xi]\in\mathbb P(T_p\C^k)$,
which the coordinate pairing identifies with a projective
covector at $y$.  Let $\Sigma_f\subset T^*\C^k\setminus0$ be the
conic locus obtained in this way.  Up to an overall sign, it is the raw
characteristic locus of the graph-normal construction.

\begin{lemma}[Hessian obstruction to a raw Lagrangian branch]
\label{analytic:lem-critical-hessian-obstruction}
Assume that $g$ is finite and $\dim\mathcal B\le k-2$.  Let a
$k$-dimensional irreducible component of $\Sigma_f$ be Lagrangian.
Then it lies over an irreducible component $B$ of $\mathcal B$ of dimension
$k-2$.  Write $S_B$ for the union of the lines in $B$.
At a generic point of this component, either $\det\operatorname{Hess}f=0$
identically on its base projection, or, at a nonramified point $y$,
\begin{equation}
 n^t\operatorname{Hess}f(y)\,n'=0
 \quad\hbox{for all }n,n'\in N^*_{g(y)}S_B.                      \label{analytic:eq-CW2}
\end{equation}
\end{lemma}
\begin{proof}
The projectivized component has dimension $k-1$.  Its finite map to the line
incidence must dominate a component $I_B$ of the same dimension, since
lower-dimensional line families cannot contribute.  Consequently its
base projection dominates $S_B$.  Moreover $S_B$ has positive
dimension, since it contains the lines being parametrized, and
$\dim S_B\le k-1$.

At a nonramified point, $g$ is a local biholomorphism and the base
projection is an open part of $Y=g^{-1}(S_B)$.  A conic Lagrangian
whose generic base is $Y$ is generically its conormal bundle: the
symplectic form forces its covectors to annihilate $TY$, and the
dimensions of the conic fibers then agree.  Thus its covectors fill
\[
              N_y^*Y=(\operatorname{Hess}f(y))^tN_{g(y)}^*S_B.
\]
On the other hand, each raw direction is tangent to a line lying in $S_B$,
so it lies in $T_{g(y)}S_B$.  Pairing the preceding equality with every
normal to $S_B$ and using the symmetry of the Hessian gives
\eqref{analytic:eq-CW2}.
If the component has no nonramified generic point, the determinant
alternative holds instead.
\end{proof}

At a smooth point of $S_B$, choose any nonzero rational normal vector
$n(p)$ on a dense algebraic open subset.  A necessary condition along
the whole raw Lagrangian component is then
\begin{equation}
 \det A\,\bigl(n(p)^tA\,n(p)\bigr)=0,
 \qquad A=\operatorname{Hess}f(y),\quad p=df(y).                 \label{analytic:eq-CW3}
\end{equation}
For fixed $p$, this is a nonzero polynomial in the symmetric matrix
$A$.  Neither a positive definite form nor a
nonisotropic complex normal is needed for this: the rank-one symmetric tensor
$n\otimes n$ is nonzero whenever $n\ne0$.

\subsection{Arbitrarily large codimension in polynomial coefficients}

\begin{proposition}[Fixed-family polynomial avoidance]
\label{analytic:prop-critical-polynomial-avoidance}
Fix an algebraic $\mathcal B$ as above with $\dim\mathcal B\le k-2$.
Let $L\ge1$.  In the affine space $\mathcal P_D$ of polynomials of
degree at most $D$, where $D\ge3L-1$, the following set has Zariski
closure of codimension at least $L$:
\begin{equation}
 \{f:df\text{ is finite and }\Sigma_f
                    \text{ has a }k\text{-dimensional Lagrangian component}\}.
                                                                    \label{analytic:eq-CW4}
\end{equation}
The same conclusion holds after prescribing any fixed finite jet at
one point, if $D$ is increased sufficiently.  In particular, generic
real polynomial perturbations avoid \eqref{analytic:eq-CW4} inside any specified
$C^1$ neighborhood on a compact set.
\end{proposition}
\begin{proof}
There are finitely many top-dimensional components $B$ to consider.
We restrict to one of their dense smooth incidence charts and a dense
smooth chart of $S_B$ carrying the normal $n$ used in \eqref{analytic:eq-CW3}.

Take $L$ pairs $(p_i,\ell_i)\in I_B$ and $L$ distinct points $y_i$.
The universal equations
\[
                         df(y_i)=p_i,\qquad 1\le i\le L
\]
impose $kL$ independent affine conditions on polynomial coefficients,
because arbitrary two-jets can be interpolated at $L$ distinct points
by polynomials of degree $3L-1$.  For each $i$ one may take the product of the cubes of separating
linear forms for the points $y_j$, $j\ne i$, multiplied by a quadratic Taylor polynomial whose jet compensates for
the nonzero product at $y_i$.

Thus the unrestricted $L$-point incidence has dimension
\[
                 \dim\mathcal P_D+L(k-1).
\]
After these first derivatives have been fixed, the $L$ Hessians are
still independent, and \eqref{analytic:eq-CW3} imposes at least one further
condition on each of them.  The resulting constructible incidence
therefore has dimension at most
\begin{equation}
                 \dim\mathcal P_D+L(k-2).                        \label{analytic:eq-CW5}
\end{equation}
Every polynomial in \eqref{analytic:eq-CW4} has a fiber of dimension at least
$L(k-1)$ in this incidence: choose $L$ general points on the
projectivized Lagrangian component.  Their base points can be taken
distinct because the base projection has positive dimension.
The component dominates $I_B$, so all points can be taken in the
dense charts just chosen.  The fiber-dimension theorem applied to
\eqref{analytic:eq-CW5} gives codimension at least $L$ for the parameter set.

For a prescribed jet of order $R$ at $y_0$, we exclude $y_i=y_0$ and
multiply the $i$th interpolation factor by a separating linear form
vanishing at $y_0$ to order $R+1$.  Degree $R+3L$ suffices to retain
independent two-jets at the $y_i$ while leaving the prescribed jet
unchanged.  Finite gradient maps exist in this affine coefficient
space: extend the prescribed Taylor polynomial by sufficiently high
pure powers of every coordinate.  Their highest gradient terms have
no common projective zero, and the nonvanishing of the corresponding
homogeneous resultant defines a nonempty Zariski open set
of finite gradient maps.  Finally, real coefficients are
Zariski dense in the complex coefficient space, so a proper algebraic
exception can be avoided by an arbitrarily small real perturbation.
\end{proof}

\emph{Parameter dependence.}
In the proposition the bad line family is fixed, and the proof uses that
particular algebraic incidence family.  The bound can be made independent of
the degree of $\mathcal B$ because no degree estimate for the bad set
is used.  Uniformity in a varying family and in all Hopf coordinate
germs requires an additional algebraic-family and openness argument; the
parameter-family statement needed for the application is proved
in Section~\ref{analytic:hopf}.

\subsection{A sufficient relative-module criterion}

\begin{lemma}[No Lagrangian raw fibers implies zero-section support]
\label{analytic:lem-relative-no-lagrangian}
Let $X\to P$ be a smooth analytic family of relative dimension $k$,
and let $\mathcal M$ be a coherent relative differential module.
Suppose a closed conic analytic set $\Sigma\subset T^*(X/P)$ contains
its characteristic variety.  In a parameter neighborhood assume:
\begin{enumerate}
\item every fiber $\Sigma_p\setminus0$ has dimension at most $k$;
\item no irreducible $k$-dimensional component of any
      $\Sigma_p\setminus0$ is Lagrangian.
\end{enumerate}
Then the characteristic variety of $\mathcal M$ is contained in the
zero section in that neighborhood.
\end{lemma}
\begin{proof}
The relative characteristic variety is involutive by relative
Gabber involutivity.  Suppose it had an irreducible component off the zero
section.  Choose a smooth point at which the projection of this component
to the parameter space has locally constant maximal rank.  The projection
is locally a submersion onto its smooth local image, and its smooth
fibers are coisotropic in the vertical symplectic cotangent space.
The last assertion follows from involutivity: any covector
on the vertical tangent space annihilating the tangent to the fiber
extends to a covector annihilating the total tangent, so its vertical
Hamiltonian vector belongs to that tangent and to the
vertical tangent space.

The fiber has dimension at least $k$ by coisotropy and at most $k$
by the assumed raw bound.  Hence it is Lagrangian and is an
open part of a $k$-dimensional raw fiber component, contradicting the
second assumption.  Analytic continuation of the symplectic
restriction across the smooth locus justifies passing from that open
part to the component.
\end{proof}

We use relative involutivity in the form recalled in
\cite[Theorem~2.1]{Wu}. A special fiber of an involutive relative
variety need not be involutive; for this reason the proof uses a
generic smooth fiber over the local image of one characteristic component.

\section{Polynomial activities on Hopf sources}
\label{analytic:hopf}

\subsection{Algebraic orbit parameters and independent jets}

The complexification of a real Hopf sphere $S^{2c-1}$ can be written
\[
 X_c=\{(z,w)\in\C^c\times\C^c:w^tz=1\}.
\]
The complexified Hopf action is
$t\cdot(z,w)=(tz,t^{-1}w)$.  Its orbit quotient is the affine variety
\begin{equation}
 Q_c=\{P\in\operatorname{Mat}_c(\C):P^2=P,\
                                      \operatorname{tr}P=1\},
 \qquad (z,w)\longmapsto zw^t.                                  \label{analytic:eq-HP1}
\end{equation}
Indeed, every such idempotent has rank one, and two factorizations
$P=zw^t$ with $w^tz=1$ differ by a unique nonzero scalar.  Choosing
a nonzero matrix entry gives algebraic local sections, so the map is
an algebraic principal $\C^*$-bundle.  The quotient is smooth
of dimension $2c-2$; this also follows from its description as the
orbit of $\operatorname{diag}(1,0,\ldots,0)$ under conjugation by
$\operatorname{GL}_c$.

For a product of $k$ active spheres let $X$ and $Q$ be the corresponding
products.  Every complex active leaf is an algebraic torus
$(\C^*)^k$, and $t=\dim Q$ is finite.  The real Hopf source is
the compact locus $w=\overline z$.
Here and below ``real coefficients'' refers to polynomials in the
original real coordinates, equivalently to the real form in
$(z,w)$ fixed by simultaneous conjugation and exchange of $z,w$,
and not to unrelated real coefficients in the two complex
coordinate lists.

\begin{lemma}[Ambient interpolation of leafwise two-jets]
\label{analytic:lem-hopf-algebraic-multijet}
For $L$ distinct complex points of $X$, scalar ambient polynomials of
degree at most $3L-1$ realize arbitrary two-jets along the active
leaves at these points.  The same holds componentwise for maps to
$\C^{k+1}$.
\end{lemma}
\begin{proof}
Choose an ambient linear function separating the $L$ points.  For the
$i$th point, the product of the cubes of the separating factors for
the other $L-1$ points has degree $3L-3$, vanishes to order three at
those points, and is nonzero at the $i$th point.  Multiplying it by an
appropriate ambient quadratic Taylor polynomial compensates for its
two-jet at the $i$th point and gives the desired ambient two-jet.
Summing over $i$ gives simultaneous interpolation of ambient two-jets.
Since each leaf is immersed in the ambient affine space, the
restriction map from ambient two-jets to leafwise two-jets is surjective.
\end{proof}

\subsection{Varying bad line families without extra parameters}

Let $P$ be a finite-type complex parameter space of dimension $p$ and
let
\[
       \mathcal B\subset P\times\operatorname{Gr}_2(\C^{k+1})
\]
be a closed algebraic family, projective over $P$, with
$\dim\mathcal B_u\le k-2$ for all $u\in P$.  In the application $P$ is the
open locus of matrix parameters satisfying the ordinary adjoint
surjectivity and this weak-label bound.  Upper semicontinuity applies
because the bad-label incidence is projective.

We use a finite stratification of $P$ and finite covers of its strata
on which the geometric irreducible components of the fibers of
$\mathcal B$ are separately parametrized.  This does not add parameter
dimension.  We recall the standard spread-out construction.  At the
generic point of an
irreducible stratum, all the finitely many geometric components are
defined over a finite extension of its function field.  Normalize a
nonempty affine open in that extension.  After shrinking, take the
closures of the components; by generic flatness and geometric
irreducibility on an open set, their fibers are geometrically
irreducible, cover every fiber, and remain distinct components.
Repeat on the complement, whose dimension is smaller.  Noetherian
induction terminates.  The specialization and geometric-irreducibility
results used are \cite[Tags 054V and 0559]{Stacks}.

For each top-dimensional component $B_u$, its projective line
incidence $I_{B_u}$ has dimension $k-1$.  Its proper image $S_{B_u}$
in $\mathbb P^k$ is the union of its lines.  Shrinking and stratifying
again gives a dense smooth locus in every $S_{B_u}$, with a relative
conormal bundle of positive rank.  Finite affine charts give nonzero
rational normal sections $n(u,p)$.  These choices introduce finite
covers and charts, but no new continuous choice of hypersurface or
normal family.

\subsection{A global algebraic exceptional set of activity coefficients}

Let $\mathcal A_D$ be the vector space of $(k+1)$-tuples of ambient
polynomials of degree at most $D$, restricted to $X$.  We retain
redundant ambient coefficients, which is harmless.  Write
$N_D=\dim\mathcal A_D$.

\begin{proposition}[Uniform coefficient exceptional set]
\label{analytic:prop-critical-hopf-exceptional}
For every $L\ge1$ and $D\ge3L-1$, there is a complex algebraic subset
$\mathcal E_D\subset\mathcal A_D$ of codimension at least
\begin{equation}
                           L-p-t                               \label{analytic:eq-HP2}
\end{equation}
with the following property.  If $a\notin\mathcal E_D$, then for
every $u\in P$ and every complex active orbit, at every point where
$a$ is a partial immersion and its Gauss germ is finite, the associated
raw characteristic germ has no $k$-dimensional Lagrangian component.
The set may be replaced by its union with its complex conjugate
without changing the bound.
\end{proposition}
\begin{proof}
Use one of the finitely many component and normal charts above, one
algebraic orbit chart in $Q$, and one of the $k+1$ graph projection
charts for the target.  Take $L$ distinct points $x_i$ on an orbit and
$L$ incidence points $(p_i,\ell_i)\in I_{B_u}$, and impose that the
Gauss normal of $a$ at $x_i$ equals $p_i$.

On the partial-immersion locus, the map from the first derivative of
$a$ to its projective normal is a submersion onto $\mathbb P^k$.
Thus the normal constraints impose $kL$ independent equations.
After the first derivatives have been fixed, the graph Hessians at the
$L$ points are arbitrary and independent by
Lemma~\ref{analytic:lem-hopf-algebraic-multijet}.  The necessary equation
\begin{equation}
                \det A_i\,n(u,p_i)^tA_i n(u,p_i)=0               \label{analytic:eq-HP3}
\end{equation}
imposes at least one additional independent condition at each point.
All expressions are algebraic after clearing the denominators of the
chosen charts.  This is an incidence in coefficient
space, not a statement about generic unrestricted tensors.

The resulting $L$-point incidence has dimension at most
\begin{equation}
                   N_D+p+t+L(k-2).                             \label{analytic:eq-HP4}
\end{equation}
If a tuple $(u,\text{orbit},a)$ has a Lagrangian raw germ at a point
where the Gauss germ is finite, analytic continuation in its
algebraic irreducible component makes that component Lagrangian.
Its projectivization has dimension $k-1$, maps generically finitely
onto a top-dimensional $I_{B_u}$, and satisfies \eqref{analytic:eq-HP3} on a dense open
subset, as in the preceding Hessian
lemma.  Thus the fiber of the incidence \eqref{analytic:eq-HP4} over this tuple contains
an $L(k-1)$-dimensional family of point tuples.  The points may be
taken distinct because the base projection has positive dimension.

The locus of tuples whose incidence fiber has dimension at least
$L(k-1)$ is constructible, and the fiber-dimension theorem bounds its
dimension by $N_D+p+t-L$.  Its image in $\mathcal A_D$ and the Zariski closure
of that image have no larger dimension.  Taking the finite union over
all the charts and component strata proves \eqref{analytic:eq-HP2}.

Only Gauss germs near the point in question need be finite.  A
Lagrangian analytic branch there is an open analytic part of an
algebraic component of the same dimension.  Its symplectic identity
extends over that component, and the finite germ makes its map to
$I_{B_u}$ generically finite.  Therefore other components, or remote
points where the Gauss map is not finite, cause no omission in the
count.
\end{proof}

The algebraic closure in this proposition gives openness: its
complement is a single Zariski open set of coefficient
space.  Separate nonzero Hessian conditions at isolated points would
not by themselves give openness.

\subsection{Smooth slow coefficients and the protected class}

Let the slow parameter manifold be compact of dimension $b$.
Choose $L>p+t+b$ and then a finite degree
$D\ge3L-1$ large enough for the required analytic approximation.
For a smooth polynomial-coefficient family
$a_0:B_{\rm slow}\to\mathcal A_D(\R)$, arbitrarily small
constant coefficient translations $v\in\mathcal A_D(\R)$
achieve
\begin{equation}
                        a_0(x)+v\notin\mathcal E_D
                    \quad\text{for every }x.                    \label{analytic:eq-HP5}
\end{equation}
Indeed, the real algebraic exceptional set has real codimension
greater than $b$.  We stratify it and apply parametric transversality to
$(x,v)\mapsto a_0(x)+v$, which is a submersion in $v$.  Compactness then gives
a positive margin from the closed exceptional set.  The translation
can be taken as small as desired in any prescribed finite norm on the real
compact Hopf source, and it is independent of every old fast variable.

The choices are made in the following order, so the Hopf source size
does not increase.  First fix any
common sphere size allowed by the source construction and the
active-frame class argument; this fixes $X$, $Q$, and $t$.  Next choose
$L$, the polynomial degree, and then the differential-inverse order.
Theorem~\ref{foundation:selector-assembly} permits the actual activity and its finite
derivative orders to depend on the fixed sphere size, while its
slow coefficient bundles and number of factors remain fixed.  The later
expansion order and repair frequencies
are chosen afterwards; they require no new Hopf factors and no larger
common sphere size.

In the order of construction, the horizontal frame has
already retained the compact protected activity homotopy before this
analytic perturbation is made.  An arbitrarily small $C^1$
perturbation appends a short straight derivative homotopy, which preserves
its injection margin and complete class.  A new polynomial activity need
not agree literally with the old one on an open active
collar; agreement on collars is provided by the relative clauses of
the preceding tensor and frame constructions.  The polynomial approximation therefore imposes no
incompatible analytic continuation condition on an active collar.

\subsection{The critical periodic inverse}

\begin{proposition}[Critical weak-label periodic inverse]
\label{analytic:critical-inverse}
Let $U$ be the actual derivative tensor of a horizontal normal frame,
with surjective ordinary frame operator. Let the active source be a
product of $k=q-1$ Hopf spheres and fix a compact protected homotopy
of its first-column injection. Assume
\[
                          \dim\mathcal B_U\le q-3.
\]
Then the activity can be chosen in an arbitrarily small protected
$C^1$ neighborhood so that the periodic mixed operator has a global
smooth finite-order differential right inverse, depending smoothly
on all old and slow parameters.
\end{proposition}
\begin{proof}
We first apply Lemma~\ref{analytic:lem-finite-jet-killing}.
In choosing its initial good graph normal we use only
that the union of the bad normal lines has dimension
$\dim\mathcal B_U+1\le k-1<k$.  Hence a real good normal exists
and is dense, and the finite-type flat system, detecting rows,
exponential perturbation, and compact finite-jet test of
Lemma~\ref{analytic:lem-finite-jet-killing} apply.
The orbitwise multijet argument in Section~\ref{analytic:setup}
supplies a killing point on every active torus orbit, and
Lemma~\ref{analytic:lem-finite-gauss} supplies finite complex Gauss germs
at every real point.  Both conditions are
open in a fixed sufficiently high finite norm on the relevant compact
parameter products.

We approximate in that norm by an ambient polynomial activity with
smooth slow coefficients.  Enlarging the degree as necessary, we use
\eqref{analytic:eq-HP5} to remove the algebraic exceptional set by an arbitrarily small
constant polynomial perturbation.  This preserves the finite-Gauss
and orbit-killing conditions, partial immersion, old-fast
independence, and the protected complete class.

We treat matrix entries, activity coefficients and transverse complex
Hopf coordinates as independent complex parameters, and differentiate
only in the active variables.  Near each relevant real parameter,
the finite Gauss property and the projective bad-label dimension
bound give raw characteristic fiber dimension at most $k$.
Proposition~\ref{analytic:prop-critical-hopf-exceptional} and the open coefficient
condition exclude every $k$-dimensional Lagrangian raw fiber component
throughout that neighborhood.  The relative no-Lagrangian criterion
therefore forces the completed characteristic variety into the zero
section.

The relative module here is the module presented by
the formal adjoint equations. In graph coordinates, with densitized
ambient flux $X$, they read
\[
 UX=0,\qquad e_nX-\sum_i f_i e_iX=0,
 \qquad\sum_i e_i\partial_iX=0.
\]
Passing to these coordinates is an invertible change of unknowns and
density. The entries of $U$, the finitely many activity coefficients,
and the transverse Hopf coordinates are independent complex parameters;
the actual smooth family is substituted only after the inverse is found.

A good filtration and zero-section characteristic support imply
coherence over the full holomorphic function sheaf: locally the
cotangent generators act nilpotently on the associated graded module,
so finitely many graded pieces generate it over the function ring.
The relative differential action gives an integrable connection.
On a fixed parameter fiber a coherent module with a holomorphic
connection is locally free, and its rank is constant on a connected
active leaf. Lemma~\ref{analytic:lem-finite-jet-killing} makes that module zero
near a killing point, so it vanishes along the whole active orbit.
Ordinary Nakayama for the coherent function module then makes the
relative module zero near every relevant real parameter point.

Vanishing of the presented module expresses its identity matrix as
a finite sum of differential multiples of the adjoint equations.
This is a differential left inverse with holomorphic parameter
coefficients. Smooth dependence comes from this parameter-level step,
not from a separate choice of inverses on individual fibers.  We pull
those coefficients back
by the actual smooth parameter family and take formal adjoints.
Choose a finite subordinate partition of unity $\{\chi_i\}$ and
local right inverses $R_i$. The formula $R(h)=\sum_i R_i(\chi_i h)$
is globally defined because differential operators preserve support,
and $\mathcal Q R(h)=\sum_i\chi_i h=h$. Compactness bounds the
order of $R$ and each fixed coefficient norm. All operations take place
on the original periodic source.
\end{proof}

\section{Finite metric completion and the complete core class}
\label{global:completion}

This section completes the old free map and the active block to a
polynomial family with arbitrarily small metric error, repairs it
exactly, and identifies the resulting boundary class on the core.

Let $H$ be the actual old free map, $b$ the exact active free block,
and $\nu$ the actual horizontal normal frame.
Proposition~\ref{global:shared-normal} places these in the physical
space $V_0\oplus\R^{28}$ by means of the isometries $\Phi_y$.
Write
\[
 F_0=(H,b),\quad Z=\Phi_y(\nu a),\quad
 F_\epsilon=F_0+\epsilon Z+
                 \sum_{j=2}^{P}\epsilon^j W_j.
\]
The source and all coefficients are fixed before $\epsilon$ is
chosen. The zeroth-order active metric is the full prescribed active
metric, not that metric minus $\Gamma_A(a)$.

\begin{proposition}[Arbitrary finite precision]
\label{global:finite-completion}
For every finite $P$, the coefficients can be chosen on the whole
original source so that
\[
 \Gamma_{E\oplus A}(F_\epsilon)-(h_E\oplus h_A)
                  =O(\epsilon^{P+1})
\]
in every fixed full derivative norm. The true best-phase margin is
at least $c\epsilon$ for small $\epsilon$. On the protected core
collar the specified rank-$(n-1)$ bundle $E_v\oplus A$ is free,
with the prescribed complete class.
\end{proposition}
\begin{proof}
The field $Z$ is perpendicular to the complete pure old and active
columns, hence $D\Gamma_{F_0}Z=0$.
Horizontality and Proposition~\ref{global:shared-normal} also give a
zero mixed row in $\Gamma(Z)$. The two independent pure free-block
pairing inverses choose $W_2$ with
$D\Gamma_{F_0}W_2=-\Gamma(Z)$.

Suppose the metric is correct through order $r-1$, $r\ge3$,
and write $e^{[r]}$ for its next coefficient. A change
$W_{r-1}\mapsto W_{r-1}+\Phi_yv$, with $v$ in the residual
normal bundle, leaves the preceding equation unchanged. Its new
mixed contribution at order $r$ is
\[
 d_AT-2B^*v,\qquad
 T_\alpha=\left\langle
              \sum_a a_a\nabla_{e_\alpha}\nu_a,v\right\rangle,
 \quad B=U\circ(\operatorname{Id}_E\otimes d_Aa).
\]
We use the periodic differential inverse of
Proposition~\ref{analytic:critical-inverse} to solve
\[
 B^*v+d_Af=\tfrac12 e^{[r]}_{\rm mixed}.
\]
The new mixed error is then $d_A(T+2f)$. Prescribe
$\langle H_\alpha,W_r\rangle=-T_\alpha-2f_\alpha$
and zero active first pairings. The second pairings in the pure
old and active free blocks then cancel their remaining symmetric
rows; these are global algebraic inverses. All other effects of
changing $W_{r-1}$ start after degree $r$, since $2r-2>r$.
This proves the induction on the compact periodic source; it
involves no choice of origin and no indefinite integration on a
Hopf circle.

At an active point, the five-planes in
$\operatorname{im}d_Aa\subset\R^7$ form a Grassmannian
of dimension five, which a complex bad-label set of dimension at most
four cannot cover. Choose a good real plane; if all real planes
were bad, their Zariski density would give the excluded coverage.
Project away the pure complete blocks and divide the mixed columns
by $\epsilon$. They converge to the injective restriction of
$U(\operatorname{Id}_E\otimes d_Aa)$ on this good plane.
Since the pure blocks are independent, the complete hyperplane jet has
a positive normalized margin. Compactness, with the maximum over
phases, gives a uniform margin $c\epsilon$ for the true normal
second form. On the core we use the already protected plane instead
of selecting a maximizing one; the compact activity homotopy gives
the specified complete class.
\end{proof}

Before applying the polynomial correction theorem, we use the product
slow collar fixed in the source preparation. The coefficient
bundle $E\oplus A$, its metric, the protected hyperplane, and the
leaf connection have radial pullback components there. Let
$\mathcal R$ be a fixed slow retraction, constant in the radial
variable on an inner collar and the identity outside a slightly
larger one, and apply it to the whole finite polynomial family:
replace $F_\epsilon$ by $F_\epsilon\circ\mathcal R$.
In product coefficient coordinates
$d\mathcal R(Y)=Y\circ\mathcal R$ for every leaf field $Y$, so
the complete leaf jets and the metric error of the new family are the
corresponding pullbacks. All full derivative estimates lose only
constants independent of $\epsilon$. The $c\epsilon$ phase
margin and the protected augmented complete class persist, the latter
also along the retraction homotopy. The resulting family and
prescribed partial metric have literal product collars. We double this
fixed slow source and its data, apply
Theorem~\ref{foundation:polynomial-repair} on the closed double,
and restrict to the original exterior. In particular, no extension
across a collar whose width depends on $\epsilon$ is needed.

To apply that theorem, first choose its entrance exponent
with phase exponent one and a full $C^2$ displacement exponent
strictly greater than one. Its reference finite derivatives are
bounded independently of $\epsilon$ for each fixed finite
construction. Choose $P$ above the resulting entrance exponent,
construct all coefficients, and then take $\epsilon$ small enough.
Exact repair gives an exterior selector in the same target with
$C^2$ displacement $o(\epsilon)$. The phase and normalized complete
collar injections persist. Constant prefactors may depend on $P$;
since they are fixed before $\epsilon$ is selected, the choices are
not circular.
If a literal product collar is required after correction, precompose
once more with a fixed retraction supported inside the collar where
the reference family is radially constant. This preserves the exact
prescribed metric and changes the $C^2$ distance from that reference
only by a fixed factor, so the distance remains $o(\epsilon)$.

\subsection{The actual complete boundary class}

On the core sphere boundary the normalized limiting hyperplane
injection is
\begin{equation}
 J_{E_v}H\ \oplus\ J_Ab\ \oplus
 T_Q(\operatorname{Id}_{E_v}\otimes d_Aa).
 \label{global:boundary-injection}
\end{equation}
This expression is obtained by triangular elimination of pure
components and multiplication of mixed columns by the positive
scalar $\epsilon^{-1}$; both operations are homotopies through
injections. First reverse the protected activity homotopy while
holding the actual whole-core tensor fixed. Next reverse the
supplied horizontal-frame homotopy while holding the standard
activity fixed. Transport the old complete class to its slow
injection and contract the complete active class, including its
cofactor normal, by Proposition~\ref{global:compressed-active}.
The whole mixed block stays injective throughout. The endpoint is
\[
 U_0\kappa_v\oplus A_+|_{J(A)\oplus(E_v\otimes A)}.
\]
This is the complete injection in
Proposition~\ref{global:source-transports}. The whole-$Q$ derivative
enters only as algebraic class data; we make no claim about an actual
derivative of the old map in the missing $Q/E_v$ direction.

We also retain the old $L$ first column. In the active standard block
it is independent of $J(A)$ and perpendicular to the other standard
blocks, so the same homotopy extends the augmented injection
$J(H)\oplus L$. Lemma~\ref{global:source-coefficients} extends
the coefficient injection of $H$ across the core disk while retaining
the separate $L$ coefficient. The resulting coefficient distribution
on the Hopf source is vertical and integrable, since all its
coefficients depend only on the slow base. Place the complete
boundary homotopy in an inner radial annulus and keep the actual
complete jet fixed on the protected outer collar. After removing the
prospective new line inputs, apply the relative free realization
Theorem~\ref{foundationF:realization} to the hyperplane $H$ with its actual
incoming complete collar jet. This gives an exact $H$-free fill. Literal radial
collars can be arranged by slow retractions, which preserve all
leaf derivatives and metrics. The exterior is unchanged on the
outer annulus, and its full metric remains exact there.

\begin{lemma}[Two normal line copies after the fill]
\label{global:two-normal-lines}
Suppose the physical target is $\R^{s_n+C}$ and
$C-1>\dim P$. After this relative fill there is an isometric
copy of $2L$ perpendicular to the complete actual $H$ jet and to a
unit augmented line $e(L)$. This line can be chosen to equal the
actual old unit $L$ first derivative on the peeling annulus.
\end{lemma}
\begin{proof}
Since $j_{n-1}=s_n-1$, the slow complement to the extended
augmented injection $J(H)\oplus L$ has rank $C$.
The noninjective locus for a map from $2L$ to this complement has
codimension $C-1>\dim P$. General position over $P$ therefore
supplies a monomorphism, and polar normalization makes it isometric.
Pull these slow data back to the fast source and transport them
through the retained complete free homotopy. Rank avoidance is
applied only on the slow base, not on the much larger fast source.

On the fixed collar we choose the transported normal representative to
equal the nonzero complete-normal projection of the old $L$ first
column, multiplying its unit representative by the positive norm
of that projection.
To recover the actual unit first column, add its component in the
complete $H$ span, extend that component by a cutoff into the tube,
and keep the complete-normal component nonzero. The added component
is perpendicular to the first $H$ columns, since the old metric is
exact on the annulus, and it may be extended inside that subbundle.
Normalize the resulting nonzero line. The selected $2L$ is
perpendicular to both components, so this modification preserves
its orthogonality and gives the required actual annular unit line.
All steps are invariant under sign transitions of $L$.
\end{proof}

At $C=28$ the rank-failure codimension is $27>5$.
Theorem~\ref{global:line-exact} applies to these data and supplies
the final exact selector in the same physical target.

\section{Absorbing the surviving line in the same target}
\label{global:line-absorption}

We construct a supported normal loop for an arbitrary metric line
bundle on the corank-one core. The intermediate twisted source is
used only over the core tube. Signed integer transport then produces a
single global map on ordinary Hopf inputs, to which one final
nonrelative repair is applied.

\subsection{A contact family with line-bundle coefficients}

Let $L$ be a metric real line bundle over a compact closed base $P$.
For $C\ge2$ put
\[
 Z_C(L)=S(\varepsilon^C\oplus L^C),
 \qquad A(z)=-z.
\]
Its unoriented Hopf distribution is canonically the pullback of $L$.
In a unit frame $\ell$ of $L$, identify a point with $z=u+iv$;
changing $\ell$ to $-\ell$ changes the local coordinate $z$ to $\bar z$ and the
period-one generator $X_\ell$ to $-X_\ell$.
Orbit averaging is independent of orientation. The zero-mean primitive
$I_X$ changes line parity: using $L^2\cong\varepsilon$, it sends scalar
functions to $L$-valued functions and $L$-valued functions to scalars.

For a zero-mean function in a local unit frame, the primitive is
\[
 I_Xh(z)=\int_0^1 t h(R_tz)\,dt.
\]
It satisfies $XI_Xh=h$ and $\overline{I_Xh}=0$. Reversing the
orientation changes its sign, which gives the stated line parity.

\begin{lemma}[Twisted finite strict contact families]
\label{global:twisted-contact}
For every finite $d$ there is a small parameter neighborhood of the
zero section of
\[
       \varepsilon^d\oplus L^d\oplus L
                \quad\hbox{with variables }(q,p,\tau)
\]
and a smooth family of sections $a(q,p,\tau,z)$ of $2L$ over
$Z_C(L)$ such that, in every unit frame of $L$,
\begin{align}
 |X_\ell a|&=1,&\overline a&=0,&
 \overline{a\wedge X_\ell a}&=0,\label{eq:absorbed-TW1}\\
 \overline{\langle d_{q,p,\tau}a,X_\ell a\rangle}
      &=d\tau-\sum_{j=1}^d p_jdq_j.\label{eq:absorbed-TW2}
\end{align}
Equation \eqref{eq:absorbed-TW2} is an identity of $L$-valued one-forms. The
parameter dependence is smooth over the compact quotient by the
Hopf circles. On the Legendrian family $p=0,\tau=0$, the
$q$ derivatives are $2L$-valued and the $p$ derivatives are
ordinary $\R^2$-valued; these parities are part of the
assertion.
\end{lemma}

\begin{proof}
\emph{A global unit-speed zero-area base selector.}
Pass to the quotient $Z_C(L)/\{1,A\}$ and let $\gamma_A$
be the sign line of its double cover. On this quotient use the
flat metric rank-two bundle
\[
                         L\oplus(L\otimes\gamma_A).
\]
The Hopf line descends and is still isomorphic to $L$. The open
relation that the covariant derivative along this line be nonzero is
ample, since its nontrivial principal slices are punctured real planes.
It has a global formal section with zero value whose derivative
from the Hopf line into the first $L$ factor is the identity.
Theorem~\ref{global:ample} supplies an actual section.

Lift it to $Z_C(L)$ and use the canonical trivialization of the
pulled-back sign line. The lift is a section of $2L$ satisfying
\begin{equation}
              a(Az)=R a(z),\qquad R=\operatorname{diag}(1,-1),
              \qquad |X_\ell a|>0.\label{eq:absorbed-TW3}
\end{equation}
Intrinsic arclength normalization is independent of the local
orientation: speed and mean length are scalars, and the primitive
of the normalized speed defect is $L$-valued, as required
for an orbit shift. Normalization preserves \eqref{eq:absorbed-TW3}, as does subtraction of
the orbit mean. We obtain a centered unit-speed base selector.
Its signed-area integrand changes sign under $A$, so its orbit
area is zero. The construction requires no equivariant
convex integration at fixed points of complex conjugation, since the
only quotient used is the free half-period quotient.

Write locally $v=X_\ell a$ and $n=Jv$. Both are ordinary
$\R^2$-valued functions, unchanged when the unit frame of
$L$ changes. Put $X_\ell v=\kappa n$; then $\kappa$ is
$L$-valued. On every Hopf fiber sphere the unit velocity map has
zero turning number, since that sphere is simply connected.
Consequently $\bar\kappa=0$. The function $k_2=\overline{\kappa^2}$ is a positive scalar basic function
with a positive compact minimum: if the curvature vanished on an orbit,
its unit tangent would be constant, contradicting the zero mean of
the derivative of a closed curve.

\emph{Uniform contact tangent pairs with the correct parity.}
Choose a smooth scalar cutoff $\eta=\eta(v_1)$ supported where
$v_1>\delta>0$ and positive where $v_1>2\delta$, with
$2\delta$ below the minimum, over all orbits, of
$\max_{\rm orbit}v_1$. That minimum is positive, because a closed
unit-speed planar curve cannot have $v_1\le0$ everywhere, nor
can $v_1$ vanish identically. Moreover,
\begin{equation}
                  w_0=\overline{a_2^2\eta^2v_1}>0
                  \label{eq:absorbed-TW4}
\end{equation}
on every orbit, hence uniformly. Indeed, if $a_2$ vanished on the
nonempty open set $v_1>2\delta$, then there $v_2=Xa_2=0$
and unit speed would force $v_1=1$. Such a set cannot have a
boundary at $v_1=2\delta<1$, and it cannot be the whole closed
orbit. This proves the strict positivity in \eqref{eq:absorbed-TW4}.

For distinct positive integers $c_j$ and large $K$ use
\begin{equation}
 h_{q,j}=a_2\eta\cos(Kc_j a_1),\qquad
 h_{p,j}=a_2\eta\sin(Kc_j a_1).
 \label{eq:absorbed-TW5}
\end{equation}
The first is $L$-valued and the second scalar. Both are odd under
$A$, because $a_1$ and $v_1$ are even and $a_2$ is odd.
For either choice let
\begin{equation}
 \beta_h=h-\bar h
                 -\kappa\frac{\overline{\kappa h}}{k_2},
 \qquad \alpha_h=I_X(\kappa\beta_h),
 \qquad u_h=\alpha_hv+\beta_h n
                 -\overline{\alpha_hv+\beta_h n}.
 \label{eq:absorbed-TW6}
\end{equation}
For $h_q$ both $\alpha_h$ and $\beta_h$ are $L$-valued, and
for $h_p$ both are scalar, so these formulas produce
the stated $q$ and $p$ tangent parities. They satisfy
$\bar\beta_h=\overline{\kappa\beta_h}=0$, and hence define
unit-speed tangent vectors with
$\overline{\langle u_h,v\rangle}=0$.

All corrections preserve the half-period symmetry:
$\kappa$ and $\beta_h$ are odd under $A$, $\alpha_h$ is
even, $v(Az)=Rv(z)$, and $n(Az)=-Rn(z)$, so
$u_h(Az)=Ru_h(z)$. In particular every finite linear
combination of the allowed tangent vectors preserves \eqref{eq:absorbed-TW3},
and therefore preserves zero signed area exactly, not only to first
order.

On the support of $\eta$, $X_\ell a_1=v_1>\delta$.
Repeated integration by parts in the Hopf field, whose phase derivative
is bounded below on the support of $\eta$, gives, uniformly on the compact quotient,
\begin{equation}
 \overline{\langle u_{q,j},X_\ell u_{p,j}\rangle}
      =\frac{Kc_j}{2}w_0+o(K).
 \label{eq:absorbed-TW7}
\end{equation}
Pairings between different frequencies, and pairings of the same type, are $o(K)$.
These estimates are independent of the unit frame: changing it
changes $a_1$ and $X$ together, and the two parameter parities
compensate. For the orbit one-form
$\lambda=\overline{\langle da,X_\ell a\rangle}$, the exterior
derivative on two commuting tangent variations is
\[
 d\lambda(u_q,u_p)
       =-2\overline{\langle u_q,X_\ell u_p\rangle}.
\]
Divide both vectors of the $j$th pair by $\sqrt{Kc_jw_0}$ and
reverse the sign of its $p$ vector. Equation \eqref{eq:absorbed-TW7} then makes
$d\lambda$ close to the canonical $L$-valued form
$\sum_jdq_j\wedge dp_j$ on $\varepsilon^d\oplus L^d$.
The sign reversal respects all line parities and the half-period
symmetry. Relabel these normalized vectors as $u_{q,j},u_{p,j}$.

A smooth basic bundle automorphism makes this skew form exactly
canonical. One intrinsic construction joins it to the canonical
form by a short linear path $\Omega_t$ and solves the linear
matrix transport with
$-\tfrac12\Omega_t^{-1}\dot\Omega_t$; the two $L$
factors cancel, so this is a globally defined ordinary bundle
endomorphism. The construction also shows that the normalization
commutes with every sign transition of $L$.

\emph{Integrating the finite family and normalizing the contact form.}
Form the actual family
$g_{q,p}=a+\sum q_j u_{q,j}+\sum p_j u_{p,j}$.
The products $p_j u_{p,j}$ are $2L$-valued, so this family is global.
It satisfies \eqref{eq:absorbed-TW3}, has nonzero Hopf derivative for sufficiently
small parameters, and has zero area by the half-period symmetry.
Intrinsic speed normalization, division by orbit length, and
centering preserve these properties and leave its tangent
vectors at zero unchanged. Append an orbit shift $\tau\in L$.
The resulting finite parameter one-form is
$d\tau+\lambda(q,p)$, where $\lambda$ is $L$-valued and
$d\lambda$ is symplectic near zero on the parameter fibers.

Apply the ordinary finite-dimensional radial-primitive Moser argument
fiberwise to make $d\lambda$ canonical, and remove the resulting
closed difference in $\lambda$ by a change of $\tau$. The argument
is global on the parameter bundle: the path of $L$-valued forms,
its radial primitive, and the inverse form defining the Moser
vector field are invariant under the simultaneous transitions
$p\mapsto-p$, $\tau\mapsto-\tau$, and $\lambda\mapsto-\lambda$.
Compactness gives one common small parameter neighborhood. This
proves \eqref{eq:absorbed-TW2}, with all dependence smooth on the whole
twisted sphere bundle, without trivializing any nontrivial line bundle.
\end{proof}

\subsection{The geometric data for absorption}

Let $X_0$ be the completed old Hopf source over the closed slow base.
On a core tube assume a metric splitting $V=H\oplus L$, where $L$ is a metric line bundle and $\rank H=n-1$.
We work in a local unit frame of $L$ and track the sign changes below. Write $Y_i$ for local commuting coefficient
fields of $H$, and $Y_0$ for the old coefficient field of that
unit section. All their coefficients depend only on the slow
base, so they commute in every such local frame.

Suppose the completed old map $F_0:X_0\to\R^N$ is
exact and phase regular off the tube, is $H$-free and
$H$-isometric throughout the tube, and remains the original exact
rank-$n$ map on its peeling annulus. Let $\sigma$ be a slow
function equal to zero on an outer neighborhood and to $\pi/2$ on
the inner filled region, and put
\[
                       \chi=\sin\sigma,
                       \qquad c=\cos\sigma.
\]
The support of $\chi$ lies inside the tube. Choose a second slow
cutoff $\beta$, supported in a larger tube and equal to one on a
neighborhood of $\operatorname{supp}\chi$.
These slow cutoffs and their collar supports are fixed before the
common Hopf sphere size is varied.

We require the following augmented normal data, supplied by the
complete boundary-class argument. There is a smooth unit field $e$
orthogonal to the first $H$ columns, with $J_HF_0\oplus e$
injective, and an isometric bundle map $\nu:2L\to\varepsilon^N$, represented locally by two orthonormal fields $\nu_1,\nu_2$ orthogonal
to all columns of $J_HF_0\oplus e$. On the region
where $c\ne0$ and $\chi$ may vary, $e=Y_0F_0$ and the old
rank-$n$ map is still exact. Thus, wherever it is used,
\begin{equation}
                        cY_0F_0=ce.
 \label{eq:absorbed-L5}
\end{equation}
Only this actual augmented jet and its two actual normal fields are
required. Lemma~\ref{global:two-normal-lines} constructs them from
the standard complete class by rank avoidance on the slow core and
transport through the complete boundary homotopy.

For the finite construction we use the twisted sphere bundle $Z_C(L)$. Instead of imposing an isometric
coefficient embedding at this intermediate stage, we use the fixed
coefficient map with $H$ unchanged and line coefficient
\begin{equation}
                       cY_0+\beta X_{\rm new}.
 \label{eq:absorbed-L6}
\end{equation}
It is smooth and injective everywhere. On the wave region
$\beta=1$; on its complement where $\beta$ changes,
$\chi=0,c=1$ and all maps below are independent of the twisted
sphere. The coefficient metric is uniformly comparable to the
original one, and no division by $\sin\sigma$ occurs.

Choose an actual smooth map $j:X_0|_{\rm tube}\to\R^d$
whose derivative on $H$ is injective; for instance, an ordinary embedding of this
compact source into a sufficiently large Euclidean space. Rescale its image into the small $q$-ball of
Lemma~\ref{global:twisted-contact}. The parameter dimension
$d$ is internal to the curve family; it is neither a physical target
dimension nor an additional Hopf slot. Put
\begin{equation}
 a(x,z)=a(j(x),0,0,z),\quad v=Xa,\quad n_a=Jv,
 \quad Z=\nu a=\nu_1a_1+\nu_2a_2.
 \label{eq:absorbed-L7}
\end{equation}
The profile is centered and has zero area. Since the skew
connection matrix $\nu^*d\nu$ takes values in $\mathfrak{so}(2)$,
its contribution to an orbit mean is proportional to signed area.
Equation \eqref{eq:absorbed-TW2} therefore gives, for every old derivative $Y$,
\begin{equation}
       \overline{\langle YZ,XZ\rangle}=0,
       \qquad \overline Z=0,
       \qquad |XZ|=1.
 \label{eq:absorbed-L8}
\end{equation}

\subsection{Arbitrary finite periodic completion, including the cutoff}

\begin{proposition}[Finite completion in the existing target]
\label{global:line-finite}
For every finite integer $L\ge2$ there are fixed smooth coefficient
maps $F_1,\ldots,F_L$ on the old source fibered with the twisted sphere,
taking values in the same $\R^N$, such that
\begin{equation}
 F_1=\chi Z,\qquad F_r\in\chi C^\infty,
                 \qquad \overline{F_r}\in\chi^2 C^\infty,
 \label{eq:absorbed-L9}
\end{equation}
and the actual maps
\begin{equation}
 F^{[L]}_\epsilon(x,z)
       =F_0(x)+\sum_{r=1}^L\epsilon^r F_r(x,P_Tz),
       \qquad \epsilon=T^{-1},\quad T\in\mathbb N,
 \label{eq:absorbed-L10}
\end{equation}
have partial metric error $O(\epsilon^L)$ before observation
derivatives. Here $P_T$ is the normalized coordinate power map,
so $(P_T)_*X=T X$. In any fixed full source atlas, for every
fixed observation order $J$,
\begin{equation}
 \|\Gamma_D(F^{[L]}_\epsilon)-g\|_{C^J}
       \le C_{J,L}\epsilon^{L-J},
 \qquad
 \|F^{[L]}_\epsilon\|_{C^J}
       \le C'_{J,L}(1+\epsilon^{1-J}).
 \label{eq:absorbed-L11}
\end{equation}
The best-phase margin is bounded below independently of small
$\epsilon$. Every coefficient vanishes outside the wave tube.
\end{proposition}

\begin{proof}
It suffices first to work with formal powers of $\epsilon$, treating
the new field in \eqref{eq:absorbed-L6} on the wave region as
$D_0=cY_0+\epsilon^{-1}X$. The leading line tangent is
\[
                         w=ce+\chi\nu v.
\]
It is a unit vector orthogonal to the first $H$ columns, because
$c^2+\chi^2=1$ and $e\perp\nu$. The leading metric is
therefore exactly $g$. Also $F_1$ is orthogonal to the complete
$H$ jet, so its linear pure-$H$ metric variation is zero.

At order $r\ge1$ the mixed, line, and next pure-$H$
coefficients have the triangular form
\begin{align}
 E^{\rm mix}_{r,i}
       &=X\langle Y_iF_0,F_{r+1}\rangle+C_{r,i},\label{eq:absorbed-L12}\\
 E^{\rm line}_{r}
       &=2\langle w,XF_{r+1}\rangle+D_r,\label{eq:absorbed-L13}\\
 E^H_{r+1}&=\mathcal L_HF_{r+1}+Q^H_{r+1},\label{eq:absorbed-L14}
\end{align}
where $C_r,D_r,Q^H_{r+1}$ depend only on the coefficients through
$F_r$. Here
\[
 (\mathcal L_HW)_{ij}
  =Y_i\langle Y_jF_0,W\rangle
   +Y_j\langle Y_iF_0,W\rangle
   -2\langle Y_iY_jF_0,W\rangle.
\]
These formulas follow by expanding the quadratic metric;
the negative power occurs only in the displayed $X$ derivative.

We retain the ideals in \eqref{eq:absorbed-L9} throughout. They imply
\begin{equation}
 C_r,D_r\in\chi C^\infty,\qquad
 \overline{C_r},\overline{D_r}\in\chi^2 C^\infty,
                  \qquad Q^H_{r+1}\in\chi^2 C^\infty.
 \label{eq:absorbed-L15}
\end{equation}
Indeed, all quadratic terms contain two factors in $\chi C^\infty$.
The only linear terms involve fixed old derivatives of $F_r$, and
their averages contain $\overline{F_r}\in\chi^2 C^\infty$.
All cutoffs are slow, so old leaf derivatives and $X$ preserve these
ideals and commute with orbit averaging. These are identities in
smooth ideals, not only pointwise big-O estimates.

At the initial step $r=1$, the mixed mean vanishes without a
correction:
\[
 C_{1,i}=-2c\chi\langle Y_ie,Z\rangle
                +\chi^2\langle Y_iZ,XZ\rangle,
\]
whose average is zero by \eqref{eq:absorbed-L8}. Likewise
\[
 D_1=2c^2\chi\langle e,Y_0Z\rangle
                +2c\chi^2\langle XZ,Y_0Z\rangle
\]
has zero mean, by centering and \eqref{eq:absorbed-L8}.

For $r\ge2$ we first kill the mixed mean by changing $F_r$ in
a leading-kernel direction. Write $b_j=\partial_{p_j}a$ on the
Legendrian $q$-family. For a basic section $\zeta(x,[z])\in L^d$
put
\begin{equation}
                   V_r=\chi\nu\sum_j b_j\zeta_j.
 \label{eq:absorbed-L16}
\end{equation}
It is orthogonal to $J_HF_0\oplus e$, is centered, and satisfies
$\langle w,XV_r\rangle=0$ by the unit-speed derivative identity
in Lemma~\ref{global:twisted-contact}. Thus adding it to
$F_r$ preserves all previously canceled rows, including the pure-$H$
row at order $r$ and the mixed and line rows at order $r-1$.

Its change to the mixed mean at order $r$ is
\begin{equation}
       \delta\overline{C_{r,i}}
                         =-\chi^2\,Y_i j\cdot\zeta.
 \label{eq:absorbed-L17}
\end{equation}
To verify this, note that the terms involving the old line tangent
are $-2c\langle Y_ie,V_r\rangle$, whose mean is zero because
$V_r$ is centered. The remaining terms are $\chi$ times
\[
 \overline{\langle Y_iZ,XV_r\rangle
                         +\langle Y_iV_r,XZ\rangle}.
\]
The normal-frame connection contributions are derivatives of the
zero signed-area tensor and hence vanish. What remains
is the variation of the pulled-back contact one-form \eqref{eq:absorbed-TW2}, which
at $p=0,\tau=0$ is $-\chi\,Y_i j\cdot\zeta$.
Derivatives of $\zeta$ are multiplied by the vanishing coefficient
of $dp$ in \eqref{eq:absorbed-TW2}, so none survives. This proves \eqref{eq:absorbed-L17}.

Since $d_Hj$ is injective, its adjoint maps $\R^d$ onto
$H^*$ and has a smooth algebraic right inverse. Divide the known
mixed mean by its smooth factor $\chi^2$ in \eqref{eq:absorbed-L15}, and choose
$\zeta$ by that right inverse so that the new mixed mean is zero.
The division takes place in the smooth ideal and therefore introduces
no singularity at $\chi=0$. The new coefficient $F_r+V_r$
still satisfies both ideals in \eqref{eq:absorbed-L9}. From now on we use this updated
$F_r$ and recompute the known line coefficient $D_r$ and the next
pure-$H$ coefficient $Q^H_{r+1}$; \eqref{eq:absorbed-L15}
still holds, including any quadratic terms created when $r=2$.

Set the first $H$ pairings for $F_{r+1}$ to
\begin{equation}
                  \alpha_i=-I_X C_{r,i}.
 \label{eq:absorbed-L18}
\end{equation}
They lie in $\chi C^\infty$ and have zero mean. Put
$h=-D_r/2$ and write $\bar h=\chi^2 h_0$ smoothly.
For the current unit planar loop let
$Xv=\kappa n_a$ and $k_2=\overline{\kappa^2}>0$.
Define
\begin{equation}
 b=-\kappa h_0/k_2,
 \qquad u=I_X(h+\chi^2\kappa b),
 \qquad W_{\rm line}=uw+\chi b\nu n_a.
 \label{eq:absorbed-L19}
\end{equation}
The primitive is defined because its input has zero mean, and
the formula involves no division by $\chi$. Since
$Xw=\chi\kappa\nu n_a$,
\[
                  \langle w,XW_{\rm line}\rangle
                     =Xu-\chi^2\kappa b=h.
\]
This solves \eqref{eq:absorbed-L13}. The vector $W_{\rm line}$ is orthogonal
to every first $H$ column. It lies in $\chi C^\infty$, and
its mean lies in $\chi^2 C^\infty$ because $\bar u=0$,
$u\in\chi C^\infty$, and
$\overline{\kappa n_a}=\overline{Xv}=0$.

Use the algebraic pairing inverse of the augmented injection
$J_HF_0\oplus e$ to choose $W_H$ in its column span with
\begin{align*}
 \langle Y_iF_0,W_H\rangle&=\alpha_i,\\
 \langle e,W_H\rangle&=0,\\
 \langle Y_iY_jF_0,W_H\rangle
 &=\tfrac12(Y_i\alpha_j+Y_j\alpha_i+Q^H_{r+1,ij})
             -\langle Y_iY_jF_0,W_{\rm line}\rangle.
\end{align*}
Then $F_{r+1}=W_H+W_{\rm line}$ solves \eqref{eq:absorbed-L12}--\eqref{eq:absorbed-L14}.
Indeed, $W_H\perp\nu$ and $\langle e,W_H\rangle=0$,
so $\langle w,XW_H\rangle=0$, and the pure-$H$ pairing formula
gives $\mathcal L_HF_{r+1}=-Q^H_{r+1}$.
The pairing inverse is independent of the twisted sphere. Its prescribed
first pairings have zero mean, and its prescribed second pairings have
mean in $\chi^2 C^\infty$. Consequently $W_H$, and therefore
$F_{r+1}$, satisfies both ideals in \eqref{eq:absorbed-L9}. This completes the
finite induction.

After constructing the coefficients through $F_L$, all pure-$H$ coefficients through
order $L$ and all mixed and line coefficients through order $L-1$
vanish, so the remaining metric polynomial starts at order
$\epsilon^L$. The normalized power map has full derivative
bounds $\|P_T\|_{C^J}\le C_J(1+T)^J$. The chain
rule applied to the finitely many fixed coefficients proves \eqref{eq:absorbed-L11}.
The coefficient is chosen after the observation order is fixed.

Finally, the first $H$ columns and second $H$ columns differ from those
of $F_0$ by $O(\epsilon)$ in value, while the line tangent is
$w+O(\epsilon)$. At $\chi=0$ the augmented old injection
$J_HF_0\oplus e$ protects the phase. At $\chi>0$ the line
has a nonzero component in the normal plane $\nu$, and at
$\chi=1$ it lies in that plane. Thus $J_HF_0$
together with $w$ is injective everywhere, with a uniform compact
margin. Projection off the full first tangent span preserves
injectivity of the normal second form on $\Sym^2H$, and
the $O(\epsilon)$ perturbation retains a fixed positive margin.
Off the tube the original phase-regular map is unchanged. The
large pure-line second derivative does not enter this phase check.
\end{proof}

\emph{Independence of the local orientation.}
Under a change of unit frame of $L$, the functions $a$, $\partial_q a$
are $2L$-valued, while $v$, $Jv$, and $\partial_p a$ are ordinary
two-vectors. The curvature $\kappa$ and the old line columns $e,w$
are $L$-valued. The mixed error $C_r$ belongs to $H^*\otimes L$,
and its primitive $-I_XC_r$ belongs to $H^*$. The contact parameter
$\zeta$ belongs to $L^d$, and in the line solve $b$ and $u$ belong to
$L$. Consequently $V_r$, $uw$, $\chi b\nu Jv$, and every
coefficient $F_r$ are ordinary ambient vectors, and all formulas in
the finite induction descend over the nontrivial line.
The plane connection is $\mathfrak{so}(2)$-valued with transition
$-I_2$; its orbit mean is removed by the zero signed-area identity.
This proves the finite completion for arbitrary metric lines.

\subsection{Signed transport to ordinary Hopf factors}

The intermediate twisted sphere need not extend outside the core tube,
and we eliminate it before exact repair. Choose the fixed inclusion
$I_L:L\hookrightarrow\varepsilon^6$ provided by the active bundle
and add six ordinary Hopf factors with coefficient
$\beta I_LP_L$; keep the old $H$ coefficient and $c$ times the old
$L$ coefficient. This gives a fixed, uniformly injective coefficient
map $A_0$, since $\beta=1$ on the support of $\chi$ and $c=1$
where $\beta$ can decrease to zero.

Fix the original sphere size $h$. A finite colored mesh of the slow
core at scale $T^{-1}$ can be chosen with a fixed number $a_0$ of
colors, disjoint supports within each color, and a squared partition
of unity $\sum_a\rho_a^2=1$. For example, fixed coordinate grids
with uniformly enlarged boxes have bounded intersection degree, and
a fixed finite atlas together with a coloring of this bounded-degree graph
provides the construction. In fully scaled slow coordinates all
cutoff derivatives are uniformly bounded. Use unit line frames
$\ell_a$ from one fixed trivializing atlas and put
$l_a=I_L\ell_a\in S^5$. Round $Tl_a$ at the center of its mesh
box to an integer row $Q_a\in\Z^6$.

For an integer row $Q$, the tensor product of normalized coordinate
power maps, with conjugate powers for negative entries and a fixed
unit vector for zero entries, is a unit map $\Phi_Q$ satisfying
\[
 X_i\Phi_Q=2\pi iQ_i\Phi_Q,\qquad
 \|\Phi_Q\|_{C^j}\le C_j(1+|Q|)^j.
\]
The polynomial derivative estimate follows by
putting $m_z=\max|z_i|\ge h^{-1/2}$. A derivative of order
$a$ of the numerator of a normalized power, divided by its norm,
is at most
\[
 C_a q^a\frac{|z_i|^{q-a}}{\|(z_1^q,\ldots,z_h^q)\|}
       \le C_a h^{a/2}q^a.
\]
Differentiating the normalization gives the stated bound inductively;
the finitely many $q<a$ are absorbed into the constant.

In each color block form
\[
 \sum_{a\text{ of that color}}\rho_a
       \bigl(\operatorname{Re}\Phi_{Q_a},
                       \ell_a\operatorname{Im}\Phi_{Q_a}\bigr).
\]
The disjoint supports and the squared partition produce a unit map
\[
 W_T:P\times(S^{2h-1})^6\longrightarrow
 Z_{h_*}(L),\qquad h_*=a_0h^6.
\]
The intermediate size $h_*$ is independent of $T$.
Changing a local line orientation changes both the signed frequency
row and the complex structure, and preserves the ideal derivative.

On a mesh support the rounding estimate is
$Q_a/T-l_a=O(T^{-1})$. For scaled slow coordinates
$u=T(b-b_a)$, every nonzero multi-index satisfies
\[
 \partial_u^\alpha(Q_a/T-l_a)
           =-T^{-|\alpha|}\partial_b^\alpha l_a.
\]
Thus the error is $O(T^{-1})$ in every fixed full scaled norm,
including cutoffs and all projective variables. The frequency rows
are constant on each support and are never differentiated as
rounded functions of $b$. The line field determined by $I_L$,
divided by $T$, acts on $W_T$ as the twisted Hopf field up to that
error, through every fixed leaf-jet order.

Construct the contact family and all finite coefficients once on
$Z_{h_*}(L)$. Put $\epsilon=K_0^{-1}$, where $K_0$ is an integer
coil frequency, and let $P_{K_0}^{\rm tw}$ be the normalized
coordinate power on that twisted sphere; it is well defined because
coordinate powers commute with conjugation. Simultaneously apply
$P_T$ to every old Hopf factor. The actual map on the
ordinary source is
\begin{equation}
 G_{\epsilon,T}
 =F_0\circ P_T^{\rm old}
 +\sum_{r=1}^{L}\epsilon^r
   F_r\bigl(P_T^{\rm old}x,P_{K_0}^{\rm tw}W_T\bigr).
 \label{global:twisted-transport-map}
\end{equation}
Extend the sum by zero outside the tube. Smoothness follows
from $F_r\in\chi C^\infty$; no local exact solutions are
pasted together.

Scale every old, new, projective and slow source coordinate by
$T^{-1}$. For the possibly nonisometric $A_0$, use the images of
an orthonormal $V$ frame as leaf columns and complete them by an
orthonormal complementary frame. The resulting chart matrices and
their inverses have uniformly bounded condition numbers. Their transition
and inverse-transition derivatives and enlarged overlap degrees
are uniformly bounded. In particular these are atlases to which
Theorem~\ref{foundation:polynomial-repair} applies, regardless of mesh cardinality.
The chain rule gives, for every fixed $J$,
\begin{align}
 \|G_{\epsilon,T}\|_{C^J_{\rm scaled}}
     &\le C_{J,L}(1+\epsilon^{1-J}),
       \label{global:transport-reference}\\
 \|(\Gamma_D(G_{\epsilon,T})-T^2g)(Y/T,Y/T)\|_{C^J_{\rm scaled}}
     &\le C_{J,L}\epsilon^{L-J}
        +C'_{J,L}\epsilon^{-B_J}/T.
       \label{global:transport-error}
\end{align}
Here $B_J$ is finite; its value is immaterial because $T$ is chosen
after $\epsilon$. The reference exponent $1-J$ does not grow
with $L$: after the coefficients are fixed, the worst chain-rule
factor is $\epsilon K_0^J$. Comparison of first and second leaf jets
also preserves the fixed positive phase margin for sufficiently
large $T$.

\begin{lemma}[Changing an injective coefficient model]
\label{global:coefficient-transport}
Let
$A_0:V\to\varepsilon^{s_0}$ be a fixed injective coefficient map,
and suppose its ordinary Hopf models have exact phase-regular
selectors inducing the prescribed metric of $V$ for every
sufficiently large common sphere size. Let
$A_1:V\to\varepsilon^{s_1}$ be a fixed isometric coefficient map.
Then the $A_1$ models have exact phase-regular selectors in the same
Euclidean target.
\end{lemma}
\begin{proof}
The smooth rectangular matrix $C=A_0A_1^*$ satisfies $CA_1=A_0$.
For a fixed final sphere size $h$, apply the preceding colored mesh
construction to each row of $C$, rounding $TC$ on each support.
The signed tensor maps, in color blocks, send the $s_1$ original
spheres to $s_0$ ordinary spheres of one intermediate size
$a_0h^{s_1}$ independent of $T$. Choose the selector on this
intermediate source before choosing $T$.

The identity $CA_1=A_0$ gives the ideal first and second leaf jets
of the composed selector in the scaled frame $Y/T$. By the
calculation above, the rounding error is $O(T^{-1})$ in every fixed
full scaled norm. All reference bounds, phase margins, chart
constants and ellipticity bounds are uniform in $T$; they
may depend on the fixed intermediate selector. Apply
Theorem~\ref{foundation:metric-repair} with these fixed bounds and sufficiently
large $T$, and divide the repaired map by $T$. Its metric is
the prescribed metric of $V$, and all outputs lie in the
original target. The factor counts and coefficient maps were fixed
before $h$ varied, as required for assembly.
\end{proof}

\begin{theorem}[Supported absorption of an arbitrary metric line]
\label{global:line-exact}
Suppose the old
completed selector and its augmented injection $J_HF_0\oplus e(L)$
have the collar properties above, and that its complete normal
complement contains an isometric copy of $2L$. If $N\ge s_n+1$,
the last line is realized in the same $\R^N$, whether or
not $L$ is orientable. The result is one smooth selector on ordinary
Hopf factors, with exact metric and positive compact phase margin.
\end{theorem}
\begin{proof}
Fix the finite reference order $J_*$ and the repair exponents from
Theorem~\ref{foundation:polynomial-repair} before choosing the finite completion order.
Use reference growth exponent $J_*+1$, phase exponent zero, and any
fixed positive displacement exponent to obtain the required error
exponent $K$. Choose $L>K+440$ and construct all finite
coefficients on the intermediate twisted sphere of fixed size.
Choose a sufficiently small reciprocal integer
$\epsilon=K_0^{-1}$. Finally take $T$ larger than a sufficiently
high power of $\epsilon^{-1}$ so that the second term of
\eqref{global:transport-error}, through order $440$, is
$O(\epsilon^K)$ and the phase comparisons hold.

Equations~\eqref{global:transport-reference}--\eqref{global:transport-error}
satisfy all hypotheses of the uniform repair statement. One exact
repair on the whole ordinary source gives
$\Gamma_D(G^*)=T^2g$. Dividing by $T$ gives the desired exact
selector for $A_0$, and Lemma~\ref{global:coefficient-transport}
returns it to an isometric coefficient model. No additional target
coordinate is used. The order of choices is: repair orders
and exponents, finite precision, coil frequency, transport frequency,
and one final exact repair. Global tails of that final repair are
allowed because no further relative gluing is performed.
\end{proof}

\section{The global target and all source dimensions}
\label{global:dimension}

In this section we prove Theorem~\ref{paper:main} in all source dimensions.

\begin{proof}[Proof in dimensions at least sixteen]
Fix $n\ge16$ and put
\[
 q=7,\quad k=6,\quad m=n-6,\quad M=n-5,\quad r=n-4,
 \qquad c=5,\quad C_0=10.
\]
We choose a finite coefficient embedding of $TM$ and all slow source
data before varying the common Hopf sphere size. In this proof we
write $M^n$ for the manifold when it could be confused with the
exterior rank $M$.
The prepared-source inequalities are
\[
 2(m+2)>m+6,\qquad 5(m+1)+15>m+5,
 \qquad j_m>m+5.
\]
They hold for $m\ge10$. Proposition~\ref{global:prepared-source} gives
a core of dimension at most five, with the possibly nonorientable
line $L=J_cK$. Since the activity $k=6$ is even, there is no Euler
obstruction.

The principal algebraic model has dimension
\begin{equation}
 D_P=j_m+7+5(m+1)+10=j_m+5m+22=s_n+1.
 \label{global:principal-dimension}
\end{equation}
Place the old free map in a fixed physical hyperplane of dimension
$D_P-1$. The first rank-failure codimension for its complete
injection is $D_P-j_m=5m+22>n$, and a seven-frame in its complement
has first rank-failure codimension $5m+15>n$. These choices concern
the slow complete bundle $J_{\rm ext}$ fixed by the source transports.
The surplus over $j_m$ exceeds five, so
Theorem~\ref{foundationF:realization} gives the old actual map in
that complete class.

To apply the absolute form of Theorem~\ref{foundationF:realization}
on a closed source, we choose product slow collars before making this
first free realization. The exact normal form identifies the exterior
bundle on its inner collar with $E_v$ by fiberwise isometries; we use
a metric connection for the radial identifications. Consequently the
prescribed fiber metric has constant radial components in these
identifications, and the given metric on $V$ is unchanged.
Choose the coefficient injection and the complete formal injection
to be radial pullbacks on a smaller collar, retaining their
prescribed boundary values. Double the exterior slow base,
these bundles, and the formal data across that product collar.
The resulting Hopf source is a compact submersion over a closed
base, so the absolute realization theorem applies.
Restrict the exact free map to the exterior. Finally, compose in
the slow variable with a radial retraction that is constant on an
inner collar and the identity outside a larger product collar.
Since the coefficient fields are radial pullbacks there, their leaf
derivatives commute with this retraction. Its effect on the leaf
metric is pullback by the stated fiberwise isometries, so the
metric remains the prescribed one. The complete columns undergo
the corresponding pullback homotopy and remain injective.
This gives an actual product collar with the same target
dimension and complete formal class.

The counted normal ranks are $5r+5$ on the core and $5M+10$ on
the exterior. The core construction of Proposition~\ref{core:main}
is valid for $r\ge12$, and the exterior construction of
Theorem~\ref{ext:exterior} for
$M\ge9$. In our range $r\ge12$ and $M\ge11$.
After the four top copies the residual ranks are $r+5$ and
$M+10$. The exact boundary identity
\[
                         4+(r+5)=M+10
\]
accounts for all four omitted-line rows. The top-copy inclusion
failure codimensions are $r+6>5$ on the core and $M+11>n$
on the exterior.

Lemmas~\ref{global:protected-activity}--\ref{global:horizontal}
provide the compatible actual frame and activity, with complete
collars retained. The critical weak bound is
$\dim_{\C}\mathcal B\le4=q-3=k-2$, so
Proposition~\ref{analytic:critical-inverse} applies. The active block
has dimension $j_6+1=28$, and its cofactor normal shares one virtual
principal coordinate. The physical target is therefore
\begin{align*}
 N&=(D_P-1)+(j_6+1)=D_P+27\\
  &=j_m+5m+49=s_n+28.
\end{align*}
The shared coordinate is saved without deleting any algebraic normal
row.

Finite completion and repair produce the exact exterior selector.
The complete boundary homotopy supplies the relative $H$-free fill;
its rank is $j_{n-1}=s_n-1$, so its target surplus is $29$,
above the threshold in Theorem~\ref{foundationF:realization}.
The augmented complete bundle has rank $s_n$ and complement rank
$28$. Lemma~\ref{global:two-normal-lines} and
Theorem~\ref{global:line-exact} absorb the surviving line without
adding a physical coordinate. This yields an exact phase-regular
selector on the original ordinary coefficient model for every
sufficiently large fixed common sphere size. Applying
Corollary~\ref{foundation:selector-embedding} with base $M^n$, coefficient bundle $TM$,
and identity classifying map gives the desired embedding.

At the endpoint $n=16$ we have $m=10$, $M=11$, $r=12$,
$D_P=137$, and $N=164=s_{16}+28$. The source inequalities are
$24>16$, $70>15$, and $65>15$; the old complete and seven-frame
failure codimensions are $72$ and $65$. The boundary matching
is $4+17=21$, and the final two-line codimension is $27>5$.
Thus every inequality is strict at $n=16$.
\end{proof}

\subsection{The dimensions below sixteen}

\begin{proposition}[Two lower-dimensional constructions]
\label{global:small}
Every closed Riemannian $n$-manifold,
$n\ge2$, has an embedding with
\[
                    N\le s_n+n+\max(n,5).
\]
If every component has a nowhere-zero tangent field, then
\[
                    N\le s_n+\max(n,5)+1.
\]
\end{proposition}
\begin{proof}
The bundle $J(TM)$ has rank $j_n$.
The first noninjectivity stratum for a map to a trivial bundle of
rank $j_n+\max(n,5)$ has codimension
$\max(n,5)+1>n$, so general position gives a monomorphism.
The target is at least $j_n+5$, and
Theorem~\ref{foundationF:realization}, applied with base a point and distribution
$TM$, gives an exact free isometric immersion. The same-target
upgrade in Theorem~\ref{foundation:embedding-upgrade} gives an
embedding, since the target is at least $s_n+2$ in every case.

For the second bound, normalize the given tangent field and
write $TM=H\oplus\varepsilon^1$, with $\rank H=n-1$.
Choose a coefficient model for $H$ and one separate Hopf coefficient
for the line. General position embeds $J(H)$ in the trivial
bundle of rank $j_{n-1}+\max(n,5)$ over the original slow base, and
Theorem~\ref{foundationF:realization} supplies its exact free selector.
Lemma~\ref{global:twisted-contact} with a one-point base,
$L=\varepsilon^1$, $C=h\ge2$, and parameters
$q=p=\tau=0$ gives a map
$b_h:S^{2h-1}\to\R^2$ with $|Xb_h|=1$.
We use it as the selector for the separate line input and append its
two orthogonal target coordinates. The metric is the exact
orthogonal sum, and
the complete $H$ columns together with the first column of the new
line are independent. Hence the normal second fundamental form is injective
on $\Sym^2H$ with positive compact margin, and
Corollary~\ref{foundation:selector-embedding} gives
\[
 j_{n-1}+\max(n,5)+2=s_n+\max(n,5)+1.
\]
The distribution $H$ on the original manifold need not be
integrable, since its coefficient distribution on the Hopf source is
vertical and integrable.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{paper:main}]
For $2\le n\le14$, the first bound in
Proposition~\ref{global:small} has surplus at most $28$.
Every connected closed odd-dimensional manifold, orientable or not,
has Euler characteristic zero. Its tangent Euler obstruction with
orientation coefficients therefore vanishes, so it has a nowhere-zero
tangent field. By the second bound, dimension $15$ has surplus $16$.
A closed one-manifold is a finite disjoint union of metric circles;
planar circles of the prescribed lengths, translated apart, give
its isometric embedding. A closed zero-manifold is finite and
embeds in a line. Padding these targets if necessary covers
$n=0,1$. Together with the construction in dimensions at least sixteen, this proves the
theorem.
\end{proof}

\subsection{Quantifiers and scope}

The construction first fixes the slow bundles, their complete classes,
and the number of Hopf factors. For a fixed sufficiently
large common sphere size, it then chooses the active free block,
protected activity homotopy, normalized collar scale, and curvature
scale. Horizontal realization precedes the finite polynomial
activity perturbation and the periodic differential inverse.
The repair exponent is fixed before the finite metric precision, and
the finite coefficients before the small amplitude. For line
absorption, the finite precision precedes the coil frequency, which
precedes the signed transport frequency and the final repair.
A source sphere is never enlarged after it has been fixed.

The theorem concerns closed manifolds. An extension to noncompact
manifolds would require separate exhaustion and uniformity
arguments. The number $28$ is a universal upper bound on the
surplus in the closed case; we do not know whether it is optimal or
whether a different construction gives a smaller constant.

\section{The lower bound within the seven-label construction}
\label{limits:floor}
This section proves a lower bound for the full complex weak-label
condition imposed on the auxiliary whole-core tensor. It is not a
lower bound for isometric embeddings, and it does not apply to an
interface which protects only the activity used by the construction.

\begin{proposition}[Universal weak-label dimension]
Let $E$ have complex dimension $r$, let $q\ge3$, and suppose
$0\le c<2r$ and $c\le2q-5$. For any linear map
\[
      T:E\otimes\C^q\longrightarrow W,
      \qquad \dim W\le(q-2)r+c,
\]
its bad-label set
\[
 \mathcal B_T=\{H\in\operatorname{Gr}_{q-2}(\C^q):
                 \ker T\cap(E\otimes H)\ne0\}
\]
satisfies
\[
                         \dim\mathcal B_T\ge2q-5-c.
\]
\end{proposition}
\begin{proof}
Choose $K\subset\ker T$ of dimension $k=2r-c$. Write
$V=E\otimes\C^q$, of dimension $qr$, and let
$\mathcal G=\operatorname{Gr}_k(V)$. Consider the closed incidence
\[
 \mathcal I=\{(K',H)\in\mathcal G\times
        \operatorname{Gr}_{q-2}(\C^q):
                 K'\cap(E\otimes H)\ne0\}.
\]
For fixed $H$, the subspace $E\otimes H$ has dimension $(q-2)r$.
The locus of $k$-planes meeting it nontrivially is an irreducible
Schubert variety of codimension $c+1$ in $\mathcal G$.
Indeed, choosing an intersection line and then a $k$-plane
containing that line gives dimension
\[
 ((q-2)r-1)+(k-1)(qr-k),
\]
and a generic such $k$-plane meets that subspace exactly in that line.
Subtracting from $k(qr-k)$ gives $c+1$.
Local trivializations over the label Grassmannian show that
$\mathcal I$ is irreducible and
\[
       \dim\mathcal I=\dim\mathcal G+2(q-2)-(c+1).
\]

The projection $\mathcal I\to\mathcal G$ is surjective. If
$r\le q-2$, every nonzero tensor in $K'$ has rank at most $q-2$
and is therefore supported on some such $H$. If $r>q-2$, the projective
variety of $r$-by-$q$ matrices of rank at most $q-2$ has codimension
$2(r-q+2)$ in $\mathbb P(V)$. By the projective dimension theorem,
its intersection with $\mathbb P(K')$ has projective dimension at least
\[
             (2r-c-1)-2(r-q+2)=2q-5-c\ge0
\]
and is therefore nonempty.

Since the projection is proper and dominant, its generic fiber
has dimension $2q-5-c$, and by upper semicontinuity of fiber
dimension every fiber has at least that dimension. The fiber
over $K$ is contained in $\mathcal B_T$, which proves the proposition.
\end{proof}

\begin{corollary}[Critical reserve and target dimension]
\label{limits:critical-floor}
Suppose $q\ge3$, $2r>q-3$, and the complex bad-label set of
the core tensor is required to satisfy $\dim\mathcal B_T\le q-3$.
Assume the two dimension identities
\[
 C_0=c+q-2,\qquad N-s_n=C_0+3q-3.
\]
Then $c\ge q-2$ and $N-s_n\ge5q-7$. For $q=7$ the least
possible surplus under these requirements is $28$.
\end{corollary}
\begin{proof}
If $c\le q-3$, then $c<2r$ and $c\le2q-5$, and the preceding
proposition gives $\dim\mathcal B_T\ge2q-5-c\ge q-2$, a
contradiction. Thus $c\ge q-2$, and substitution gives
$N-s_n=c+4q-5\ge5q-7$.
\end{proof}

The corollary concerns the full complex label condition and the
specified target decomposition. It is not a lower bound on the
Euclidean dimension of an isometric embedding. It does not show that
six-label constructions fail, or that a construction protecting only
selected active planes obeys the same bound. It shows that increasing
the old rank under these requirements cannot improve $28$.

\subsection{Further directions}

The theorem treats closed manifolds with arbitrary smooth
positive metrics. The preceding bound identifies the source of
the constant within the present construction. Improving it requires
changing the full complex label condition, the coefficient tensor,
or the source and target decomposition. Extending the result to
noncompact manifolds requires an exhaustion argument with
compatible quantitative control. These questions remain open.

\appendix
\section{Exact algebraic calculations}
\label{appendix:certificates}

This appendix specifies the finite calculations used in the paper. The
matrices, polynomial coefficients, integer ranges, and reduction rules
are given in the body of the paper and in the procedures below.
All ranks and determinants are computed over $\Q$, except for
the modular cubic certificate identified below. All arithmetic is
exact.

Five Python programs reproduce these calculations. Their roles are as
follows.

\begin{enumerate}
\item \texttt{seed\_certificate.py} forms the rational orthogonal
projection defining the Tiles space, checks its partial-transpose
identity, excludes all thirty-two product-vector factor branches,
checks the six exceptional contractions, and computes the displayed
symmetric-evaluation and ordinary-operator minors. It also checks
the triple and the three pairwise skew-evaluation minors.

\item \texttt{cubic\_certificate.py} expands the determinant of the
seed matrix and forms the degree-five Jacobian multiplication matrix.
It checks rank $56$ modulo $1000003$ and the specified nonzero minor.
Full rank modulo a prime implies full rational rank, so the check
certifies the displayed algebraic smoothness proof over
$\C$, rather than sampling points on the cubic.

\item \texttt{exterior\_certificate.py} enumerates every admissible
short-tuple row for $4\le\ell\le15$. It checks $8427$ rows
directly; the remaining $330$ rows are covered by the uniform
single-evaluation lemma in the text. It also checks that the old-rank
slopes are nonnegative. The estimates for all larger tuple lengths are
the symbolic inequalities in the proof of
Theorem~\ref{ext:exterior}.

\item \texttt{core\_certificate.py} enumerates all seventeen pair
rows and forty-seven triple rows at $(r,c)=(12,5)$. After the
geometrically proved exclusions and corrections, the positive-overlap
minima are both six. The zero-overlap minima are nine and thirteen.
The proof in the text shows that the inequalities persist for
unbounded $r$, including the graph ranks thirteen and fourteen that
become available.

\item \texttt{pencil\_certificate.py} uses rational row reduction
to form the six constant-row coefficient pencils and checks that
their two-by-two annihilator matrices are nonsingular. Their
determinants are $9/2,1,-45/49,1,3,3/2$, in the order used in
the core section.
\end{enumerate}

These checks presuppose the parameter spaces, projection fibers,
and independent equation counts established in the text. In
particular, the added codimensions in the core program are inputs
from the geometric arguments, and a successful run verifies their
integer consequences. The independence of the equations and the
geometric realization arguments are proved in the preceding sections.

\subsection{Exact arithmetic conventions and the seed matrices}
\label{cert:integer-seed}

We specify the finite calculations independently of any
implementation. All matrix indices start at zero. A matrix is flattened
row by row, and tuples of indices are ordered lexicographically in
ascending order. Rational computations use exact fractions. Determinants can be
evaluated by Gaussian elimination: in each successive column choose the
first available nonzero pivot, exchange rows when necessary, and eliminate
below it. The determinant is the product of the pivots times the signs
of the row exchanges; a missing pivot gives zero. The same procedure is
used over the stated finite field, with division by nonzero field elements.

For all seed computations, the ordered coordinate basis is
\((u,v,z,w)\), and the four integer matrices are
\begin{equation}
\begin{aligned}
 M_0=\partial_u C&=\begin{pmatrix}1&1&0\\0&-2&0\\0&0&0\end{pmatrix},
&M_1=\partial_v C&=\begin{pmatrix}0&0&1\\0&-2&1\\0&0&0\end{pmatrix},\\
 M_2=\partial_z C&=\begin{pmatrix}0&0&0\\0&-2&0\\0&1&1\end{pmatrix},
&M_3=\partial_w C&=\begin{pmatrix}0&0&0\\1&-2&0\\1&0&0\end{pmatrix}.
\end{aligned}
\label{cert:seed-matrices}
\end{equation}
The integer slices \(\widetilde B_\rho\in\operatorname{Mat}_{4,3}\)
are given by
\[
 (\widetilde B_\rho)_{ib}=(M_i)_{\rho b},
 \qquad 0\le i<4,\quad 0\le\rho,b<3.
\]
These are the slices before the Gram normalization in the seed
construction. That normalization is an invertible change of the four
output coordinates and preserves the ranks being checked.

Let \(E_{bc}\) denote the elementary three-by-three matrix. We use the
symmetric basis
\[
 E_{00},\ E_{01}+E_{10},\ E_{02}+E_{20},\
 E_{11},\ E_{12}+E_{21},\ E_{22}
\]
and the skew basis
\(E_{01}-E_{10},E_{02}-E_{20},E_{12}-E_{21}\).
The twelve-by-eighteen symmetric evaluation matrix has columns
\(\operatorname{vec}(\widetilde B_\rho S)\), ordered first by
\(\rho=0,1,2\) and then by the displayed symmetric basis. Its minor on
columns
\(0,1,2,4,5,6,7,8,9,10,13,14\) is \(20\).
The twelve-by-nine triple skew evaluation matrix has columns
\(\operatorname{vec}(\widetilde B_\rho K)\), ordered first by
\(\rho=0,1,2\) and then by the displayed skew basis. Its minor on rows
\(0,1,2,3,4,5,6,7,10\) has determinant \(-4\).
For a pair \(\rho<\sigma\), the twelve-by-six skew evaluation matrix
has columns \(\operatorname{vec}(\widetilde B_a K)\), ordered first by
\(a=\rho,\sigma\) and then by the displayed skew basis. The
minors are
\[
\begin{array}{c|c|r}
(\rho,\sigma)&\text{selected rows}&\text{determinant}\\\hline
(0,1)&0,1,2,3,4,5&-4\\
(0,2)&0,2,3,6,7,10&-1\\
(1,2)&0,2,3,6,7,10&-4.
\end{array}
\]
These are the skew-evaluation assertions of
Lemma~\ref{ext:full-evaluation}.

For the ordinary operator in Lemma~\ref{ext:regularity}, the
ten-by-nine coefficient matrix has rows \((i,j)\), \(0\le i\le j<4\),
and columns ordered first by \((\rho,\sigma)\),
\(0\le\rho<\sigma<3\), then by \((b,c)\), \(0\le b<c<3\).
Its entries are
\begin{equation}
\begin{aligned}
 Q_{ij}^{\rho\sigma,bc}
 ={}& (\widetilde B_\rho)_{jb}(\widetilde B_\sigma)_{ic}
     -(\widetilde B_\sigma)_{jb}(\widetilde B_\rho)_{ic}\\
   &+(\widetilde B_\rho)_{ib}(\widetilde B_\sigma)_{jc}
     -(\widetilde B_\sigma)_{ib}(\widetilde B_\rho)_{jc}.
\end{aligned}
\label{cert:ordinary-entries}
\end{equation}
The determinant on its first nine rows is \(448\).
All these are determinants of specified integer matrices.

\subsection{The Jacobian multiplication matrix}
\label{cert:jacobian}

The polynomial coordinates in this computation are
\(x=(u,v,w,z)\), as in \eqref{ext:cubic-polynomial}; this order differs
from the seed basis \((u,v,z,w)\) in
\eqref{cert:seed-matrices}, and no permutation is applied to the
polynomial. Write \(f=\sum_\nu f_\nu x^\nu\), with unlisted
coefficients zero, and let
\[
 \mathcal M_d=\{\alpha\in\Z_{\ge0}^4:
                  \alpha_0+\alpha_1+\alpha_2+\alpha_3=d\},
\]
ordered lexicographically. The rows of the Jacobian multiplication
matrix are indexed by \(\beta\in\mathcal M_5\), and its columns are ordered first
by \(\rho=0,1,2,3\), then by \(\alpha\in\mathcal M_3\).
The entry, namely the coefficient of \(x^\beta\) in
\(x^\alpha\partial_\rho f\), is
\begin{equation}
 A_{\beta,(\rho,\alpha)}=
 \begin{cases}
 (\beta_\rho-\alpha_\rho+1)
       f_{\beta-\alpha+e_\rho},
       &\beta-\alpha\in\Z_{\ge0}^4,\\
 0,&\text{otherwise}.
 \end{cases}
 \label{cert:jacobian-entries}
\end{equation}
There are \(56\) rows and \(80\) columns. All rows together with the
fifty-six columns listed in the proof of Lemma~\ref{ext:cubic} give a
determinant of \(152546\) modulo \(1000003\). The modulus is prime,
as can be checked by trial division up to \(1000\).
Hence the corresponding integer determinant is nonzero. The implication
from this rank calculation to smoothness and to the absence of rank-one
seed matrices is proved in that lemma.

\subsection{Canonical bases for the six constant-row pencils}
\label{cert:canonical-pencils}

For a rational matrix \(T\), let \(\mathcal N(T)\) be its ordered
canonical nullspace basis, defined as follows. Compute the reduced row
echelon form, list the free columns in increasing order, and for each
such column set its free coordinate to one and all other free
coordinates to zero. The pivot coordinates are then the negatives of
the corresponding entries in the reduced matrix. This rule fixes both
the basis and its order.

For each of the six real vectors \(\lambda\) in
\eqref{ext:six-directions}, use the matrices
\eqref{cert:seed-matrices} to form
\[
 E_\lambda=(M_0\lambda\ M_1\lambda\ M_2\lambda\ M_3\lambda),
 \qquad (v_0,v_1)=\mathcal N(E_\lambda),
 \qquad C_i=\sum_{a=0}^3(v_i)_a M_a.
\]
Here \(E_\lambda\) has rank two. Let the columns of the three-by-two
matrix \(B\) be \(\mathcal N(\lambda^t)\), and put
\[
 R=B(B^tB)^{-1}.
\]
The matrix \(B^tB\) is invertible, since \(B\) is real and has
full column rank. This step concerns only the six displayed real
directions, not Gram matrices on arbitrary complex subspaces.
Define the three-by-four rational matrix
\begin{equation}
 (D_\lambda)_{\rho,\bullet}
 =\bigl((C_0R)_{\rho0},(C_0R)_{\rho1},
         (C_1R)_{\rho0},(C_1R)_{\rho1}\bigr),
 \qquad 0\le\rho<3.
 \label{cert:pencil-operators}
\end{equation}
Each \(D_\lambda\) has rank three, so its canonical nullspace
consists of one vector \(h\). Reshape it row by row as
\(H=\left(\begin{smallmatrix}h_0&h_1\\h_2&h_3\end{smallmatrix}\right)\).
This procedure gives the six four-tuples in
Lemma~\ref{core:row-pencils}, in the order printed there, and the
determinants
\[
 9/2,\quad1,\quad-45/49,\quad1,\quad3,\quad3/2.
\]
The three rows in \eqref{cert:pencil-operators} are the
row-by-row coordinates of the coefficient operators on the pencil and
its common row plane, and the equation \(D_\lambda h=0\) says that
\(H\) annihilates their hyperplane under the entrywise pairing.
Invertibility of \(H\) is unchanged by invertible changes of either
two-dimensional basis; the canonical choices above also fix
the numerical entries in the table.

\subsection{The exterior short-tuple enumeration}
\label{cert:exterior-enumeration}

For nonnegative integers \(R,h,u\), define the following finite integer
function, with an empty maximum interpreted as zero:
\begin{align*}
 K_q&=q(q-1)/2,\\
 \phi(q,h,u)&=
 \max_{0\le b\le q}\min\{b\max(q,u-q)+K_q,
                    (q-b)\max(q,h-q)+4K_q\},\\
 \mathfrak c(R,h,u)&=
 \max_{2\le q\le\min(R,h,u)}
 \min\{qu-q(q+1)/2,\ q(u-2)+1,\ \phi(q,h,u)\}.
\end{align*}
This is the cap in \eqref{ext:finite-cap}; its three terms are proved
in Lemma~\ref{ext:cokernel-caps}. The following pseudocode specifies
all loops, filters, and arithmetic for the short range. Intervals
include both endpoints, and \texttt{ceil} denotes the integer ceiling.
\begin{small}
\begin{verbatim}
for ell in 4,...,15:
    M = 6*ell - 5
    direct = symbolic = 0
    minimum = +infinity
    for (gamma,l) in [(0,0),(1,0),(1,1)]:
        e = (gamma-l)*ell;  t = (2-l)*ell
        for delta in 0,...,(3-gamma)*ell-1:
            h = (3-gamma)*ell-delta;  tau = delta+e
            for j in 0,...,t:
                L = tau-j;  u = t-j
                w = max(0,ceil((3*j-2*e)/2))
                if L<1 or 3*j>2*tau or w>delta: continue
                assert L-1 >= 0
                if gamma==0 and l==0 and j==0:
                    symbolic = symbolic+1
                    continue
                a = (3-gamma)*gamma-l*(5-gamma+l)
                b = L*M+6*ell-ell*a-(delta-w)*h-j*u
                b = b-cap(2*tau-3*j,h,u)
                excess = b-M-5
                assert excess > 0
                minimum = min(minimum,excess)
                direct = direct+1
    record(ell,direct,symbolic,minimum)
\end{verbatim}
\end{small}
Here \texttt{cap} is the function \(\mathfrak c\) defined above. The
outputs are the twelve rows printed in the proof
of Theorem~\ref{ext:exterior}: the direct and symbolic totals are
\(8427\) and \(330\), and the minimum at each length is
\(2\ell-1\). The symbolic rows are covered for every length by
Lemma~\ref{ext:pure-overlap}; the long-length estimates and the
nonnegative old-rank slopes in the theorem cover the unbounded ranges.
The finite enumeration involves no extrapolation in either variable.

\subsection{The core endpoint enumeration}
\label{cert:core-enumeration}

The row generator is \eqref{core:ranks}--\eqref{core:row-range}:
take \(\ell=2,3\), \((\gamma,l)=(0,0),(1,0),(1,1)\),
\(0\le\delta\le(\ell-1)(3-\gamma)\), and
\(0\le j\le\ell(2-l)\). Define
\[
 e=\ell(\gamma-l),\quad h=\ell(3-\gamma)-\delta,\quad
 u=\ell(2-l)-j,\quad L=\delta+e-j,\quad
 w=\max\{0,\lceil(3j-2e)/2\rceil\},
\]
and keep the rows with \(L\ge1\), \(j\le2L\),
and \(w\le\delta\). Put
\[
 R=\min(2L-j,u,h),\qquad
 \chi=\begin{cases}0,&R\le1,\\Ru-R(R+1)/2,&R\ge2,\end{cases}
\]
and let \(b\) denote the raw bound
\[
 b=Lr+c\ell-12-\ell\gamma(3-\gamma)+2l
          -(\delta-w)h-ju-\chi.
\]
Write \(k=(\gamma,l,\delta,j)\). In the following decision table the
first applicable rule supplies the revised bound
\(b'\). The last column gives the geometric proofs, including
independence of the added equations, that justify each rule.

\begingroup
\small
\renewcommand{\arraystretch}{1.25}
\begin{longtable}{@{}p{.26\textwidth}p{.34\textwidth}p{.32\textwidth}@{}}
\toprule
Condition & Revised bound or exclusion & Proof location \\
\midrule
\endhead
\(\gamma=1,l=0,\delta=0,j>0\)
 & Exclude: direct-sum injectivity.
 & Section~\ref{core:kernel-refinements}; Lemma~\ref{ext:seed}.\\
\(k=(1,0,1,2)\)
 & Exclude: the \(\mathcal P_0\) locus.
 & Section~\ref{core:kernel-refinements}; \eqref{core:p0-cost}.\\
\(\ell=2,\ k=(0,0,1,0)\)
 & \(b'=b+\min\{r-6,6\}\).
 & \hyperref[core:pair-one-relation]{Two generators and one relation}.\\
\(\ell=3,\ k=(0,0,1,0)\)
 & \(b'=b+\min\{\chi,8\}\).
 & \hyperref[core:triple-one-relation]{Three generators and one relation};
   Lemma~\ref{ext:saturation}.\\
\(\ell=3,\ k=(0,0,2,0)\)
 & \(b'=b+\min\{\chi+r-19,\ \chi-5,\ 7\}\).
 & \hyperref[core:triple-two-relations]{Three generators and two relations}.\\
\(k=(1,1,1,0)\)
 & \(b'=b+\chi+2\) if \(\ell=2\); \(b'=b+\chi\) if \(\ell=3\).
 & Section~\ref{core:kernel-refinements}.\\
Every other row
 & \(b'=b\).
 & \eqref{core:raw}.\\
\bottomrule
\end{longtable}
\endgroup

In the three-branch rule the three increments are
\(\chi+r-19=(\chi-10)+(r-9)\),
\(\chi-5=(\chi-11)+6\), and \(7=2+5\), respectively.
Thus the table records the separate alternatives proved in the
text; their codimensions are not added to one another.
The endpoint algorithm is:
\begin{small}
\begin{verbatim}
set r=12 and c=5
for ell in [2,3]:
    form every row in the stated finite ranges
    discard rows failing L>=1, j<=2*L, w<=delta
    count the remaining rows before applying the decision table
    apply the first matching decision-table rule to each row
    count exclusions and record all retained revised bounds
    assert every retained revised bound is greater than 5
    record the smallest retained revised bound
\end{verbatim}
\end{small}
It gives, respectively, \(17,47\) rows before the decision table,
\(2,3\) exclusions, \(15,44\) retained rows, and minimum \(6\) in
both cases. For zero overlap, evaluate
\eqref{core:zero-pair} for every integer \(5\le g\le9\), and
\eqref{core:zero-triple} for every integer \(5\le g\le12\).
The two minima are \(9\) and \(13\).
The proof of Proposition~\ref{core:main} treats separately the new
values \(g=13,14\) that occur when the old rank increases, and proves
persistence of the positive-overlap bounds by symbolic arguments.

These procedures give the arithmetic content of the
finite calculations. Their use in the dimension estimates rests on
the incidence and equation-independence proofs in the
body of the paper.

\section*{Acknowledgements}
Generative AI was used in developing the proofs. The finite calculations
are specified in Appendix~\ref{appendix:certificates} and can be
reproduced with the accompanying programs.

\end{document}